\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
\fi
\usepackage[a4paper,left=26mm,right=26mm,top=24.5mm,bottom=24.5mm,headheight=23pt,headsep=8mm]{geometry}
\usepackage{microtype,booktabs,enumitem,xcolor}
\usepackage{fancyhdr,titlesec}
\usepackage[bookmarksnumbered=true,linktoc=all]{hyperref}
\usepackage{bookmark,needspace}
\usepackage{array}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1}
\definecolor{accent}{HTML}{155967}
\definecolor{ink}{HTML}{182D38}
\definecolor{grayline}{HTML}{AABCC0}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Determinacy on Every Ordinal and the Ultrapower Axiom},
  pdfsubject={Ordinal-definable games, canonical inner models and comparison of measures},pdfauthor={Serafim Batzoglou},
  pdfkeywords={determinacy, ordinal definability, canonical models, Vopenka cardinal, Ultrapower Axiom, Martin measure}}
\setlist{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection.}}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.45em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 1pt}{4pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{grayline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{\fancyhf{}\fancyfoot[C]{\small\thepage}\renewcommand{\headrulewidth}{0pt}}
\newtheoremstyle{statement}{6pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{statement}
\newtheorem*{unified}{Main theorem}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}

\newcommand{\AD}{\mathsf{AD}}
\newcommand{\OD}{\mathrm{OD}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\GH}{\mathrm{GH}}
\newcommand{\VP}{Vop\v enka}
\newcommand{\tP}{\mathbb P}
\newcommand{\tQ}{\mathbb Q}

\newcommand{\one}{\mathbf{1}}
\newcommand{\cat}{\mathbin{{}^\frown}}
\newcommand{\forces}{\Vdash}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cut}[2]{#1\mathbin{|}#2}
\newcommand{\pow}{\mathcal P}
\newcommand{\ct}[1]{\mathcal P_{\omega_1}(#1)}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\dot{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Nexp}{\mathcal N}
\newcommand{\site}{\mathcal U}

\newcommand{\stage}{\mathsf F}

\newcommand{\ck}[1]{\check{#1}}
\newcommand{\cofomega}{E^\lambda_\omega}
\newcommand{\ccol}[1]{\operatorname{Col}(\omega,{<}#1)}
\newcommand{\scol}[1]{\operatorname{Col}(\omega,#1)}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\cf}{cf}
\DeclareMathOperator{\crit}{crit}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Con}{Con}
\DeclareMathOperator{\otp}{otp}

\DeclareMathOperator{\pr}{p}
\newcommand{\sect}[1]{\S\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\phead}[1]{\par\Needspace{3.8\baselineskip}\addvspace{7pt}\noindent{\bfseries\color{ink}#1.}\enspace\ignorespaces}
\newcommand{\guideentry}[2]{\noindent\hyperref[#1]{\makebox[1.65em][l]{\ref*{#1}.}#2}\nobreak\hfill\pageref{#1}\par}
\newcommand{\htop}{\Lambda}
\newcommand{\lean}[1]{\textup{\texttt{#1}}}
\newcommand{\ODD}{\mathsf{D}_{\mathrm{OD}}}
\newcommand{\parthead}[2]{\clearpage\pdfbookmark[1]{#2}{part#1}\noindent{\color{accent}\scshape Part #1}\enspace{\large\color{ink}\bfseries #2}\par\smallskip{\color{grayline}\hrule}\smallskip}
\title{Determinacy on Every Ordinal and the Ultrapower Axiom}
\author{Serafim Batzoglou}
\date{}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\rightmargin}{1.5em}}\item\small\noindent\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}
\newcommand{\TA}{\mathsf{TA}}
\newcommand{\UA}{\mathsf{UA}_{\rm ord}}
\newcommand{\quasi}{\mathcal Q}
\newcommand{\meas}{\mathcal U}
\newcommand{\Ket}{<_{\mathrm k}}
\newcommand{\cantor}{2^\omega}
\newcommand{\degrees}{\mathcal D}
\newcommand{\hart}{\mathfrak h}
\newcommand{\cone}{\operatorname{Cone}}
\begin{document}
\thispagestyle{firstpage}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\small\color{accent}\textsc{Set theory}\hfill Version 3\enspace$\cdot$\enspace 31 December 2026}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{.75pt}}\par
\vspace{9pt}
{\centering\fontsize{20.6}{24.5}\selectfont\bfseries\color{ink}
Determinacy on Every Ordinal\\[2pt]and the Ultrapower Axiom\par}
\vspace{7pt}
{\centering\large\href{https://orcid.org/0009-0009-1513-8452}{Serafim Batzoglou}\par}
\vspace{3pt}
{\centering\small Proofs, formalization and text by OpenAI Codex\enspace
\hyperref[provenance]{(contributions and sources)}\par}
\vspace{5pt}
\begin{abstract}
Can full choice coexist with determinacy for ordinal-definable games on every ordinal?
Assuming a \VP\ cardinal, we construct a transitive model \(W\) of
\(\ZFC\) in which every length-\(\omega\) game on a nonzero ordinal
is determined if its payoff is definable from ordinals and a countable
sequence of ordinals. The canonical inner model \(D=N^W\) of the
Berkeley Inner Model Theory Group~\cite{BIMT} satisfies dependent
choice and Taranovsky's axiom~\cite{Tar}. In \(D\), for every game
of this length on any nonempty set, one player wins with a referee
who may answer requests arbitrarily. This answers Taranovsky's
consistency question relative to the stated hypothesis.

In \(\ZF+\DC\) we show that Taranovsky's axiom implies the
Ultrapower Axiom on ordinals. In \(D\) any two countably complete
ultrafilters on the same ordinal admit an internal comparison.
On spaces of countable subsets of ordinals, two measures can fail
to compare even when one projects to the other. In \(W\) comparison fails at
every measurable \(\kappa\). Each normal measure belongs to a family
of at least \(2^\kappa\) pairwise incomparable normal measures with
the same restriction to \(D\) and the same Mitchell rank in \(W\).

Set forcing over a \(\ZFC\) ground that adds a countable sequence
of ordinals produces undetermined ordinal-definable games on every
sufficiently large regular cardinal. Over any countable transitive
model of \(\ZFC\) with unboundedly many extendibles we force the
continuum hypothesis while preserving the canonical model, ordinal-definable
payoffs on old sets of moves, the outcome of every old game and every
Mitchell order on normal measures. We construct a forcing-invariant
inner model \(I\) of \(\ZFC\)
contained in \(D\) and strictly contained in the generic \(\HOD\) of \(W\).
Every uncountable regular cardinal of \(W\) is Ramsey in \(I\).

Lean, Doppio and Nanoda checked the formal proofs of the joint
theorem for \(D,W\) and the main conclusions of Part~VIII
(\S\S\hyperref[vthreeproofs]{\ref*{vthreeinvariant}}--\ref{scope}).
\end{abstract}

\section{Introduction}\label{intro}

Two players take turns writing bits, forever. A set of infinite
binary sequences specifies which plays the first player wins.
The game is \emph{determined} if one player has a winning strategy.
Can two universes agree on all possible plays and strategies, yet
disagree on whether every such game is determined?

They can. Our inner universe \(D\) contains every real of the
outer universe \(W\). A binary play is a real, and a real can
code a strategy by listing its replies to all finite histories.
For every binary payoff in \(D\) we find a winning strategy in
\(W\). Its code is already in \(D\), where it wins against the
same plays.

What changes in \(W\) is which \emph{sets} of plays are available.
Among the additional payoffs is one that defeats every strategy
of either player. No such payoff is definable from ordinals alone.
This last assertion holds even when the players replace bits by
moves below any fixed nonzero ordinal.

\phead{The consistency question}
Taranovsky~\cite{Tar} asked whether a form of determinacy for
\emph{all} sets of moves and \emph{all} payoffs is consistent with
dependent choice. At each turn a player may ask a referee for an
element of a specified nonempty set. The player's instructions
must work for every answer. We answer this question by constructing the inner universe.
In the outer universe we obtain the length-\(\omega\) case of
Taranovsky's proposal for definable games of countable length.

\phead{Why measures enter the picture}
Take two zero-one probability measures defined on all subsets of
their respective spaces. Can we realize them as marginals of a
joint measure on \emph{all} subsets of the product, with conditional
measures of the same kind in both directions? This is a precise
test for comparing ultrapowers. In \(D\) we use the referee to
construct such a joint measure for any two measures on the same
ordinal. The implication from the game axiom to comparison requires
no large cardinal assumption.

\clearpage
\noindent{\large\bfseries\color{ink}The two universes of the \hyperlink{pairmain.2}{main theorem}}\par
\medskip
We write \(\ZF\) for Zermelo--Fraenkel set theory, \(\DC\) for
dependent choice and \(\ZFC\) for \(\ZF\) with full choice. The
Berkeley Inner Model Theory Group~\cite[Definition~2.2]{BIMT}
defines a canonical inner model \(N^V\) of a universe \(V\).
Our construction realizes the following properties together for
\emph{one} pair \(D=N^W\subseteq W\). Countability and power sets
are computed in the model under discussion.

\medskip
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.24}
\newcommand{\twocol}[1]{\multicolumn{2}{@{}>{\raggedright\arraybackslash}p{.764\linewidth}@{}}{#1}}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}@{\hspace{.026\linewidth}}>{\raggedright\arraybackslash}p{.366\linewidth}@{\hspace{.027\linewidth}}>{\raggedright\arraybackslash}p{.371\linewidth}@{}}
\toprule
\textbf{Feature} & \textbf{Inner model \(D=N^W\)} & \textbf{Outer model \(W\)}\\
\midrule
Axioms & \(\ZF+\DC\), full choice fails & \(\ZFC\)\\[3pt]
Common objects & \twocol{The same ordinals, reals, countable sequences of ordinals and ordinary strategies for binary games.}\\[3pt]
Large cardinals & \twocol{Each model has a proper class of extendible cardinals.}\\[3pt]
Size of the continuum & The reals cannot be wellordered. & The continuum hypothesis holds in this construction (\sect{vthreesplit}).\\[3pt]
Binary games & For every payoff one player wins by an ordinary strategy. & Some payoffs are undetermined. All ordinal-definable payoffs are determined.\\[3pt]
A game in \(D\) on any nonempty set & One player wins with a referee. & The same player has an ordinary winning strategy.\\[3pt]
Games on ordinals & \twocol{If the payoff is definable over \(W\) from ordinals and a countable sequence of ordinals, it belongs to \(D\) and one player has an ordinary winning strategy in \(W\).}\\[3pt]
Ultrapower Axiom on ordinals & Holds on every ordinal. & Fails at every measurable cardinal.\\[3pt]
Normal measures at a measurable \(\kappa\) of \(W\) & Restricting to subsets in \(D\) gives a normal measure in \(D\). There the Mitchell order wellorders all normal measures on \(\kappa\). & At least \(2^\kappa\) incomparable measures realize each attained pair of restriction and Mitchell rank in \(W\).\\
\bottomrule
\end{tabular}\par
\endgroup

\phead{Where comparison fails}
A \emph{measure} on \(I\) here is a countably complete ultrafilter,
equivalently a countably additive probability measure on all subsets
of \(I\) taking just the values zero and one. Identify it with the
collection of sets of measure one. In \(D\) any two measures on
an ordinal can be compared. Two changes can destroy this conclusion.

\emph{Keep the ordinal and pass to \(W\).} Fix a normal measure on
\(\kappa\) in \(W\). Knowing its answer on \emph{every} subset in
\(D\), even together with its Mitchell rank in \(W\), still leaves
at least \(2^\kappa\) mutually incomparable possibilities.

\emph{Stay in \(D\) and change the domain of the measures.}
The countable subsets of an uncountable ordinal include all subsets
of \(\omega\), hence a copy of the reals. Since the reals cannot be
wellordered in \(D\), we cannot relabel this space by an ordinal.
On such spaces we derive from Taranovsky's axiom a definable proper class of
measures, each projecting to all its predecessors, with no two
admitting an internal comparison.

\phead{Changing the size of the continuum}
Any set forcing over \(W\) that adds a countable sequence of ordinals
produces an undetermined ordinal-definable game on an ordinal
(\sect{vthreeground}).
\begingroup\small
\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\quad}ccccc}
 \text{Outer model} & W & \xrightarrow{\ \text{add Cohen reals}\ } & B
   & \xrightarrow{\ \text{add no reals}\ } & C\\
 \text{Size of the continuum} & \aleph_1 && \aleph_2 && \aleph_1\\
 \text{Canonical inner model} & D && J && J\\[2pt]
 \text{Referee determinacy in the inner model} & \text{Yes} && \text{Yes} && \text{Yes}\\
 \text{Ordinal-definable determinacy on all ordinals in the outer model}
   & \text{Yes} && \text{No} && \text{No}
\end{array}
\]
\endgroup
The first step changes the canonical model. The second adds an
enumeration of the same reals by \(\omega_1\), preserving \(J\)
and the outcome of every game in \(B\). For a normal measure on
\(\kappa\) in \(W\), even fixing its rank in \(W\), its restriction
to \(D\) and its extension's restriction to \(J\) leaves at least
\(2^\kappa\) possibilities (\cor{vthreeincomparable}).

The models \(B,C\) share an undetermined ordinal-definable game.
Can two such models of \(\ZFC\) with the same reals and canonical
inner model have different continuum sizes while both satisfy
ordinal-definable determinacy on every ordinal? This remains open. One countable
transitive model with continuum \(\aleph_2\) and the five conclusions
of the \hyperlink{pairmain.2}{main theorem} would suffice
(\sect{vthreeroute}).

\clearpage
\subsection{Determinacy in the two models}\label{twoworlds}

In the game \(G_X(A)\), players I and II alternately choose
elements of a nonempty set \(X\), starting with I. Player I wins
if the resulting sequence belongs to \(A\subseteq X^\omega\).
The game is \emph{determined} if one player has a strategy that
wins against every sequence of opposing moves.

There is a simple reason to restrict the payoffs in the presence
of choice. Consider a game on \(X=\{0,1\}\). Each strategy leaves
continuum many possible plays, since the opponent is free to
choose half the bits. There are only continuum many strategies
for the two players together. Wellorder them in order type
\(2^{\aleph_0}\). At each stage take a previously unused play
consistent with the current strategy and award it to the opponent.
Award the remaining plays arbitrarily. This is the diagonal
construction of Gale and Stewart~\cite{GS,MartinBook}.

The construction can be carried out from a wellordering of the
reals. Can it be carried out from ordinals alone? Recall that a
set is \emph{ordinal definable} (\(\OD\)) if a formula of set
theory defines it uniquely from finitely many ordinals. The formula
may quantify over all sets. Martin's determinacy theorem~\cite{Martin} restricts the
payoff to be Borel. Here we restrict the parameters in its
definition, with no bound on the complexity of the formula.

Write \(\ODD\) for the assertion
\begin{equation}\label{D}
  \forall\lambda\in\Ord\setminus\{0\}\quad
  \forall A\in\OD\cap\pow(\lambda^\omega)\quad
                G_\lambda(A)\text{ is determined}.
\end{equation}
The following result gives a negative answer to the question
about the diagonal construction, consistently with choice.

\begin{mainthm}[Determinacy with choice]\label{main}
Assume \(\ZFC\) and a \VP\ cardinal. There is a countable transitive
set \(W\) such that
\[
        W\models\ZFC+\text{a proper class of extendible cardinals}+\ODD .
\]
\end{mainthm}

All the ordinals, definitions, strategies and plays in \eqref{D}
are interpreted in the \emph{same} \(W\). Countability of \(W\)
is an assertion in the ambient universe. Inside \(W\) there is
no ordinal bound on the extendible cardinals. Such a cardinal
\(\kappa\) admits, for each \(\eta>\kappa\), an elementary embedding
of the rank \(V_\eta\) into a higher rank that fixes the ordinals
below \(\kappa\) and sends \(\kappa\) above \(\eta\)
\cite[\S27]{Bagaria}. An elementary embedding preserves the
truth of first-order formulas with parameters. For a \VP\ cardinal
\(\Omega\) and any \(A\subseteq V_\Omega\), there is a
\(\kappa<\Omega\) with such embeddings respecting \(A\) for all
\(\kappa<\eta<\Omega\), both ranks below \(\Omega\)
\cite[Definition~6 and Proposition~7]{BT}. We give the equivalent
structure formulation in \sect{scope}.

To allow arbitrary payoffs we must reconsider what a player
may do. Given a nonempty family \(\mathcal F\) of nonempty sets,
play on \(\mathcal F\cup\bigcup\mathcal F\). If the first two
moves are \(A,x\), let I win exactly when \(A\in\mathcal F\)
and \(x\notin A\). Every opening has a winning reply, so I cannot
force a win. An ordinary winning strategy for II would give a
choice function for \(\mathcal F\). Determinacy
for all such games would imply choice, which in turn gives the
undetermined binary game above.
This difficulty motivates Taranovsky's proposal~\cite{Tar} and
the formulation in terms of states in the Berkeley group's
\emph{Determinacy beyond the continuum}~\cite[\S\S1--2]{DetCon}.

\begin{definition}[Taranovsky~\cite{Tar}]\label{weakdef}
A \emph{referee strategy}, or \emph{weak quasistrategy}, allows
a player to specify a nonempty set before each of that player's
moves. A referee returns an arbitrary member of the set. The
strategy then prescribes a move. Both the requests and the moves
may depend on the previous play and on all answers so far.
The instructions form a set and must win for \emph{every}
sequence of answers. Taranovsky's axiom \(\TA\) asserts that
one player has such a winning strategy in every \(G_X(A)\).
\end{definition}

In the choice game II requests an element of \(A\) if
\(A\in\mathcal F\) and otherwise repeats \(A\). In longer games the ability to remember a referee's
answer matters, since the move may reveal only part of it.
Dependent choice (\(\DC\)) lets us play two such strategies against
each other, so they cannot both win. Full choice allows the
player to fix a wellordering of all possible answers and dispense
with the referee. To use this observation across two models we
must know that the larger model introduces no new plays or
answer sequences for the strategy in question.

\begin{mainthm}[The canonical inner model]\label{companion}
One can choose the \(W\) of \thm{main} so that \(D=N^W\)
satisfies \(\ZF+\DC\), contains every payoff in \eqref{D} of \(W\),
and contains every countable sequence in \(W\) of elements of \(D\).
For every nonempty \(X\in D\) and \(A\in D\) with
\(A\subseteq X^\omega\), the same player has
\begin{enumerate}
\item a winning referee strategy for \(G_X(A)\) in \(D\),
\item an ordinary winning strategy for \(G_X(A)\) in \(W\).
\end{enumerate}
\end{mainthm}

In particular, \(D\) and \(W\) have the same binary plays and
the same ordinary binary strategies, since all of these are coded by reals.
They cannot have the same binary payoffs. An undetermined payoff
constructed in \(W\) by the Gale--Stewart argument~\cite{GS}
must be absent from \(D\), for otherwise \thm{companion} would
supply a winning strategy in \(W\).

We have \(D\models\TA\). This answers Taranovsky's consistency
question~\cite{Tar} under the stated large cardinal hypothesis.
For his proposal about ordinal-definable games of arbitrary
countable length, the result here concerns length \(\omega\).

\subsection{Comparison of measures}

To see the force of \(\TA\), consider two measures \(U,V\) on
sets \(I,J\). We want a measure \(H\) on \(I\times J\) with
marginals \(U,V\) that we can calculate by conditioning on
\emph{either} coordinate. Given a relation \(E\subseteq I\times J\),
write \(E_i\) for its row at \(i\) and \(E^j\) for its column at
\(j\). We seek measures \(Q_i\) on \(J\) and \(P_j\) on \(I\)
such that
\[
 E\in H
 \quad\Longleftrightarrow\quad
 \{i:E_i\in Q_i\}\in U
 \quad\Longleftrightarrow\quad
 \{j:E^j\in P_j\}\in V .
\]
The two families must work for every \(E\).

Even when \(U=V\), using this same measure in every row and
column may fail. If all strict tails of an ordinal have measure
one, the relation \(i<j\) has large rows and small columns.
Allowing the conditional measures to depend on the index changes
the answer. Point masses at the respective indices give a common
measure concentrated on the diagonal.

There is a second interpretation of this problem. A measure
\(U\) identifies functions that agree on a set in \(U\).
The resulting structure is the \emph{ultrapower} by \(U\).
Can one iterate each of two ultrapowers once more, using a
measure internal to each, so that they have a common target
and agree on the original universe? This is the problem of
\emph{internal comparison}. For a fixed ordinal, Goldberg proved that comparison
for all pairs is equivalent to the existence of such conditional
measures for all pairs
\cite[Definitions~3.1--3.2 and Proposition~3.3]{Gold}.
We prove the equivalence for each individual pair on arbitrary
supports in \(\ZF\).
The Ultrapower Axiom on ordinals, denoted by \(\UA\), asserts
that any two measures on the same ordinal admit such a comparison.

The \emph{support} of a measure here is the set on which it is
defined. A map \(p:J\to I\) \emph{projects} \(V\) to \(U\) if
\(A\in U\) precisely when \(p^{-1}[A]\in V\).
Write \(\ct X\) for the set of at most countable subsets
of \(X\), including \(\varnothing\). A measure on \(\ct X\) is
\emph{fine} if almost every \(s\) contains \(x\), for each fixed
\(x\in X\). It is \emph{diagonally normal} if, whenever \(A_x\)
has measure one for each \(x\in X\), almost every \(s\) belongs
to every \(A_x\) with \(x\in s\). Thus a requirement may depend
on an element of the very set being tested.

A \emph{normal measure} on a cardinal \(\kappa\) contains all
strict tails and satisfies the analogous diagonal condition with
\(s=i<\kappa\) and \(x<i\). An uncountable cardinal \(\kappa\)
is \emph{measurable} if it carries an ultrafilter containing no
singleton and closed under intersections indexed by any ordinal
below \(\kappa\). Under \(\DC\) this is equivalent to carrying a
normal measure (see the proof of \thm{bare}(i) and
\cite[Theorem~10.20]{Jech}).

The Mitchell order puts a normal measure \(U\) below \(V\) if
\(U\) occurs in the ultrapower by \(V\). The Ketonen order
compares general measures on an ordinal by expressing one as an
average of measures concentrated on smaller initial segments.
We use Goldberg's formulations without choice~\cite[\S3]{Gold}.

In \(W\) the Mitchell rank of \(U\) is the least ordinal strictly
above the ranks of all its predecessors. If two distinct normal
measures on the same cardinal admit an internal comparison, one
must precede the other in the Mitchell order (\lem{orient}).
For such a pair, equal rank therefore rules out internal comparison.

\Needspace{25\baselineskip}
\pdfbookmark[2]{Main theorem}{pairmain}
\begin{unified}
Assume \(\ZFC\) and a \VP\ cardinal. There is a countable
transitive set \(W\) such that, for \(D=N^W\), all the following
hold together.
\begin{enumerate}
\item \(W\) satisfies \(\ZFC\) with a proper class of extendibles.
For every nonzero ordinal \(\lambda\) of \(W\), every payoff on
\(\lambda\) definable over \(W\) from ordinals and a countable
sequence of ordinals in \(W\) admits an ordinary winning strategy
for one of the players in \(W\).
\item \(D\) satisfies \(\ZF+\DC+\TA\) with a proper class of
extendibles. It contains all the payoffs in (i) and every
countable sequence in \(W\) of elements of \(D\). In each game
in \(D\) the player who wins there with a referee wins in \(W\)
by an ordinary strategy.
\item In \(D\), \(\UA\) holds. The Ketonen order wellorders the
measures on each ordinal, and the Mitchell order wellorders the
normal measures on each cardinal.
\item In \(D\), for every set \(X\) there is a unique fine
diagonally normal measure \(\quasi_X\) on \(\ct X\).
There is a definable strictly increasing unbounded sequence
\((\lambda_\xi:\xi\in\Ord)\) such that for every \(\xi<\eta\)
the map \(s\mapsto s\cap\lambda_\xi\) projects
\(\quasi_{\lambda_\eta}\) to \(\quasi_{\lambda_\xi}\),
but these measures admit no internal comparison.
\item In \(W\), \(\UA\) fails. At every measurable \(\kappa\)
of \(W\), each normal measure \(U\) has a normal trace
\(T=U\cap\pow(\kappa)^D\) in \(D\). For each realized pair
of a trace and a Mitchell rank in \(W\), at least
\((2^\kappa)^W\) normal measures in \(W\) have that trace and
rank. They form a Mitchell antichain, and no two distinct
members admit an internal comparison in \(W\).
\end{enumerate}
\end{unified}

\subsection{Two ways in which comparison fails}

Fix a measurable cardinal \(\kappa\) in \(W\) and a normal measure \(U\) on it.
Its trace \(T\) witnesses measurability in \(D\) and compares there
with every measure on \(\kappa\).

\emph{Change the support, keeping the universe fixed.}
Relabeling extends ordinal comparison to all wellorderable
supports in \(D\) (\cor{crossordinal}). We cannot relabel \(\ct\kappa\)
this way since it contains \(\pow(\omega)\) (see the proof of
\lem{capturepoint}). For every cardinal \(\tau>\kappa\) in \(D\), the map
\[
 \ct\tau\ \longrightarrow\ \ct\kappa,\qquad t\longmapsto t\cap\kappa
\]
projects \(\quasi_\tau\) to \(\quasi_\kappa\). Draw \(t\) with law
\(\quasi_\tau\) and set \(s=t\cap\kappa\). Could a different joint law
with the same marginals admit conditioning in both directions?
By \thm{disintegration} it too would satisfy \(s=t\cap\kappa\)
almost surely and hence be the same law. Yet conditioning \(t\)
on \(s\) fails already at the next cardinal, ruling out internal
comparison (\thm{bare}(i)).

\emph{Change the universe, keeping the support fixed.}
In \(W\) ask how to extend \(T\) from \(\pow(\kappa)^D\) to
\(\pow(\kappa)^W\). Even prescribing the rank of \(U\) in
\(W\) leaves the incomparable extensions in (v). No equality
of ranks across models is involved, and we do not assert that
every normal measure of \(D\) has an extension.

These failures have different explanations. The first follows
from the same game axiom that gives comparison on ordinals.
The second depends on how we construct \(W\). At every regular
uncountable cardinal \(\kappa\) in \(W\) we obtain one sequence
\((A_i:i<\kappa)\) of subsets of \(\kappa\) with the following
property. Call an ultrafilter \emph{uniform} if each of its
members has size \(\kappa\). If a nonempty family \(\mathcal F\)
of uniform ultrafilters on \(\kappa\) is definable over \(W\)
from parameters in \(D\), every subset of \(\kappa\) occurs
as \(\{i:A_i\in U\}\) for some \(U\in\mathcal F\). For any realized pair
\((T,\alpha)\), the normal measures with trace \(T\) and rank
\(\alpha\) in \(W\) form just such a family. Indeed, the
parameters \(T,\alpha,\kappa,\pow(\kappa)^D\) all belong to
\(D\). Since different patterns require different measures,
the family has size at least \((2^\kappa)^W\).

\subsection{How determinacy produces comparisons}

Goldberg proved that \(\ZF+\AD^+\) gives ordinal comparison below
\(\Theta\), the first nonzero ordinal onto which the reals do
not map. He also obtained comparison on all ordinals in
\(L(\mathbb R)\) assuming ambient \(\ZFC\) and determinacy in
\(L(\mathbb R)\)~\cite[Introduction, Theorem~4.13 and Corollary~4.20]{Gold}.
Here \(\AD\) is determinacy for games on the integers, and
\(\AD^+\) is Woodin's strengthening
\cite[\S1]{Gold}. Our hypothesis instead permits games on arbitrary
sets with a referee. From \(\ZF+\DC+\TA\) we obtain comparison on
\emph{all} ordinals without any hypothesis on how the universe is
defined. In particular the implication applies inside \(D\) once
we know \thm{companion}.

\Needspace{5\baselineskip}
A simple game already produces a measure. Two players
alternately name countable subsets of \(X\), forming a union
\(s\). Given \(S\subseteq\ct X\), player II wants \(s\in S\).
The families \(S\) for which II can win with a referee form
the quasi-club measure \(\quasi_X\). Taranovsky~\cite{Tar}
has I aim for \(S\), and the Berkeley group~\cite[\S1]{DetCon}
uses single moves in \(X\). We prove the equivalence of the
game descriptions in \lem{quasi}.
Fineness is visible in the rules. To ensure that a given
\(x\) belongs to the union, II need only include it on the
first move.

Let \(U\) be a measure on an ordinal \(\delta\). Take a countable
list \(s\subseteq\pow(\delta)\) with \(\delta\in s\) and \(s\)
closed under complements. By countable completeness the point
\[
                  m_U(s)=\min\bigcap (U\cap s)
\]
exists and answers every question on the list correctly.
For \(A\in s\) we have \(m_U(s)\in A\) exactly when \(A\in U\).
Comparing these minima for \(\quasi_{\pow(\delta)}\)-almost every
\(s\) gives a wellorder, as in the Berkeley group's construction
on the canonical algebra~\cite[Proposition~3.2]{BIMT}. We use
this order to code measures by ordinals. Only after constructing
the conditional measures do we identify it with the Ketonen order.

In a sufficiently high rank take a countable elementary
substructure \(M\) containing \(U,V,\delta\), the coding and
the strategies used below. Any existential assertion true in
the rank with parameters from \(M\) has a witness in \(M\).
We seek points \(a,b\) giving the correct answers for \(U,V\)
on \(s=M\cap\pow(\delta)\). Their minimality will follow later
(\thm{ket}). If the row family belongs to \(M\), then for each
relation \(E\subseteq\delta\times\delta\) in \(M\) the set
\(\{i:E_i\in Q_i\}\) is on the list. It belongs to \(U\) exactly
when \(E_a\in Q_a\). We want this to mean \(b\in E_a\), but
\(a\) may lie outside \(M\), so \(E_a\) may be missing from the list.

The game of growing tuples (Lemmas~\ref{tuples} and~\ref{control})
gives \(a\) and an elementary substructure \(B_a\) containing
\(a\) and the relevant objects of \(M\). Every ordinal in \(B_a\)
has the form \(f(a)\) for a function \(f\in M\). Construct
\(b,B_b\) similarly. The cut-and-choose game (\lem{capturepoint})
gives a measure in \(B_a\) agreeing with \(b\) on every subset
of \(\delta\) in \(B_a\), including \(E_a\). The ordinal code
of this measure belongs to \(B_a\), so it equals \(f(a)\) for
some \(f\in M\). Decoding \(f\) at every index gives the whole
row family \(i\mapsto Q_i\) in \(M\). Reversing the roles gives
the column family in \(M\). By elementarity, any disagreement
would have a witness \(E\in M\). Yet for each such \(E\) both
calculations test whether \((a,b)\in E\).

For measures on countable subsets a different test is needed.
We prove the uniqueness of \(\quasi_X\) among fine diagonally
normal measures and give a criterion for comparing two of
them using just their bases. A consequence is an exact answer for spaces of words.
For ordinals \(2\le\gamma\le\lambda\), write \(\gamma^\omega\)
for the set of countable sequences in \(\gamma\). Then
\[
 \quasi_{\gamma^\omega}\text{ and }\quasi_{\lambda^\omega}
       \text{ compare internally}
 \quad\Longleftrightarrow\quad
        \text{there is a surjection }\gamma^\omega\to\lambda .
\]
Thus for \(\gamma=2\) comparison holds exactly for
\(2\le\lambda<\Theta\).
This calculation concerns countable sets of \emph{words}.
For countable sets of \emph{ordinals}, the failure above a
measurable cardinal also holds starting at \(\Theta\) and each
of its finite cardinal successors.

A related distinction already appears under \(\ZF+\AD\), without
assuming dependent choice. Martin's measure declares a set of
Turing degrees large if it contains a cone, the set of all
degrees above some fixed degree~\cite[Theorem~3.1]{Jackson}. We show that a measure on a
wellorderable set compares with Martin's measure precisely when
it is closed under intersections indexed by the reals. In
particular Martin's measure does not compare with its classical
projection to the club measure on \(\omega_1\)
described by Blass~\cite{Blass}. Indeed, the complements of
the singletons in \(\omega_1\) have club measure one
\cite[\S1.1]{Gold}. Since countable ordinals have real codes,
these sets form a real-indexed family with empty intersection.
Thus a projection can give a map between ultrapowers even when
no internal comparison is possible.

\subsection{Parameters and the set of moves}\label{examples}

The extra parameter in clause (i) of the main theorem allows
every real in \(W\). An arbitrary set parameter would allow us to
name the payoff itself. Three examples illustrate the precise
scope of the result.

\phead{A definable payoff with no definable winning strategy}
Ordinal definability itself can be expressed by a formula.
A unique definition reflects to some rank \(V_\theta\) containing
the object and the parameters. Conversely a unique definition
in \(V_\theta\) gives a definition in the universe using \(\theta\)
and the formula code as additional ordinals
\cite[Theorem~12.14 and (13.25)]{Jech}.

In \(W\) there must be a real which is not ordinal definable.
Otherwise \(\HOD\), the inner model of hereditarily
ordinal-definable sets, would contain all binary plays and all
ordinary binary strategies, since strategies can be coded by reals.
It satisfies \(\ZFC\)~\cite[Theorem~13.26]{Jech}. Performing
the diagonal construction there would give an ordinal-definable
payoff still defeating every strategy in \(W\), contrary to
\thm{main}.

Now let I win if the sequence of I's own bits is not ordinal
definable. The rule uses no parameters. Player I wins by playing
any one of the reals just proved to exist. Playing an ordinal-definable
winning strategy against constant zero replies would produce an
ordinal-definable real, a contradiction. In fact no play in the
payoff is ordinal definable, since its even subsequence would
then be ordinal definable. This also shows that
\(\HOD^W\subsetneq D\subsetneq W\), once we establish the
inclusion \(\HOD^W\subseteq D\).

\phead{Relabeling the moves}
Choice makes every set of moves bijective with an ordinal.
Relabeling preserves the existence of winning strategies, but
can destroy definability of the payoff. In \(\ZFC\) take
\(X=\pow(2^\omega)\sqcup 2\). Require I to name an undetermined
binary payoff \(B\) on the first move. The two players then
play the binary game for \(B\), with II now moving first and
trying to land in \(B\). The first illegal move loses.
This rule again uses no parameters.

A winning strategy for I would choose a particular \(B\) and
win that game for its second player. A winning strategy for II,
after any legal opening, would win that \(B\) for its first
player. Legal openings exist by the diagonal construction.
Hence neither player can win. In \(W\) \emph{every} relabeling
of this game by an ordinal produces a payoff outside \(\OD\).

\phead{A game beyond the continuum}
In \(W\) put \(\lambda=(2^{\aleph_0})^+\). There are too few
reals even to name all first moves. For an \(\OD\) subset
\(S\) of \(\lambda\), let the players choose ordinals below
\(\lambda\), with I winning if their supremum belongs to \(S\).
The ordinals below \(\lambda\) closed under the winning responses
contain a club, that is, a closed unbounded set
\cite[Chapter~8]{Jech}. At each point of this club of cofinality
\(\omega\), the opponent can play a sequence cofinal in that
point. Closure keeps the replies below it. Thus membership
in \(S\) is constant on these points.
The same idea yields Taranovsky's consequence~\cite{Tar}
that \emph{every} regular uncountable cardinal of \(W\) is
measurable in \(\HOD^W\). This assertion about \(\HOD^W\)
gives no conclusion here about \(\UA\) in that model.

\subsection{The construction of the two models}

The main difficulty is to obtain \(\TA\) in the prescribed
canonical model. The Berkeley Inner Model Theory Group constructs
\(N^V\) from canonical sets of ordinals and the club filters on
countable subsets~\cite[Definition~2.2]{BIMT}. Assuming a proper
class of supercompact cardinals in \(V\), the group proves that
every set of reals in \(N^V\) is universally Baire in \(V\) and
that \(N^V\) satisfies determinacy for games with real moves
\cite[Theorem~2.10 and Corollary~2.11]{BIMT}.

The latter conclusion already gives referee strategies in
\(N^V\) for games whose move set is a surjective image of the
reals there. Given the surjection, play the game on reals,
requesting a preimage of each opposing move and applying the
surjection to one's own reply. To treat larger move sets we
first prove an exterior determinacy theorem. It applies to
any background \(V\) with the indicated large cardinals and
supplies ordinary strategies in \(V\). To obtain referee
strategies in \(N^W\) we will use a specific construction of
\(W\).

A \emph{tree} \(T\) on \(X\times Z\) is a set of pairs of finite
strings of equal length, closed under simultaneous restriction.
Let \([T]\) denote its set of infinite branches. The \emph{projection}
of \(T\) is
\[
  \pr[T]=\{x\in X^\omega:\exists u\in Z^\omega\ \forall n<\omega\
                       (x\res n,u\res n)\in T\}.
\]
For an ordinal \(\mu\), a \emph{complementing pair at \(\mu\)}
for \(A\subseteq X^\omega\) consists of trees \(T^+,T^-\) with
ordinal witness alphabets whose projections in the ground universe
are \(A\) and \(X^\omega\setminus A\), respectively. We require
their projections to partition \(X^\omega\) in every extension by
a forcing of ground cardinality at most \(\abs\mu\). Both the play
\(x\) and the witness \(u\) in the display may be new in the extension.
We also call the two trees \emph{absolute complements} at that bound.

\Needspace{13\baselineskip}
\begin{mainthm}[Exterior determinacy]\label{external}
Assume that \(V\) satisfies \(\ZFC\) and has a proper class of
supercompact cardinals. Let \(N=N^V\) be the canonical model of the Berkeley Inner
Model Theory Group~\cite[Definition~2.2]{BIMT}. For every nonempty
\(X\in N\) and every \(A\in N\) with \(A\subseteq X^\omega\),
the following hold in \(V\).
\begin{enumerate}
\item For every ordinal \(\mu\) there is a complementing pair at
\(\mu\) for \(A\).
\item One of the players has an ordinary winning strategy for \(G_X(A)\).
\item The payoff \(A\) has homogeneous tree representations of
arbitrarily high completeness.
\end{enumerate}
\end{mainthm}

A homogeneous representation assigns to each position of length
\(n\) a measure on \(Z^n\) for a fixed witness set \(Z\). Along a
play the measures project to one another. The play belongs to
the payoff exactly when every sequence of measure-one sets
\(B_n\), one at each length, admits a single \(v\in Z^\omega\)
with \(v\res n\in B_n\) for all \(n\). This is well-foundedness
of the tower of measures~\cite[Definitions~1.1--1.4]{Steel}.

The distinction between trees and strategies is crucial. If
we restrict the moves to a smaller alphabet, a winning strategy
may prescribe a move outside it. The trees still test both
outcomes of every remaining play. Neeman's projection
theorems~\cite[Corollaries~6.7 and~6.10]{Neeman} then recover
a strategy for the restricted game.

Taranovsky proposed restoring choice by forcing to pass from
referee strategies to ordinary strategies~\cite{Tar}. Our proof
obtains the ordinary strategies first. Starting from a \VP\
cardinal, we construct a model \(D\) of \(\ZF+\DC\) and restore
choice by forcing over it. The resulting \(W\) has unboundedly
many extendibles, hence unboundedly many supercompacts
\cite[Lemma~27.1]{Bagaria}. The forcing adds no countable lists
of elements of \(D\). By the symmetry of the forcing
(\thm{restore}(ii)), each payoff in clause (i) of the main
theorem belongs to \(D\). At this point we know only
\(N^W\subseteq D\), whereas
\thm{external} applies to payoffs in \(N^W\). We need a way
to treat the games in the potentially larger model \(D\).

At each stage the same formula, evaluated in the ground,
defines the canonical model of the extension independently of
the generic filter (\thm{restore}). Starting with \(V_\Omega\)
for a \VP\ cardinal \(\Omega\), we iterate this operation,
taking intersections at limits. Only after passing to a countable
copy do we choose the generic filter giving \(W\). The ground
for this forcing occurs at a limit index \(\kappa\) in the
copied sequence, with
\[
             D=M_\kappa=\bigcap_{t<\kappa}M_t,
                   \qquad N^W=M_{\kappa+1}.
\]
For given game data \(X,A\) in \(D\), there is an elementary
embedding \(q\) between suitable ranks that respects the indexed
sequence and has least moved ordinal \(\kappa\). Since
\(q(\kappa)>\kappa\), the images \(q(X),q(A)\) belong to
\(M_{q(\kappa)}\subseteq N^W\). Since \(q\) fixes each earlier
index, approximation puts the same graph \(f=q\res X\) in
each earlier model and hence in \(D\). For every play \(x\)
on \(X\) in \(W\) we now have
\[
                x\in A\quad\Longleftrightarrow\quad f\circ x\in q(A).
\]
Indeed \(x\) belongs to \(D\) and \(q\) fixes \(\omega\).
The two trees for the image game pull back along \(f\). Their
witnesses work unchanged even in forcing extensions containing
plays on which \(q\) is undefined.

This gives ordinary winners in \(W\) for all games in \(D\).
Each winning strategy belongs to some bounded stage \(D[G_b]\)
and already wins there, since the plays are unchanged. The
partial order \(P_b\) that adds \(G_b\) belongs to \(D\) and is
countably closed there. Some condition in \(P_b\) forces a
particular name to be a winning strategy. Starting from this condition, the player asks
the referee at each turn for a stronger condition and the move it
forces the strategy to play. Countable closure gives one condition
certifying all these moves together (\lem{nameweak}). Thus the
player wins with a referee in \(D\).

To prove \(D\subseteq N^W\) we return to the union
game. For any such game in \(D\), the winning side contains
a closed unbounded family of countable sets in \(W\).
In \sect{fixed} we replace each exterior test needed to recognize
a canonical set of ordinals by a test in \(D\) agreeing with
it on such a family. This gives agreement on sets of ordinals.
Coding the restrictions of the embeddings by ultrafilters then
gives agreement on all sets. The same union games thus supply
both the measure used to compare least points and the decisions
that identify the model in which the comparison holds.

\clearpage
\subsection{Organization of the proof}

The comparison arguments come first because they require no
construction of a model. In Part~I we derive ordinal comparison
and the two wellorderings from the game axiom. Part~II treats
Martin's measure and the obstruction to comparison along
projections. Part~III gives the general criterion for canonical
measures and computes it for words and for several classes of
ordinals.

On a first reading, assume the restoration theorem (\thm{restore}). In Part~IV the
exterior game theorem (\thm{external}(i)--(ii)) and the moving
index give ordinary strategies in \(W\) (\prop{diaggames}).
In Part~VI forcing names give referee strategies in \(D\)
(\prop{weakdiag}) and club tests give \(D=N^W\) (\sect{fixed}).
Part~VII proves multiplicity in \(W\) and completes the main
theorem. Return to Part~V, the proof of \thm{restore}, for the
two restorations used in \sect{fixed}.1 (\S\S\ref{lift}--\ref{comparison})
and the iteration used in \sect{outside}.2 (\S\S\ref{step}--\ref{iteration}).

Two further results can be read separately. In \sect{consequences}
we study continuous reducibility of payoffs from \(D\) in \(W\),
as suggested by Taranovsky~\cite{Tar}. There is no infinite strict
descent, although a single binary payoff has a proper class of
degrees below it. Section~\ref{homog} proves the homogeneity
assertion of \thm{external} in its general background.
Part~VIII asks what happens to plays, winners and definable
payoffs under further forcing. Section~\ref{vthreeground}
explains the cost of adding a play. Section~\ref{vthreecompanion}
changes the size of the continuum while preserving the outcome
of each old game. Section~\ref{vthreeinvariant} locates the
undetermined payoff outside the new canonical model.

Two consequences concern smaller universes. In \(\ZFC\),
ordinal-definable integer determinacy gives the first two instances
of the generalized continuum hypothesis in \(\HOD(x)\) for all
reals \(x\) computing a suitable fixed real. Assuming ordinal-definable
determinacy on an infinite ordinal \(\nu\), we can prescribe the
even entries of \(y\in\nu^\omega\) and obtain both equalities
and ordinal-definable integer determinacy in \(\HOD(y)\)
(\thm{vthreeletters}). For the parameter-free intersection \(I\) of
\sect{vthreeinvariant}, every uncountable regular cardinal \(\chi\)
of \(W\) is Ramsey in \(I\) and \(V_\chi^I\prec I\).

\medskip
\begingroup\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.27}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.38\linewidth}@{\hspace{.025\linewidth}}p{.595\linewidth}@{}}
\toprule
\textbf{Hypothesis} & \textbf{Conclusion and proof}\\
\midrule
\(\ZF\) &
Product characterization of internal comparison
(\thm{criterion}).\\
\(\ZF+\DC+\TA\) &
Ordinal comparison, wellorderings and uniqueness
(\thm{gameUA}). Incomparable measures with coherent
projections (\thm{classtower}). Exact comparison tests
(\thm{twohit} and Theorems~\ref{words}--\ref{bare}).\\
\(\ZF+\AD\) &
Comparison with Martin's measure (\thm{martincrit}).\\
\(\ZFC\) with unboundedly many supercompacts &
Trees and ordinary strategies for games of the canonical
model (\thm{external}).\\
\(\ZFC\) with a \VP\ cardinal &
A single pair \(D\subseteq W\) with the game and comparison
properties of the \hyperlink{pairmain.2}{main theorem}
(Theorems~\ref{main}, \ref{companion} and~\ref{many},
and \sect{return}).\\
\bottomrule
\end{tabular}\par
\endgroup

\medskip
\noindent\textbf{Sections of the paper}\par
\begingroup\small
\begin{center}
\begin{minipage}[t]{.485\linewidth}
\guideentry{products}{Product measures and ultrapowers}
\guideentry{trace}{Games and fine measures}
\guideentry{ordinals}{Comparison on ordinals}
\guideentry{realtest}{Martin's measure}
\guideentry{tower}{Projections and disintegration}
\guideentry{intrinsic}{The two-sided criterion}
\guideentry{cutoffs}{Words and ordinals}
\smallskip
\guideentry{transfer}{Changing the set of moves}
\guideentry{trees}{Trees for canonical games}
\guideentry{descent}{The decreasing sequence}
\guideentry{step}{Dependent choice}
\guideentry{iteration}{The forcing iteration}
\guideentry{lift}{Elementary ranks and extendibles}
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}
\guideentry{comparison}{Comparing two restorations}
\guideentry{referee}{Referee strategies and clubs}
\guideentry{fixed}{Identifying the canonical model}
\guideentry{consequences}{Continuous reducibility}
\guideentry{homog}{Homogeneous representations}
\smallskip
\guideentry{outside}{Exterior antichains}
\guideentry{return}{The proof of the main theorem}
\guideentry{vthreeground}{Grounds and definable games}
\guideentry{vthreecompanion}{Changing the continuum}
\guideentry{vthreeinvariant}{An invariant inner model}
\guideentry{scope}{Formal verification}
\guideentry{provenance}{Attribution and sources}
\end{minipage}
\end{center}
\endgroup

\parthead{I}{From determinacy to the Ultrapower Axiom}
\section{Product measures and internal comparison}\label{products}

We now work in a single universe of \(\ZF\). The general comparison
arguments in Parts~I--III do not depend on the construction
of the two models. The first task is to
prove an equivalence that allows us to dispense with ultrapowers
in most of the proofs. A comparison is a diagram of maps between
structures. Its equivalent formulation asks for two decompositions
of one measure on a product. This second formulation makes
sense entirely in terms of sets.

For a set \(I\) write \(\meas(I)\) for the set of countably
complete ultrafilters on \(I\). We call \(I\) the support.
A set is \(U\)-large if it belongs to \(U\), and a property holds
\(U\)-almost everywhere if its truth set is \(U\)-large.
No measure exists on the empty support. If \(p\colon J\to I\)
and \(V\in\meas(J)\), the \emph{pushforward} \(p_*V\) is given
by \(A\in p_*V\) if and only if \(p^{-1}[A]\in V\).
When this pushforward equals \(U\), we say that \(p\) projects
\(V\) to \(U\).

\subsection{Conditioning on either coordinate}

We use the following version of Goldberg's combinatorial
comparison~\cite[Definition~3.2]{Gold}, allowing two different
supports. Let \(U\in\meas(I)\) and \(V\in\meas(J)\). Write \(E_i\) for
the row at \(i\) and \(E^j\) for the column at \(j\) of a relation
\(E\subseteq I\times J\). A \emph{product test} for \(U,V\)
consists of two functions
\[
     i\longmapsto Q_i\in\meas(J),\qquad
     j\longmapsto P_j\in\meas(I)
\]
such that for every \(E\subseteq I\times J\)
\begin{equation}\label{product}
       \{i:E_i\in Q_i\}\in U
       \quad\Longleftrightarrow\quad
       \{j:E^j\in P_j\}\in V .
\end{equation}
Either side defines the same measure \(H\) on the product.
Indeed, complements are decided in each fiber and then on the
base. For a sequence of positive tests, intersect the large sets of
indices and then take the countable intersection in each surviving
fiber. The two cylinder tests give the marginals \(U,V\).
The constant choices \(Q_i=V\), \(P_j=U\) express \emph{Fubini
commutation}. The choices in \eqref{product} are free to vary but
must be made before \(E\) is given.

One example explains why we allow this variation. To compare
\(U\) with itself, take both families to
be point masses at their respective indices. Then \(H\) lives on
the diagonal. When \(I\) is an ordinal and all strict tails are large,
this works even though the constant choices fail on \(i<j\).

\subsection{Internal ultrapowers without choice}

The passage from the product test to ultrapowers requires care
without the axiom of choice. We use Goldberg's conventions \cite[\S\S2.1--2.2, Definition~3.1]{Gold}.
We write \(\mathsf V\) for the universe to distinguish it from
the measure \(V\).
The ultrapower \(\mathsf V_U\) has points \([f]_U\) for functions
with domain \(I\), equality modulo \(U\), and membership
\[
           [f]_U\in_U[g]_U\quad\Longleftrightarrow\quad
                  \{i:f(i)\in g(i)\}\in U .
\]
The map \(j_U\) sends a set to the class of the corresponding
constant function. To code a class by a set, take all its representatives of least
rank. We keep the ultrapower uncollapsed. Without choice a
fiberwise existential assertion need not admit a function
selecting witnesses. Thus one cannot appeal to the full
\L o\'s theorem, and two different points can have the same
members~\cite[\S2.1]{Gold}.

What, then, does it mean to use a measure internal to this
structure? Consider the support \([i\mapsto Y_i]_U\).
Apply the operation \(Y\mapsto\meas(Y)\) coordinatewise.
A point of the resulting set has the form \([i\mapsto w_i]_U\),
where \(w_i\in\meas(Y_i)\) for \(U\)-almost every \(i\).
Its members constitute the internal measure. Requiring this
representation is stronger than asking for an ultrafilter on
the available subset classes~\cite[\S2.2]{Gold}. On the
exceptional indices we can replace the support by a singleton
and the measure by its point mass without changing either class.

The next ultrapower uses functions in the interpretation of the
function class with this domain. A representative is an array
\(i\mapsto f_i\) with \(\dom(f_i)=Y_i\) almost everywhere. On bad
coordinates use a function constantly \(\varnothing\). Thus the
array flattens to a function \((i,y)\mapsto f_i(y)\) on
\(S=\{(i,y):i\in I,\ y\in Y_i\}\). Conversely every function on
\(S\) gives such an array by taking its sections. Equality and
membership of arrays are exactly equality and membership modulo
the sum measure
\begin{equation}\label{summeasure}
              B\in [U,w]
           \quad\Longleftrightarrow\quad \{i:B_i\in w_i\}\in U .
\end{equation}
For two arrays \(f,h\) we form the agreement set coordinatewise,
using \(\{y\in Y_i:f_i(y)=h_i(y)\}\) at index \(i\). Testing this
array against the internal measure gives \eqref{summeasure}.
The same calculation applies to membership. Detecting a
difference by evaluating both functions at a single argument
class would require choosing witnesses to disagreement on a
large set of indices. The coordinatewise test avoids that choice.
The second
ultrapower map sends \([g]_U\) to the class represented by
\((i,y)\mapsto g(i)\). Countable completeness of the sum follows
by the intersection argument for \eqref{product}. In this
description of iteration we never choose representatives for a
whole family of classes simultaneously.

An \emph{internal comparison} is a pair of such second maps,
one after each of \(j_U,j_V\), into a common target up to
isomorphism, with equal composites on \(\mathsf V\).
Equivalently the two sum structures are isomorphic over all ground
constants. Isomorphism here refers to equality and membership.
In diagram form, each route from \(\mathsf V\) to \(M^*\)
must give the same map.
\[
\begin{array}{ccc}
\mathsf V & \xrightarrow{\ j_U\ } & \mathsf V_U\\
{\scriptstyle j_V}\big\downarrow & & \big\downarrow{\scriptstyle i_U}\\
\mathsf V_V & \xrightarrow{\ i_V\ } & M^*
\end{array}
\]
The requirement of internality applies to \(i_U\) and \(i_V\).
We write \(\UA\) for the assertion that every pair of measures
on the \emph{same ordinal} admits an internal comparison.

\begin{theorem}[Product criterion, \(\ZF\)]\label{criterion}
For measures on arbitrary sets, internal comparison is equivalent
to the existence of a product test \eqref{product}.
\end{theorem}

\begin{proof}
Given the test, iterate by the families \(Q_i\) and \(P_j\).
The first sum is \(H\), the second its image by coordinate
interchange. The interchange identifies the two ultrapowers
and respects constants.

Conversely, fix sum presentations on \(S\) over \(I\) and \(T\)
over \(J\), with their isomorphism. In the common target let
\(a,b\) be the classes of the first projections on the respective
sides. They belong to the constant copies of \(I,J\).
On \(S\) they therefore have representatives \(i,r(i,y)\)
and on \(T\) representatives \(s(j,z),j\). These take values in
the specified sets everywhere after using one fixed default in each
nonempty set. Push the measure on the \(i\)-fiber through \(r(i,-)\)
to obtain \(Q_i\), and the one on the \(j\)-fiber through \(s(j,-)\)
to obtain \(P_j\).

We must check that testing the representative pair for membership
in \(E\) gives the same answer on the two sides. The isomorphism
is not assumed to preserve an extra pairing operation. If \(a=b\),
the test is simply membership of \(a\) in the constant copy of
\(\{i\in I:(i,i)\in E\}\). Suppose \(a\ne b\). Write \(E^*\)
for the constant copy of \(E\). In either structure the test is
equivalent to
\begin{equation}\label{pattern}
 \exists z\in E^*\ \exists p,q\in z\quad
    (a\in p\ \land\ b\notin p\ \land\ a\in q\ \land\ b\in q).
\end{equation}
For the forward direction take the pointwise Kuratowski pair,
singleton and doubleton of the representatives. For the reverse
direction take representatives of the three witnesses. On one
large set all the finitely many tests hold simultaneously,
including the negative test by ultrafilterhood. There
\(z=\{\{u\},\{u,v\}\}\) for \((u,v)\in E\).
The two different represented values force \(q\) to be the
doubleton and \(p\) the singleton, with values \(u,v\) in that
order for \(a,b\). Thus \eqref{pattern} suffices.
Both descriptions are invariant under the isomorphism. Evaluating
them by the two sums gives precisely \eqref{product}.
\end{proof}

Goldberg's Proposition~3.3~\cite{Gold} states the equivalence
for universal comparison on a fixed ordinal. The pairwise form
above has a useful feature in first-order set theory. Starting
from the diagram we needed representatives for just \(a,b\).
Starting from the set witnesses in \eqref{product} we obtained
a definable isomorphism by coordinate interchange. We may
therefore use \eqref{product} as a set-theoretic formulation
even for supports that cannot be wellordered.

\begin{lemma}[Changing supports]\label{retract}
If \(I,J\subseteq K\), the pushforwards of \(U,V\) along
the inclusions into \(K\) compare exactly when \(U,V\) compare.
\end{lemma}
\begin{proof}
Extend a product test by pushing its fibers along the inclusions
and putting fixed point masses at unused indices. In the reverse
direction take retractions \(r\colon K\to I\), \(s\colon K\to J\)
using one point on each side. Apply the test on \(K\) to the
inverse image of \(E\) under \(r\times s\). On indices in \(I\)
push the row measures along \(s\), and on \(J\) push the column
measures along \(r\). This gives \eqref{product}.
\end{proof}

\section{Games and fine measures on countable subsets}\label{trace}

For the rest of Part~I assume \(\ZF+\DC+\TA\). Three games enter
the argument. In a union game the players enumerate a countable
set. Determinacy tells us which collections of countable sets
are large. In the next game the players impose requirements
on a point and a sequence of witnesses. Determinacy lets us
meet these requirements simultaneously. A final game of cutting
a set in two gives a measure representing a point on a prescribed
collection of tests.

\begin{mainthm}[Ordinal comparison from determinacy]\label{gameUA}
Taranovsky's axiom over \(\ZF+\DC\) implies \(\UA\).
For each set \(X\) the quasi-club filter \(\quasi_X\) on
\(\ct X\) is the unique fine diagonally normal measure. On each
ordinal the Ketonen order is a wellorder, agreeing on normal
measures with the Mitchell order. More precisely, for each
pair \(U,V\) on \(\delta\), put \(m_U(s)=\min\bigcap(U\cap s)\),
with the empty intersection interpreted as \(\delta\), and define
\(m_V\) similarly. Then
\[
 U\Ket V\quad\Longleftrightarrow\quad
 \{s\in\ct{\pow(\delta)}:m_U(s)<m_V(s)\}\in\quasi_{\pow(\delta)}.
\]
\end{mainthm}

There are two distinct issues in the assertion of uniqueness.
One must rule out a second fine normal measure, and one must
identify the measure that remains. Goldberg and Sargsyan discuss
this distinction in connection with Woodin's uniqueness theorem
for real images under \(\AD_{\mathbb R}\), determinacy for
games with real moves~\cite[\S4]{Nair}. They obtain uniqueness and
comparison results for Nairian models under
\(\AD^++\AD_{\mathbb R}+V=L(\pow(\mathbb R))\) with
\(\xi<\Theta\) strongly inaccessible in \(N_\xi\)
\cite[Theorems~4.2--4.3]{Nair}. Their Theorem~4.2 concerns
\(N_\xi\cap V_\xi\). Here both assertions follow from the game
axiom directly. We make no inference that those models satisfy
that axiom.

\subsection{Referee strategies and legal moves}

We use Definition~\ref{weakdef} throughout. Equivalently, the
player can start with a fixed state and allow a nonempty set
of pairs consisting of a new state and a move at each turn
\cite[\S2]{DetCon}. Indeed the previous answers may serve as
the state, and conversely the player can ask the referee for
such a pair. When the players have different move sets, we tag
the moves and declare the first illegal move a loss for its
maker. Every legal position in the games below has an extension.
By \(\DC\) a winning system cannot permit an illegal response
at a reachable legal history.

We shall repeatedly use the fact that the referee can be
eliminated when the \emph{opponent} has only countably many
possible moves. Suppose we have fixed consistent answers through
a given finite level of the tree of opponent histories. There are
only countably many requests at the next level. Countable choice
extends the answers through that level, and dependent choice
iterates this construction. The moves prescribed using these
answers give an ordinary strategy, which we may complete
arbitrarily off the reachable histories. In particular
\(\TA\) implies \(\AD\) in our setting~\cite[\S1]{DetCon}.

\subsection{The quasi-club measure}

Fix \(X\). In the \emph{union game} the players alternately
choose countable subsets of \(X\), allowing finite sets and the
empty set. Given \(S\subseteq\ct X\), one player wants the union
to belong to \(S\), the other to its complement. In the
\emph{listing game} the moves are individual elements of \(X\)
and the test is applied to the range. We use the listing game
only when \(X\ne\varnothing\).

Recall that a measure \(Q\) on \(\ct X\) is \emph{fine} if
\(\{s:x\in s\}\in Q\) for every \(x\in X\). We use the following
meaning of \emph{normal} here, also called diagonal normality.
\begin{equation}\label{diag}
  (A_x:x\in X)\in{}^X Q
     \quad\Longrightarrow\quad
     \{s\in\ct X:\forall x\in s\ (s\in A_x)\}\in Q .
\end{equation}
The quantifier ranges over families given by a single function on \(X\). We will
use it for sets defined by multivalued relations, without selecting
values of those relations.

To describe the winning sets without reference to a strategy,
we use the elementary-substructure definition of
Goldberg and Sargsyan~\cite[\S4, following Theorem~4.2]{Nair}. The notation \(H\prec\mathcal A\)
means that formulas with parameters in \(H\) have the same truth
value in the substructure on \(H\) and in \(\mathcal A\).
For a set structure \(\mathcal A\) in a countable language with
domain containing \(X\) as a subset, put
\[
    C_X(\mathcal A)=\{H\cap X:H\prec\mathcal A,\ H
                              \text{ at most countable}\}.
\]
Let \(\quasi_X\) consist of those \(S\subseteq\ct X\) containing some \(C_X(\mathcal A)\).
We call each \(C_X(\mathcal A)\) a \emph{generator}. Taranovsky~\cite{Tar}
uses the union game with I aiming for \(S\). The Berkeley
group~\cite[\S1, p.~2]{DetCon} uses the listing game with II
aiming for \(S\). We need the description by
elementary substructures as well. It will allow us to prove
uniqueness by forcing the outcome of a play to equal a prescribed
trace \(H\cap X\).

\begin{lemma}\label{quasi}
The filter \(\quasi_X\) is a fine normal measure. In the game of
forming a union of countable subsets of \(X\), the player aiming
for \(S\) wins with a referee exactly when \(S\in\quasi_X\).
For \(X\ne\varnothing\) the same holds for the game of listing
elements of \(X\) and testing their range.
\end{lemma}
\begin{proof}
By \(\DC\) we may take countable elementary hulls of countable
sets of parameters in a set structure in a countable language.
At each stage add witnesses to the countably many true existential
requests with parameters from the current set. Iterate by \(\DC\)
and use the Tarski--Vaught criterion~\cite[Lemma~1.31]{Geschke}. No global selection of
witnesses is needed.

A sufficiently high rank with a structure, its language enumeration
and satisfaction relation named has the following property.
Each countable elementary hull restricts on the named domain to
an elementary substructure, by reflection of the individual
witness requests. We use this observation repeatedly, taking limit
ranks high enough for the indicated power sets, sequences and
satisfaction tables. Thus countably many trace conditions can be
imposed together by naming all the data in one rank. Use countable
choice to obtain their witnesses. This gives a proper countably
complete filter, fine by naming a point.

For \eqref{diag}, let \(A_x\in\quasi_X\) for every \(x\in X\).
By Collection take a set of possible witnesses, with their
enumerations and truth tables, sufficient for all \(x\).
Name the relation pairing \(x\) with its valid witnesses from this
set in a higher rank containing \(X\) and the family.
For \(x\in H\cap X\), elementarity supplies a witness in \(H\).
Restricting \(H\) as above gives \(H\cap X\in A_x\).
This proves diagonal closure without an \(X\)-indexed choice.

Now name winning instructions in a high rank and take any countable
elementary \(H\) there. Let the opponent exhaust \(H\cap X\)
by singleton and empty moves. Keep every finite transcript in \(H\).
At each own turn there is a possible answer in \(H\) by elementarity.
Every countable move in \(H\) lies entirely in \(H\), since a
nonempty one has an enumeration there and all integers are in \(H\).
Use \(\DC\) to continue. The union is precisely \(H\cap X\).
Thus the winning side contains a generator. By \(\TA\) one side
wins, so the filter decides every test and its decision gives the
winner. For the listing game name one element of \(X\) as well,
and exhaust the nonempty trace with repetitions. For \(X\) empty
the union is always empty and the measure is principal.
\end{proof}

\subsection{A game for simultaneous witnesses}

The main problem with a countable list of measure-one requirements
is that realizing the list can create a need for more witnesses.
If a relation projects to a large set, the projection alone may
have forgotten all the earlier witnesses. We therefore retain
finite tuples and require later tuples to extend earlier ones.
The precedent is the ideal game of Galvin, Jech and Magidor
\cite{GJM}. We adapt the use of finite prefixes and ordinal
minimization in the arguments of Woodin and Steel presented by
Goldberg~\cite[\S4.2, Theorems~4.7 and~4.9]{Gold}. The rank
will depend on the history, the index and the individual tuple.

Fix \(U\in\meas(I)\) and \(Y\ne\varnothing\). A position is built
from moves \((n,R)\), where \(n<\omega\), \(R\subseteq I\times Y^n\)
and \(\pr_I R\in U\), with \(\pr_I\) denoting projection.
\emph{Empty} starts with any move. \emph{Nonempty} replaces \(R\)
by a subset at the same length, keeping a large projection.
Empty then strictly increases the length and may restrict further.
Each new tuple at \(i\) must truncate to a tuple at \(i\) in
Nonempty's last relation. Nonempty wins if there are \(b\in I\)
and \(y\in Y^\omega\) with
\[
              (b,y\res n)\in R\qquad
                   \text{for every move }(n,R).
\]
Keeping a relation unchanged or appending a free coordinate gives
legal continuations at the respective turns.

\Needspace{6\baselineskip}
\begin{lemma}[Growing tuples]\label{tuples}
Nonempty has a winning referee strategy.
\end{lemma}
\begin{proof}
Suppose Empty has winning instructions. Consider nodes
\((h,i,t)\) where \(h\) is a legal finite history through an
Empty move consistent with the instructions, \emph{including
the actual answers}, and \((i,t)\) belongs to the last relation.
An immediate successor extends \(h\) by one round, keeps \(i\)
and extends \(t\). An infinite chain gives a play, with coherent
answers, and a single infinite tuple since lengths grow strictly.
Truncation takes care of both moves of every round, including
any prefix before the first node. This contradicts the win.
By \(\DC\) the relation is well-founded. Give the nodes ordinal
ranks \(r(h,i,t)\), decreasing to successors.

After each Empty move let Nonempty retain, separately at each
\(i\) in the projection, \emph{all} tuples of minimum rank.
This is a legal move by Separation. Continue using \(\DC\) for
Empty's answers. Countable completeness gives a single \(i\)
in all the projections. At that \(i\) every new tuple extends
a retained tuple, hence has rank strictly below the preceding
minimum. The successive minima form an infinite decreasing
sequence of ordinals. This rules out Empty. Apply \(\TA\).
\end{proof}

The first application illustrates why we retained \emph{all}
minimizing tuples. A nonempty countable set has an enumeration, but
selecting an enumeration for every countable set in advance
would be an additional choice principle. In the game we can keep
all enumerations initially and decide one coordinate at a time.

\begin{theorem}[Uniqueness]\label{unique}
Every fine measure on \(\ct X\) satisfying \eqref{diag} equals
\(\quasi_X\).
\end{theorem}
\begin{proof}
The empty case is immediate. Fix such a measure \(Q\), a set
\(S\in Q\) and a generator \(C_X(\mathcal A)\). We will find a
single \(s\in S\cap C_X(\mathcal A)\).

Use \lem{tuples} with \(I=\ct X\) and \(Y=X^\omega\).
Take a countable elementary \(M\) in a high rank naming all the
data, including the winning instructions and the structure with
its satisfaction data. Empty opens by requiring
\(s\in S\setminus\{\varnothing\}\) and a first tuple entry
\(e\colon\omega\to X\) with range \(s\). Fineness makes this
projection large. No enumeration of each \(s\) has been selected.

Play in \(M\) against the instructions. More precisely, keep each
finite transcript there as in \lem{quasi}, scheduling countably
many tasks from outside \(M\). On successive Empty turns require
that \(s\) contain each \(x\in M\cap X\) in turn, and interleave
tasks fixing each \(e(n)\). Append a free coordinate at every
such turn. The first kind of requirement is legal by fineness.
For the second, at the current relation let
\[
  B_x=\{s:\text{some surviving tuple at }s
                      \text{ has }e(n)=x\}.
\]
Some \(B_x\in Q\). Otherwise the diagonal intersection of the
complements meets the projection at an \(s\) where any surviving
\(e\) supplies the contradiction \(e(n)\in s\).
Elementarity gives such an \(x\) in \(M\), so impose \(e(n)=x\).

The win supplies \(s,e\) with \(M\cap X\subseteq s\) and
\(s=\ran(e)\subseteq M\cap X\). Thus \(s\in S\), and restriction
of \(M\) to the domain of \(\mathcal A\) puts \(s\) in the
generator. Its complement cannot be in \(Q\). Hence
\(\quasi_X\subseteq Q\), giving equality by \lem{quasi}.
\end{proof}

\section{Comparison on ordinals}\label{ordinals}

Fix two measures \(U,V\) on an ordinal \(\delta\). In the product
criterion the difficult quantifier is the first one. We have
to find two families of conditional measures \emph{before} the
relation \(E\) is given. The proof exploits a familiar feature
of elementary substructures. If both families belong to a
countable elementary substructure \(M\) containing \(U,V\),
it suffices to check the criterion on the countably many relations
in \(M\). Otherwise a counterexample would be reflected to \(M\).

There are three steps. We first give measures ordinal codes.
Next, we show how to represent an arbitrary point \(b<\delta\)
by a measure, as far as the tests in a countable structure are
concerned. Finally, we adjoin a point \(a\) realizing \(U\)
to the structure, keeping control of its new ordinals.
The code of the measure representing \(b\) will then be the
value at \(a\) of an old function. Decoding that function gives
the entire row family in \(M\).

\subsection{Ordinal codes for measures}

Fix \(\delta>0\) and write \(\mathcal U=\meas(\delta)\).
For \(U\in\mathcal U\) and \(s\in\ct{\pow(\delta)}\) let
\begin{equation}\label{minpoint}
                 m_U(s)=\min\bigcap(U\cap s),
                 \qquad \bigcap\varnothing=\delta
                 \quad\text{in this formula}.
\end{equation}
The minimum exists by countable completeness. Compare the functions
\(m_U\) modulo \(\quasi_{\pow(\delta)}\), writing \(U\prec_* V\)
if \(m_U(s)<m_V(s)\) almost everywhere. This adapts the order of
\cite[Proposition~3.2]{BIMT} to the present setting. Distinct
measures are separated by some \(A\) and its complement. By
fineness almost every \(s\) contains both, so the minima differ
almost everywhere. Ultrafilterhood now gives a strict linear
order. A descending sequence would give one \(s\) witnessing every
strict inequality, by countable completeness. By \(\DC\) this is a
wellorder. Fix its order isomorphism
\[
                         d\colon\mathcal U\longrightarrow\gamma
\]
onto an ordinal. This construction of the code \(d\) precedes any comparison of
ultrapowers. Its identification with the Ketonen ordering will
follow from the same argument that yields comparison.

\subsection{Representing a point by a measure}

For a point \(a<\delta\) the principal measure at \(a\) answers
every membership question about \(a\). If \(a\) is missing from
a countable elementary substructure \(B\), its principal measure
will be missing too. The following lemma supplies a substitute
\emph{in} \(B\), at the cost of requiring agreement only on the
questions belonging to \(B\).

\begin{lemma}[Point capture]\label{capturepoint}
There is a sufficiently high rank \(\mathcal A\) expanded by
countably many constants such that for any countable \(B\prec
\mathcal A\) and \emph{any} \(a<\delta\) there is a
\(T\in B\cap\mathcal U\) with
\begin{equation}\label{capturetest}
       A\in T\quad\Longleftrightarrow\quad a\in A
              \qquad(A\in B\cap\pow(\delta)).
\end{equation}
The rank may be taken arbitrarily high and further expanded in
a countable language.
\end{lemma}
\begin{proof}
We adapt the stopping argument in Goldberg's proof of
Corollary~4.3~\cite[\S4.1]{Gold}, where Kechris's coding
theorem~\cite{KechrisCoding} is used. Consider a game of
\(\omega\) rounds. In each round Cut offers a subset
\(A\subseteq\delta\) and Choose selects \(A\) or its complement.
Cut wins if some point survives all the selections.

A winning referee strategy for Cut could be made ordinary on the
binary tree of replies as in \sect{trace}. The least survivor on
each branch would inject \(\cantor\) into \(\delta\), since the
first split separates the survivors. This is impossible. Indeed
if the reals were wellorderable, for every countable set of reals
take the first real missing from it. Such a real exists by Cantor's
theorem~\cite[Theorem~4.1]{Jech}. Modulo \(\quasi_{\cantor}\) this function is constant,
by deciding each bit and intersecting the resulting large sets.
Fineness at the constant value contradicts its definition.
Thus Choose has winning instructions by \(\TA\).

Take a limit rank containing all tests for measures on \(\delta\),
the instructions with their finite histories and all their
responses. Name the instructions, \(\delta,\pow(\delta),\mathcal U\)
and \(d\). In \(B\) consider finite rounds with the actual answers
in \(B\), always retaining \(a\) on the selected side. The point
\(a\) itself need not be in \(B\). Some such history, possibly
empty, admits no further such round, since otherwise \(\DC\)
would give a play defeating Choose.

Fix such a terminal history. No offer, even one outside \(B\),
can now permit both selections. If some offer did, elementarity
would give an offer and two answers in \(B\). One answer would
retain \(a\), contrary to termination. Thus every offer
\(A\subseteq\delta\) has a unique permitted side. Define \(T\)
on \emph{all} offers by putting \(A\in T\) exactly when this
side is the complement of \(A\). The history and instructions
alone define \(T\), so \(T\in B\). For \(A\in B\) an answer
is available in \(B\), so the permitted side excludes \(a\).
This gives \eqref{capturetest} on precisely the tests we need. If \(T\) failed an ultrafilter law or countable
completeness there would be a counterexample in \(B\). All the
entries of a witnessing sequence in \(B\), and its intersection,
belong to \(B\). On those tests \(T\) agrees with the principal
measure at \(a\), a contradiction.
\end{proof}

\subsection{Adjoining a point without losing control of ordinal codes}

In the preceding lemma the point was arbitrary and the structure
fixed. We now construct them together. The point must answer
the tests of a given measure, while every ordinal in the new
structure must be obtainable by evaluating an old function at
that point. We impose this last condition only on ordinals.
The wellordering just constructed makes that sufficient.

\begin{lemma}[Controlled extension]\label{control}
Fix a set structure \(\mathcal A\) in a countable language on a
set \(Y\supseteq\delta\), and \(U\in\mathcal U\). For every
countable elementary \(M\) in a sufficiently high rank naming
\(\mathcal A,\delta,U\), the satisfaction data and a winning
Nonempty strategy for \(U,Y\), there exist \(a<\delta\) and a
countable \(B_a\prec\mathcal A\) such that
\begin{align}
  &(M\cap Y)\cup\{a\}\subseteq B_a, \label{extend}\\
  &a\in A\ \Longleftrightarrow\ A\in U
                         &&(A\in M\cap\pow(\delta)),\label{realize}\\
  &\xi=f(a)\text{ for some ordinal-valued } f\in M
             \text{ on }\delta &&(\xi\in B_a\cap\Ord).\label{ordcontrol}
\end{align}
\end{lemma}
\begin{proof}
Use the strategy of \lem{tuples}. Open with the unrestricted
relation of length zero. All finite transcripts will belong to
\(M\). The countable schedule we describe is external to \(M\),
as may be the final play. At each step the finite parameters of
the task belong to \(M\), and a legal answer to the winning
instructions is available there by elementarity. Continue by
\(\DC\). Meet the following tasks in a list revisiting each
infinitely often, acting once when the requisite coordinates
are present. Every Empty turn increases the length, appending a
free coordinate if none is otherwise needed.

\begin{enumerate}
\item For each \(A\in M\cap U\), restrict the projection to its
intersection with \(A\). This is large.
\item For each existential formula of \(\mathcal A\) with
parameters drawn from the index, finitely many tuple coordinates
and \(M\cap Y\), append a witness whenever the formula holds on
the given assignment. Keep all possible witnesses there and allow
any value elsewhere. The projection is unchanged.
\item For each coordinate \(k\), replace a nonordinal value by
zero \emph{for the purpose of computing a minimum}. At each
index retain all tuples minimizing this ordinal value of the
\(k\)-th entry among surviving tuples. Again the projection is
unchanged. The function of these minima, extended by zero outside
the projection, belongs to \(M\) by its definition from the
current relation and \(k\).
\end{enumerate}

Let \(a,y\) witness the win and put
\(B_a=(M\cap Y)\cup\{a\}\cup\ran(y)\).
The first tasks give \eqref{realize}, since \(M\) contains the
complement of every test it contains. The second tasks give the
Tarski--Vaught criterion, including the values of any named
functions by using their graphs. The third tasks give
\eqref{ordcontrol} for ordinal entries of \(y\), since the
winning tuple has, at the length of each restriction, one of the
minimizing prefixes retained there. The identity and
constant functions handle \(a\) and the old parameters.
\end{proof}

\subsection{Recovering the conditional measures}
From now on use a single small rank \(Y=V_\theta\) with the
expansion of \lem{capturepoint}, high enough also for all subsets
of \(\delta\times\delta\), their sections and the ordinal codes.
Only \emph{after} fixing it take the winning tuple strategies
for \(U,Y\) and \(V,Y\), where \(U,V\in\mathcal U\).
Take one large rank naming these rules, both measures, the
expanded structure and all its named data. Include the full sets
of unary and binary tests, and take the rank high enough to
compute all functions and operations below. Equivalently use
reflection for the finite list of assertions about these sets.
Call any countable elementary \(M\) of this larger structure
\emph{prepared}. These \(M\)'s furnish a generator on
\(\pow(\delta)\). No structure is required to contain the strategy
for the tuple game played on its own domain.

Apply \lem{control} twice in the same \(M\), obtaining \(a,B_a\)
for \(U\) and \(b,B_b\) for \(V\). We can now recover a family of measures in \(M\) from the
ordinal code of a single measure in one of these extensions.

\begin{lemma}[Decoding]\label{decode}
For every \(c<\delta\) there is a function \(Q\in M\) from
\(\delta\) to \(\mathcal U\) such that \(Q_a=Q(a)\) agrees
with the point \(c\) on \(B_a\cap\pow(\delta)\). Likewise
at \(b\) for \(B_b\).
\end{lemma}
\begin{proof}
Capture \(c\) in \(B_a\) by \lem{capturepoint}, obtaining
\(T\in B_a\cap\mathcal U\). Then \(d(T)\in B_a\), so
\(d(T)=f(a)\) for an ordinal-valued \(f\in M\) by
\eqref{ordcontrol}. Decode \(f\) by \(d^{-1}\), using \(U\)
off the range of \(d\). The resulting total function \(Q\)
belongs to \(M\) and \(Q(a)=T\). Neither point need belong
to \(M\), nor need \(T\).
\end{proof}

\subsection{From one pair of points to all binary tests}

\begin{theorem}[Direct comparison]\label{direct}
Any two measures on the same ordinal admit an internal comparison.
\end{theorem}
\begin{proof}
There is nothing to prove at zero. With the data above, decode
\(b\) in \(B_a\) to obtain \(Q\in M\), and \(a\) in \(B_b\)
to obtain \(P\in M\). For \(E\subseteq\delta\times\delta\)
in \(M\), the row \(E_a\) belongs to \(B_a\), since \(E\)
itself belongs to \(M\cap Y\). Similarly \(E^b\in B_b\).
Hence
\begin{align*}
       \{i:E_i\in Q_i\}\in U
        &\ \Longleftrightarrow\ E_a\in Q_a
           \ \Longleftrightarrow\ (a,b)\in E\\
        &\ \Longleftrightarrow\ E^b\in P_b
           \ \Longleftrightarrow\ \{j:E^j\in P_j\}\in V .
\end{align*}
The outer equivalences use \eqref{realize} on sets defined in
\(M\). The intermediate assertions use \(a,b\), which may lie outside
\(M\). The equivalence of the two ends involves only
\(\delta,U,V,P,Q\) and the set of binary tests, all in \(M\).
By elementarity any failure of this equivalence would therefore
have a witness \(E\in M\).
Thus \eqref{product} holds for all \(E\). Apply \thm{criterion}.
\end{proof}

The proof used the least-point wellorder to code measures by
ordinals. It required no information about the Ketonen order.
We now identify the two orders by arranging that one of the
realizing points lies strictly below the other.

\subsection{Recognizing the Ketonen order}

Following \cite[Definition~3.4]{Gold}, put \(U\Ket V\) if some
\(F\colon\delta\to\mathcal U\) satisfies
\begin{equation}\label{kettest}
       A\in U\quad\Longleftrightarrow\quad
       \{i<\delta:A\cap i\in F(i)\}\in V
                         \qquad(A\subseteq\delta).
\end{equation}
At \(A=\delta\) this says \(i\in F(i)\) for \(V\)-almost all
\(i\), so the inner measures concentrate below their indices
where needed.

\begin{theorem}[Least points]\label{ket}
For \(U,V\in\meas(\delta)\),
\[
 U\Ket V\quad\Longleftrightarrow\quad U\prec_* V
   \quad\Longleftrightarrow\quad
 \{s\in\ct{\pow(\delta)}:m_U(s)<m_V(s)\}\in\quasi_{\pow(\delta)} .
\]
In particular the Ketonen order is a wellorder. For a prepared
\(M\) the realizing point supplied by \lem{control} for \(V\)
is exactly \(m_V(M\cap\pow(\delta))\).
\end{theorem}
\begin{proof}
First suppose \eqref{kettest} holds. Name \(F,U,V,\delta\)
in a high rank. For each countable elementary hull \(M\) there put
\(s=M\cap\pow(\delta)\) and \(b=m_V(s)\).
For each \(A\in U\cap s\), the test on the right of
\eqref{kettest} belongs to \(V\cap s\), hence \(A\cap b\in F(b)\).
Include \(A=\delta\). Countable completeness gives a point below
\(b\) in every \(A\in U\cap s\). Thus \(m_U(s)<b\) on a
generator. In particular \(V\Ket V\) is impossible.

Conversely fix a prepared \(M\), set \(s=M\cap\pow(\delta)\)
and let \(b,B_b\) be as above. Suppose \(c=m_U(s)<b\).
Since \(s\) is closed under complements, \(c\) realizes \(U\)
on \(s\). Decode \(c\) at \(b\) to obtain \(F\in M\). Then for
each \(A\in s\)
\[
  A\in U\ \Longleftrightarrow\ c\in A\
        \Longleftrightarrow\ A\cap b\in F(b)\
        \Longleftrightarrow\ \{i:A\cap i\in F(i)\}\in V ,
\]
where indices range over \(\delta\). Here \(A\cap b\in B_b\)
and the last test belongs to \(M\). Reflecting a counterexample
between the ends yields \eqref{kettest} for every \(A\).
If \(U\prec_* V\), choose \(M\) with \(m_U(s)<m_V(s)\) by
intersecting with the prepared generator. Since \(m_V(s)\le b\),
the argument applies. Finally take \(U=V\) in the argument
from \(c<b\). Strict inequality would give \(V\Ket V\).
This proves the assertion about the realized point under the
stated preparation.
\end{proof}

\begin{corollary}\label{crossordinal}
Measures on two possibly different ordinals compare.
\end{corollary}
\begin{proof}
Push both to the larger ordinal by inclusion, apply
\thm{direct}, and use \lem{retract}.
\end{proof}

\phead{Position of the principal measures}
Write \(u_\alpha\) for the point mass at \(\alpha<\delta\).
On the fine set of tests containing \(\{\alpha\}\) its least
point is \(\alpha\). Consequently
\[
   u_\alpha\Ket V\quad\Longleftrightarrow\quad
                   \{i<\delta:\alpha<i\}\in V .
\]
Indeed, include the tail and its complement among the tests.
If the tail is positive then every realization lies above
\(\alpha\). Otherwise every realization is at most \(\alpha\).
In the first case the constant family \(F(i)=u_\alpha\)
already witnesses \eqref{kettest}. In particular the principal
measures occur in their original ordinal order.

\subsection{Normal measures and the Mitchell order}

On a cardinal \(\kappa\), call a measure normal if it contains
all strict tails and is closed under diagonal intersections
\(\{i<\kappa:\forall \alpha<i\ (i\in A_\alpha)\}\).
Equivalently one may require nonprincipality, completeness for
ordinal-indexed families of length less than \(\kappa\), and this
diagonal property. Indeed the latter completeness applied to
singleton complements gives tails, and to intersect a shorter
list one pads by the whole set and restricts the diagonal to a
tail. For a normal \(V\), every function regressive on a large
set is constant on a large set, by diagonalizing the complements
of its fibers.

Represent \(A\subseteq\kappa\) in \(\mathsf V_V\) by
\(A^\circ=[i\mapsto A\cap i]_V\). Its members are exactly the
constant classes of elements of \(A\), by regressivity and tails.
Distinct \(A\)'s give distinct classes. Moreover, if
\(f(i)\subseteq i\) almost everywhere, put
\(A=\{\alpha<\kappa:\{i:\alpha\in f(i)\}\in V\}\).
Diagonalize the correct decision for every \(\alpha\). This
gives \(f(i)=A\cap i\) almost everywhere.

We use Goldberg's formulation of the Mitchell relation
without choice~\cite[\S3.3]{Gold}.
The assertion \(U\triangleleft V\) means that one point in
\(\mathsf V_V\) has as its members exactly the \(A^\circ\)
for \(A\in U\). We do not require that point to represent an
internal measure.

\begin{proposition}\label{mitchell}
For normal measures on \(\kappa\), \(U\triangleleft V\) if and
only if \(U\Ket V\). In particular the Mitchell order is a wellorder.
\end{proposition}
\begin{proof}
Given \(F\) as in \eqref{kettest}, use the point represented by
\(i\mapsto F(i)\cap\pow(i)\). Every member is a cut class by the
preceding diagonal argument, and \eqref{kettest} decides precisely
which cut classes occur.

Conversely if \([G]_V\) witnesses \(U\triangleleft V\), then
\(A\in U\) iff \(r(A)\in V\), where
\(r(A)=\{i<\kappa:A\cap i\in G(i)\}\).
Here the decision at \(i\) depends only on \(A\cap i\).
Such reductions compose, since all decisions below \(i\) can
already be made from that prefix. None reduces a measure to
itself. Otherwise form \(A\) recursively by putting \(i\in A\)
iff \(i\notin r(A)\), using just the earlier decisions. Then
\(r(A)=\kappa\setminus A\), impossible. Thus \(U\ne V\), and
\(V\Ket U\) would give a reduction in the reverse direction
by \eqref{kettest}. Apply \thm{ket}.
\end{proof}

This is the restriction argument of \cite[3.10--3.14]{Gold}
in the present setting. Alternatively one can deduce comparison
and the Mitchell conclusion from \thm{ket} by
\cite[Theorems~3.8 and~3.14]{Gold}. The direct proofs,
together with \thm{unique}, complete \thm{gameUA}.

\parthead{II}{The limits of internal comparison}
\section{Comparison with Martin's measure}\label{realtest}

For this section assume only \(\ZF+\AD\). We write \(C=\cantor\)
for the reals and call a set a \emph{real image} if there is a
surjection from \(C\) onto it. The simplest way to compare a
measure \(U\) with every measure on a real image is to require
\(U\) to be closed under intersections indexed by the reals.
Indeed, in the product test of \sect{products}, \(U\) can then
decide all the columns of a relation simultaneously on a single
large set of rows.

This condition might seem much stronger than necessary.
It gives Fubini commutation, whereas internal comparison allows
the measure used on each row or column to vary. We shall show
that on a wellorderable support the full intersection property
already follows from internal comparison with one particular
measure.

For reals \(x,y\), write \(x\le_T y\) if an algorithm with access
to the bits of \(y\) can compute the bits of \(x\). Mutual
computability partitions \(C\) into \emph{Turing degrees}.
Let \(\degrees\) be the set of degrees. A degree \(d\) computes
\(x\), written \(x\le_T d\), if any representative does. The
\emph{cone} above \(x\) is
\[
                  \cone(x)=\{d\in\degrees:x\le_T d\}.
\]
Martin's cone theorem~\cite[Theorem~3.1]{Jackson} gives a measure
\(m\) on \(\degrees\) by declaring a set large if it contains a
cone. Two features of this definition will be decisive. Each
degree computes only countably many reals, yet for each fixed
real almost every degree computes it.

\begin{mainthm}[Martin's measure]\label{martincrit}
Let \(U\) be a measure on a wellorderable set \(I\). The following
are equivalent.
\begin{enumerate}
\item \(U\) admits an internal comparison with \(m\).
\item \(U,m\) admit a product test.
\item \(U\) is closed under real-indexed intersections, that is,
\(\bigcap_{x\in C}A_x\in U\) for every function \(x\mapsto A_x\)
from \(C\) into \(U\).
\item \(U\) commutes in the Fubini sense with every measure on
every real image.
\item \(U\) admits an internal comparison with every such measure.
\end{enumerate}
The equivalences remain valid if we replace \(m\) in (i) and (ii)
by any given fine diagonally normal measure on \(\ct C\).
\end{mainthm}

\subsection{Choice, cones and Baire category under determinacy}

We recall why the cone definition gives a countably complete
ultrafilter without assuming dependent choice. First, \(\AD\)
implies countable choice for sets of reals~\cite[Lemma~1.5]{Jackson}.
Given nonempty sets \(D_n\subseteq C\) for \(n<\omega\), let I
open with an integer \(n\) and let II play the successive bits
of a real, winning if that real belongs to \(D_n\). Ignore the
later moves of I. Against any strategy for I, a single element
of the set named at the opening suffices for II to win. Thus II
has a winning strategy by determinacy. Playing it against each
opening followed by constant replies selects a real from every
\(D_n\).

For \(B\subseteq\degrees\), let the players alternately write
bits of a real, with I winning if its degree lies in \(B\).
Code a winning strategy by a real \(r\). Every degree in
\(\cone(r)\) occurs in a play compatible with that strategy.
Indeed, let the opponent write a representative \(y\) of the
degree on the free turns. From \(y\) one can compute the strategy
and hence the entire play, and the play recovers \(y\) on the
opponent's turns. Thus either \(B\) or its complement contains
a cone. Two cones contain in their intersection the cone above
the interleaving of their bases. For countably many sets in \(m\),
use countable choice for sets of reals to select cone bases and
code the resulting sequence by a single real. The cone above this
code lies in every set of the sequence.

We shall also need a way to recover every real from just two
members of a sufficiently large set. Recall that a set is
\emph{meager} if it is a countable union of nowhere dense sets,
and \emph{comeager} in an open set if its relative complement is
meager there.

\begin{lemma}\label{category}
If a wellordered family covers \(C\), some member \(F\) is
nonmeager. For every nonmeager \(F\subseteq C\) there is an
integer \(n\) such that
\[
                h_n[F\times F]=C,\qquad
          h_n(x,y)(k)=x(n+k)+y(n+k)\pmod 2 .
\]
\end{lemma}
\begin{proof}
Under \(\AD\), a wellordered union of meager sets is meager and
every set of reals has the Baire property
\cite[Theorems~2.16 and~2.5]{Jackson}. These results transfer
from Baire space to Cantor space by discarding the countable set
of eventually zero sequences and recording the gaps between ones.
The remaining subspace is dense, so a nowhere dense subset of it
remains nowhere dense in \(C\), and a nowhere dense set in \(C\)
restricts to a nowhere dense set there. Cantor space itself is
nonmeager already in \(\ZF\). Given a sequence of nowhere
dense sets, start with the empty string. At each step take the
first proper extension whose cylinder misses the next set,
ordering strings by length and then lexicographically. Their
union is a real outside every set in the sequence.

By the Baire property, a nonmeager \(F\) is comeager in some
cylinder determined by an initial string of length \(n\).
For any \(z\in C\), translation by \(0^n\cat z\) in the Cantor
group preserves this cylinder. Both \(F\) and its translate are
comeager there, so they meet. Thus some \(x,y\in F\) differ
by \(0^n\cat z\), giving \(h_n(x,y)=z\). This is the argument
of Pettis's theorem in this group~\cite[Theorem~9.9]{Kechris}.
\end{proof}

\subsection{From a product test to real-indexed intersections}

\begin{proof}[Proof of \thm{martincrit} for \(m\)]
By \thm{criterion}, (i) and (ii) are equivalent. We first prove
the implication from (iii) to (iv). Fix a surjection \(C\to J\),
a measure \(V\) on \(J\), and a relation \(E\subseteq I\times J\).
For each \(j\in J\), exactly one of \(E^j\) and \(I\setminus E^j\)
belongs to \(U\). Pull this family of large sets back along the
surjection and use (iii). On the resulting \(U\)-large intersection,
every row \(E_i\) equals the same set \(\{j:E^j\in U\}\).
Consequently
\[
          \{i:E_i\in V\}\in U
             \quad\Longleftrightarrow\quad \{j:E^j\in U\}\in V.
\]
This is (iv). The constant families in \eqref{product} give (v),
which implies (i) since the degree map sends \(C\) onto \(\degrees\).

It remains to deduce (iii) from (ii). Suppose we have a product
test with row measures \(Q_i\) on \(\degrees\) and column measures
\(P_d\) on \(I\). Take any family \((A_x:x\in C)\) of members
of \(U\). For each \(x\), the first marginal gives
\[
                         B_x=\{d:A_x\in P_d\}\in m .
\]
We want one \(U\)-large set of indices satisfying all the
conditions \(i\in A_x\). At a fixed column \(d\), countable
completeness allows us to impose a countable collection of
conditions. We take those indexed by reals computable from \(d\) for
which \(A_x\) already belongs to \(P_d\). Define
\[
         (i,d)\in E\quad\Longleftrightarrow\quad
     \forall x\le_T d\ \bigl(d\in B_x\ \Longrightarrow\ i\in A_x\bigr).
\]
For any one representative of \(d\), there are only countably
many programs using it as an oracle. Thus \(E^d\in P_d\) for
every \(d\). Applying \eqref{product} gives
\[
                       I_0=\{i:E_i\in Q_i\}\in U .
\]

We now pass from countably many conditions in a column to all
conditions in a single row. For each \(i\) let
\[
                       F_i=\{x:\cone(x)\in Q_i\}.
\]
The second marginal gives \(\{i:x\in F_i\}\in U\) for every
\(x\in C\). Consequently, for \emph{any} \(I_1\in U\), the
sets \(F_i\) with \(i\in I_1\) cover \(C\).

Suppose \(\bigcap_x A_x\notin U\), and take
\(I_1=I_0\setminus\bigcap_x A_x\). Since \(I_1\) is wellorderable,
\lem{category} gives an \(i\in I_1\) for which \(F_i\) is
nonmeager. We claim \(F_i=C\). Indeed for every \(x\in C\)
there are \(r,s\in F_i\) with \(x=h_n(r,s)\). Every degree
computing both \(r\) and \(s\) computes \(x\), so
\[
                   \cone(r)\cap\cone(s)\subseteq\cone(x).
\]
Both cones on the left belong to \(Q_i\), proving the claim.

Fix \(x\in C\). Since \(B_x\in m\), there exists a real \(t\)
with \(\cone(t)\subseteq B_x\). We choose this one base only
after fixing \(x\). The three sets \(E_i,\cone(t),\cone(x)\)
belong to \(Q_i\) and therefore have a common element \(d\).
The condition for \(x\) in the definition of \(E\) now gives
\(i\in A_x\). This works for every \(x\), contradicting
\(i\in I_1\).
\end{proof}

The variant for a fine measure illustrates the role of the
computation relation. On \(\ct C\) the countable set \(s\) itself
specifies the reals available in its column. To use the category
lemma we must also impose conditions indexed by \(h_n(x,y)\)
for pairs \(x,y\in s\). Two diagonal intersections suffice.

\begin{proof}[Proof for a fine diagonally normal measure \(\mu\)]
The set \(J=\ct C\) is a real image. Encode a sequence of reals
by a real and take its range, reserving a separate bit for the
empty set. Consequently the only implication needing a new proof
is (ii) to (iii).

Take a product test for \(U,\mu\) and a family
\((A_z:z\in C)\) in \(U\). The sets
\(B_z=\{s:A_z\in P_s\}\) belong to \(\mu\).
For fixed \(n,x\) form the diagonal intersection of the sets
\(B_{h_n(x,y)}\) over \(y\), as in \eqref{diag}. Diagonalize
the resulting family over \(x\), then intersect over \(n\).
For \(\mu\)-almost every \(s\), we obtain
\[
           A_{h_n(x,y)}\in P_s
                 \qquad(n<\omega,\ x,y\in s).
\]
Define
\[
           (i,s)\in E\quad\Longleftrightarrow\quad
           \forall n<\omega\ \forall x,y\in s\
                          (i\in A_{h_n(x,y)}).
\]
For a given \(s\) this requires only countably many intersections.
Thus \(E^s\in P_s\) for \(\mu\)-almost every \(s\), and
\(I_0=\{i:E_i\in Q_i\}\in U\) by \eqref{product}.

Let \(F_i=\{x:\{s:x\in s\}\in Q_i\}\). By fineness and the
second marginal, the \(F_i\) indexed by any \(U\)-large set
cover \(C\). If \(\bigcap_z A_z\notin U\), take
\(i\in I_0\setminus\bigcap_z A_z\) with \(F_i\) nonmeager.
For any \(z\) choose \(n\) and \(x,y\in F_i\) such that
\(z=h_n(x,y)\), using \lem{category}. The sets \(E_i\),
\(\{s:x\in s\}\) and \(\{s:y\in s\}\) are all \(Q_i\)-large.
Any \(s\) in their intersection gives \(i\in A_z\), again a
contradiction.
\end{proof}

The obstruction is particularly strong below \(\Theta\), the first
nonzero ordinal which is not a real image. This bound exists by
Hartogs's theorem~\cite{Hartogs}. Indeed the fibers of a surjection
from \(C\) onto an ordinal give an injection of that ordinal into
\(\pow(C)\).

\begin{corollary}\label{belowtheta}
No nonprincipal measure on an ordinal below \(\Theta\) compares
with \(m\), or with a fine diagonally normal measure on \(\ct C\).
\end{corollary}
\begin{proof}
The ordinal zero carries no measure. For \(0<\alpha<\Theta\)
fix a surjection \(f\colon C\to\alpha\). A nonprincipal measure
on \(\alpha\) contains every set \(\alpha\setminus\{f(x)\}\),
yet their intersection over \(x\in C\) is empty. This violates
\thm{martincrit}(iii).
\end{proof}

\subsection{A projection without an internal comparison}

A projection between measures gives a natural map between their
ultrapowers. If \(p\colon J\to I\) and \(p_*V=U\), this
\emph{factor map} is
\begin{equation}\label{factor}
       k_p\colon\mathsf V_U\longrightarrow\mathsf V_V,\qquad
                    [f]_U\longmapsto[f\circ p]_V .
\end{equation}
Preimages under \(p\) preserve the tests of equality and membership
in both directions, and \(k_pj_U=j_V\). Thus \(k_p\) and the
identity of \(\mathsf V_V\) already give a commuting diagram.
For an internal comparison, however, each map must itself arise
by an internal ultrapower, up to isomorphism. The identity does
so by a principal iteration. In the next example the factor
map fails this requirement. More strongly, no choice of a common
target and two internal maps can give a comparison.

The projection itself is classical, as described by
Blass~\cite{Blass}. Its target is
Solovay's measure under determinacy, the club filter on
\(\omega_1\)~\cite[\S1.1]{Gold}. Here a club in \(\omega_1\) is
an unbounded subset closed under suprema of increasing countable
sequences.

\begin{proposition}\label{clubexample}
Let \(p(d)\) be the supremum of the order types of wellorders
of subsets of \(\omega\) computable from \(d\). Then \(p_*m\)
is the club measure on \(\omega_1\). The factor map
\eqref{factor} exists, but the two measures admit no internal
comparison.
\end{proposition}
\begin{proof}
A real can code a wellorder of a subset of \(\omega\) by coding
both its domain and its order relation. The order types computable
from \(d\) are downward closed, by restricting an order below a
fixed element, and closed under successor, by recoding. Their
supremum \(p(d)\) is therefore the least ordinal with no such
code, denoted \(\omega_1^d\). This ordinal is countable.
Indeed countable choice for sets of reals lets us choose codes
for a countable sequence of countable ordinals. Combining the
codes bounds that sequence below \(\omega_1\), so \(\omega_1\)
is regular. For any representative of \(d\) there are only
countably many programs to consider.

We claim that \(p[\cone(x)]\) contains a club for each \(x\in C\).
The relevant form of Sacks's theorem~\cite{Sacks} says that
every countable \(x\)-admissible ordinal \(\alpha>\omega\) occurs as
\(\omega_1^y\) for some \(y\ge_T x\)~\cite[Theorem~3.3]{Chan}.
Here \(x\)-admissibility means that \(L_\alpha[x]\) satisfies
Kripke--Platek set theory. The club argument for admissible
ordinals~\cite[proof of Theorem~3.12, p.~12]{Mont} also works
without choice.

First, the ordinals \(\omega<\alpha<\omega_1\) such that
\(L_\alpha[x]\prec L_{\omega_1}[x]\) contain a club. In the
relative constructible hierarchy~\cite[Ch.~13]{Jech}, each
countable level is countable as a set and the hierarchy has a
canonical wellordering. For each such level, the countably many
formulas and finite parameter tuples give only countably many
least witnesses in \(L_{\omega_1}[x]\). Regularity bounds their
levels below \(\omega_1\). Take limit ordinals closed under these
bounds and apply the elementary substructure test
\cite[Lemma~1.31]{Geschke}. The level \(L_{\omega_1}[x]\) is
admissible by regularity, since for bounded collection one bounds
the levels of witnesses over a countable set. Hence each such
\(\alpha\) is \(x\)-admissible.

For any one of these \(\alpha\), fix a real \(r\) coding it
and apply the relativized Sacks theorem in \(L[x,r]\). This
inner model satisfies \(\ZFC\), sees \(\alpha\) as countable
and computes the same \(L_\alpha[x]\). It supplies
\(y\ge_T x\) with \(\omega_1^y=\alpha\). The equality persists
in the ambient universe. For each order computable from \(y\),
an ordinal rank or a descending sequence in the inner model
settles well-foundedness in the ambient universe as well.
The claim follows, without choosing the reals \(y\) simultaneously
for all \(\alpha\).

Every member of \(p_*m\) therefore contains a club. Since the
club filter is proper and \(p_*m\) is an ultrafilter, the two
coincide. This measure is nonprincipal, and \(\omega_1\) is
a real image by the wellorder coding above, assigning value zero
to invalid codes. The failure of comparison now follows from
\cor{belowtheta}.
\end{proof}

\begin{corollary}\label{commonreal}
In \(\ZF+\AD\) there are two measures on a single real image
with no internal comparison. In particular, assuming ambient
\(\ZFC\) and \(\AD\) in \(L(\mathbb R)\), that model satisfies
\(\UA\) but fails comparison even on a single real image.
\end{corollary}
\begin{proof}
Solovay's club measure on \(\omega_1\) and Martin's measure are
incomparable by \cor{belowtheta}, independently of the identification
of the projection. Push both measures forward by inclusion into
\(\omega_1\cup\degrees\). By \lem{retract} they remain
incomparable. A leading bit selects one of the two surjections
onto the summands, so their union is a real image. For the
second assertion apply the first inside \(L(\mathbb R)\) and
use Goldberg's ordinal comparison theorem
\cite[Introduction and Corollary~4.20]{Gold}.
\end{proof}

The appeal to Goldberg in this proof concerns only the positive
assertion on ordinals in \(L(\mathbb R)\). The obstruction on a
real image and the projection in \prop{clubexample} follow from
\(\ZF+\AD\) alone. \sect{jointcheck} describes formal
proofs of both clauses of \cor{commonreal}.

\section{Disintegration and the limits of comparison}\label{tower}

We return to \(\ZF\). The last example exhibited a projection
whose factor map is not internal. In general that observation
alone would leave open the possibility of a different internal
comparison. For fine diagonally normal measures on countable
subsets of nested sets we can rule out this possibility. The
two marginals force any product test to give the same measure
on the product. We shall determine this measure and then use a
counting argument to exclude comparison for a proper class of
pairs.

\subsection{Conditional measures on the fibers of a projection}

Fix \(X\subseteq Y\), put \(I=\ct X\) and \(J=\ct Y\), and let
\(p\colon J\to I\) be intersection with \(X\). Suppose \(U,V\)
are fine diagonally normal measures on \(I,J\), respectively.
We do not yet assume \(p_*V=U\).

If \(t\) is distributed according to \(V\), learning
\(s=t\cap X\) restricts \(t\) to the fiber \(p^{-1}\{s\}\).
We ask whether one can assign conditional measures on almost
all such fibers in a way that recovers \(V\). More precisely, \(V\)
\emph{disintegrates over
\(U\) along \(p\)} if a function \(s\mapsto Q_s\in\meas(J)\)
satisfies
\begin{align}
  &\{s:p^{-1}\{s\}\in Q_s\}\in U,\label{fiber}\\
  &B\in V\quad\Longleftrightarrow\quad
                 \{s:B\in Q_s\}\in U\qquad(B\subseteq J).
                 \label{disint}
\end{align}
Condition~\eqref{fiber} says that almost every conditional
measure concentrates on the indicated fiber. Condition~\eqref{disint}
recovers \(V\) by averaging these measures over \(U\). The same
family must work for every \(B\).

\begin{theorem}[Graph and disintegration, \(\ZF\)]\label{disintegration}
Under these hypotheses the following are equivalent.
\begin{enumerate}
\item \(U,V\) have an internal comparison.
\item \(U,V\) admit a product test.
\item \(V\) disintegrates over \(U\) along \(p\).
\item \(p_*V=U\) and the factor \(k_p\) is internal up to
isomorphism.
\end{enumerate}
In every product test the common measure is the image of \(V\)
under \(t\mapsto(p(t),t)\).
\end{theorem}
\begin{proof}
The equivalence of (i) and (ii) is \thm{criterion}. Assume (ii)
and write \(H\) for the common measure. We prove that \(s=t\cap X\)
for \(H\)-almost every pair \((s,t)\). Each inclusion will use
one of the two presentations of \(H\).

For each \(x\in X\), fineness of \(V\) and the second marginal
give
\[
              \{s:\{t:x\in t\}\in Q_s\}\in U .
\]
By diagonal normality of \(U\), for \(U\)-almost every \(s\)
the inner set belongs to \(Q_s\) simultaneously for all \(x\in s\).
Since \(s\) is countable, these sets have \(Q_s\)-large intersection.
Thus \(s\subseteq t\) holds \(H\)-almost everywhere.

For the reverse inclusion, the first marginal and fineness of \(U\)
give \(\{t:\{s:x\in s\}\in P_t\}\in V\) for each \(x\in X\).
Extend this family to \(Y\) by using \(J\) itself for \(x\in Y\setminus X\).
Diagonal normality of \(V\) and countable completeness of each
\(P_t\) now give \(t\cap X\subseteq s\) almost everywhere.
Consequently
\[
                  \{(s,t):s=p(t)\}\in H .
\]
On this graph the second coordinate determines the pair.
The second marginal therefore determines \(H\) as asserted,
and the first marginal gives \(p_*V=U\). Testing the graph
by rows yields \eqref{fiber}. Testing the cylinders \(I\times B\)
by rows yields \eqref{disint}. This proves (iii).

Conversely, assume (iii). Iterate the ultrapower by \(U\) using
the internal measure represented by \(s\mapsto Q_s\). By
\eqref{summeasure} the resulting sum tests any
\(E\subseteq I\times J\) by the left side of
\[
    \{s:E_s\in Q_s\}\in U
          \quad\Longleftrightarrow\quad
    \{t:(p(t),t)\in E\}\in V .
\]
To verify the equivalence, apply \eqref{disint} to the set
on the right. On the fiber of \(s\) that set agrees with
\(E_s\), and \eqref{fiber} makes this equality sufficient for
\(U\)-almost every \(s\).

The sum is therefore the graph measure, with first marginal
\(p_*V=U\). Restricting representatives along \(t\mapsto(p(t),t)\)
identifies its ultrapower with \(\mathsf V_V\). Precomposition
with the second projection is the inverse identification, since
the two maps are inverse almost everywhere. Under this identification
the second ultrapower map sends every \([f]_U\) to
\([f\circ p]_V\). Thus it realizes the factor \(k_p\) itself,
proving (iv). Finally, (iv) gives (i) by taking the identity
iteration on the \(V\)-side.
\end{proof}

\subsection{A bound from Hartogs's theorem}

We now allow an arbitrary support \(I\) for \(U\). The second
measure \(V\) is still fine and diagonally normal on \(J=\ct Y\).
Suppose there is a product test with row measures \(Q_i\) and
column measures \(P_t\). Define
\[
          F_i=\{y\in Y:\{t:y\in t\}\in Q_i\},\qquad
          A_y=\{i:y\in F_i\}.
\]
As in the fine-measure argument for \thm{martincrit}, the second
marginal gives \(A_y\in U\) for every fixed \(y\). Thus almost
every \(F_i\) contains \(y\), with the exceptional set allowed to
depend on \(y\). A much stronger restriction appears when we let
the point \(y\) vary with \(i\).

\begin{lemma}\label{seen}
For every function \(g\colon I\to Y\),
\[
     \{i:g(i)\in F_i\}\in U
        \quad\Longleftrightarrow\quad
     g\text{ is constant on a member of }U .
\]
\end{lemma}
\begin{proof}
If \(g\) is constantly \(y\) on a large set, intersect that set
with \(A_y\). Conversely, if \(g\) has no large fiber, the
first marginal gives
\[
                   \{t:\{i:g(i)\ne y\}\in P_t\}\in V
                         \qquad(y\in Y).
\]
Diagonalize in \(V\). For almost every \(t\) the inner sets
belong to \(P_t\) for all \(y\in t\). Their countable intersection
gives \(\{i:g(i)\notin t\}\in P_t\). Applying \eqref{product}
to the relation \(g(i)\notin t\) yields
\(\{i:g(i)\notin F_i\}\in U\).
\end{proof}

In the language of ultrapowers the members of \([i\mapsto F_i]_U\)
are precisely the constant images of points of \(Y\). Indeed, a
representative with values in \(F_i\) almost everywhere can be
extended to a function into \(Y\) using one fixed default off
the large set. For \(Y=\varnothing\) there are no members.
This describes membership without assuming extensionality.

The obstruction arises when many points \(y\) have exactly the
same set \(A_y\). We can then vary \(y\) among these points while
retaining membership in \(F_i\) on a single large set. To count
how many distinct sets \(A_y\) are possible without using choice,
write \(\hart(Z)\) for the Hartogs ordinal of \(Z\), the least
ordinal admitting no injection into \(Z\)~\cite{Hartogs}.

\begin{theorem}[Height obstruction, \(\ZF\)]\label{height}
Suppose \(\pi\colon I\to\kappa\) has no fiber in \(U\), where
\(\kappa\) is an ordinal. If
\[
                       \lambda\ge\hart(\pow(I)\times\kappa),
\]
then \(U\) has no internal comparison with any fine diagonally
normal measure on \(\ct\lambda\).
\end{theorem}
\begin{proof}
Given a comparison, use \thm{criterion} to obtain a product test
with \(Y=\lambda\). Some fiber of \(y\mapsto A_y\) has order type
at least \(\kappa\). Otherwise we could record both the set \(A_y\)
and the position of \(y\) in its fiber. The map
\[
              y\longmapsto
          \bigl(A_y,\otp\{z<y:A_z=A_y\}\bigr)
\]
would inject \(\lambda\) into \(\pow(I)\times\kappa\), contrary
to the bound.

Let \((y_\alpha:\alpha<\kappa)\) list in increasing order the
first \(\kappa\) points of one such fiber, with common value
\(A\in U\). Then \(g(i)=y_{\pi(i)}\) has no large fiber because
\(\pi\) has none. Yet \(g(i)\in F_i\) for every \(i\in A\),
contradicting \lem{seen}.
\end{proof}

The bound is sufficient for failure of comparison. The hypothesis
on \(\pi\) says precisely that the specified pushforward
\(\pi_*U\) is nonprincipal. We need this ordinal-valued map as
part of the hypothesis when \(I\) is arbitrary.

\subsection{A proper class of coherent projections}

Assume again \(\ZF+\DC+\TA\). For each set \(X\) let
\(\quasi_X\) be the quasi-club measure of \lem{quasi}. If
\(X\subseteq Y\), intersection \(p^Y_X(t)=t\cap X\) projects
\(\quasi_Y\) to \(\quasi_X\). To see this, take a generator
\(C_X(\mathcal A)\) for \(\quasi_X\) as in \sect{trace}. In a
sufficiently high rank containing \(Y\), name \(\mathcal A\),
its domain, the language enumeration, the satisfaction relation
and \(X\). Every countable elementary substructure of this
expanded rank restricts on the original domain to an elementary
substructure of \(\mathcal A\). Its trace on \(Y\) therefore
belongs to the inverse\pagebreak[4] image of \(C_X(\mathcal A)\).
Thus that inverse image belongs to \(\quasi_Y\). Since the
two filters on \(\ct X\) are ultrafilters, inclusion gives
equality. This argument uses only the description by generators, so it
does not require uniqueness among all fine diagonally normal
measures.

These projections are coherent. For \(X\subseteq Y\subseteq Z\),
we have \(p^Y_X\circ p^Z_Y=p^Z_X\) pointwise. We shall choose
ordinal bases far enough apart that every pair of distinct
levels also satisfies the height obstruction.

\begin{mainthm}[A tower of projections]\label{classtower}
In \(\ZF+\DC+\TA\) there is a definable strictly increasing
sequence of ordinals \((\lambda_\xi:\xi\in\Ord)\), indexed by all
ordinals, such that for every \(\xi<\eta\), \(\quasi_{\lambda_\eta}\) projects to
\(\quasi_{\lambda_\xi}\) by intersection but the two measures
admit no internal comparison. In particular the projection
admits no disintegration. For every ordinal \(\beta\), the sequence
\(\seq{(\lambda_\xi,\quasi_{\lambda_\xi}):\xi<\beta}\) is a set.
\end{mainthm}
\begin{proof}
For each \(\lambda\ge\omega_1\) define
\[
                 \pi(s)=\sup(s\cap\omega_1)
                     \qquad(s\in\ct\lambda).
\]
By countable choice, which follows from \(\DC\), a countable
set of countable ordinals has countable supremum.
For every \(\alpha<\omega_1\), fineness at \(\alpha+1\)
gives \(\pi(s)>\alpha\) almost everywhere. Hence no fiber belongs
to \(\quasi_\lambda\), and we can apply \thm{height} with the
same target ordinal \(\omega_1\) at every level.

Starting with \(\omega_1\), at each successor take a height
at least as large as the bound for the preceding level. Explicitly,
\begin{align*}
          \lambda_0&=\omega_1,\\
          \lambda_{\xi+1}
              &=\max\{\lambda_\xi+1,\
                     \hart(\pow(\ct{\lambda_\xi})\times\omega_1)\},\\
          \lambda_\eta&=\sup_{\xi<\eta}\lambda_\xi
                                  &&(\eta\text{ a nonzero limit}).
\end{align*}
This recursion is strictly increasing and unbounded. Its unique
partial solutions define the heights uniformly. The formula
using generators defines the measures uniformly, so Replacement
gives every set-length segment without any class choice.
For each \(\xi\), the height \(\lambda_{\xi+1}\) and hence every
later height meets the bound of \thm{height} for
\(\quasi_{\lambda_\xi}\). This excludes internal comparison.
The projection law and \thm{disintegration} give the remaining
claims.
\end{proof}

\begin{corollary}[Principality test]\label{principal}
A measure on an ordinal \(\delta\) is principal if and only if it
compares with every member of this tower. The single bound
\(\hart(\pow(\delta)\times\delta)\) excludes all nonprincipal
measures on \(\delta\) from comparison with \(\quasi_\lambda\)
at every height \(\lambda\) at least that large.
\end{corollary}
\begin{proof}
For a nonprincipal measure the identity on \(\delta\) has no
large fiber. Apply \thm{height} and use unboundedness of the
sequence. Conversely, a point mass commutes with every measure,
since both Fubini tests evaluate the row at its point.
\end{proof}

By \lem{retract} we can also place two distinct levels on one
support by including the smaller support in the larger. They
remain incomparable there. Thus the same hypothesis that gives
comparison for measures on ordinals also supplies a proper class
of failures for measures on countable sets of ordinals.
The construction of this class used neither ordinal comparison
nor the argument with Turing degrees.

\begin{corollary}\label{finefail}
In \(\ZF+\DC+\TA\) two measures on a single real image can fail
to compare, with both measures obtained from the canonical fine
measures by pushforward.
\end{corollary}
\begin{proof}
Push \(\quasi_{\omega_1}\) forward by \(s\mapsto\sup s\).
As in \thm{classtower}, the resulting measure on \(\omega_1\)
is nonprincipal. Since \(\TA\) with \(\DC\) implies \(\AD\)
by \sect{trace}, we may apply the fine-measure case of
\thm{martincrit}. By the singleton complements in \cor{belowtheta},
this measure cannot compare with \(\quasi_C\) for \(C=\cantor\).
Push both measures forward by inclusion into
\(\omega_1\cup\ct C\) and apply \lem{retract}. The two codings
in \sect{realtest} make this union a real image.
This proof uses neither the cone dichotomy nor Solovay's club
measure theorem.
\end{proof}

\parthead{III}{Comparison of the canonical measures}
\section{A two-sided criterion for comparison}\label{intrinsic}

The recursion in \thm{classtower} leaves large gaps between
successive levels. To decide what happens at two \emph{given}
levels we need a more precise criterion. We shall obtain one
that applies to any two sets \(X,Y\). It refers only to the
two canonical measures and families of subsets of their bases.
In particular, one need not search for auxiliary measures on
the fibers of a projection.

Throughout Part~III assume \(\ZF+\DC+\TA\). We abbreviate
\(\ct X\) to \(C(X)\). The measure \(\quasi_X\) of \thm{unique}
has base \(X\) and support \(C(X)\). This distinction matters
when we replace an ordinal by the space of all countable
sequences from it.

\subsection{A condition on families of subsets}

Suppose a measure \(U\) on \(I\) compares with \(\quasi_Y\).
By \lem{seen}, the row measures determine sets \(F_i\subseteq Y\)
with two properties. Every fixed \(y\) occurs in almost every
\(F_i\), yet any function selecting a point of \(F_i\) almost
everywhere must be constant almost everywhere. Now consider subsets \(A_i\subseteq F_i\) that are nonempty
almost everywhere. Without choice we cannot simply select a
point of each nonempty \(A_i\) and apply the assertion about
functions. We prove directly that some fixed point belongs
to \(A_i\) almost everywhere.

\begin{definition}\label{hitdef}
Write \(R(U,Y)\) if there exists a function \(i\mapsto F_i\subseteq Y\)
satisfying the following conditions.
\begin{enumerate}
\item For each \(y\in Y\), \(\{i:y\in F_i\}\in U\).
\item For every family \(A_i\subseteq F_i\), if
\(\{i:A_i\ne\varnothing\}\in U\), then
\(\{i:y\in A_i\}\in U\) for some fixed \(y\in Y\).
\end{enumerate}
We call (ii) the \emph{fixed-hit condition}.
\end{definition}

For example, let \(I=C(X)\) and \(U=\quasi_X\). The family
\(F_s=s\) satisfies (i) by fineness. If every fixed point were
absent from \(A_s\) almost everywhere, diagonal normality would
say that almost every \(s\) contains no point of \(A_s\).
As \(A_s\subseteq s\), this is exactly the contrapositive of (ii).

For wellordered \(Y\), (ii) says precisely that every selector
defined almost everywhere is constant modulo \(U\). In one
direction use singleton sections, in the other the least element
of each nonempty section. For empty \(Y\) the empty sections
give a witness.

\begin{lemma}\label{hitcalculus}
Witnesses to \(R(U,Y)\) agree modulo \(U\). The condition passes
to subsets and to surjective images of \(Y\), and implies \(R(U,Y^2)\).
For \(U=\quasi_X\) the family \(s\mapsto s\) witnesses \(R(U,X)\).
\end{lemma}
\begin{proof}
If \(F,G\) are witnesses, a large set of nonempty differences
\(F_i\setminus G_i\) would give a fixed point missed by \(G_i\)
almost everywhere. Interchange the families. Restriction is
intersection with a fixed set. For a surjection \(f\) take
\(f[F_i]\), pulling back each test within \(F_i\) and pushing
the fixed point forward. For \(F_i^2\), test a family of relations
first on its first projections, then on its sections at the fixed
first coordinate. The identity family was verified above.
\end{proof}

\begin{theorem}[Two-sided criterion]\label{twohit}
For arbitrary sets \(X,Y\),
\[
  \quasi_X,\quasi_Y\text{ compare internally}
      \quad\Longleftrightarrow\quad R(\quasi_X,Y)\ \land\ R(\quasi_Y,X).
\]
The joint law in every product test is the image of
\(\quasi_{X\sqcup Y}\) by splitting the tagged set into its two traces.
For \(X\subseteq Y\), the single condition \(R(\quasi_X,Y)\)
is necessary and sufficient for disintegration along intersection.
\end{theorem}

\subsection{Diagonal intersections in the product}

To prove sufficiency we use \(R(\quasi_X,Y)\) to specify the
rows of one measure on the product. The condition
\(R(\quasi_Y,X)\) gives the columns of a second measure. To show that they coincide we shall identify each
with the same canonical measure on a tagged union. The crucial
step is to lift diagonal normality from a marginal to the
whole product.

For a measure \(H\) on \(I\times C(Y)\) consider the following
property of the \emph{whole} law. For every family
\((E_y:y\in Y)\) of members of \(H\),
\begin{equation}\label{jointdiag}
             \{(i,t):\forall y\in t\ ((i,t)\in E_y)\}\in H .
\end{equation}
Diagonal normality of the second marginal tests only the
special case in which each \(E_y\) has the form \(I\times B_y\).
In \eqref{jointdiag} membership in \(E_y\) may depend on both
coordinates.

\begin{lemma}\label{rowlaw}
Suppose \(H\) has a product test with marginals \(U,\quasi_Y\).
Then \eqref{jointdiag} holds and \(R(U,Y)\) follows. Conversely
a witness to \(R(U,Y)\) gives a sum over \(U\) with second
marginal \(\quasi_Y\) satisfying \eqref{jointdiag}.
\end{lemma}
\begin{proof}
For the first assertion use the column presentation, with measures
\(P_t\) on \(I\). For each \(y\) the condition \(E_y^t\in P_t\)
holds for \(\quasi_Y\)-almost every \(t\). Intersect diagonally
in \(\quasi_Y\), then intersect over \(y\in t\) by countable
completeness of \(P_t\).

Now use the rows \(Q_i\). Put
\[
                 F_i=\{y\in Y:\{t:y\in t\}\in Q_i\}.
\]
The second marginal gives (i) of Definition~\ref{hitdef}.
Suppose that \(A_i\subseteq F_i\) is nonempty on a large set
of indices, but no fixed \(y\) belongs to \(A_i\) on a large
set. Then the sets \(E_y=\{(i,t):y\notin A_i\}\)
are all large. Their diagonal says \(t\cap A_i=\varnothing\)
almost surely. But whenever \(A_i\ne\varnothing\), a single
member of \(A_i\) shows that \(t\cap A_i\ne\varnothing\)
for \(Q_i\)-almost every \(t\). No simultaneous choices are needed.

Conversely, given \(F\), take \(Q_i\) to be the image of
\(\quasi_{F_i}\) under inclusion of \(C(F_i)\) into \(C(Y)\).
Uniqueness and Replacement give one family. Form the sum \(H\)
over \(U\). Its second marginal is fine by (i). For
\(E_y\in H\) put
\[
               A_i=\{y\in F_i:(E_y)_i\notin Q_i\}.
\]
Each fixed \(y\) belongs to \(A_i\) only on a small set of indices,
so almost every \(A_i\) is empty. In each such row, diagonal
normality on \(F_i\) proves the required test, since \(t\subseteq F_i\)
almost surely there. This gives \eqref{jointdiag}. Applied to
cylinders it gives diagonal normality of the marginal. By
\thm{unique} the marginal is \(\quasi_Y\).
\end{proof}

\begin{proof}[Proof of \thm{twohit}]
Necessity follows twice from \lem{rowlaw}. For sufficiency,
form its row sum for \(U=\quasi_X\). This sum also has the
\(X\)-diagonal property. For each \(x\) take the large set of
first indices passing the row test, diagonalize in \(\quasi_X\)
and intersect the countably many required events within each
good row. Under the bijection
\[
           C(X)\times C(Y)\ \longrightarrow\ C(X\sqcup Y),
           \qquad(s,t)\longmapsto s\sqcup t ,
\]
the sum is fine and diagonally normal. Indeed a diagonal test on
the tagged union splits into the two tests just verified.
By uniqueness its image is \(\quasi_{X\sqcup Y}\).
The reverse construction, after switching coordinates, therefore
gives precisely the same law. Its columns and the first rows
satisfy \eqref{product} for every relation. Apply \thm{criterion}.
The same uniqueness calculation applies to any product test.
When \(X\subseteq Y\), \(t\mapsto t\cap X\) always witnesses
the reverse condition by \lem{hitcalculus}. Use \thm{disintegration}.
\end{proof}

\subsection{Disintegration when the first support is wellorderable}\label{reverse}

The preceding proof used an independent hypothesis for each
direction and uniqueness to identify the resulting sums. When
the first support is wellorderable we can construct the columns
directly from the joint law. The following stronger disintegration
statement is useful in its own right. The calculations in the
next section will require only the two-sided criterion.

\begin{theorem}\label{reversecolumns}
Suppose \(I\) is wellorderable and \(H\) is a measure on
\(I\times C(Y)\). Suppose \(H\) satisfies \eqref{jointdiag}
and has second marginal \(\quasi_Y\). There is a family \(t\mapsto P_t\) of
measures on \(I\) such that
\[
           E\in H\quad\Longleftrightarrow\quad
                      \{t:E^t\in P_t\}\in\quasi_Y
                      \qquad(E\subseteq I\times C(Y)).
\]
Consequently a measure \(U\) on \(I\) compares with \(\quasi_Y\)
exactly when \(R(U,Y)\) holds.
\end{theorem}

\begin{proof}
Identify \(I\) with a nonzero ordinal \(\delta\). For empty
\(Y\) take the first marginal as the sole column. Suppose now
that \(Y\ne\varnothing\). We shall play the game of
\lem{tuples} twice. The first play realizes the joint tests by
a pair \((a,t_0)\). The second realizes the marginal tests by a
countable set \(t\) and allows us to recover a column measure
representing \(a\). The proof requires \(t=t_0\). We achieve
this by prescribing the range of an enumeration in both games,
as in the proof of \thm{unique}.

Take the smaller structure \(\mathcal A\) of \lem{capturepoint}
on a limit rank \(V_\theta\), high enough to contain \(Y^\omega\),
\(C(Y)\), the relation algebra and the section operation.
Name each of these sets as a single object. Include the ordinal
\(\zeta\) and an injection \(d:\meas(\delta)\to\zeta\) as in
\sect{ordinals}. Take winning Nonempty instructions from \lem{tuples}
for \(H\) with alphabet \(Y^\omega\), and for \(\quasi_Y\) with
alphabet \(V_\theta\). Now take a countable elementary \(M\)
in a larger rank naming all the data, both strategies, satisfaction
for \(\mathcal A\), the full relation algebra and the function
sets used below. Put \(t_0=M\cap Y\).

\phead{Realizing the joint tests}
In the game for \(H\), at index \((a,t)\) require the first entry of the tuple
to enumerate \(t\ne\varnothing\). This has large projection.
As in \thm{unique}, keep each finite transcript with its answers
in \(M\), using \(\DC\) and a countable schedule outside \(M\).
Restrict successively to each member of \(M\cap H\), require
each \(y\in M\cap Y\) to belong to \(t\), and fix each digit of
the enumeration in \(M\cap Y\). For the last task let \(D_y\)
be the projection of the surviving tuples whose enumeration has
that digit equal to \(y\). If all \(D_y\) were small, the
diagonal \eqref{jointdiag} of their complements would meet the
current projection, impossible since the digit belongs to \(t\).
Reflect one successful \(y\) into \(M\). Append a free coordinate
at each restriction. The winning tuple now gives \((a,t_0)\)
such that
\begin{equation}\label{jointpoint}
        E\in H\quad\Longleftrightarrow\quad (a,t_0)\in E
             \qquad(E\in M\cap\pow(\delta\times C(Y))).
\end{equation}
Here we used closure of the tests in \(M\) under complements.

\phead{Realizing the marginal tests}
In the game for \(\quasi_Y\) use the index \(t\) with the same enumeration tasks,
now using ordinary diagonal normality, and restrict to each member
of \(M\cap\quasi_Y\). Interleave the tasks of \lem{control}.
With the index \(t\), old parameters in \(M\cap V_\theta\)
and finitely many tuple entries, append all possible witnesses
for a true existential request in \(\mathcal A\), allowing a
free entry otherwise. For each coordinate, minimize its value
in \(\zeta\) at each index, reading entries outside \(\zeta\)
as zero. Retain every minimizing tuple. Both operations keep
the projection unchanged. The minima, extended by zero off
the projection, give a function \(C(Y)\to\zeta\) in \(M\).
Schedule every request after its coordinates become available,
increasing tuple length at every Empty move.

Again the index must be \(t_0\), and it realizes \(\quasi_Y\)
on all tests in \(M\). With \(z\) the winning tuple,
\[
              B=(M\cap V_\theta)\cup\{t_0\}\cup\ran z
                  \prec\mathcal A .
\]
Indeed the witness requirements give the Tarski--Vaught
criterion~\cite[Lemma~1.31]{Geschke}.
Each ordinal in \(B\cap\zeta\) is \(f(t_0)\) for some
\(f:C(Y)\to\zeta\) in \(M\), by minimization, constants and
the identity with default zero outside \(\zeta\).

\phead{Recovering all columns}
Apply \lem{capturepoint} to \(a\) and \(B\). The resulting
measure \(T\in B\) agrees with \(a\) on the subsets of \(\delta\)
in \(B\). Decode \(d(T)=f(t_0)\) by applying \(d^{-1}\) to
\(f\), with the point mass at zero as default. This gives a
family \(P\in M\) with \(P_{t_0}=T\). For \(E\) as in
\eqref{jointpoint}, \(E^{t_0}\in B\). Thus
\[
 E\in H\ \Longleftrightarrow\ (a,t_0)\in E
 \ \Longleftrightarrow\ E^{t_0}\in T
 \ \Longleftrightarrow\ \{t:E^t\in P_t\}\in\quasi_Y .
\]
The first and last conditions involve only parameters in \(M\)
besides \(E\). If they disagreed on any relation, they would
disagree on one in \(M\). This gives the columns on all tests at
once. For the last assertion apply this to the sum of
\lem{rowlaw}, using the other direction of that lemma for necessity.
\end{proof}

\section{Countable sequences and ordinal bases}\label{cutoffs}

There is a simple coding distinction between a word and a letter.
A countable sequence of words in an alphabet \(\gamma\) is a
doubly indexed array of letters. A bijection of \(\omega^2\)
with \(\omega\) turns this array back into a single word.
A countable sequence of letters, by contrast, need not be
codable by a single letter. This distinction leads to different
comparison theorems for the two bases \(\gamma^\omega\) and
\(\gamma\).

Here \(\gamma^\omega\) denotes the set of words
\({}^\omega\gamma\). We write \(X\twoheadrightarrow Y\) when
there exists a surjection from \(X\) onto \(Y\), and recall
that \(\Theta\) is the least positive ordinal which is not a
surjective image of the reals. Both results below are in
\(\ZF+\DC+\TA\).

\begin{theorem}[Words]\label{words}
For ordinals \(2\le\gamma\le\lambda\),
\[
        \quasi_{\gamma^\omega},\quasi_{\lambda^\omega}
          \text{ compare internally}
             \quad\Longleftrightarrow\quad
                     \gamma^\omega\twoheadrightarrow\lambda .
\]
In particular, \(\quasi_{2^\omega}\) compares with
\(\quasi_{\lambda^\omega}\) exactly for \(2\le\lambda<\Theta\)
among these alphabets.
\end{theorem}

In the next theorem the measures are on countable sets of
ordinals themselves. In particular, its assertion at \(\Theta\)
is distinct from the binary case of the preceding theorem.

\begin{theorem}[Ordinal bases]\label{bare}
For each of the following uncountable cardinals \(b\), and
\emph{every} cardinal \(\tau>b\), the projection of \(\quasi_\tau\)
to \(\quasi_b\) by intersection admits no disintegration. Equivalently,
the two measures have no internal comparison.
\begin{enumerate}
\item \(b\) is measurable, in the sense that it carries a
nonprincipal ultrafilter closed under intersections indexed by
each ordinal less than \(b\).
\item \(b=\Theta^{+n}\) for a finite \(n\ge 0\), where the
superscript denotes \(n\) successive cardinal successors.
\end{enumerate}
\end{theorem}

The obstruction in \thm{bare} starts at the very next
cardinal, even if that successor is singular. The proof for
\(\Theta\) uses bounds on the ordinals that can be coded by
words. The proof for a measurable cardinal uses an averaging
argument instead. Both begin with a consequence of the
fixed-hit condition.

\subsection{Counting positions without choosing enumerations}

\begin{lemma}\label{positions}
Suppose \(F_i\subseteq\nu\) witnesses \(R(U,\nu)\) for an ordinal
\(\nu\). If for each fixed \(\alpha<\nu\) the section
\(F_i\cap\alpha\) is countable almost everywhere, then
\(\otp(F_i)\le\omega_1\) almost everywhere. For \(\nu>0\)
this gives \(I\times\omega_1\twoheadrightarrow\nu\), where
\(I\) is the support of \(U\).
\end{lemma}
\begin{proof}
If the rows with a point in position \(\omega_1\), counting from
zero, were large, that point would be a fixed \(\alpha\) almost
everywhere by Definition~\ref{hitdef}(ii). Its predecessors
contradict the assumption for this one \(\alpha\).
Replace the exceptional rows by the empty set. The remaining rows still cover
\(\nu\) by (i). Read each point by its row and its position,
with value zero for missing positions.
\end{proof}

\begin{corollary}\label{nextcount}
For an uncountable cardinal \(b\),
\[
           R(\quasi_b,b^+)\quad\Longrightarrow\quad
                         b^\omega\twoheadrightarrow b^+ .
\]
\end{corollary}
\begin{proof}
Let \(F_s\) be a witness. Fix \(\alpha<b^+\) and any one
injection \(e:\alpha\to b\). Restrict the identity witness to
\(\ran e\) and transport it back. By \lem{hitcalculus},
\begin{equation}\label{initialhit}
                 F_s\cap\alpha=e^{-1}[s]
                      \qquad(\quasi_b\text{-almost every }s).
\end{equation}
The exceptional set may depend on \(e\) and \(\alpha\).
The right side is countable. Thus \lem{positions} gives a
surjection from \(C(b)\times\omega_1\) onto \(b^+\).
It remains to code an element of \(C(b)\times\omega_1\)
by one word in \(b\).
Use disjoint infinite sets of positions for a listing of a
nonempty set and a real coding a countable wellorder, with
one bit reserved for the empty set. Use two letters for bits
and defaults on invalid codes. Every countable ordinal has at
least one such code.
\end{proof}

\subsection{The cutoff for words}

For a nonempty \(X\) write
\[
             \theta_X=\min\{\alpha>0:X\not\twoheadrightarrow\alpha\}.
\]
Such an ordinal exists by Hartogs's theorem~\cite{Hartogs},
since the fibers of a surjection inject its range into \(\pow(X)\). This is an initial ordinal, and no larger ordinal
is an image either, by retraction.

\begin{lemma}\label{wordcount}
Suppose \(X\) has at least two elements and
\(X\twoheadrightarrow X^\omega\). For every nonzero ordinal
\(\lambda\),
\[
          R(\quasi_X,\lambda)\quad\Longleftrightarrow\quad
                         \lambda<\theta_X .
\]
\end{lemma}
\begin{proof}
If \(\lambda<\theta_X\), a surjection from \(X\) onto
\(\lambda\) transports the identity witness by \lem{hitcalculus}.
Conversely a witness for any \(\lambda\ge\theta_X\) restricts to
one for \(\delta=\theta_X\), so we need only exclude the latter.
Using two fixed letters, a word can code a real, hence a countable
ordinal. Thus \(\delta>\omega_1\). As in \cor{nextcount}, one
input in \(X\) codes a pair in \(C(X)\times\omega_1\), since
it codes a whole word in \(X\).

Suppose \(F_s\) witnesses \(R(\quasi_X,\delta)\). For each fixed
\(0<\alpha<\delta\), choose one surjection \(f:X\to\alpha\).
Then \(F_s\cap\alpha=f[s]\) almost everywhere by uniqueness.
Apply \lem{positions} to get a surjection from
\(C(X)\times\omega_1\) onto \(\delta\), a contradiction.
\end{proof}

\begin{proof}[Proof of \thm{words}]
Let \(X=\gamma^\omega\) and \(Y=\lambda^\omega\). Both code
their own countable powers by a bijection
\(\omega\times\omega\to\omega\).
If the measures compare, \thm{twohit} gives \(R(\quasi_X,Y)\).
Projection to the first letter gives \(R(\quasi_X,\lambda)\).
Apply \lem{wordcount}.

Conversely a surjection \(X\to\lambda\) gives one
\(X^\omega\to\lambda^\omega\), using countable choice to lift
one word at a time. Flattening gives \(X\twoheadrightarrow Y\).
Retract \(\lambda\) onto \(\gamma\) letter by letter for the
opposite surjection. Now apply \lem{hitcalculus} to the two
identity witnesses and use \thm{twohit}. For \(\gamma=2\),
\(\theta_X=\Theta\).
\end{proof}

Both families of conditional measures can be taken principal.
For \(f:X\twoheadrightarrow Y\), fineness and countable completeness
make the row measure in \lem{rowlaw} a point mass at the countable
set \(f[s]\). The maps \(s\mapsto f[s]\cap X\) and \(s\mapsto s\)
both witness \(R(\quasi_X,X)\), so \(f[s]\cap X=s\) almost
everywhere by \lem{hitcalculus}. This gives the graph of
\thm{disintegration} without requiring a bijection between \(X\)
and \(Y\).

\subsection{At the cutoff and its finite successors}

\begin{proof}[Proof of \thm{bare}(ii)]
We prove the result more generally starting at
\(\delta=\theta_X\) for any \(X\) as in \lem{wordcount}.
By \thm{twohit}, restriction and \cor{nextcount}, it suffices
at each \(b=\delta^{+n}\) to show
\begin{equation}\label{nosurjection}
                         b^\omega\not\twoheadrightarrow b^+ .
\end{equation}

The induction rests on the following bound for ranges. Suppose \(\cf(b)>\omega\)
and no \(\alpha^\omega\) for \(0<\alpha<b\) maps onto \(b\).
For any ordinal-valued function on \(b^\omega\), the range on
\(\alpha^\omega\) has \emph{order type} less than \(b\).
Otherwise take positions in the first \(b\) values in increasing
order, using zero elsewhere. Every word is bounded, so every
value in the full range has a least such alphabet of occurrence.
Code it by this alphabet and its position in that range. This
injects the full range into \(b\times b\), which has cardinality
\(b\) even in \(\ZF\)~\cite[Ch.~3]{Jech}. This proves
\eqref{nosurjection}. Using order types gives one canonical code for each value.
Individual bounds on cardinalities would still leave us with a
family of injections to choose.

For \(b=\delta\), a countable cofinal sequence of nonzero
ordinals would, by countable choice, give a sequence of
surjections from \(X\) onto them. Combining these with
\(X\twoheadrightarrow\omega\times X\) would contradict the
definition of \(\delta\). The latter coding uses one part of a
word for a natural number and a separate letter for the element
of \(X\). For each \(0<\alpha<\delta\), lifting a single
surjection onto \(\alpha\) coordinatewise gives
\(X\twoheadrightarrow\alpha^\omega\). Thus the range argument
applies at \(\delta\).

If \eqref{nosurjection} holds at \(b\), each nonzero
\(\alpha<b^+\) is an image of \(b\). Taking least preimages
lifts words, so \(\alpha^\omega\) cannot map onto \(b^+\).
Also \(\cf(b^+)>\omega\), since countable choice would give
injections of the members of a countable cofinal sequence into
\(b\), hence an injection of \(b^+\) into \(\omega\times b\).
The argument applies at \(b^+\). This completes the finite
induction. At a limit of cofinality \(\omega\) the bounded-word
argument no longer applies.
\end{proof}

\subsection{Above a measurable cardinal}

At a measurable cardinal \(b\) we can reduce the number of
indices without coding countable sets by ordinals. A normal
measure on \(b\) allows us to recover \(\quasi_b\) by averaging
the measures \(\quasi_\xi\) for \(\xi<b\). Averaging the rows
of a putative witness in the same way gives a family indexed by
\(b\) instead of \(C(b)\). We first explain why such a family
would be impossible.

\begin{lemma}\label{covercount}
Let \(\nu=b^+\) for an infinite cardinal \(b\). There is no
measure \(L\) on \(b\) and family \(K_\xi\subseteq\nu\)
such that
\begin{align*}
 &\text{for each }y<\nu,\quad y\in K_\xi
                         &&\text{for \(L\)-almost every \(\xi\)},\\
 &\text{for each }\alpha<\nu,\quad |K_\xi\cap\alpha|<b
                         &&\text{for \(L\)-almost every \(\xi\)}.
\end{align*}
\end{lemma}
\begin{proof}
If \(\nu\) is regular, consider the point in position \(b\)
of each \(K_\xi\), using zero if absent. All these points lie
below a single \(\alpha<\nu\). By the second condition almost
every \(K_\xi\) has order type at most \(b\). Such sets cover
\(\nu\) by the first. The least covering index among them and
the position in its set inject \(\nu\) into \(b\times b\).

If \(\nu\) is singular, fix a cofinal sequence
\((\alpha_j:j<\theta)\) with \(\theta\le b\). The sets
\(K_\xi\cap\alpha_j\) of order type less than \(b\) cover
\(\nu\). Indeed, for a given \(y\) first take \(j\) with
\(\alpha_j>y\), then intersect the two large sets of indices.
The first covering pair in lexicographic order and the position
in its section inject \(\nu\) into \(\theta\times b\times b\).
Both conclusions are impossible. We never chose a sequence of
injections of the ordinals \(\alpha_j\) into \(b\).
\end{proof}

\begin{proof}[Proof of \thm{bare}(i)]
We first normalize the given ultrafilter \(U\) on \(b\).
We give the argument to specify the choice used here
(cf.~\cite[Theorem~10.20]{Jech}). The classes
modulo \(U\) of functions \(b\to b\) are wellordered by
almost everywhere comparison. A descending sequence, with
representatives chosen by countable choice, would descend at a
single point by countable completeness. Use \(\DC\) for
well-foundedness. Choose a representative \(p\) of the least
class with no large fiber, which exists by the identity function.
Completeness below \(b\) puts \(p\) above every constant
almost everywhere. Every function below it almost everywhere
is constant modulo \(U\). Thus \(L=p_*U\) contains the strict
tails, and regressive functions on large sets are constant
modulo \(L\). Equivalently, \(\xi\mapsto\xi\) witnesses
\(R(L,b)\), using least elements for fixed hits.

Taking \(F_\xi=\xi\) in the construction of \lem{rowlaw}
gives the following averaging identity for every \(A\subseteq C(b)\).
\[
     A\in\quasi_b\quad\Longleftrightarrow\quad
          \{\xi<b:A\cap C(\xi)\in\quasi_\xi\}\in L .
\]
Suppose comparison with \(\quasi_\tau\) holds and put \(\nu=b^+\).
Take a witness \(F_s\) to \(R(\quasi_b,\nu)\) by \thm{twohit}
and restriction. Define
\[
 K_\xi=\{y<\nu:\{s\in C(\xi):y\in F_s\}\in\quasi_\xi\}.
\]
Apply the identity to \(\{s:y\in F_s\}\) for each fixed \(y<\nu\).
This gives the first condition of \lem{covercount}.
For fixed \(\alpha<\nu\) and one injection \(e:\alpha\to b\),
pass the single equality of sets \eqref{initialhit} through
the sum. For \(L\)-almost every \(\xi\), it holds for
\(\quasi_\xi\)-almost every \(s\). For each such \(\xi\) we have
\[
                       K_\xi\cap\alpha=e^{-1}[\xi].
\]
Indeed if \(e(y)<\xi\) use fineness at \(e(y)\), and otherwise
use \(s\subseteq\xi\). This reasoning takes place after fixing
a good row, with no intersection over the possible \(y\)'s.
The right side injects into \(\xi<b\). Thus the second
condition of \lem{covercount} also holds, a contradiction.
\end{proof}

At the measurable base only the marginal calculation was needed.
In particular we never had to select conditional measures for
the projection whose internality was at issue. These tests leave
open a numerical characterization at arbitrary uncountable
ordinal bases.

\parthead{IV}{Determinacy in the exterior universe}
\section{Transferring a payoff to a new alphabet}\label{transfer}

We now turn to the hypothesis behind the comparison results. To
obtain referee strategies in \(D\), we first construct ordinary
winning strategies in a universe with choice.

Suppose we can translate a game on \(X\) into a game on \(Y\) by
applying a fixed map \(f\colon X\to Y\) to each move. Even if the
translation preserves the outcome of every play, a winning strategy
on \(Y\) may prescribe moves outside \(f[X]\). For example, in
the binary game in which I wins exactly when the first bit is \(1\),
restricting the alphabet to \(\{0\}\) changes the winner from I to II.

The object we can transfer is a pair of trees describing the two
possible outcomes. For an elementary example, consider the payoff of
eventually zero binary sequences. One witness for membership is a
bound beyond which all bits vanish. A witness for nonmembership is
a strictly increasing sequence of positions occupied by ones.
In either case a finite observation of the play and the proposed
witness suffices to detect any failure. These two descriptions still
exhaust the possibilities if forcing adds new binary sequences.

The central assertion for the change of alphabet is the first
clause of \thm{external}. We choose the trees once the size bound
is given. The same two trees must then work for every forcing
within the bound, every generic filter and every play.
We shall derive determinacy from this assertion by a collapse
argument of Neeman~\cite[proof of Theorem~6.17]{Neeman}.
The stronger representation by homogeneous trees has a separate
proof in \sect{homog}, adapting Woodin's argument and the
Martin--Steel theorem as presented by
Steel~\cite[proof of Theorem~3.1 and Theorem~2.1]{Steel}.

We use the standard conventions for set forcing
\cite[Chs.~14--15]{Jech}. A smaller condition is stronger, and a
generic filter over the ground universe meets each dense open set
belonging to that universe. In the present argument we can express
uniformity over all the forcings within a given bound as a single
requirement. For \(\mu>0\) we can test a proposed pair in extensions by
a single forcing, possibly larger than the bound. To see this,
represent any nonempty order of size at most \(\abs\mu\) by a
preorder on \(\mu\), pulling back along a surjection. A dense open
set in the preorder has dense open image, and a generic filter
pulls back to a generic filter giving the same extension. Now take
the disjoint sum of all preorders on \(\mu\) and adjoin a greatest
element. Every dense open set in the sum restricts to a dense open
set on each summand. A generic for a summand extends to one for the
sum just by adding the greatest element. Conversely, any generic
for the sum selects one summand and restricts to a generic there.
For \(\mu=0\) the definition imposes only the ground requirement.

\subsection{Pullbacks and the collapse argument}

For \(f\colon X\to Y\) and a tree \(T\) on \(Y\times Z\), the
pullback tree keeps the witness coordinate unchanged. Put
\[
   f^*T=\{(s,t):s\in X^{<\omega},\ t\in Z^{\abs s},\
                              (f\circ s,t)\in T\}.
\]
\begin{lemma}\label{pull}
In every forcing extension, for each \(x\in X^\omega\) and
\(u\in Z^\omega\),
\[
                   (x,u)\in[f^*T]\quad\Longleftrightarrow\quad
                   (f\circ x,u)\in[T].
\]
If \(T^+,T^-\) are absolute complements for \(B\) at \(\theta\)
and \(x\in A\) if and only if \(f\circ x\in B\) for all ground
plays \(x\), then \(f^*T^+,f^*T^-\) are absolute complements for
\(A\) at \(\theta\).
\end{lemma}
\begin{proof}
The defining equivalence holds on every finite initial segment.
On ground plays the assumed translation therefore identifies the
two projections. For a new play \(x\) in an extension by a forcing of ground
size at most \(|\theta|\), exactly one of the original
trees admits a witness over \(f\circ x\). The same witness works
over \(x\) in the corresponding pullback. This argument requires
no prior extension of the payoff \(A\) to the new plays.
\end{proof}

Write \(\scol\nu\) for the forcing of finite partial functions
from \(\omega\) to \(\nu\), ordered by extension. It makes
\(\nu\) itself countable. The next lemma explains why a single
bound, chosen from the alphabet alone, suffices for determinacy.

\begin{lemma}[Neeman's collapse argument]\label{neeman}
Let \(\nu\) be Woodin and \(\varnothing\ne X\in V_\nu\).
Suppose \(T^+,T^-\) project to \(A\subseteq X^\omega\) and its
complement, respectively. If their projections cover \(X^\omega\)
in a \(\scol\nu\)-extension, then \(G_X(A)\) is determined in
the ground universe.
\end{lemma}
\begin{proof}
Following Neeman~\cite[Corollaries~6.7 and~6.10, proof of
Theorem~6.17]{Neeman}, use the same collapse generic for the two
trees. Suppose neither player wins in the ground universe.
Apply Corollary~6.10 to \(T^+\). Since I has no ground strategy
forcing entry into \(\pr[T^+]\), II has a strategy in the
extension to avoid \(\pr[T^+]\) as computed there.
Apply Corollary~6.7 to \(T^-\). Since II has no ground strategy
forcing entry into \(\pr[T^-]\), I has a strategy in the extension
to avoid \(\pr[T^-]\). Playing these two strategies against each
other produces a play outside both projections, contradicting
coverage.
\end{proof}

The rank bound in Neeman's alternatives concerns the alphabet
\(X\). The witness ordinals of the two trees may exceed \(\nu\).
We can therefore choose a Woodin cardinal \(\nu\) first and then
ask for a complementing pair at \(\nu\).

\begin{proposition}[Change of alphabet]\label{lettermap}
Let \(W\) be a transitive model of \(\ZFC\) with a proper class
of supercompact cardinals. Suppose \(X,A,f\in W\),
\(X\ne\varnothing\), \(A\subseteq X^\omega\), and \(Y,B\in N^W\)
with \(B\subseteq Y^\omega\). If in \(W\)
\[
 f\colon X\longrightarrow Y,\qquad
 A=\{x\in X^\omega:f\circ x\in B\},
\]
then in \(W\) the payoff \(A\) has absolute complements at every
bound and \(G_X(A)\) is determined.
\end{proposition}
\begin{proof}
Work in \(W\). Given any bound, take the complementing pair for
\(B\) supplied by \thm{external}(i) and apply \lem{pull}. In
particular, choose a supercompact \(\nu\) above the rank of \(X\).
It is Woodin~\cite[Exercise~34.1]{Jech}, and \(\scol\nu\) has
size \(\nu\). The pair at that bound gives determinacy by
\lem{neeman}.
\end{proof}

Neither \(f\) nor its range needs to belong to \(N^W\). This
freedom is essential twice. In proving the tree assertion we shall
represent each letter of \(X\in N\) by a set of ordinals and choose
the representatives in \(V\). In constructing \(W\) we shall
translate a game into \(N^W\) by an elementary embedding whose
restriction to the letters is available in \(W\).

\section{Complementing trees for games in the canonical model}\label{trees}\label{sources}

We prove \thm{external}(i) and (ii) in an arbitrary universe
\(V\models\ZFC\) with a proper class of supercompact cardinals.
The Berkeley Inner Model Theory Group proves that every set of
reals in \(N\) is universally Baire in
\(V\)~\cite[Theorem~2.10]{BIMT}. In their proof, a stationary tower
embedding \(j\) associates a meaning to membership in the payoff
even for a real added by forcing. Each digit of the new real is
an integer and hence fixed by \(j\).

On a general alphabet two difficulties arise together. The image
of a letter can depend on the generic filter used to construct
\(j\). Moreover, if forcing adds a play \(z\) consisting of ground
letters, \(j(z)\) need not be defined. We shall first replace the
letters by codes whose images are independent of the filter. Applying
the resulting ground function one coordinate at a time makes sense
even on a new play. We then show how to recognize membership of this
sequence in the image of the payoff by the finite tests of a tree.

\subsection{The stationary tower and the invariance theorem}

We recall the facts about countable sets and generic embeddings
used in the proof. A \emph{club} in \(\ct X\) is a family cofinal
under inclusion and closed under unions of increasing
\(\omega\)-sequences. A subset of \(\ct X\) is \emph{stationary}
if it meets every club, and \emph{club-large} if it contains a club.
We include the finite subsets in \(\ct X\).

In \(\ZFC\) a family is club-large precisely when it contains all
countable subsets closed under a specified countable collection
of finitary operations on \(X\), allowing constants.
The club filter projects by intersection to the club filter on
any smaller support~\cite[Lemma~8.26 and Theorem~8.27]{Jech}.
For instance, given operations on \(X\) and a nonempty subset
\(Y\subseteq X\), take all their terms on inputs from \(Y\).
Use a fixed default in \(Y\) whenever a term has value outside
\(Y\). Each countable set closed under the resulting operations
is the intersection with \(Y\) of its hull in \(X\).
Conversely, closure under operations on \(Y\) can be imposed on
the trace of a set on \(X\) by extending the operations to \(X\).
For \(Y=\varnothing\) the filter is principal at \(\varnothing\).

Let \(\delta\) be supercompact. If \(G\) is generic for the
countable stationary tower \(\tQ_{<\delta}\), write
\[
                    j\colon V\longrightarrow T\subseteq V[G]
\]
for the generic ultrapower embedding, identifying the well-founded
ultrapower with its transitive collapse. Here we use the following
property of the tower, for which see Larson~\cite{Larson} and
Jech~\cite[Theorem~34.14 and its proof]{Jech}. For \(X\in V_\delta\),
the set \(j[X]=\{j(x):x\in X\}\) is countable in \(T\).
Given \(S\subseteq\ct X\), we have
\[
\begin{aligned}
 S\text{ is stationary}
   &\ \Longleftrightarrow\ j[X]\in j(S)\text{ for some generic }G,\\
 S\text{ is club-large}
   &\ \Longleftrightarrow\ j[X]\in j(S)\text{ for every generic }G.
\end{aligned}
\]
Thus the tower allows us to examine a stationary family at a
particular countable set in its image. That set, often called the
\emph{seed}, contains the image of every ground element of \(X\).

The restriction \(j\res X\) is a set in \(V[G]\), even when it
depends on \(G\). To see this, consider ultrapower terms on the
allowed supports with values in a fixed transitive rank containing
\(X\). The quotient of this set of terms contains the classes of
the constants for \(X\) and all their predecessors. Indeed we can
change any representative off a large set to take values in the
chosen rank. Collapsing this well-founded relation yields the graph
of \(j\res X\) uniformly from \(G\), and hence a forcing name.

The invariance theorem of the Berkeley
group~\cite[Theorems~2.3(1)--(2) and~2.13]{BIMT} singles out the
sets of ordinals \(S\) for which \(j(S)\) is independent of \(G\).
These are exactly the \emph{canonical} sets of ordinals. One may
test canonicity at any supercompact height~\cite[Corollary~2.14]{BIMT}. For a fixed height the
common image is in \(V\). Indeed, in the product of two copies of
the tower, the two names agree. If two conditions could decide
membership of an ordinal differently, taking one in each factor
would contradict that agreement. The same invariance theorem gives
independence of \(j\res\Ord\).

Let \(C_\eta\) consist of the canonical subsets of \(\eta\) and let
\(F_\eta\) be the ambient club filter on \(\ct{C_\eta}\).
In the notation of \cite[Definition~2.2]{BIMT}, the canonical model
and its expansion are
\[
       N=\bigcup_{\eta\in\Ord} L(C_\eta)[F_\eta],
   \qquad \Nexp=(N,\vec F\cap N),
   \qquad \vec F=\{(\eta,S):S\in F_\eta\}.
\]
These classes have uniform definitions. The expansion records
whether a set contains a club in the ambient universe. The
operations witnessing this fact need not themselves belong to
\(N\). We shall use two further properties of this construction.

\begin{enumerate}
\item \emph{Coding and closure.}
The transitive inner model \(N\) satisfies \(\ZF\) and is closed
under countable sequences from \(V\). For each nonempty \(X\in N\),
some \(C_\eta\) admits a surjection onto \(X\) in \(N\), and
\(C_\eta=\pow(\eta)\cap N\)
\cite[Proposition~2.4 and Theorem~2.7]{BIMT}.
Every member of \(N\) is definable over \(\Nexp\) from one
canonical set of ordinals, by coding finitely many ordinals and
sets of ordinals together~\cite[proof of Lemma~2.6]{BIMT}.
Closure gives \(\DC\) in \(N\), since a sequence meeting any
instance of dependent choice can first be constructed in \(V\).
\item \emph{Agreement after forcing.}
In a further extension of \(V[G]\) there is a \(V\)-generic filter
\(H\subseteq\ccol\delta\) for which
\begin{equation}
                \Nexp^T=\Nexp^{V[G]}=\Nexp^{V[H]}
                \label{common}
\end{equation}
by \cite[Theorem~2.3(3)--(4)]{BIMT}. This is equality of the
expanded structures, including the club predicate. In particular,
\(V[G]\) and \(V[H]\) have the same countable sequences of ordinals,
since each has exactly the sequences of its own \(N\).
This agreement on sequences will allow us to use the same play
in the two extensions.
\end{enumerate}

A supercompact above the rank of a set forcing remains
supercompact, since its embeddings lift using the same generic
filter over a sufficiently closed target~\cite{Cummings}. Thus
both \(V[G]\) and \(V[H]\) have unboundedly many supercompacts.
In later applications, the same supply follows from unboundedly
many extendibles~\cite[Theorem~20.24(i)]{Jech}. Indeed for each
\(\xi>d\) an extendibility embedding at \(d\) on a sufficiently
high rank yields a fine normal measure on \(\mathcal P_d(\xi)\)
by testing whether \(j[\xi]\) belongs to the image of a set.

\subsection{Evaluating a new play one letter at a time}\label{lifted-input}

Fix \(X,A\) as in \thm{external}. Choose in \(N\) a surjection
\(e\colon Y=C_\eta\to X\) and set
\[
              B=\{z\in Y^\omega:e\circ z\in A\}.
\]
Countable closure ensures that this definition in \(N\) accounts
for every play in \(V\). A section \(X\to Y\) of \(e\) exists in
\(V\), so by \lem{pull} it suffices to find complementing trees
for \(B\). Choose a formula \(\psi\) and a canonical set of ordinals
\(S\) such that
\[
              z\in B\quad\Longleftrightarrow\quad
              \Nexp\models\psi(z,S) \qquad (z\in Y^\omega).
\]

Fix a forcing bound \(\theta\). Choose an uncountable regular
\(\rho>\theta\) with \(Y\in H_\rho\), where \(H_\rho\) consists
of sets of hereditary cardinality less than \(\rho\).
Take a supercompact \(\delta\) above the ranks of the data with
\(H_{\rho^+}\in V_\delta\). For the tower embedding at \(\delta\)
put
\[
               b(y)=j(y)\quad(y\in Y),\qquad S^*=j(S).
\]
Since \(y\) and \(S\) are canonical sets of ordinals, these values
belong to \(V\) and are independent of the generic filter
\cite[Theorem~2.3(2)]{BIMT}. The forcing relation and Replacement
therefore give the entire function \(b\) in \(V\). We have used
the codes in \(Y\) precisely to obtain this single ground function.

For \(z\in Y^\omega\) we want to test whether \(b\circ z\) belongs
to \(j(B)\) without access to \(j\). By \eqref{common} we can
use the canonical model of a collapse extension for this test.
Here \(\ccol\delta\) has finite conditions on \(\omega\times\delta\),
with values below the column index. It collapses the ordinals
\emph{below} \(\delta\). Its presentation is unchanged by small
forcing. This is a different collapse from the one in \lem{neeman}.

Let \(\varphi(z)\) assert that the greatest condition of
\(\ccol\delta\) forces
\[
                   b\circ z\in N\quad\text{and}\quad
                   \Nexp\models\psi(b\circ z,S^*).
\]
The parameters \(b,S^*,\delta\) and the input \(z\) are interpreted
by their canonical names for ground sets over the universe in
which we evaluate \(\varphi\). Relativizing the fixed formula \(\psi\) to the
uniformly defined expansion gives a first-order assertion about
set forcing.

\begin{lemma}\label{bridge}
Let \(G\) be generic for \(\tQ_{<\delta}\), with associated embedding
\(j\). If \(R\in V_\delta\) is a ground forcing and \(g\in V[G]\)
is \(V\)-generic for \(R\), then for every \(z\in(Y^\omega)^{V[g]}\),
\begin{equation}
           V[g]\models\varphi(z)
              \quad\Longleftrightarrow\quad b\circ z\in j(B).
              \label{bridgeeq}
\end{equation}
For \(z\in(Y^\omega)^V\) the right side is equivalent to \(z\in B\).
\end{lemma}
\begin{proof}
Take \(H\) as in \eqref{common}. First we show \(g\in V[H]\).
Enumerate \(R\) in \(V\) by an ordinal \(\alpha<\delta\).
An enumeration of \(\alpha\) by \(\omega\) in \(V[H]\) belongs
to \(V[G]\) as well. Relative to the two enumerations, \(g\) is
coded in \(V[G]\) by a real. Since \(V[H]\) has the same reals,
it can recover \(g\).

By the absorption lemma of Sakai and Tanno~\cite[Fact~5, p.~235]{ST},
applied at \(\omega\) and the inaccessible cardinal \(\delta\) of
\(V\), we have
\[
 V[H]=V[g][H']\qquad
    (H'\text{ generic over }V[g]\text{ for }\ccol\delta).
\]
Indeed \(g\) has hereditary size less than \(\delta\) in \(V[H]\),
since a transitive ground rank below \(\delta\) containing the
conditions has a ground enumeration of length less than \(\delta\).
Adjoining \(g\) to \(V\) gives the forcing extension \(V[g]\)
because \(g\) is ground-generic.

Each letter \(b(y)\) belongs to \(j(Y)\in N^T\).
By \eqref{common} and countable closure in \(V[G]\), the entire
sequence \(b\circ z\) lies in the common canonical model. In \(T\),
elementarity gives the definition of \(j(B)\) by \(\psi\) with
parameter \(S^*\). The same definition has the same value in the
expansion computed in \(V[H]\). By homogeneity of the collapse
over \(V[g]\)~\cite[Ch.~15]{Jech}, the greatest condition decides
this assertion with that same truth value,
which proves \eqref{bridgeeq}. Finally, for \(z\in V\),
\(b\circ z=j(z)\) since \(j\) fixes \(\omega\), and elementarity
gives the last assertion.
\end{proof}

\subsection{Correctness on a club of countable sets}

We adapt Woodin's tree production lemma as presented by
Steel~\cite[Theorem~4.2]{Steel}. A generic filter meets every
dense open set in the ground universe. A branch of a tree can
record only countably many such requirements. We need to know
which countable collections suffice to evaluate a play correctly.
The stationary tower supplies a club of them.

Put \(U=H_{\rho^+}\). Consider all ground forcing orders \(R\)
whose underlying sets are nonzero ordinals below \(\rho\),
including the trivial forcing. We use \(R\)-names \(\tau\in U\)
and require a condition to force that \(\tau\) is a sequence of
letters from \(Y\). Such names suffice for all plays added by these
orders. Indeed, below a condition forcing that a given name denotes
a play, take for each coordinate a maximal antichain deciding its
value and form a name for the resulting function graph. The union
of the transitive closures of the conditions and letters used has
size at most \(\rho\). Every dense subset of \(R\) also belongs to
\(U\).

Write \(\varphi^+=\varphi\) and \(\varphi^-=\neg\varphi\). In \(V\)
form two kinds of relations on the data in \(U\),
\begin{align*}
  \mathsf{V}_\epsilon(R,\tau,p)&\quad\Longleftrightarrow\quad
  p\forces_R \bigl(\tau\in(\ck Y)^\omega\ \land\ \varphi^\epsilon(\tau)\bigr),\\
  E(R,\tau,p,n,y)&\quad\Longleftrightarrow\quad
  p\forces_R \tau(\ck n)=\ck y .
\end{align*}
The first records conditions deciding the outcome of the test in
\lem{bridge}, which itself involves a further collapse. The second
records decisions of individual letters. We also record the order,
membership and dense-open relations for these forcings. These
tables belong to \(V\), although the tables themselves need not
belong to \(U\).

Call \(L\in\ct U\) \emph{correct} if the following assertion holds
in \(V\). Suppose \(R,\tau\in L\) are an order and name as above
and \(p_n\in R\cap L\) form a descending sequence meeting every
dense open subset of \(R\) that belongs to \(L\). If
\(z\in(Y\cap L)^\omega\) satisfies
\begin{equation}
         \mathsf{V}_\epsilon(R,\tau,p_0),\qquad
         E(R,\tau,p_n,n,z(n))\quad(n<\omega),
         \label{tests}
\end{equation}
then \(\epsilon=+\) if and only if \(z\in B\).

\begin{lemma}\label{correct}
The correct sets contain a club in \(\ct U\).
\end{lemma}
\begin{proof}
If the failures of correctness form a stationary set, choose a
tower generic \(G\) for which \(j[U]\) belongs to the image of this
set. In \(T\) take a witness to failure at \(j[U]\). Its order,
name, conditions and letters have the forms \(j(R),j(\tau),j(p_n)\)
and \(j(y_n)\), respectively. In \(V[G]\) use \(j\res U\) to recover
their preimages. The resulting sequences may be new, but each
individual assertion about entries of the image tables pulls back
by elementarity to an assertion about the ground tables.

In particular the \(p_n\) descend in \(R\). For each ground dense
open \(D\subseteq R\), we have \(D\in U\), so \(j(D)\) was among
the requirements at \(j[U]\). Hence some \(p_n\) belongs to \(D\).
The upward closure of the sequence is therefore a \(V\)-generic
filter \(g\in V[G]\). By the forcing theorem~\cite[Ch.~14]{Jech}, the ground tables give
\[
        \tau_g=z=\seq{y_n:n<\omega},\qquad
        V[g]\models\varphi^\epsilon(z).
\]
By \lem{bridge}, the sign is positive precisely when
\(\seq{j(y_n):n<\omega}\in j(B)\), contradicting the failure in
\(T\).

The use of the tables here is important. Pulling an entry of
\(j(\mathsf{V}_\epsilon)\) back to \(\mathsf{V}_\epsilon\) restores
the original parameters \(b,S^*,\delta\). This is why the argument
does not require absoluteness of a forcing relation between \(T\)
and \(V\) on a new sequence.
\end{proof}

\subsection{Construction and complementarity of the trees}

Fix a club \(C\) of correct sets. For each order \(R\), name
\(\tau\), and finite history \(s=\seq{(p_i,y_i):i<n}\), choose
\(L(R,\tau,s)\in C\) containing \(R,\tau\) and all the entries
\(p_i,y_i\). Require also
\[
                 L(R,\tau,s\res i)\subseteq L(R,\tau,s)
                       \quad(i<n).
\]
Unboundedness of \(C\) permits this recursion on \(n\). Enumerate
each of these nonempty sets surjectively by \(\omega\), writing
\(d(R,\tau,s,k)\) for the \(k\)-th term. Make all these choices
in \(V\).

For a proposed branch over \(z\in Y^\omega\), the witness letters
are triples \((R,\tau,p_n)\) with \(R,\tau\) constant and \(p_n\)
descending in \(R\). The tree \(T^\epsilon\) imposes
\eqref{tests} and a schedule for meeting the dense open sets.
Write \(s_i=\seq{(p_j,z(j)):j<i}\). At round \(n\) require, for
every \(i,k\le n\),
\begin{equation}
    \text{if \(d(R,\tau,s_i,k)\) is dense open in \(R\), then }
                        p_n\in d(R,\tau,s_i,k).
                        \label{schedule}
\end{equation}
Even \(s_n\) uses only conditions chosen before round \(n\).
Thus the tests through any round depend on a finite initial
segment and ground tables. The strings passing them, together
with the empty string, form a tree in \(V\). Wellorder the set of
witness letters to code them by ordinals. Forcing preserves the
finite tests since every finite string of ground letters belongs
to the ground universe.

For a branch in \(V\), the union of the increasing sequence
\(L(R,\tau,s_i)\) belongs to \(C\). It contains the order, name,
conditions and input letters. Each dense open set in this union
occurs at some finite pair of indices, so \eqref{schedule} ensures
that it is met. Correctness now gives the required sign of the
branch. In particular the two projections are disjoint in \(V\).
The tree of triples consisting of one input and witnesses of both
signs is consequently well-founded. Its ordinal rank function
continues to witness well-foundedness in any forcing extension.
This proves disjointness for new plays as well.

For coverage, take the trivial forcing or any forcing of size
at most \(\abs\theta\). Present it on an ordinal below \(\rho\)
and let \(g\) be generic.
Given \(z\in Y^\omega\) in \(V[g]\), choose a name \(\tau\in U\)
as above. Some condition in \(g\) forces that \(\tau\) is a play
and decides the truth of \(\varphi(\tau)\). Starting below this
condition, recursively choose \(p_n\in g\) extending the earlier
choices and deciding the \(n\)-th letter. The finitely many dense
open sets required at round \(n\) by \eqref{schedule} are already
specified, so genericity, directedness and openness allow us to
meet them at the same step. This constructs a branch with the
correct sign. The trivial forcing gives ground coverage. In fact
the positive projection in \(V[g]\) is precisely the set of plays
satisfying \(\varphi\) there. The proof of coverage used no
assumption about correctness for new countable sets.

We have obtained absolute complements for \(B\) at the prescribed
bound. Pull them back along the section of \(e\) by \lem{pull}.
Choosing a bound large enough for the collapse of a Woodin cardinal
above the rank of \(X\), we obtain determinacy by \lem{neeman}.
This proves \thm{external}(i) and (ii). The proof of the homogeneous
representations in \sect{homog} uses these results in this same
general background.

\section{A decreasing sequence of inner models}\label{descent}

We now construct a universe \(W\) in which the change of alphabet
applies to every ordinal-definable payoff on an ordinal. The
difficulty is to reconcile two ways of finding games. Restoring
choice by homogeneous forcing over a suitable model \(D\) puts
every such payoff in \(D\). Our determinacy theorem, however, is
about games in \(N^W\). The forcing argument gives the inclusion
\(N^W\subseteq D\), whereas a direct application of
\thm{external} would require the other inclusion.

To overcome this difficulty we arrange that \(D\) and \(N^W\)
are consecutive terms of a decreasing sequence. An elementary
embedding will move the index of \(D\) forward in that sequence.
It will therefore send the alphabet and payoff into \(N^W\).
At the same time it will fix every earlier index. This will allow
us to recover the graph of the translation on the alphabet inside
\(D\), as required for \prop{lettermap}.

The construction involves two recursions. In this section we
define the decreasing sequence of models and deduce \thm{main}
from the properties of a single successor step. The proof of those
properties, in \sect{step}--\sect{comparison}, is itself a forcing
iteration. We work initially at the height of a \VP\ cardinal to
obtain enough embeddings. We then pass to a countable elementary
substructure so that we can realize a generic filter in the original
universe.

\subsection{The successor operation}

Assume \(\ZFC\) and let \(\Omega\) be a \VP\ cardinal.
Write \(K^*=V_\Omega\) and \(\cut M\xi=M\cap V_\xi\).
We shall call a transitive model \(E\subseteq K^*\) of \(\ZF+\DC\)
a \emph{stage} if its ordinal height is \(\Omega\) and it satisfies
the following two requirements in the ambient universe.
\begin{enumerate}
\item Every countable sequence of elements of \(E\) belongs to \(E\).
\item For every additional predicate on \(K^*\), stationarily many
\(\delta<\Omega\) admit elementary embeddings with arbitrarily high
source ranks below \(\Omega\), preserving \(E\) and that predicate,
of the form
\begin{equation}\label{tag}
 q\colon(V_\eta,\in,E\cap V_\eta,\ldots)\longrightarrow
         (V_\zeta,\in,E\cap V_\zeta,\ldots),
 \qquad \crit(q)=\delta,\qquad q(\delta)>\eta .
\end{equation}
We require these embeddings to satisfy \(q\res X\in E\) whenever
\(X\in E\) and \(\rk(X)+\omega<\eta\).
\end{enumerate}
Here the critical point \(\crit(q)\) is the least ordinal moved
by \(q\). Preservation of the predicate \(E\) by itself would
locate the individual images \(q(x)\) in \(E\). The last condition
puts the entire graph on \(X\) in \(E\).

To establish this graph condition at a successor we shall use
approximation. For a transitive \(J\subseteq E\) of the same
height, say that \(J\) has \emph{\(d\)-approximation in \(E\)}
if every \(B\in E\) with \(B\subseteq J\) satisfies
\[
  \bigl(\forall u\in J\text{ small}\quad B\cap u\in J\bigr)
                                      \quad\Longrightarrow\quad B\in J .
\]
Here \(u\) is small if in \(J\) there is a surjection onto \(u\)
from some \(\cut J\beta\) with \(\beta<d\). We use the convention
of Hamkins and Usuba in \cite[Definition~3.4]{BIMT}, which makes
sense without a wellordering of \(u\). The Berkeley group proves
\(d\)-approximation for \(N^V\) in \(V\) at an extendible
\(d\)~\cite[Theorems~3.6 and~3.7]{BIMT}. In our applications there
will also be a smaller extendible.

\begin{theorem}[Restoration and comparison]\label{restore}
There is a parameter-free formula \(\Phi\) of set theory such that
the operation
\begin{equation}\label{F}
             \stage(E)=\{x\in E:E\models\Phi(x)\}
\end{equation}
has the following properties at every stage \(E\).
\begin{enumerate}
\item \(J^*=\stage(E)\) is a transitive model of \(\ZF+\DC\) of
height \(\Omega\), closed under ambient countable sequences, and
has \(d\)-approximation in \(E\) for some \(d<\Omega\).
\item Let \(U\) be the transitive collapse of a suitable countable
elementary hull containing \(E,K^*,\Omega\). The hull may include
any prescribed countable collection of additional parameters.
Denote the copies of \(E,K^*,\Omega\) by \(D,K,\htop\), respectively.
There is a forcing \(P=\bigcup_{b<\htop}P_b\) in \(U\) such that
each \(P_b\in D\) is weakly homogeneous in \(D\) and countably
closed in both \(D\) and \(U\). For every \(U\)-generic
\(G\subseteq P\), put
\begin{equation}\label{defW}
            W_G=\bigcup_{b<\htop}D[G_b],\qquad G_b=G\cap P_b .
\end{equation}
Then \(W_G\) satisfies \(\ZFC\) with unboundedly many extendibles
and has height \(\htop\). The models \(W_G,D,K\) have the same
countable sequences of elements of \(D\). Every subset of a set
in \(D\) definable over \(W_G\) from parameters in \(D\) belongs
to \(D\). Moreover,
\begin{equation}\label{ident}
       N^{W_G}=\stage(D)=\text{the copy of }J^*\text{ in }U .
\end{equation}
\end{enumerate}
\end{theorem}

We take a countable elementary substructure of a sufficiently
large set structure containing the data of the construction and
apply the Mostowski collapse~\cite[Chs.~6 and~12]{Jech}.
Its inverse \(\pi\) maps
\(U\) onto the hull and sends \(D,K,\htop\) to \(E,K^*,\Omega\).
The copy of \(J^*\) is the unique element sent to \(J^*\) by
\(\pi\). Thus \eqref{ident} relates the two heights. At height
\(\Omega\) the formula \eqref{F} gives an operation on sets
that we can iterate without choosing any generic filters. At the countable height
\(\htop\) we can choose a generic and identify the result of this
operation with the canonical model of the resulting universe
with choice.

\subsection{Limit stages and restrictions of embeddings}

We use Brooke-Taylor's characterization of a \VP\ cardinal
\cite[Definition~6 and Proposition~7]{BT}. For every predicate
\(A\subseteq K^*\) there is a \(\delta<\Omega\) such that for each
\(\delta<\eta<\Omega\) there are \(\zeta<\Omega\) and an elementary
embedding
\begin{equation}
 q\colon(V_\eta,\in,A\cap V_\eta)\longrightarrow
              (V_\zeta,\in,A\cap V_\zeta),
 \qquad \crit(q)=\delta,\qquad q(\delta)>\eta.
 \label{bt}
\end{equation}
Several predicates can be coded together by tuples with numerical
labels. To ensure that no tuples are lost at the top rank, one
may first take a source above \(\eta+\omega\), then restrict to
\(V_\eta\to V_{q(\eta)}\) using satisfaction for set structures.

There are stationarily many such critical points. Indeed let
\(C\subseteq\Omega\) be club and include \(C\) as an additional
predicate. If \(\delta\notin C\), choose \(\alpha<\delta\) bounding
\(C\cap\delta\). The least member of \(C\) above \(\alpha\) is at
least \(\delta\). In a sufficiently high source it is definable
from the fixed ordinal \(\alpha\) and the predicate \(C\), so it
must be fixed. Yet its image is at least \(q(\delta)>\eta\), a
contradiction. These critical points are extendible in \(K^*\),
hence Mahlo there~\cite[Chapters~10 and~20]{Jech}. Mahloness is
absolute here since \(K^*=V_\Omega\) contains all subsets of
\(\delta\).

Using the single formula \(\Phi\) of \thm{restore}, define
\begin{equation}\label{sequence}
 M_0=K^*,\qquad M_{a+1}=\stage(M_a),\qquad
 M_a=\bigcap_{t<a}M_t\quad(0<a<\Omega\text{ limit}).
\end{equation}
The recursion makes sense for set structures before we have proved
that every \(M_a\) is a stage. At a limit,
the challenge is to compute power sets in the intersection. Each
earlier model may contain subsets that disappear later. We shall
recover each rank of the intersection by repeating the same
recursion inside every earlier model.

\begin{lemma}\label{limit}
Let \(a<\Omega\) be a nonzero limit. If each \(M_t\) for \(t<a\)
is a stage, then \(M_a\) is a transitive model of \(\ZF+\DC\)
of height \(\Omega\), closed under ambient countable sequences.
Moreover \(\cut{M_a}\rho\in M_a\) for every \(\rho<\Omega\).
\end{lemma}
\begin{proof}
Fix \(b<a\) and \(\rho<\Omega\). Choose
\(\max\{a,\rho\}<\lambda<\Omega\) such that
\(\cut{M_t}\lambda\prec M_t\) for \(b\le t<a\).
For each \(t\) the suitable \(\lambda\)'s contain a club. In the
ambient universe, bound the ranks of existential witnesses for
all parameters of bounded rank and take closure points of these
bounds. Inaccessibility of \(\Omega\) gives the bounds, and there
are fewer than \(\Omega\) clubs to intersect.

Inside \(M_b\) start with its own rank at \(\lambda\) and repeat
\eqref{sequence} up to \(a\) on the resulting set structures.
At a successor the satisfaction test for \(\Phi\) agrees with the
test in the full model by elementarity. At a limit we may intersect
starting at \(b\) since the sequence decreases, and intersection
of the computed sequence is absolute. Thus this internal computation
gives exactly \(\cut{M_t}\lambda\) for \(b\le t\le a\). Cutting
the last structure at \(\rho\) shows that \(\cut{M_a}\rho\)
belongs to every \(M_b\), as required.

Transitivity and the common ordinals give Extensionality, Foundation
and Infinity. For Pairing, Union and Power Set, compute the desired
set inside each earlier model using a sufficiently high common
rank of \(M_a\). For example the power set of \(x\) in \(M_a\)
consists of the subsets of \(x\) in any such rank above
\(\rk(x)+1\). For Separation and Replacement choose a rank
reflecting the relevant formulas for \(M_a\), using the same
external bounds on witnesses. The elementary substructure test
requires no prior axioms in \(M_a\). In the case of Replacement,
regularity of \(\Omega\) bounds all the image ranks on the given
domain. Satisfaction in a single common rank therefore computes
the same subset or image in each earlier model. Finally, closure
under countable sequences passes to the intersection, so a
dependent choice sequence constructed in the ambient universe
belongs to \(M_a\).
\end{proof}

For each completed successor step choose an ordinal \(d_t<\Omega\)
witnessing approximation of \(M_{t+1}\) in \(M_t\).
Represent the sequence constructed so far by the predicate
\[
                      (t,x)\longmapsto x\in M_t .
\]
Preserving this predicate relates the images of elements of
\(M_t\) to the model indexed by \(q(t)\). First consider the
case when all indices in question are fixed.

\begin{lemma}[Fixed indices]\label{graphs}
Let \(q\) as in \eqref{bt} preserve the sequence predicate.
Suppose \(b<\delta=\crit(q)\), the construction has succeeded
through \(M_b\), and \(d_t<\delta\) for \(t<b\).
If \(X\in M_b\) and \(\rk(X)+\omega<\eta\), then
\(q\res X\in M_b\).
\end{lemma}
\begin{proof}
Set \(B=q\res X\). We show by induction that \(B\in M_i\) for
\(i\le b\). The rank bound puts \(B\) in \(K^*\), and the limit
step follows by intersection. At a successor \(i=t+1\), put
\(J_t=M_{t+1}\). By induction \(B\in M_t\). Also \(B\subseteq J_t\),
since \(X\in J_t\) and preservation of the predicate at the fixed
index \(t+1\) gives \(q(x)\in J_t\) for every \(x\in X\).

It remains to compute \(B\cap u\) in \(J_t\) for every small
\(u\in J_t\). Fix in \(J_t\) a surjection
\(v\colon\cut{J_t}\beta\to u\), with \(\beta<d_t\).
The sets \(u,v\) may have ranks too high for \(q\) to act on them.
Only the first coordinates of the pairs in \(u\) matter for
reconstructing the relevant part of the graph. In \(J_t\) form
the partial map \(w\) on \(\cut{J_t}\beta\) taking \(y\) to \(x\)
whenever \(v(y)=(x,z)\) for some \(x\in X\) and some \(z\).
The rank bounds on \(X,\beta\) put \(w\) in the domain of \(q\).
Hence \(q(w)\in J_t\) by the fixed index. Since
\(\beta<d_t<\delta\), every argument of \(w\) is fixed. Thus
\(q(w)(y)=q(w(y))\) on \(\dom w\), and
\[
        B\cap u=u\cap\{(w(y),q(w)(y)):y\in\dom w\}\in J_t .
\]
By \(d_t\)-approximation in \(M_t\) we conclude \(B\in J_t\).
\end{proof}

We now have an induction proving that every \(M_a\) is a stage.
For \(M_0=V_\Omega\) this follows from inaccessibility and
\eqref{bt}, since the required graphs have rank below \(\Omega\).
For \(a>0\), \thm{restore}(i) at the predecessor or \lem{limit}
at a limit gives the axioms, height and countable closure.
Add any requested predicate to the sequence predicate and take
critical points above \(a\) and every \(d_t\) for \(t<a\).
These bounds have supremum below \(\Omega\), so stationarily many
critical points remain. They yield \eqref{tag} at the fixed index
\(a\), and \lem{graphs} puts the required restrictions in \(M_a\).
We may therefore apply \thm{restore} at \(M_a\) to obtain the
next approximation bound. Only bounds from strictly earlier steps
were used to justify this application.

\subsection{Translating the game at the critical point}

Use \eqref{bt} again, now with the predicate coding the entire
sequence. Choose a critical point \(\kappa^*\) in the club of
nonzero limit ordinals closed under \(t\mapsto d_t\).
For this choice the embeddings fix all indices below
\(\kappa^*\) and move \(\kappa^*\) itself. These are precisely
the two properties needed to translate a game.

Apply \thm{restore}(ii) to \(M_{\kappa^*}\). Include in the hull
the sequence of models, the bounds, \(\kappa^*\) and a family of
witnessing embeddings with unbounded source heights.
Write \(\kappa\) for the copy of \(\kappa^*\) in \(U\), and from
now on use \(M_t\) for the stages of this countable copy until we
explicitly return to the original sequence. Since \(U\) is countable,
we can meet its dense sets one by one and choose a \(U\)-generic
filter \(G\) in the ambient universe. We obtain
\begin{equation}\label{diagonal}
 \begin{aligned}
 J=M_{\kappa+1}=\stage(D)=N^W\ \subseteq\ D=M_\kappa
          &\ \subseteq\ K=M_0,\\
 D &\ \subseteq\ W=W_G=\bigcup_{b<\htop}D[G_b].
 \end{aligned}
\end{equation}
All four models are countable and transitive. We assume no inclusion
between \(K\) and \(W\). Here \(J\) temporarily denotes \(N^W\)
until we prove \(N^W=D\) in \sect{fixed}.

By \thm{restore}(ii), \(K,D,W\) agree on countable sequences of
elements of \(D\), in particular on the plays on any alphabet in
\(D\). A sequence of this kind with entries in \(J\) belongs to
\(J\) as well, by countable closure of \(N^W\) in \(W\)
\cite[Proposition~2.4]{BIMT}. The agreement concerns sequences
in the indicated models. In the ambient universe even their common
ordinal height \(\htop\) is countable.

We can use the embedding statements in the countable copy because
elementarity between two set structures is expressible by their
satisfaction relations. The assertion of \lem{graphs} about the
chosen family of embeddings likewise quantifies over sets in the
large structure. Passing to the hull and collapsing therefore
supplies the actual restrictions in the corresponding countable
stages. This allows us to obtain the next conclusion before proving
the reverse inclusion \(D\subseteq J\).

\begin{proposition}\label{diaggames}
For every nonempty \(X\in D\) and every \(A\in D\) with
\(A\subseteq X^\omega\), the game \(G_X(A)\) is determined in
\(W\), and \(A\) has absolute complements there at every forcing
bound.
\end{proposition}
\begin{proof}
Take an embedding \(q\) from the family with critical point
\(\kappa\) and source rank in \(K\) high enough to contain
\(X,A,(X^\omega)^K\) and satisfy the rank bounds of \lem{graphs}.
We claim
\begin{equation}
        q(X),q(A)\in M_{q(\kappa)}\subseteq J,\qquad
                              f=q\res X\in D.
        \label{movement}
\end{equation}
For the first assertion, apply preservation of the sequence
predicate at \(\kappa\). Since \(q(\kappa)\ge\kappa+1\), the
image model is contained in \(J\). For the second, fix any
\(t<\kappa\). We have \(X\in M_t\), and every earlier approximation
bound is below \(\kappa\). Thus \lem{graphs} puts \(q\res X\) in
\(M_t\). Thus this graph belongs to their intersection
\(D=M_\kappa\). The argument applies to any set in \(D\) satisfying
the rank bound.

Let \(x\) be any play on \(X\) in \(W\). Agreement on countable
sequences puts \(x\) in the source of \(q\). Since \(q\) fixes
\(\omega\), we have \(q(x)=f\circ x\). Elementarity yields
\begin{equation}
                 x\in A\quad\Longleftrightarrow\quad
                 \seq{f(x(n)):n<\omega}\in q(A).
                 \label{pointwise}
\end{equation}
Both \(J\) and \(W\) recognize \(q(A)\subseteq q(X)^\omega\).
For each element of \(q(A)\), being a function graph on \(\omega\)
with values in \(q(X)\) is a bounded assertion.

We can now work in \(W\) with \(Y=q(X)\), \(B=q(A)\) and the
map \(f\) of \eqref{movement}. The model \(W\) has unboundedly
many extendibles, hence unboundedly many supercompact cardinals.
Equation~\eqref{pointwise} is exactly the hypothesis of
\prop{lettermap}. This is where pulling back the trees matters.
A strategy on \(q(X)\) could prescribe a letter outside \(f[X]\),
and further forcing could add a play \(z\) for which \(q(z)\)
is undefined. The finite tests on \(f\circ z\) still apply to
both outcomes. The proposition therefore gives the asserted trees
and an ordinary winning strategy in \(W\).
\end{proof}

\begin{proof}[Proof of \thm{main} from \thm{restore}]
For every ordinal \(\lambda>0\) in \(W\) we have
\((\lambda^\omega)^W=(\lambda^\omega)^D\in D\).
An ordinal definition over \(W\) uses parameters belonging to
\(D\), so \thm{restore}(ii) puts each such payoff in \(D\).
By \prop{diaggames} its game is determined in \(W\).
We chose \(W\) before specifying the alphabet, the formula or
its parameters.
\end{proof}

\subsection{Parameters in the ground model}

The proof uses ordinal parameters only through their membership
in \(D\). In particular, it needs no wellordering in \(D\) of
the alphabet or of any parameter.

\begin{corollary}[Countable parameters]\label{parameters}
Let \(X\in D\) be nonempty. Every payoff on \(X\) definable over
\(W\) from finitely many parameters in \(D\) belongs to \(D\)
and gives a determined game in \(W\). In particular \eqref{D}
allows an additional parameter, any countable sequence of
ordinals belonging to \(W\).
\end{corollary}
\begin{proof}
Apply \thm{restore}(ii) to the set \((X^\omega)^D\), then use
\prop{diaggames}. A countable sequence of ordinals in \(W\) is
a sequence of elements of \(D\) and therefore itself belongs to
\(D\). It may thus serve as a single parameter.
\end{proof}

For example, the players can choose an entire countable subset
of \(\lambda\) at each move. The models agree on \(\ct\lambda\),
since every enumeration in \(W\) of a nonempty countable subset
of \(\lambda\) belongs to \(D\). Hence \cor{parameters} applies.
Simply wellordering this alphabet in \(W\) and invoking
\thm{main} would leave a difficulty. The chosen wellordering
would enter the definition of the translated payoff and might
itself fail to be ordinal definable.

The model construction yields, by soundness, the relative
consistency implication
\[
 \Con(\ZFC+\text{a \VP\ cardinal})
     \ \Longrightarrow\
 \Con(\ZFC+\text{a proper class of extendible cardinals}+\ODD).
\]
In fact the original universe contains the countable transitive
witness \(W\). It is there that we construct the sequence of
height \(\Omega\), collapse an elementary hull and choose a
generic filter over its countable image.

To complete the argument we must prove \thm{restore}. The
iteration in \sect{step}--\sect{lift} restores choice while
preserving enough large cardinals to apply \thm{external}.
The comparison of two such extensions in \sect{comparison}
then gives the single formula defining \(N^{W_G}\) over \(D\)
independently of \(G\). It is this uniform definition that allows
the internal recursion at the limit stages of \eqref{sequence}.

\parthead{V}{Restoring choice}
\section{The gain in dependent choice at a successor stage}\label{step}

We begin the proof of \thm{restore}. The aim is to wellorder
successively larger parts of \(D\) while leaving its countable
sequences unchanged. The first step illustrates the difficulty.
With countable approximations we can add a wellordering of any
given rank without adding countable sequences. To keep the sets
of ordinals below increasingly large bounds unchanged from some
stage onward, we will need closure under longer descending
sequences. But to use this closure to decide the entries of a
long sequence of ordinals, we must first be able to construct
a sequence of conditions making those decisions. The ground
hypothesis gives only countable dependent choice.

We use Woodin's method of restoring choice, described by Aguilera,
Bagaria and L\"ucke \cite[proof of Theorem~6.6]{ABL}. Each collapse
will supply the dependent choice needed for the next one. The
additional requirements of \thm{restore} determine how we iterate.
The definition must be the same in every ground, the extension
must have enough extendibles for \thm{external}, and the quotients
must preserve the club tests that recognize canonical sets.
We address these requirements in \sect{iteration}, \sect{lift}
and \sect{comparison}, respectively.

\subsection{The ground and its countable presentation}

Let \(E\) be any stage in the sense of \sect{descent}. Throughout
the proof of \thm{restore}, \(D\) denotes the countable copy of
\(E\). In particular we do not assume that it is the canonical
model of the extension.

Take a countable elementary substructure of \(H_\chi\) containing
all the specified parameters and let \(U\) be its transitive
collapse \cite[Chs.~6 and~12]{Jech}. Here \(H_\chi\) consists of
sets whose transitive closures have size less than the regular
cardinal \(\chi\). Choose \(\chi\) above the sizes of the transitive
closures of the parameters and above \(\beth_{\Omega+\omega}\).
This leaves room for the power sets, functions, names and dense
sets used at and just above \(\Omega\). We use \(H_\chi\) only for
set constructions, satisfaction in set structures and forcing
calculations of bounded rank. Equivalently one may reflect the
finitely many ambient assertions into a sufficiently high rank,
using satisfaction for the set structures as a single predicate.

Write \(\pi\colon U\to H_\chi\) for the inverse collapse. Thus
\[
 \pi(\htop)=\Omega,\qquad \pi(K)=K^*,\qquad \pi(D)=E,\qquad
 K=V_{\htop}^U,\quad D\subseteq K.
\]
The parameters of the hull are fixed before any generic is chosen.
The embedding requirement on \(E\) can be expressed by set
satisfaction. Its counterpart for \(D\) therefore holds in \(U\)
for every predicate there. Likewise, \(U\) regards \(\htop\) as
inaccessible and \(D\) as closed under countable sequences.
This last assertion applies to lists \emph{in \(U\)}. From the
ambient universe even \(U\) is countable.

In \sect{step}--\sect{lift} the \emph{exterior} means \(U\)
or the indicated generic extension of \(U\). All exterior cardinal
and stationarity calculations take place in that model. We use
countability in the ambient universe to realize a generic through
any specified condition over each countable transitive ground,
by meeting its dense sets in succession. Thus we can test forcing
assertions in all such extensions.

Our forcing orders may be preorders, with stronger conditions
smaller. Over \(D\) we use the set forcing theorem in \(\ZF\)
\cite[Definition~0.13 and Theorems~0.17--0.18]{JacksonForcing}.
In particular, if \(p\) forces that a witness exists, then every
extension of \(p\) has a further extension forcing some name to
witness the assertion. This name may depend on the extension.
The assertion that one can always find a name working at \(p\)
itself is the maximum principle, equivalent in general to the axiom of
choice \cite[pp.~1--3, Theorem~2]{Miller}.

\phead{Embeddings in the ground}
The stage hypothesis gives, for arbitrarily large \(\delta<\htop\),
transitive sets \(M,N\in D\) with
\begin{equation}\label{link}
 \begin{gathered}
 M\prec D,\quad N\prec D,\quad
 j\colon M\longrightarrow N\text{ elementary},\quad j\in D,\\
 \crit(j)=\delta,\qquad j(\delta)=\theta>\sup(\Ord\cap M).
 \end{gathered}
\end{equation}
Here \(M\) and \(N\) are auxiliary ranks of \(D\). We reserve
the superscript in \(N^W\) for the canonical model.

To prove \eqref{link}, work in \(U\). The ordinals \(\lambda\)
with \(\cut D\lambda\prec D\) contain a club in \(\htop\).
Indeed, inaccessibility lets us bound the ranks of existential
witnesses for parameters of each bounded rank. Closure points
of these bounds suffice. Include the club in the predicate of
\eqref{tag}. Choose a corresponding critical point \(\delta\),
a club point \(\lambda>\delta\), and then an embedding \(q\)
with source high enough above \(\lambda\). Both \(\lambda\)
and \(q(\lambda)\) are in the club. Set
\[
        M=\cut D\lambda,\qquad N=\cut D{q(\lambda)},\qquad
        j=q\res M .
\]
Elementarity of \(j\) follows by set satisfaction and its graph
belongs to \(D\) by the stage hypothesis. We also have
\(M\prec N\) by inclusion. For \(A\in M\), the restriction
\(j\res A\) belongs to \(N\). Indeed, it is a subset in \(D\) of
\(A\times j(A)\), whose full \(D\)-power set belongs to \(N\)
by elementarity. Transitivity of \(N\) gives the assertion.

\subsection{Dependent choice and the collapse}

A rule on a nonempty set \(A\) assigns to each history
\(s\in A^{<\tau}\) a nonempty set of legal next moves in \(A\).
We write \(\DC_\tau\) for the assertion that every such rule admits
a sequence \(x\in A^\tau\) following it at every coordinate.
The rule sees the entire preceding history. We may extend a rule
from legal histories to all histories by allowing every move
elsewhere. At a limit a history is legal if all its preceding
steps were legal. We write \(\DC_{<\gamma}\) for the collection
of these assertions for \(\tau<\gamma\).

\begin{lemma}\label{blocks}
In \(\ZF\), if \(\DC_\gamma\) holds for an infinite cardinal \(\gamma\),
then \(\DC_\tau\) holds for every ordinal of cardinality at most
\(\gamma\). If \(\sigma\) is a limit ordinal of cofinality less than
\(\sigma\), then \(\DC_{<\sigma}\) implies \(\DC_\sigma\).
\end{lemma}
\begin{proof}
Truncation gives all lengths \(\tau\le\gamma\). For longer
ordinals \(\tau\) of cardinality \(\gamma\), argue by induction
on \(\tau\). At a successor we need only one further move. At a
limit, partition \(\tau\) into successive intervals using a continuous
cofinal sequence of length \(\cf(\tau)\) starting at zero. Once
the earlier intervals have been filled legally, the induction
hypothesis gives a legal continuation through the next interval.
These continuations belong to the union of the corresponding
function sets, so they can serve as single moves in a new rule.
Since \(\cf(\tau)\le\gamma\), dependent choice at this shorter
length supplies a coherent sequence of such moves.
The same argument at \(\sigma\) proves the second assertion,
since the intervals and the cofinal sequence all have length
strictly below \(\sigma\).
\end{proof}

Call \(\gamma\) a \emph{level} if it is a regular uncountable
cardinal and \(\DC_{<\gamma}\) holds in the model under
consideration. At a level \(\gamma\), for any ordinal
\(\delta>\gamma\), we use the collapse
\begin{equation}\label{collapse}
 Q(\gamma,\delta)=
 \{p:\dom p\subseteq\gamma\times\delta,\ \abs{\dom p}<\gamma,\
             p(\xi,\beta)\in V_{1+\beta}\text{ for }(\xi,\beta)\in\dom p\},
\end{equation}
where conditions are partial functions ordered by extension.
View a condition as a matrix with \(\gamma\) rows and \(\delta\)
columns. In the generic union each column \(\beta\) maps
\(\gamma\) onto the old \(V_{1+\beta}\). Both requirements are
dense. An unfilled entry can be filled with \(\varnothing\), and
any specified value can be inserted in a fresh row. Least
preimages now wellorder every old rank below \(\delta\).

The choice of domain size in \eqref{collapse} is important.
A solution of length \(\gamma\) to a dependent choice problem
on a ground set can be new even though each proper initial
segment of it belongs to the ground. The next lemma ensures
the latter property.

\begin{lemma}\label{onecc}
In \(\ZF\), for a level \(\gamma\), \(Q(\gamma,\delta)\) is
\(<\gamma\)-closed and adds no
lists of ground elements of lengths below \(\gamma\).
\end{lemma}
\begin{proof}
Take the union of a descending sequence of length below
\(\gamma\). In lexicographic order each domain has order type
below the initial ordinal \(\gamma\). By regularity these order
types have a common bound below \(\gamma\). An entry in the
union is specified by its first occurrence and its position in
that domain. The product rule for infinite wellordered cardinals
\cite[Ch.~3]{Jech} therefore bounds the size of the union by a
cardinal below \(\gamma\), without a choice of enumerations.
For a name for a list of length \(\tau<\gamma\), use \(\DC_\tau\)
to decide successive entries, taking unions at limits. A final
lower bound decides the whole list.
\end{proof}

\subsection{Reflection from a larger collapse}

To gain dependent choice at length \(\gamma\), we will solve a
given problem in a larger extension. There the set of possible
moves is wellorderable. The preceding lemma will ensure that
each proper history we construct still lies in the domain of
the original rule.

\begin{proposition}\label{onestep}
Suppose a set forcing \(P_*\) in \(D\) forces that \(\gamma\) is
a level. There is a \(\delta>\gamma\) such that \(P_*\) forces
that \(\delta\) is regular uncountable and that \(Q(\gamma,\delta)\)
forces \(\delta\) to be a level.
\end{proposition}
\begin{proof}
Take \(j\) as in \eqref{link} with \(\delta\) above \(\gamma\)
and the ranks of the carrier and order of \(P_*\). We first
lift \(j\) through \(P_*\), then through the two collapses of
respective heights \(\delta\) and \(j(\delta)\). The lifts use
the forcing criterion for elementary embeddings \cite{Cummings},
which we check here in the absence of choice.

\phead{The common prefix}
Fix a \(D\)-generic \(g\) on \(P_*\). The order and its elements
are fixed by \(j\), so \(g\) serves on both sides. We obtain
\[
          j_g\colon M[g]\longrightarrow N[g],
       \qquad M[g]\prec N[g]\prec D[g]\quad\text{by inclusion}.
\]
For the inclusions, the forcing relations agree by elementarity
and the truth lemma applies at \(g\). For \(j_g\), send
\(\tau_g\) to \(j(\tau)_g\). A condition in \(g\) forcing a
formula about names also forces the corresponding formula about
their images in the target. This applies to equalities and
negations as well.

The lift has the same action on ordinals as \(j\). Every element
of \(M[g]\) still has rank below \(\theta=j(\delta)\), since
evaluation does not increase name rank. Moreover
\(j_g\res A\in N[g]\) for \(A=\tau_g\in M[g]\). To recover this
graph in \(N[g]\), use the ground restriction of \(j\) to the set
of immediate subnames of \(\tau\). For each subname occurring
with a condition in \(g\), evaluate the subname and its image at
\(g\) and retain the pair. The lift respects equality of evaluations.

Write \(M',N',j'\) for \(M[g],N[g],j_g\). In \(M'\), \(\delta\)
is a regular cardinal. Otherwise a cofinal map from a smaller
ordinal to \(\delta\) would be sent to a cofinal map into
\(\theta\) whose values were all below \(\delta\). This regularity
also holds in \(D[g]\) by elementary inclusion. Similarly the
hypothesis on \(\gamma\) makes it a level in \(M'\) and \(N'\).

\phead{The two collapses}
Put \(Q=Q(\gamma,\delta)^{M'}\). Elementary inclusion makes
this the same order as \(Q(\gamma,\delta)^{N'}\), whereas
\(j'(Q)=Q(\gamma,\theta)^{N'}\). Each \(p\in Q\) is fixed by
\(j'\). Its entries have rank below \(\delta\), where the two
models agree, and hence are fixed by rank induction. An enumeration
of \(p\) of length less than \(\gamma\) rules out extra entries
in \(j'(p)\).

Restriction to columns below \(\delta\) projects \(j'(Q)\)
onto \(Q\), since a stronger restriction can be combined with the
untouched columns. If \(h\) is generic over \(N'\) for \(j'(Q)\),
then \(k=h\cap Q\) is generic over \(M'\) for \(Q\) and
\(j'[k]\subseteq h\). We obtain
\[
     \ell\colon B=M'[k]\longrightarrow C=N'[h],\qquad
     \ell(\tau_k)=j'(\tau)_h,\qquad B\subseteq C .
\]
There are now two maps from \(B\) to \(C\). The inclusion follows
from \(k\in C\) by evaluation of names. It is \(\ell\) that we
know to be elementary. Indeed, a formula true in \(B\) is forced
by some condition in \(k\), whose image in \(h\) forces the
corresponding formula in the target. As before, this also proves
well-definedness. Since \(\crit(\ell)=\delta\), the cofinal map
argument again shows that \(\delta\) is regular uncountable in \(B\).

\phead{Reflection of a solution}
Fix \(X\in B\) and a name for \(X\) in \(M'\) with set \(A\)
of immediate subnames. We need three facts.
\begin{enumerate}
\item \(\ell\res X\in C\). Evaluate the graph of \(j'\res A\)
using \(k\) on the left and \(h\) on the right, retaining pairs
for the subnames active at \(k\).
\item \(C\) can wellorder \(X\). The set \(A\in M'\) has rank
below \(\theta\), so a column of the larger collapse covers a
rank containing its members. Keep the indices of active subnames,
evaluate by \(k\), and use the least index of each resulting value.
\item Every list in \(C\) of length \(\tau<\gamma\) from \(X\)
belongs to \(B\). Use (ii) to associate to each entry the
subname at its least index. By \lem{onecc} for the larger collapse
this list of \emph{names} belongs to \(N'\). Its graph is a
subset of \(\tau\times A\) in \(N'\). Since \(M'\prec N'\) by
inclusion, the power set of this product computed in \(N'\)
belongs to \(M'\). Transitivity puts the graph itself in \(M'\).
Evaluating at \(k\) recovers the list in \(B\).
\end{enumerate}

Let \(R\in B\) be a total history rule of length \(\gamma\) on
\(X\). In \(C\) construct a solution \(s\) by always taking the
least legal move under the wellordering in (ii). At each step
(iii) puts the history in \(B\), where \(R\) is total. The full
solution \(s\) need not belong to \(B\), so we cannot yet apply
\(\ell\) to it. Instead, (i) puts
\(s^*=(\ell\res X)\circ s\) in \(C\). For each \(i<\gamma\),
the history \(s\res i\) belongs to \(B\) and
\(\ell(s\res i)=s^*\res i\), since \(\ell\) fixes \(i\) and its
elements. Hence \(s^*\) solves \(\ell(R)\). By elementarity,
\(R\) has a solution in \(B\).

This proves \(\DC_\gamma\) in \(B\). Each nonzero ordinal below
\(\delta\) is a surjective image of \(\gamma\) there by the columns
of the smaller collapse, using a default value for entries outside
the ordinal. By \lem{blocks} we obtain \(\DC_{<\delta}\). Every
condition in \(Q\) can occur in the projection of a generic for
the larger collapse, so no condition can force failure in \(M'\).
The first-order forcing assertion transfers from \(M'\) to
\(D[g]\) by elementary inclusion. The same \(\delta\) works for
every \(g\), since we fixed it before choosing \(g\).
\end{proof}

\section{The iteration and closure of its quotients}\label{iteration}

The embedding in \prop{onestep} proves that the next collapse
exists. We now discard the embedding and select the collapse by a
first-order definition in \(D\). This will allow the elementary
maps of \sect{lift} to recognize the iteration and carry one
initial segment to another.

The principal issue is what to do at a limit stage. To lift the
embeddings we need bounded supports at certain heights. To preserve
the dependent choice gained so far we need to take long unions of
conditions. The difficulty is that a list of conditions in a
quotient may depend on the generic for the earlier stages. At
the limits where we require bounded support, we must therefore
bound the supports of \emph{all possible values} of such a list,
given a name for it.

\subsection{The levels and the support rule}

Work in \(D\). Start with the trivial order \(P_0\) and
\(\gamma_0=\omega_1^D\). By \lem{blocks}, dependent choice holds
at every countable length. It also implies regularity of
\(\omega_1^D\), since a countable cofinal sequence would allow us
to enumerate \(\omega_1^D\) by choosing countable listings of the
ordinals in the sequence. We will maintain
\begin{equation}
 P_b\forces_D\text{\(\gamma_b\) is regular uncountable and
                         \(\DC_{<\gamma_b}\) holds.}
 \label{invariant}
\end{equation}
Given \(P_b,\gamma_b\), let \(\delta\) be the least ordinal above
\(\gamma_b\) such that \(P_b\) forces both that \(\delta\) is
regular uncountable and that \(Q(\gamma_b,\delta)\) makes
\(\delta\) a level. Proposition~\ref{onestep} applies to the set
forcing \(P_b\), so such an ordinal exists. Put
\[
 P_{b+1}=P_b*\nm Q(\gamma_b,\delta),\qquad \gamma_{b+1}=\delta .
\]
We use only the two forcing assertions about this least ordinal,
without assuming it has any further large cardinal properties.

At a nonzero limit \(j\) take a direct limit if both of the
following conditions hold.
\begin{enumerate}
\item \(j\) is uncountable and in \(D\) no subset of any
\(V_\alpha^D\), \(\alpha<j\), maps cofinally into \(j\).
\item \(P_b\in\cut D j\) and \(\gamma_b<j\) for every \(b<j\).
\end{enumerate}
In all other cases take the inverse limit. Thus conditions are
sequences of names with empty coordinates omitted. At each
direct limit up to and including the length of the sequence its
support below that limit must be bounded there. An inverse limit
adds no further restriction.

Put \(\sigma=\sup_{b<j}\gamma_b\). Before choosing \(\gamma_j\)
we will prove that \(P_j\) is weakly homogeneous and forces
\(\DC_{<\sigma}\). In particular it decides the ordinal in the
following definition. Let \(\gamma_j\) be the value forced by
\(P_j\) for
\begin{equation}
 \begin{cases}
 \sigma&\text{if \(\sigma\) is a regular cardinal},\\
 \abs{\sigma}^{+}&\text{otherwise}.
 \end{cases}
 \label{levels}
\end{equation}
Here cardinality, regularity and cardinal successor are all
computed in the \(P_j\)-extension.

\subsection{Names for conditions}

To make this recursion precise we need a set of names at each
coordinate. We also want an automorphism followed by its inverse
to recover the \emph{same code} for a condition. We achieve both
by coding a named function by all the decisions about its entries
within a fixed rank bound.

First let \(R\) be a set forcing in \(D\). For each \(\delta\)
there is one set \(B\) of \(R\)-names whose evaluations cover
\(V_\delta\) in every \(R\)-extension. To see this, below any
condition we can find a stronger one forcing a particular name to
be \(V_\delta\). For each original condition take the least rank
bound allowing such a name. Replacement bounds all these ordinals.
Thus there is a least ground rank such that densely many conditions
force some particular name in that rank to be \(V_\delta\).
Let \(B\) consist of all names in this rank. It includes the
immediate subnames of each such name for \(V_\delta\), which gives
the required coverage.

At coordinate \(b\), use \(R=P_b\) and \(\delta=\gamma_{b+1}\).
For a name for a legal condition in \(Q(\gamma_b,\delta)\),
take all triples
\[
     (p,(\xi,\beta),\tau)\in P_b\times(\gamma_b\times\delta)\times B
\]
such that \(p\) forces that the entry at \((\xi,\beta)\) exists
and equals \(\tau\). A graph which is invalid in some extension
is interpreted there as the empty function. A graph specified
only below a condition is likewise empty when the generic omits
that condition. We incorporate these conventions into the forcing
test for each entry. The truth lemma and the choice of \(B\) show
that the triples recover the function on evaluation. Two names
forced equal by the top condition now give identical codes.

The same construction works when a formula with named parameters
is forced to define a unique legal graph. We use Separation in
\(D\) to collect the triples witnessing its entries. Thus we can
form names for the unions and permutations below without the
maximum principle.

We code an iteration condition by pairs consisting of a coordinate
and a triple at that coordinate. An empty coordinate contributes
no pairs. The \emph{literal order} \(u\le v\) requires, for each
\(k\), that \(u\res k\) force \(u(k)\) to extend \(v(k)\), with
the empty function understood at omitted coordinates. Equivalent
conditions may still have different codes, since this comparison
uses the particular prefix \(u\res k\).

This presentation gives the desired two-step forcing. Indeed, if
\(a\in P_b\) forces a name to be a valid next coordinate, the
normalized version with the empty default agrees with that name
below \(a\). Hence the map from normalized pairs into the usual
two-step iteration preserves and reflects order and has dense
range. In particular the collapse at \(b\) uses the ranks of
the full \(P_b\)-extension of \(D\).

\subsection{Projections, countable closure and homogeneity}

Restriction to an initial segment is a projection. If we strengthen
a prefix we may concatenate it with the old tail, since the
comparisons remain true under stronger conditions and the resulting
support satisfies the same bounds. This applies in the exterior
as well.

Every countable descending sequence of conditions in \(D\) has a
lower bound. Construct it coordinate by coordinate. Below the
prefix already constructed, name the union of the functions at
that coordinate. Regularity in \eqref{invariant} and the domain
calculation in \lem{onecc} make the union legal. At each direct
limit the support remains bounded, since the first direct limit
test implies regularity and uncountability in \(D\).

The same countable closure holds in \(U\), since every countable
list in \(U\) of conditions belongs to \(D\). In \(U\) it holds
even for \(P=\bigcup_{b<\htop}P_b\), by regularity of \(\htop\)
there. Thus if \(G\) is \(U\)-generic, \(U[G]\) has no new
countable sequences of elements of \(D\). Indeed we can decide
the entries in succession and take a lower bound, with \(D\)
itself as a set in \(U\). The same argument works in the extension
by two mutually generic filters, since the product is countably
closed.

We will need homogeneity even after fixing a prefix. At a single
collapse we can make two domains disjoint by moving the rows
of the first away from those of the second. In the iteration we
must also transfer the names at all later coordinates.

\begin{lemma}\label{homogeneous}
For \(b\le j\), if the \(b\)-prefixes of \(u,v\in P_j\) are compatible,
some automorphism in \(D\) of \(P_j\) fixing the \(b\)-prefix sends
\(u\) to a condition compatible with \(v\).
\end{lemma}
\begin{proof}
Start with the identity on \(P_b\). At coordinate \(k\ge b\),
transport the name \(u(k)\) by the automorphism already defined
on \(P_k\). In the prefix extension, list in increasing order the
rows used by this transported function. Exchange them with the
first rows of the same order type outside both this list and
the rows used by \(v(k)\). There are enough unused rows because
\(\gamma_k\) is regular. The resulting permutation acts on all
functions at the coordinate and respects the restrictions on
column values.

Use the name for this definable permutation after transporting
names by the prefix automorphism, then normalize. The inverse
undoes the permutation and the transport in the opposite order.
We recover the original codes because normalization depends only
on equality forced by the top condition. At limits the actions
on prefixes agree, and empty coordinates remain empty. This
defines an automorphism in \(D\), since \(u,v\) and the preceding
action determine each step.

To obtain a common extension, start with any common strengthening
of the \(b\)-prefixes. At later coordinates take the named unions.
The rows are disjoint there, and the support above the prefix lies
in the union of two allowed supports.
\end{proof}

\subsection{Closure after forcing with a prefix}

For \(b<j\), let \(g_b\) be generic over \(D\) for \(P_b\).
In \(D[g_b]\) use the quotient
\[
 P_j/g_b=\{p\in P_j:p\res b\in g_b\}.
\]
The projection factors the forcing into \(P_b\) followed by this
quotient. Indeed, the map \(p\mapsto(p\res b,\ck p)\) preserves
order and has dense range. Below any two-step condition, decide
its second component, strengthen the first component below the
prefix of that representative, and concatenate. The map also
reflects compatibility. Given a common extension of two images,
strengthen to decide a common quotient representative. That it
literally extends both original conditions is a bounded assertion
in the fixed ground order, hence holds already in \(D\).

In this quotient let \(v\le^*u\) mean that every literal extension
of \(v\) in the quotient is compatible there with \(u\).
Equivalently \(v\) forces \(u\) into the quotient generic. We
use this separative order because a list in \(D[g_b]\) can
select its representatives using \(g_b\). Even if their tails
can be united, their prefixes need not have a common lower bound
in \(g_b\). Instead we construct one ground condition whose tail
reads the list from the prefix generic. To prove that condition
is a lower bound in \(\le^*\), we may strengthen its prefix
separately for each term of the list.

\begin{lemma}\label{quotient}
Suppose the levels below \(j\) have been defined and satisfy
\eqref{invariant}. In \(D[g_b]\) each \(\le^*\)-descending sequence
of length \(\tau<\gamma_b\) in \(P_j/g_b\) has a \(\le^*\)-lower bound.
\end{lemma}
\begin{proof}
Fix a \(P_b\)-name for the sequence \(\seq{p_l:l<\tau}\)
and a condition \(a\in g_b\) forcing the hypotheses. In \(D\)
we build \(r\in P_j\) with \(r\res b=a\). At \(k\ge b\), below
\(r\res k\), use the normalized name for the union of the
evaluated functions \(p_l(k)\), reading the sequence from the
\(b\)-generic. Elsewhere use the empty function. We must check
the support bound and show that the functions agree wherever
their domains overlap.

\phead{The support bound}
Let \(h\) be a direct limit with \(b<h\le j\). For each
\((l,s)\in\tau\times P_b\) with \(s\le a\) deciding \(p_l\),
record the least bound below \(h\) for the support of that
representative below \(h\). This gives a partial function in
\(D\). Since \(\tau<\gamma_b<h\) and \(P_b\in\cut D h\), its
domain has rank below \(h\). By the first direct limit test the
recorded bounds have a common bound below \(h\). Above that
bound and \(b\), no member of the sequence can have a nonempty
coordinate below \(h\), by density of decisions. The corresponding
coordinates of \(r\) are therefore omitted. This single bound
works for all prefix generics containing \(a\).

\phead{Agreement of the functions}
Although the sequence descends only in the separative order, we
will get a literal comparison once the prefix has decided a term
of the sequence. Our inductive assertion at \(k\) is
\begin{equation}
 s\cat r[b,k)\le p\res k
 \quad\text{if }s\le a,\quad s\forces p_l=\ck p,\quad s\le p\res b.
 \label{literal}
\end{equation}
For each \(l\) these \(s\)'s are dense below \(a\), since \(a\)
forces \(p_l\res b\) into the generic. The assertion holds at
\(b\), and passes to limits coordinatewise.

Suppose some condition below \(r\res k\) forces a conflict
between the functions at \(k\) for \(l<m\). By projection and
density we may strengthen to \(u\) whose \(b\)-prefix \(s\)
decides the two representatives as \(p,p'\) and literally extends
both of their \(b\)-prefixes. By \eqref{literal},
\(u\le p\res k,p'\res k\). Consequently
\(t=u\cat p'[k,j)\) extends \(p'\) and is incompatible with \(p\)
by the forced conflict at \(k\). Since \(t\res b=s\), the
condition \(s\) forces that \(t\) belongs to the quotient and
witnesses the failure of \(p'\le^*p\). This contradicts the
assumption on \(a\).

The union is therefore a function. Its domain has size below
\(\gamma_k\) by the calculation in \lem{onecc}, since
\(\tau<\gamma_b\le\gamma_k\) as ordinals and \(\gamma_k\) is
regular in the prefix extension. The union gives
\eqref{literal} at \(k+1\), completing the induction.

Finally, let \(v\le r\) in the quotient and fix \(l<\tau\).
Strengthen \(v\res b\) within \(g_b\) to an \(s\) as in
\eqref{literal} deciding \(p_l=p\). Concatenating \(s\) with
the tail of \(v\) gives a common literal extension of \(v,p\)
in the quotient. Hence \(r\le^*p_l\) for each \(l\).
\end{proof}

\begin{corollary}\label{dcquot}
The quotient preserves \(\DC_{<\gamma_b}\) and adds no lists of
ground elements of ordinal length less than \(\gamma_b\). The recursion
defines all set stages with strictly increasing levels satisfying
\eqref{invariant}.
\end{corollary}
\begin{proof}
Fix \(\tau<\gamma_b\). Use \(\DC_\tau\) in \(D[g_b]\) to
construct a descending sequence in the separative order.
For a name for a list of ground elements, decide one entry at
each step. For a dependent choice problem in the extension,
choose instead a condition and an immediate subname for the
next legal element of the underlying set. The earlier subnames
provide a name for the history. In both constructions the choices
range over sets. A separative strengthening preserves all earlier
forcing assertions, and \lem{quotient} supplies lower bounds at
limit steps and at the end. The final bound forces the decided
list or the named solution, respectively.

Return to the recursion at a limit \(j\). Every length below
\(\sigma=\sup_{b<j}\gamma_b\) is below some \(\gamma_b\), so
the quotient argument gives \(\DC_{<\sigma}\) in the extension
by \(P_j\). If \(\sigma\) is a regular cardinal this suffices.
Otherwise \(\cf(\sigma)<\sigma\), so \lem{blocks} gives
\(\DC_\sigma\). In this extension put \(\mu=\abs{\sigma}\).
If \(\mu^+\) were singular, take a cofinal sequence in it of
length at most \(\mu\). By \(\DC_\mu\) we could choose injections
of all the ordinals in this sequence into \(\mu\) simultaneously.
Taking the first ordinal covering a given point and its assigned
image would inject \(\mu^+\) into \(\mu\times\mu\). Thus \(\mu^+\)
is regular, and \lem{blocks} gives dependent choice at all lengths
below it.

By \lem{homogeneous} with trivial prefix, any two decisions of
the ordinal in \eqref{levels} agree. This determines \(\gamma_j\)
in \(D\) and proves \eqref{invariant} at \(j\). Together with
\prop{onestep} this completes the recursion. The earlier levels
were used as ordinal bounds, irrespective of changes in their
cardinalities.
\end{proof}

For later use, the entire recursion is first-order over \(D\).
An initial segment is recorded by a set listing carriers, order
relations, levels and name bounds. The forcing tests are definable
in \(D\), as are the least ordinals satisfying them. At limits we
can test supports and compare conditions before selecting the
next level. Uniqueness gives agreement on overlaps, and Replacement
collects the shorter initial segments at each set limit. In
particular none of the embeddings used to justify the recursion
occurs as a parameter in its definition.

\section{Elementary ranks and extendible cardinals in the extension}\label{lift}

Fix a \(U\)-generic \(G\) for \(P\) and write
\(W=W_G=\bigcup_{b<\htop}D[G_b]\) as in \eqref{defW}.
It is important that \(P\) is a set in \(U\). In \(D\) we have
a definition of the iteration, but only its proper initial
segments are set forcings there. A \(P\)-name belonging to \(D\)
uses a bounded prefix even when we include all its subnames,
since the coordinate indices occur in the condition codes.
Thus its evaluation lies in \(W\), and every member of \(W\)
has such a name.

So far we have a transitive union of set forcing extensions.
Replacement in this union requires proof. We will find arbitrarily
large ordinals \(\lambda\) for which the model
\(V_\lambda^{D[G_\lambda]}\) satisfies \(\ZFC\) and is elementary
in \(W\). This will give us \(\ZFC\) in the union and reduce
questions about definitions over \(W\) to questions about set
forcing. At these same heights we can lift the elementary maps
needed for extendibility.

\subsection{Stages with bounded names}

In \(U\) choose a club \(C\subseteq\htop\) of limit ordinals
\(\lambda\) such that \(\cut D\lambda\prec D\) and
\(\rk(P_b),\rk({\le_b}),\gamma_b<\lambda\) for all \(b<\lambda\).
Here \(\le_b\) denotes the order relation of \(P_b\).
As in \sect{step}, for each rank of parameters the exterior can
bound the ranks of witnesses in \(D\) for all formulas having
witnesses. There are fewer than \(\htop\) parameters at the
specified rank, and \(\htop\) is regular in \(U\). Take closure
points of these bounds and of the bounds for the forcing stages.

We call \(\lambda\in C\) \emph{good} if it is inaccessible and
Mahlo in \(U\). Stationarily many members are good, since the
critical points supplied by the stage hypothesis are extendible
in \(K\) and hence Mahlo, as in \sect{descent}. At such a
\(\lambda\), every rank below \(\lambda\) has exterior size less
than \(\lambda\), so both direct limit tests apply. We obtain
\begin{equation}
 P_\lambda=\bigcup_{b<\lambda}P_b=P\cap V_\lambda,\qquad
                     \sup_{b<\lambda}\gamma_b=\lambda.
 \label{good}
\end{equation}
Indeed a condition of rank below \(\lambda\) uses only
coordinates bounded below \(\lambda\), and all conditions at
these earlier stages have rank below \(\lambda\) by the choice
of \(C\). The levels are strictly increasing, hence cofinal
in \(\lambda\).

\begin{lemma}\label{goodcc}
The order \(P_\lambda\) has the \(\lambda\)-chain condition in \(U\),
and \(\gamma_\lambda=\lambda\).
\end{lemma}
\begin{proof}
Work in \(U\) and take a sequence \(\seq{p_i:i<\lambda}\) in
\(P_\lambda\). By Mahloness, stationarily many inaccessibles
\(i<\lambda\) are closed under the bounds on earlier stage ranks
and levels. At each such \(i\) the iteration takes a direct
limit, so \(\supp(p_i)\cap i\) has a bound below \(i\).
By the pressing down lemma \cite[Ch.~8]{Jech}, a single bound
works on a stationary set. The order up to this bound has
exterior size less than \(\lambda\), so on a stationary subset
even the restrictions are identical.

Choose two remaining indices, the later one above the entire
support of the earlier condition. Beyond the common restriction
their supports are disjoint, so the two conditions are compatible
by concatenation. This proves the chain condition. In particular
\(\lambda\) remains regular in the exterior prefix extension
\cite[Ch.~15]{Jech}, hence also in \(D[G_\lambda]\). Since
every condition can occur in an exterior generic, \eqref{levels}
and \eqref{good} give \(\gamma_\lambda=\lambda\).
\end{proof}

\begin{lemma}\label{lownames}
For a good \(\lambda\) let \(R_\lambda=V_\lambda^{D[G_\lambda]}\).
Then \(R_\lambda\models\ZFC\). Its elements are exactly the
evaluations of the \(P_\lambda\)-names in \(\cut D\lambda\).
\end{lemma}
\begin{proof}
First work in \(D[G_\lambda]\). For each ordinal
\(\alpha<\lambda\), choose \(b<\lambda\) with \(\gamma_b>\alpha\).
Every subset of \(\alpha\) is already in \(D[G_b]\), by
\cor{dcquot} applied to its characteristic function. For names
for these subsets we may use a single set of \(D\)-rank below
\(\lambda\), namely the power set in \(D\) of
\(\{\ck\xi:\xi<\alpha\}\times P_b\). Indeed we can retain all
pairs for which the condition forces membership of the indicated
ordinal. A later collapse before \(\lambda\) has a column covering
a rank containing this name set and its elements, since the levels
are cofinal in \(\lambda\). By least representatives the name set
and then \(\pow(\alpha)\) are wellorderable of size below
\(\lambda\).

Inductively the same holds for every rank below \(\lambda\).
At a successor, an injection of the preceding rank into an ordinal
reduces the assertion to the power set calculation. At a limit
below \(\lambda\), use \(\DC_{<\lambda}\) to choose injections
of the earlier ranks into ordinals below \(\lambda\). Regularity
bounds their targets. Code an element by its first rank of
appearance and its image under the corresponding injection.
This proves the size assertion. For Replacement in \(R_\lambda\),
compute the image of the domain by set satisfaction in
\(D[G_\lambda]\). Its ranks are bounded below \(\lambda\) by
smallness of the domain and regularity. The remaining axioms
follow from the rank construction and the wellorderings.

It remains to prove that low ranks have low names. Induct on
the rank of \(x=\tau_{G_\lambda}\in R_\lambda\). In the exterior
prefix extension choose names of rank below \(\lambda\) in
\(D\) for the members of \(x\), using the induction hypothesis.
The size calculation and exterior regularity give a common rank
bound \(\rho<\lambda\) for these names. We must assemble a name
for \(x\) in \(D\), even though the choices were made outside it.

Return to the exterior ground \(U\). For each \(P_\lambda\)-name
\(\nu\in\cut D\rho\), choose a maximal antichain deciding
\(\nu\in\tau\) by the forcing relation of \(D\). Such decisions
are dense in the actual order. There are fewer than \(\lambda\)
names to consider, and by \lem{goodcc} each antichain has size
less than \(\lambda\). Thus all the conditions used have ranks
below one \(\beta<\lambda\). The antichains need not belong to
\(D\), but the exterior generic meets them.

In \(D\) we can now use the name
\[
 \{(\nu,p):\nu\in\cut D\rho\text{ a name},\
     p\in P_\lambda\cap V_\beta,\ p\forces_D\nu\in\tau\}.
\]
It includes every positive decision on the chosen antichains,
and the forcing test excludes any value outside \(x\). Thus it
evaluates to \(x\). Its rank is below \(\lambda\), and only
the two ordinal bounds were needed from the exterior construction.
Conversely evaluation cannot increase name rank, and a low name
uses a bounded prefix hereditarily.
\end{proof}

\subsection{Elementarity in the union}

To compare \(R_\lambda\) with \(W\) we translate each fixed
formula \(\varphi\) into a first-order predicate
\(p\forces^{\rm bd}\varphi(\vec\tau)\) over \(D\).
The names have bounded support, including the supports of their
subnames. For atomic formulas use set forcing at any common stage
containing \(p\) and all these names. Projection makes the
choice of stage immaterial, since the names have the same
evaluations in an extension and its prefix. Interpret conjunction
componentwise and put
\begin{align*}
 p\forces^{\rm bd}\neg\varphi
   &\ \Longleftrightarrow\
      \text{no }r\le p\text{ forces }\varphi,\\
 p\forces^{\rm bd}\exists x\,\varphi(x)
   &\ \Longleftrightarrow\
      \forall r\le p\ \exists s\le r\ \exists\tau\
                           s\forces^{\rm bd}\varphi(\tau).
\end{align*}
Here \(\tau\) ranges over bounded names. Although the translation
is over \(D\), the collection of names and the dense classes
used in the proof are sets in \(U\). Induction on formulas gives
monotonicity and the truth lemma at \(G\). For negation, conditions
deciding the formula are dense. For an existential assertion true
in \(W\), a particular witness has a name, and the induction
hypothesis supplies a forcing condition in \(G\). Conversely,
below a condition forcing existence the generic must meet the
dense set of instances with a named witness.

The same translation over \(\cut D\lambda\) interprets precisely
\(R_\lambda\) at \(G_\lambda\) by \lem{lownames}. Since
\(\cut D\lambda\prec D\), the translations agree on all low
parameters. Whenever a formula holds in \(R_\lambda\), some
condition of \(G_\lambda\) therefore forces it in the translation
over \(D\), and the formula holds in \(W\). This applies to
negations as well. We conclude that
\begin{equation}
                   R_\lambda\prec W,\qquad R_\lambda=\cut W\lambda .
                   \label{elementary}
\end{equation}
For the second equality, \(W\) is transitive of height \(\htop\)
and satisfies \(\ZFC\) by the first assertion. Its ranks below
\(\lambda\) agree with those of \(R_\lambda\) by elementarity
and transitivity. We can carry out the argument on formula codes
in \(U\) using satisfaction for set structures. It requires no
class forcing theorem over \(D\).

\subsection{Definable subsets of ground sets}

Suppose \(B\subseteq X\in D\) and for \(x\in X\) we have
\[
            x\in B\quad\Longleftrightarrow\quad W\models\varphi(x,\vec a)
            \qquad(\vec a\in D^{<\omega}).
\]
Choose a good cut \(\lambda\) above the ranks of \(X\) and the
parameters. By \eqref{elementary} the question about \(x\) can
be asked in \(V_\lambda^{D[G_\lambda]}\). In fact we can recover
\(B\) in \(D\) by the test
\[
 x\in X\quad\text{and}\quad
  \one\forces_{P_\lambda}
           V_{\ck\lambda}\models\varphi(\ck x,\check{\vec a}).
\]
The rank in the forcing assertion is computed in the extension.
The truth lemma gives a condition deciding the instance. The
automorphisms of \lem{homogeneous} fix the checked parameters,
so no condition can force the opposite answer. Separation in
\(D\) gives \(B\).

In the application to games, \(X\) here is the whole space of
plays. It is enough that this space belongs to the ground. We
need no uniform definition of its individual plays. The list
assertion of \thm{restore}(ii) follows from the countable closure
proved in \sect{iteration}, since \(D\subseteq W\subseteq U[G]\)
and \(D\subseteq K\subseteq U\).

\subsection{Lifting through the given generic extension}

To prove extendibility in \(W\) we must lift a ground embedding
through a generic filter that has \emph{already} been chosen.
The usual master condition argument \cite{Cummings} asks for
a condition below the images of all members of the source
generic. A condition constructed from that filter might lie
outside the ground. Instead, as in \lem{quotient}, we construct
a ground condition whose tail depends on the generic for an
earlier part of the iteration. In this case the earlier generic
will be the very filter we want to lift.

Work in \(U\). Add \(C\) and the set of good cuts to the
predicate of the stage. Choose a critical point \(\delta\)
as in \eqref{tag} which is itself good. There are unboundedly
many such \(\delta\), by stationarity and Mahloness of the
critical points. For arbitrarily large good \(\lambda>\delta\),
take \(q\) as in \eqref{tag} with source high enough above
\(\lambda\) to contain the required ranks and to meet the
bounds for the graph requirement. Then \(q(\delta)>\lambda\),
and both \(q(\delta)\) and \(q(\lambda)\) are good.

The definition of the iteration gives
\(q(P_\lambda)=P_{q(\lambda)}\). Indeed \(P_\lambda\) consists
of the elements of \(\cut D\lambda\) which belong there to some
stage of the fixed recursion, and the same description applies
at the image. Both \(q\res P_\lambda\) and \(q\res(\cut D\lambda)\)
belong to \(D\) by the graph requirement. For \(p\in P_\lambda\),
\begin{equation}
          q(p)\res q(\delta)=q(p\res\delta)=p\res\delta .
          \label{gap}
\end{equation}
The last equality holds because the direct limit at \(\delta\)
puts \(p\res\delta\) below \(\delta\) in rank. Thus every
\(q(p)\) has empty support on \([\delta,q(\delta))\). In
particular, the entire source generic up to \(\lambda\) will
be available by the time the tail of the master condition begins.

\begin{lemma}\label{master}
There exists \(r\in P_{q(\lambda)}\) with empty prefix below
\(q(\delta)\) forcing
\(q[\nm G_\lambda]\subseteq\nm G_{q(\lambda)}\), where the two
generics are the indicated restrictions of the same generic.
\end{lemma}
\begin{proof}
Use \(q\res P_\lambda\in D\). In \(D\) start \(r\) with
empty prefix below \(q(\delta)\). At coordinate \(k\ge q(\delta)\)
use the normalized name below \(r\res k\) for the union of the
evaluated functions \(q(p)(k)\) with \(p\in\nm G_\lambda\).
The prefix supplies the index set of this union. At each step
we maintain the literal comparisons
\begin{equation}
   s\cat r[\lambda,k)\le q(p)\res k
           \quad(s,p\in P_\lambda,\ s\le p).
           \label{masterliteral}
\end{equation}
The initial case is \eqref{gap}. To check compatibility at
\(k\), take a prefix generic containing \(r\res k\). If \(p\)
belongs to its restriction to \(\lambda\), we may strengthen the
\(\lambda\)-prefix within the generic below \(p\). Thus
\(q(p)\res k\) belongs to the prefix generic by
\eqref{masterliteral}. For two such \(p,p'\) take a common
stronger \(t\) in the \(\lambda\)-generic. The same argument
applies to \(t\). Since \(q(t)\le q(p),q(p')\), its evaluated
function at \(k\) extends both functions in question. The union
therefore gives \eqref{masterliteral} at \(k+1\). At limits the
comparisons hold coordinatewise.

There are two size requirements. First,
\(P_\lambda\in\cut D{q(\delta)}\) by goodness of \(q(\delta)\).
A column before \(q(\delta)\) covers a rank containing the
members of \(P_\lambda\), giving an enumeration of this order of
length below \(q(\delta)\). Use that enumeration at \(k\), with
the empty function at inactive indices. Since
\(\gamma_k\ge\gamma_{q(\delta)}=q(\delta)\) and \(\gamma_k\)
is regular at its stage, the domain bound from \lem{onecc}
applies.

Second, let \(h\) be any direct limit with
\(q(\delta)<h\le q(\lambda)\). The function assigning to each
\(p\in P_\lambda\) the least bound for the support of \(q(p)\)
below \(h\) belongs to \(D\), since the graph of the restriction
of \(q\) does. Its domain has rank below \(h\). Thus the direct
limit test gives a common bound below \(h\) for the supports
of \emph{all} these images. Below \(q(\delta)\) the support of
\(r\) is empty. This proves that \(r\) is a ground condition.
At the final stage \eqref{masterliteral} gives the claimed
forcing assertion.
\end{proof}

We now return to the given generic \(G_{q(\lambda)}\). The
downward closure of the orbit of \(r\) under the automorphisms
in \(D\) fixing the \(q(\delta)\)-prefix is dense, by
\lem{homogeneous} and the empty prefix of \(r\). Applying the
inverse of a suitable such automorphism to \(G_{q(\lambda)}\)
gives a filter \(H\) containing \(r\). It is still generic over
\(U\), agrees with \(G\) up to \(\lambda\), and gives the same
extension \(D[H]=D[G_{q(\lambda)}]\). By \lem{master},
\(q[G_\lambda]\subseteq H\).

For a name \(\tau\in\cut D\lambda\) define the lift by
\[
                   \tau_{G_\lambda}\longmapsto q(\tau)_H .
\]
For each formula, use the bounded-name translation in the
two ground cuts. By elementarity of \(q\) on these cuts, any
forcing assertion at a member of \(G_\lambda\) transfers to one
at a member of \(H\). Applying this to equalities gives
well-definedness. By \lem{lownames} and \eqref{elementary} we
have an elementary map
\(\cut W\lambda\to\cut W{q(\lambda)}\).
Its graph belongs to \(W\), since \(W\) can evaluate the ground
graph on low names using the two bounded generics.

On ordinals the lift agrees with \(q\). Restriction to any
requested lower source rank above \(\delta\) gives an elementary
map to the corresponding image rank, by set satisfaction. Since
\(q(\delta)>\lambda\) and the good \(\lambda\)'s are unbounded,
this proves extendibility of \(\delta\) in \(W\).

\phead{A uniform bound on the stage of appearance}
The unbounded set of ground points \(\delta\) just obtained
works for every \(U\)-generic \(G\). We call them \emph{common
cuts}. For each such \(\delta\) and each \(G\) we have
\begin{equation}\label{appearance}
 \rk(x)<\delta,\quad x\in W_G
    \quad\Longrightarrow\quad
 x\in D[G_b]\text{ for some }b<\delta
 \text{ with }\rk(P_b),\rk({\le_b})<\delta .
\end{equation}
Indeed \eqref{elementary} and \lem{lownames} supply a name of
rank below \(\delta\), using a bounded prefix. The choice of
\(C\) bounds the stage ranks. In the comparison to follow the
index \(b\) can vary with \(x\), while a single \(\delta\)
works simultaneously for two independent restorations.

\section{Comparing two restorations at one tower height}\label{comparison}

We have restored choice over \(D\). We must still show that
the canonical model of the extension is contained in \(D\),
and is definable there by a formula independent of the generic.
This is the part of \thm{restore} that allows us to iterate the
operation \(\stage\) on successive grounds.

Consider two independent restorations \(L=W_G\) and \(R=W_H\)
of the same \(D\). Suppose \(S\) is a set of ordinals in \(N^L\).
It suffices to show \(S\in R\), since two independent generics
can yield the same set of ordinals only if it belongs to the ground.
We know how to recognize \(S\) in \(L\). Its image under a
stationary tower embedding is independent of the tower generic
\cite[Theorems~2.3, 2.7 and 2.13]{BIMT}. To use this criterion
on the right we first pass to a small forcing extension of \(R\)
containing \(S\). We will transfer constancy of the image to
that extension by comparing club tests. We can then descend to
\(R\) by the preservation results of \cite{BIMT}.

This argument applies at every stage \(E\). The reverse inclusion
concerns only the particular stage in \eqref{diagonal}.
In \sect{referee} the union game gives the same club decisions
in \(K\) and \(W\) for tests in \(D\). In \sect{fixed} we return
to \(W_G,W_H\) to replace an exterior test by one in \(D\)
agreeing with it on a club in \(W_G\).

\subsection{Club tests in the two systems of extensions}

Take \(G,H\) mutually generic for \(P\times P\) over \(U\). For
\(b<\htop\) write
\[
              L_b=W_G[H_b],\qquad R_b=W_H[G_b].
\]
Thus \(L_0=L\) and \(R_0=R\). We enlarge each restoration by
successively adjoining initial segments of the other generic.
Product genericity \cite[Ch.~15]{Jech} and projection give
genericity over the indicated bases. The two increasing systems
have the same union
\begin{equation}
 \site=\bigcup_{b<\htop}L_b=\bigcup_{b<\htop}R_b
       =\bigcup_{b,c<\htop}D[G_b,H_c].
 \label{unionmodel}
\end{equation}
Indeed, a name in \(W_G\) for forcing with the \(H_c\)-coordinate
belongs to some \(D[G_b]\), where it is the value of a bounded
\(G\)-name. Evaluation at \(H_c\) can therefore be carried out in
\(D[G_b,H_c]\). Conversely a bounded product name can be evaluated
in both \(L_c\) and \(R_b\). We use only the equality of the unions
in \eqref{unionmodel}, with no assumption on the axioms of \(\site\).

\phead{Countable closure in the intermediate models}
Each passage to a later stage on the same side is by set forcing
which is countably closed in the earlier model. Here we need
closure in the literal order. The longer closure of \lem{quotient}
was in the separative order, over a different ground.

By countable closure of the product and closure of \(D\), every
countable list of original conditions in \(U[G,H]\) belongs to
\(D\). In particular a descending sequence in a literal quotient
has its list of prefixes in \(D\). These prefixes belong to the
earlier generic and have a common extension in it. Indeed, given
such a ground list, it is dense to be incompatible with one of its
terms or below all of them. To see this, extend successively
through the list, stopping at any incompatibility and otherwise
taking a lower bound. The generic rules out the first alternative.
Combine the resulting common prefix with the original tails and
take coordinatewise unions as in \sect{iteration}. This proves
literal countable closure in the intermediate model. The projections
of \sect{iteration} give the required factorization.

\phead{Agreement on clubs}
For \(X\in D\), all these models have the same \(\ct X\).
Suppose \(S\subseteq\ct X\) belongs to stages on both sides.
We claim that all stages containing \(S\) agree on whether \(S\)
contains a club.

On a single side, a positive answer persists because the operations
witnessing club membership still work when there are no new
countable subsets of \(X\). A negative answer means that the
complement is stationary. Countably closed forcing preserves this
stationarity. For completeness, fix a condition and a name for a
countable sequence of club operations. Consider the countable elementary
submodels of a sufficiently large structure containing these
parameters and \(X\). Their traces on \(X\) contain a club
by closure under Skolem functions, so one such trace belongs
to the stationary complement of \(S\).
Construct a descending sequence in the submodel below the given
condition meeting its dense sets, and take a lower bound. For
each tuple from the trace, the sequence decides each named
operation at that tuple with a value in the trace. The lower
bound therefore forces the trace into the club.

To pass between the two sides, a positive answer on one side has
a witnessing sequence of operations. By \eqref{unionmodel} that
sequence occurs at some stage of the other side, where it still
works because the countable subsets of \(X\) agree. Passing to a
stage also containing \(S\) gives the desired agreement.

\subsection{Representatives with bounded support and range}

Fix a nonempty ordinal \(Y<\htop\) and a common cut
\(\delta>Y\) as in \sect{lift}. This one tower height will
serve for the entire comparison of a given subset of \(Y\).
The order of these choices matters. Externally
\(\cf(\htop)=\omega\), so choosing countably many stages first
and then trying to bound them could exhaust the available heights.

Call \(b\) \emph{small} if \(b,\rk(P_b),\rk({\le_b})<\delta\).
Use the stationary tower at \(\delta\) in each base and at every
small stage on either side. Indeed \(\delta\) is extendible in
both bases, and remains supercompact after these small forcings.
Each stage on either side still has cofinally many supercompacts,
by preservation above the rank of the forcing \cite{Cummings}.

A test function in one of these models is a map
\[
                     f\colon\ct{\xi_f}\longrightarrow Y,
                         \qquad \xi_f<\delta .
\]
Both its support and its range have rank below \(\delta\), so
the graph does also. In particular, every such \(f\) in one
base occurs at a small stage of the \emph{other} system. For
example if \(f\in L\), then by \eqref{appearance} it belongs
to some \(D[G_b]\subseteq R_b\) with \(b\) small.

Following \cite[Definition~2.12]{BIMT}, take a generic tower
ultrapower \(j\) of the specified model.
Call it an \emph{outcome} and call \(j(f)(j[\xi_f])\) the value
of \(f\) at this outcome. We say that \(f\) \emph{represents}
\(\alpha\) if the value is \(\alpha\) at every outcome in this
model. The generics are taken externally over the countable
transitive model in question, so we can realize every condition.
The tower is well-founded and set forcing preserves ordinals,
so all possible values are ordinals of that model.

We use the Galvin--Hajnal comparisons of
\cite[\S2.1 and \S2.3, (GH)]{BIMT}. For
\(f\colon\ct{\xi_f}\to\Ord\) and \(g\colon\ct{\xi_g}\to\Ord\), let
\(f\leq_{\GH}g\) mean that
\[
  f(a\cap \xi_f)\leq g(a\cap \xi_g)
       \quad\text{for club-many }a\in\ct{\xi_f\cup \xi_g}.
\]
Write \(<_{\GH}\) for the test with strict inequality and
\(f\equiv_{\GH}g\) for agreement on a club. The weak
inequality is a preorder modulo club agreement. Even
when \(f\) and \(g\) are inequivalent, \(f\le_{\GH}g\) need
not imply \(f<_{\GH}g\). Equality of the two values can occur
at some outcomes and strict inequality at others. Indeed, by the
seed test in \sect{sources}, \(f\le_{\GH}g\) holds exactly
when the corresponding weak inequality holds at every outcome,
and similarly for strict inequality. For this test use the seed
for the joint support and intersect it with the image of each
support. The preceding club argument shows that these comparisons
agree between the two systems wherever the graphs occur.
Likewise the two club tests for \(f(a)\in S\) and
\(f(a)\notin S\) agree wherever \(S\subseteq Y\) is also present.

We need two further facts from the Berkeley Inner Model Theory
Group.
\begin{enumerate}
\item By \cite[Definition~2.12 and Theorems~2.13, 2.15]{BIMT},
every ordinal in a base has a representative there at \(\delta\)
with support of \emph{size} less than \(\delta\). The support
may have high rank, the function may take arbitrary ordinal
values, and the represented ordinal may exceed \(\delta\).
\item In passing from a base to a small stage, the images of
canonical sets of ordinals retain their fixed values. Representatives
with low support and bounded range as above continue to represent
the same ordinals. Conversely, a set of ordinals at the small
stage with constant tower image belongs to the base
\cite[Theorems~2.3, 2.7, 2.25, 2.28]{BIMT}. For this last
assertion, first recover the common image in the stage by the
product argument of \sect{sources}, then apply the characterization
and preservation theorems. The forcing orders are countably
closed, so the descending sequence argument above gives a generic
condition for each relevant countable elementary submodel and
also meets any countable list of dense open sets. Thus the orders
are proper and countably distributive in their \(\ZFC\) bases.
Quotienting a preorder by mutual extension, if necessary,
keeps its rank below \(\delta\).
\end{enumerate}
In particular, the tower image of \(Y\) is constant within
each base and its small extensions, since ordinals belong to the
canonical model. We make no assumption that the two bases give
the same image of \(Y\).

\begin{lemma}[Bounding the representatives]\label{cap}
Every \(\alpha\) below the common image of \(Y\) on a given side
is represented in its base by a test function. In particular every
possible value of a test at a small stage on this side has such a
base representative.
\end{lemma}
\begin{proof}
Choose a representative \(u\) of \(\alpha\) as in (i), with
support \(X_u\), and a surjection \(e\colon\xi\to X_u\) in the
base with \(\xi<\delta\). For empty support take \(\xi=0\).
For \(a\in\ct\xi\) put
\[
 f(a)=
 \begin{cases}
 u(e[a])&\text{if }u(e[a])\in Y,\\
 0&\text{otherwise}.
 \end{cases}
\]
At the seed we have \(j(e)[j[\xi]]=j[X_u]\). Thus the first
clause applies because \(\alpha\in j(Y)\), and \(f\) represents
\(\alpha\). The last assertion follows because every possible
value at a small stage lies below the same image of \(Y\).
\end{proof}

\subsection{Transferring constancy between the two systems}

The two systems agree on comparisons of test functions. We now
deduce that a representative in one base cannot acquire a
variable tower value on the other side. The argument compares
three functions in succession. It is the distinction between
weak and strict club inequalities that detects variation.

\begin{lemma}\label{twosides}
A test function representing an ordinal in one base has constant
value in every small stage on the opposite side containing it.
\end{lemma}
\begin{proof}
Suppose \(f\) represents \(\alpha\) in \(L\) but varies in
\(R_b\). Choose such a counterexample with \(\alpha\) least.
Let \(\beta\) be the least value of \(f\) in \(R_b\).
By \lem{cap} there is a test function \(g\in R\) representing
\(\beta\). It still represents \(\beta\) in \(R_b\).
Consequently in \(R_b\) we have
\begin{equation}\label{three}
      g\le_{\GH}f,\qquad g\not<_{\GH}f,\qquad f\not\le_{\GH}g .
\end{equation}
The first two assertions express that the minimum is \(\beta\)
and is attained. The third records that some value is larger.

Take a small stage \(L_c\) containing \(g\). The same three
comparisons hold there, but now it is \(f\) that is constant,
with value \(\alpha\). Hence \(g\) attains \(\alpha\) as its
maximum and also has a smaller value. Let \(\gamma<\alpha\) be
its minimum in \(L_c\), and by \lem{cap} take \(h\in L\)
representing \(\gamma\).

In \(L_c\), the pair \(h,g\) now satisfies the three relations
of \eqref{three} in place of \(g,f\). Transfer these relations
to a small stage \(R_d\) containing \(h\). There \(g\) is
constant with value \(\beta\), so \(h\) attains \(\beta\) and
also takes a smaller value. The three stages are summarized below.

\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Stage & Fixed tower value & Varying test & Its tower values\\
\midrule
\(R_b\) & \(g=\beta\) & \(f\) & minimum \(\beta\), some value \(>\beta\)\\
\(L_c\) & \(f=\alpha\) & \(g\) & maximum \(\alpha\), minimum \(\gamma<\alpha\)\\
\(R_d\) & \(g=\beta\) & \(h\) & maximum \(\beta\), some value \(<\beta\)\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Each equality in the second column refers to the value at every
tower outcome. The function itself can vary on its domain.
We have transferred only club comparisons, without ever comparing \(\alpha\) with
\(\beta\). The function \(h\) gives a new counterexample on
the original side, representing \(\gamma<\alpha\) in \(L\) and
varying in \(R_d\). This contradicts minimality. Interchanging
\(L\) and \(R\) proves the other direction.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{ordcapture}
Every set of ordinals in \(N^L\) belongs to \(D\).
\end{lemma}
\begin{proof}
Fix \(S\in N^L\) and choose \(Y,\delta\) as above with
\(S\subseteq Y\) and \(\rk(S)<\delta\). By \eqref{appearance}
there is a small \(R_b\) containing \(S\). We claim that the
image of \(S\) is constant in \(R_b\).

Fix an ordinal \(\alpha\) below the right-hand tower image of
\(Y\). By \lem{cap} choose \(f\in R\) representing \(\alpha\).
It still represents \(\alpha\) in \(R_b\). Choose a small
\(L_c\) containing \(f\). By \lem{twosides} its value there is
constant, say \(\beta\). The image of \(S\) is also constant
in \(L_c\) by preservation from \(L\). If this image contains
\(\beta\), the seed criterion says that \(f(a)\in S\) holds
on a club in \(L_c\). If it omits \(\beta\), the opposite test
holds on a club there. The same club verdict holds in \(R_b\),
where it decides whether \(\alpha\) belongs to the image of
\(S\) at every outcome. This covers every possible member of
the image, proving the claim. Now the preservation theorem
\cite[Theorem~2.25]{BIMT}, applied as in (ii)
above, gives \(S\in R\).

Finally \(S\in L\cap R\), so \(S\) has names over \(D\) on
two bounded prefixes, one on each factor. In the product of
these prefixes some condition \((p,q)\) forces the two names
equal. For each \(\xi\in Y\), \(p\) must decide membership of
\(\xi\) in the first name. Otherwise two incompatible decisions
below \(p\) could each be paired with the same deciding extension
of \(q\), contradicting the forced equality. Separation over
\(Y\) in \(D\) recovers \(S\).
\end{proof}

\subsection{A uniform definition over the ground}

To pass from sets of ordinals to all of \(N^L\), take \(x\in N^L\)
and argue by induction on rank. By induction the members of
\(x\) lie in \(D\), so \(x\subseteq\cut D{\rk(x)}\).
As in the proof of \cite[Lemma~2.6]{BIMT}, membership in \(x\)
is definable over \(\Nexp^L\) from a single canonical set of
ordinals \(S\). By \lem{ordcapture}, \(S\in D\). Relativize the
formula to the uniform definitions of the carrier and the club
predicate, requiring the prospective member itself to belong to
the carrier. This gives a definition over \(L\) with parameter
\(S\in D\). The result on definable subsets in \sect{lift}
now gives \(x\in D\). Thus \(N^{W_G}\subseteq D\) for every
\(G\), since we can always choose an independent \(H\) over
\(U[G]\).

\begin{proof}[Conclusion of the proof of \thm{restore}]
For each \(x\in D\), the truth of \(x\in N^{W_G}\) is independent
of \(G\). Indeed choose one good cut above \(x\), elementary
for every \(G\), and use homogeneity of its prefix as in
\sect{lift}. Define \(\Phi(x)\) to say that some condition
forces \(\ck x\) to belong to the uniformly defined canonical
model, using the bounded-name translation of \sect{lift}.
Every condition belongs to some \(U\)-generic, and the truth
lemma gives a condition for every true instance. Consequently
\(\stage(D)=N^{W_G}\). The formula uses only the first-order
recursion and the fixed definition of the canonical model.

It remains to transfer this conclusion from the countable copy
back to the original stage. Put \(J=\stage(D)\). By the Berkeley
group's results \cite[Proposition~2.4 and Theorem~2.7]{BIMT},
\(J=N^{W_G}\) is a transitive model of \(\ZF\) of height \(\htop\),
closed under countable lists in \(W_G\) of its elements. In
particular it is closed under such lists in \(D\). In \(W_G\)
choose an extendible \(d\) above a smaller extendible. Then \(J\)
has \(d\)-approximation in \(W_G\)
\cite[Definition~3.4 and Theorem~3.7]{BIMT}, hence also in \(D\),
since \(D\subseteq W_G\) and smallness is computed in \(J\).

These properties of \(D,J\) refer only to the two sets, their
elements, ordinals and set satisfaction. In particular the list
quantifier ranges only over lists in \(D\). Thus the properties
hold in \(U\), which contains \(J\) by Separation using \(\Phi\).
Apply \(\pi\). The same formula defines
\(\pi(J)=\stage(E)\). Since \(E\) already contains every ambient
countable list of its elements, the transferred list property
gives full ambient countable closure for \(\stage(E)\). This
also gives \(\DC\), by first constructing a solution in the
ambient universe. The transferred approximation bound works in
\(E\), proving (i) and completing (ii).
\end{proof}

\parthead{VI}{The canonical model and its games}
\section{Referee strategies and agreement on clubs}\label{referee}

The construction has given us the inclusions \eqref{diagonal},
\[
                 J=N^W\subseteq D=M_\kappa\subseteq K=M_0,
                 \qquad D\subseteq W .
\]
We aim to prove \(J=D\). The first step is to show that \(D\)
satisfies Taranovsky's axiom \(\TA\)~\cite{Tar}. The link to
canonicity is the game in which the players construct a countable
set by taking a union. The Berkeley group proves that the exterior
club filter decides every test in the canonical model
\cite[Theorem~2.8]{BIMT}. We will use the game to obtain decisions
for all tests in \(D\) before we know that \(D\) is canonical.

The two models of choice relevant here are the initial model \(K\)
and the restoration \(W\) of \(D\). They agree on the plays of a
game in \(D\), although neither model need contain the strategies
of the other. By \prop{diaggames} the game has an ordinary winning
strategy in \(W\). We shall extract a referee strategy in \(D\)
for the same player. Either outer model can then supply the
referee's answers, so the winner will be the same in both.

\subsection{From a forcing name to a referee strategy}

The following argument is due to Taranovsky~\cite{Tar}. To continue
a play according to a name for a strategy, the player may need
to remember more than the move just made. The referee can also supply a condition
that forces the move.

\begin{lemma}[Referee answers from a name]\label{nameweak}
Work in \(\ZF+\DC\). Suppose \(P\) is a countably closed set
forcing and \(p\in P\) forces a specified name \(\nm\sigma\) to be
a winning strategy for one player in the ground game \(G_X(A)\),
with the parameters of the game given by their check names.
That player has a winning weak quasistrategy in the ground.
\end{lemma}
\begin{proof}
The player keeps a condition \(r\), initially \(p\). At a finite
position \(s\) where the player is to move, the request to the
referee is the set
\[
     \{(t,x)\in P\times X:t\leq r,\
                       t\forces\nm\sigma(\ck s)=\ck x\}.
\]
Since \(r\) forces the move to belong to \(\ck X\), the
membership clause of the forcing relation
\cite[Definition~0.13]{JacksonForcing} makes this request
nonempty. Given \((t,x)\), the player plays \(x\)
and replaces \(r\) by \(t\). The finite transcripts and this rule
form sets in the ground.

Consider any completed transcript there. The conditions form a
descending sequence, so a single lower bound forces \emph{every}
move of the player to agree with \(\nm\sigma\). It therefore forces
the prescribed outcome for the check name of this play. Membership
of the play in the ground payoff is absolute, so the player wins.
\end{proof}

Countable closure and \(\DC\) ensure that the forcing adds no
countable lists of elements of a ground set. Indeed one can
decide the entries in succession and take a lower bound. It follows
that a strategy in a bounded extension wins there if it wins in a
larger universe with the same plays. The truth lemma
\cite[Theorem~0.17]{JacksonForcing} then gives a condition and
a particular name as required in \lem{nameweak}.

Taranovsky's converse~\cite{Tar} explains the role of closure.
Given winning referee instructions, collect all possible answers in
a set \(R\), adding a dummy element if necessary. Force with countable
partial functions from \(\omega_1\) into \(R\), ordered by extension.
The union of a descending sequence is a condition by \(\DC\), and
density gives a surjection from \(\omega_1\) onto \(R\) in the
extension. At each request use the answer with least preimage.
Every play following this rule, together with the sequence of
answers, belongs to the ground. Thus the ordinary strategy wins.

\subsection{Union games and the club filter}

In Taranovsky's union game~\cite{Tar} the players build a countable
set by taking turns to add countably many elements. Taranovsky uses
this game to define a fine measure. Here its usefulness comes from
a characterization of ordinary winners in a model of choice.
Recall from \sect{sources} that a set is club-large if it contains
a closed unbounded set.

\begin{lemma}[Union games]\label{union}
Work in \(\ZFC\). Fix \(S\subseteq\ct X\). The two players
alternately play members of \(\ct X\), and I wins if the union of
the moves belongs to \(S\). Player I has a winning strategy if and
only if \(S\) is club-large. Player II has a winning strategy if and
only if its complement is club-large.
\end{lemma}
\begin{proof}
Fix a winning strategy for either player. Take a countable
elementary submodel \(L\) of a sufficiently large structure
containing \(X\), the game and the strategy. The opponent can play
singletons and empty sets whose union is \(L\cap X\). Every finite
position then belongs to \(L\), by induction, and so does each
response. A countable subset of \(X\) belonging to \(L\) is
contained in \(L\), as one sees by taking an enumeration in \(L\).
Thus the union of \emph{all} the moves is exactly \(L\cap X\).
The collection of traces contains a club. Indeed one may take
all hulls under a fixed countable family of Skolem functions
and project to \(X\), as in \sect{sources}. Every trace gives
the outcome required by the strategy.

Conversely, suppose the desired outcome holds on all countable
sets closed under a fixed countable family of finitary operations.
At each turn the player takes the union of the previous moves and
adds the values of the operations on all finite tuples from that
union, including the constants. Each move is countable. Every
finite tuple from the final union appears by some stage, so the
union is closed under all the operations. Either player can use
this rule. For \(X=\varnothing\) the only possible union is
\(\varnothing\), as required.
\end{proof}

\begin{proposition}\label{weakdiag}
Every full game of length \(\omega\) in \(D\) has a winning
referee strategy in \(D\). For each such game, the same player has
an ordinary winning strategy in \(K\) and in \(W\).
For every \(Y\in D\) and every \(S\in D\) with \(S\subseteq\ct Y\),
the club filters of \(K\) and \(W\) decide \(S\) and agree on
the decision.
\end{proposition}
\begin{proof}
The winning strategy in \(W\) given by \prop{diaggames} belongs
to \(D[G_b]\) for some \(b\), by \eqref{defW}. It wins there
because the two models have the same plays. The truth lemma gives
a condition of \(P_b\) forcing a name for this strategy to win.
By \thm{restore}(ii), \(P_b\) is countably closed in \(D\).
Apply \lem{nameweak} in \(D\).

In \(K\) and in \(W\), choice now gives an answer to each possible
request in the resulting instructions. Using these answers defines
an ordinary strategy in each model. Both strategies win because
every countable transcript of moves and answers in either model
belongs to \(D\), again by \thm{restore}(ii).

In particular the three models agree on \(\ct Y\), since countable
sets can be enumerated. The union game for \(S\) belongs to \(D\).
By \lem{union} its common winner in \(K\) and \(W\) determines
which of \(S\) and its complement is club-large in both.
\end{proof}

In the notation of \lem{quasi}, for \(S\in D\) as above this gives
\[
 S\in\quasi_Y^D
 \quad\Longleftrightarrow\quad
 S\text{ is club-large in }K
 \quad\Longleftrightarrow\quad
 S\text{ is club-large in }W .
\]
Indeed all three tests ask whether I wins the same union game,
with a referee in \(D\) and by ordinary play in the two exteriors.
Each exterior can use its own witnessing clubs, just as it can use
its own strategies. Both \(K\) and \(W\) satisfy \(\ZFC\) with
unboundedly many extendibles, the former by elementarity from
\(K^*\). We have used no preservation of regular cardinals between
these models.

The game assertion extends to games with varying legal moves.
Use the union of the move sets as the alphabet, adjoining a dummy
move if needed. The first player to make an illegal move loses,
and after a terminal position the outcome is fixed. At any reachable
legal position against a legal opponent, every allowed referee
answer in a winning system must prescribe a legal move. Otherwise
\(\DC\) would extend the transcript to a loss.

Since \(D\models\ZF+\DC\), \prop{weakdiag} already answers
Taranovsky's consistency question~\cite{Tar} under the large cardinal
hypothesis of \thm{main}. To obtain \thm{companion} we must
locate these instructions in the \emph{canonical} model \(J=N^W\).
Even when the game belongs to \(J\), the inclusion \(J\subseteq D\)
leaves open whether the instructions belong to \(J\).

\section{Identifying the canonical model}\label{fixed}

In \sect{comparison} we proved that every canonical set of ordinals
of \(W\) belongs to the ground \(D\). We begin with the converse.
Fix
\(S\subseteq Y\) in \(D\), where \(Y\) is a nonzero ordinal.
By the Berkeley tower criterion
\cite[Theorems~2.3(2), 2.7 and 2.13]{BIMT}, it suffices to show
that \(j(S)\) is independent of the generic tower embedding \(j\)
at a suitable height in \(W\).

Consider one ordinal below the common value of \(j(Y)\). A function
\(f\) representing it reduces the question of membership in \(j(S)\)
to a decision by the club filter about the test
\[
                           f(a)\in S .
\]
Proposition~\ref{weakdiag} gives a
decision for every test in \(D\), whereas \(f\) belongs to \(W\)
and may lie outside \(D\). We shall find in \(D\) a test that
agrees with this one on a club. The new test may depend on \(S\).
It is enough to recover each membership decision separately,
without recovering \(f\).

In the second step we pass from sets of ordinals to arbitrary
sets by coding the graph of an elementary embedding with a sequence
of ultrafilters.

\subsection{Comparing the membership tests in two restorations}

Return to the two restorations \(L=W=W_G\) and \(R=W_H\) of
\sect{comparison}, choosing \(H\) generic over \(U[G]\).
We will use \(R\) to obtain a name in \(D\) for the second test.
Fix a common cut \(\delta>Y\) and a test function \(f\in L\)
representing \(\alpha\) at \(\delta\) in \(L\). By
\eqref{appearance}, \(f\) occurs at a small stage \(R_b\),
where it has a constant tower value \(\beta\) by \lem{twosides}.
We need no equality between \(\alpha\) and \(\beta\).
By \lem{cap} choose \(g\in R\) representing \(\beta\).
It retains this value in \(R_b\), so the seed test gives
\(f\equiv_{\GH}g\) in \(R_b\).

Put
\[
       I=\xi_f\cup\xi_g,\qquad \mathcal I=\ct I .
\]
There is a club \(C\subseteq\mathcal I\) in \(R_b\) on which
\(f(a\cap\xi_f)=g(a\cap\xi_g)\). By \eqref{unionmodel} we can
choose \(c\) large enough that \(g\in D[H_c]\) and
\(C\in L[H_c]\). All these models agree on countable lists of
elements of \(\mathcal I\), so \(C\) is still a club witnessing
the agreement in \(L[H_c]\). The smallness of \(b\) was needed for
the tower comparison. There is no corresponding restriction on \(c\).

Let \(Q=P_c\). We enlarge the support so that a countable subset
can record both points of \(I\) and information about the forcing.
In \(D\) put
\[
    Z=Q\cup I\cup\mathcal I\cup(Q\times\mathcal I),
                   \qquad \mathcal Z=\ct Z.
\]
The two tests on \(\mathcal Z\) are
\[
  A=\{z\in\mathcal Z:f(z\cap\xi_f)\in S\}\in L,\qquad
  B=\{z\in\mathcal Z:g(z\cap\xi_g)\in S\}\in D[H_c].
\]
Choose \(Q\)-names \(\dot B\in D\) for \(B\) and \(\dot C\in L\)
for \(C\). A condition \(q\in H_c\) forces over \(L\) that
\(\dot C\) is a club on \(\mathcal I\) and that, for every \(z\),
\begin{equation}\label{promise}
       z\in\ck{\mathcal Z},\quad z\cap\ck I\in\dot C
               \quad\Longrightarrow\quad
          (z\in\ck A\ \longleftrightarrow\ z\in\dot B).
\end{equation}
Indeed these assertions hold in \(L[H_c]\), so the truth lemma
applies. The common countable lists ensure that \(Q\) is countably
closed in \(L\) and adds no countable subsets of \(I\). Notice
the asymmetry. The name for \(B\) belongs to \(D\), while the name
for the club witnessing agreement need only belong to \(L\).

\subsection{Recovering a test in the ground}

\begin{lemma}\label{local}
There is a \(T\subseteq \mathcal Z\) in \(D\) such that \(T\) and \(A\)
agree on a club in \(L\).
\end{lemma}
\begin{proof}
In \(L\) form the table
\[
 E_*=\{(r,b)\in Q\times\mathcal I:r\forces_L\ck b\in\dot C\}.
\]
The table may lie outside \(D\), but its trace on each countable
\(z\subseteq Z\) belongs to \(D\). For club-many \(z\), the trace
contains enough entries to force \(z\cap I\) into \(\dot C\).
A definition in \(D\) must work even when we have no way to
identify the true trace there. We therefore quantify over all
tables satisfying a local density condition. A single condition
can meet the requirements of \emph{two} such tables, in particular
those of a candidate and of the true trace.

For \(z\in\mathcal Z\), call \(E'\subseteq Q\times\mathcal I\)
\emph{local at \(z\)} if for each \(a\in z\cap\mathcal I\)
and \(t\in z\cap Q\) with \(t\le q\), there are \(r\in z\cap Q\)
and \(b\in z\cap\mathcal I\) such that
\[
                   r\le t,\qquad a\subseteq b,\qquad (r,b)\in E'.
\]
Say that \(s\le q\) \emph{covers \(E'\) at \(z\)} if for every
\(a\in z\cap\mathcal I\) there is an entry \((r,b)\in E'\) with
\(s\le r\), \(b\in z\cap\mathcal I\) and \(a\subseteq b\).
The condition \(s\) need not belong to \(z\).

In \(D\) define \(z\in T\) to mean that some table \(E'\) local at
\(z\) has the following property.
\begin{equation}\label{positive}
 \text{For every \(s\le q\) covering \(E'\) at \(z\), some \(u\le s\)
             forces over \(D\) that \(\ck z\in\dot B\).}
\end{equation}
Every parameter in this definition belongs to \(D\), including
the individual condition \(q\). The definition makes no reference
to \(E_*\).

\emph{Locality of the true trace.}
In \(L\) take the club of \(z\) satisfying the following closure
requirements. Include \(q,\varnothing\) in \(z\) and require
\(a\subseteq z\) for \(a\in z\cap\mathcal I\). Close \(z\) under
\((a,x)\mapsto a\cup\{x\}\) for \(a\in\mathcal I,\ x\in I\).
Finally require that \(E_*\cap z\) be local at \(z\).
To obtain the last condition, fix \(t\le q\) and
\(a\in\mathcal I\). Since \(t\) forces \(\dot C\) to be
unbounded and \(Q\) adds no countable subsets of \(I\), some
\(r\le t\) forces a ground \(b\supseteq a\) into \(\dot C\).
In \(L\) close under choices of \(r,b,(r,b)\) from \(t,a\).
Together with enumerations of the nonempty countable \(a\)'s,
these requirements use only countably many finitary operations.
For every \(z\) in this club both \(z\) and \(E_*\cap z\) belong
to \(D\), by agreement on countable lists of elements of \(Z\).

For such a \(z\), any \(s\) covering \(E_*\cap z\) forces over
\(L\) that \(z\cap I\in\dot C\). To see this, start with the
empty set and successively include the points of \(z\cap I\).
At each step extend the current set, with the new point added,
to a \(b\in z\cap\mathcal I\) forced by \(s\) to belong to
\(\dot C\). The closure requirements and the covering property
permit each step. All these \(b\)'s lie inside \(z\cap I\).
Their increasing union is \(z\cap I\), as desired by closure
of the forced club. For a finite or empty trace one application
of the covering property to the whole trace suffices.

\emph{Agreement on the club.}
If \(z\in A\), the true trace witnesses \(z\in T\). Indeed for
any \(s\) covering the trace, take an \(L\)-generic filter through
\(s\). This is possible in our countable presentation. The filter
is also generic over \(D\), and by \eqref{promise} the evaluation
of \(\dot B\) contains \(z\). By the truth lemma in the latter
extension and directedness of the filter, some extension of \(s\)
forces this over \(D\), proving \eqref{positive}.

Conversely let \(E'\in D\) witness \(z\in T\). In \(D\) list the
countably many requests \(a\in z\cap\mathcal I\) for each of the
two tables \(E'\) and \(E_*\cap z\). Starting from \(q\), descend
in \(z\cap Q\), using locality to meet each successive request.
Dependent choice suffices. A lower bound in \(Q\) covers both
tables. By \eqref{positive} we can strengthen it to force
\(\ck z\in\dot B\) over \(D\). An \(L\)-generic filter containing
this condition both realizes the decision over \(D\) and puts
\(z\cap I\) in the interpretation of \(\dot C\). Thus
\eqref{promise} gives \(z\in A\).
\end{proof}

\begin{lemma}\label{ordsets}
For every \(\eta<\htop\),
\begin{equation}\label{ordagree}
             C_\eta^W=\pow(\eta)\cap J=\pow(\eta)\cap D .
\end{equation}
\end{lemma}
\begin{proof}
Fix \(S\subseteq\eta\) in \(D\) and take \(Y=\eta+1\), so that
\(Y\) is nonzero even when \(\eta=0\). Fix a common cut \(\delta>Y\).
For any \(\alpha\) below the fixed tower image of \(Y\) in \(W\),
choose \(f\) representing \(\alpha\) by \lem{cap}. Apply
\lem{local} to \(f,S\). By \prop{weakdiag}, either \(T\) or its
complement contains a club in \(W\). Intersect this club with the
club of agreement and project from \(Z\) to \(\xi_f\). The
projection contains a club by \sect{sources}. On it the test
\(f(a)\in S\) has a constant answer.

By the seed test, this answer decides whether \(\alpha\in j(S)\)
for every generic tower embedding \(j\) at \(\delta\) in \(W\).
Each \(\alpha\) has its own test and its own club. Since the image
of \(Y\) is fixed, these decisions determine all of \(j(S)\).
The converse direction of the tower criterion in \(W\)
\cite[Theorems~2.3(2), 2.7 and 2.13]{BIMT} gives \(S\in J\).
Together with \(J\subseteq D\) and the description of \(C_\eta^W\)
in \sect{sources}, this proves \eqref{ordagree}.
\end{proof}

\subsection{Coding an embedding by ultrafilters}

Without choice we cannot simply code an arbitrary set by a set
of ordinals. Instead we adapt the coding argument in the proof of
\cite[Theorem~3.3]{BIMT} to the rank embeddings in our construction.
We need the graph of such an embedding on \(C_\eta^W\). For each
ordinal in the image of \(\eta\), record which sets have images
containing that ordinal. Each record is an ultrafilter. The Berkeley
results on ultrafilters \cite[Propositions~3.1 and 3.2]{BIMT}
allow us to encode the whole sequence of records by a single set
of ordinals.

\begin{lemma}\label{measuregraph}
For \(\eta>0\) write \(C=C_\eta^W\). If \(q\) is as in
\eqref{movement}, with source rank sufficiently high for \(C,\eta\)
and their countable lists, then \(q\res C\in J\).
\end{lemma}
\begin{proof}
By \eqref{ordagree}, \(C\) is a set in \(D\). By the graph
argument of \eqref{movement}, \(q\res C\in D\). For each
\(\xi<q(\eta)\) put
\[
                         u_\xi=\{A\in C:\xi\in q(A)\}.
\]
The sequence \(\seq{u_\xi:\xi<q(\eta)}\) belongs to \(D\).
In \(W\) each \(u_\xi\) is a countably complete ultrafilter on
the algebra of subsets of \(\eta\) belonging to \(J\). Indeed
\(q\) preserves the Boolean operations. Every countable list
of members of \(C\) in \(W\) belongs to \(D\) and hence to \(K\).
Its intersection belongs to \(C\) by \eqref{ordagree}, and \(q\)
carries this intersection to the intersection of the images since
it fixes \(\omega\).

By the Martin--Woodin argument in \cite[Proposition~3.1]{BIMT},
each \(u_\xi\) belongs to \(J\).
By \cite[Proposition~3.2]{BIMT}, \(J\) has an injection of its
set of countably complete ultrafilters on \(\eta\) into some
ordinal \(\alpha\). Use this injection in \(D\) to replace each
\(u_\xi\) by its ordinal index. The resulting sequence is coded
by a subset of an ordinal via the lexicographic wellorder of
\(q(\eta)\times\alpha\). By \eqref{ordagree} the code belongs to
\(J\). In \(J\) decode the sequence and use
\[
                   q(A)=\{\xi<q(\eta):A\in u_\xi\}
                   \qquad(A\in C)
\]
to recover the graph. This argument requires no closure of \(J\)
under sequences of length \(q(\eta)\).
\end{proof}

\begin{proof}[Proof of \thm{companion}]
We show that for \(Y\in J\) every subset \(S\subseteq Y\) in
\(D\) belongs to \(J\). The assertion is immediate for the empty
set. Otherwise choose in \(J\) a surjection
\(v\colon C_\eta^W\to Y\) by \cite[Proposition~2.4 and
Theorem~2.7]{BIMT}, enlarging \(\eta\) if necessary so that
\(\eta>0\). Choose \(q\) as in \lem{measuregraph}, high enough
also for \(v,Y,S\). Since the index \(\kappa\) moves,
\(q(v),q(Y),q(S)\in J\) by \eqref{movement}. The graph
\(q\res C_\eta^W\) belongs to \(J\) by the lemma. We can therefore
form in \(J\) the set
\[
                     \{(v(A),q(v)(q(A))):A\in C_\eta^W\}.
\]
Elementarity gives \(q(v)(q(A))=q(v(A))\), so surjectivity makes
this precisely the graph of \(q\res Y\). Since \(y\in S\) if and
only if \(q(y)\in q(S)\) for \(y\in Y\), its preimage of \(q(S)\)
is \(S\). Thus \(S\in J\).

Now take \(x\in D\) and suppose by rank induction that every
element of \(x\) belongs to \(J\). Then \(x\) is a subset of the
single set \(V_{\rk(x)}^J\), so the assertion just proved gives
\(x\in J\). This proves \(D=J=N^W\).

In particular the referee strategies in \prop{weakdiag} belong to
\(N^W\). The same players win by ordinary strategies in \(W\).
Payoff capture and countable closure in \thm{restore} give the
remaining assertions of \thm{companion}.
\end{proof}

\begin{corollary}[Stabilization at the original height]\label{eventual}
In the original universe the sequence \eqref{sequence} is constant
from \(\kappa^*\) onwards. Its eventual value has height \(\Omega\)
and satisfies
\[
 \stage(M_{\kappa^*})=M_{\kappa^*}=\bigcap_{a<\Omega}M_a .
\]
\end{corollary}
\begin{proof}
The model \(D\) of height \(\htop\) is the countable copy of
\(M_{\kappa^*}\). The equality just proved says \(D=\stage(D)\).
Since \(\stage\) is given by a fixed formula \(\Phi\), this is a
statement about satisfaction in the set structure \(D\). It holds
in \(U\), which contains \(D\). Applying the uncollapsing map
\(\pi\) gives \(M_{\kappa^*}=\stage(M_{\kappa^*})\). Successor
steps preserve this value. At every later limit the intersection
includes the term at \(\kappa^*\) and every other factor contains
it. Thus all later terms, and the full intersection, are equal to
\(M_{\kappa^*}\).
\end{proof}

\begin{corollary}\label{strict}
In the countable presentation, \(\HOD^W\subsetneq N^W\subsetneq W\).
\end{corollary}
\begin{proof}
If \(x\in\HOD^W\) and all its elements belong to \(D\), then
\(x\) is an ordinal-definable subset of \(\cut D{\rk(x)}\).
Capture in \thm{restore} gives \(x\in D\), proving the first
inclusion by rank induction. The binary game of \sect{examples}
in which I must produce a real that is not ordinal definable
has a winning play in \(W\). Its even subsequence belongs to
\(D\) by countable closure and lies outside \(\HOD^W\).
If \(D=W\), choice would turn all the referee strategies into
ordinary winners, contrary to the binary diagonal argument
of \sect{intro}.
\end{proof}

\subsection{The supremum game and measurability in \texorpdfstring{\(\HOD\)}{HOD}}\label{supgame}

One consequence of exterior determinacy needs only \thm{main}.
The supremum game of \sect{examples}, introduced there at
\((2^{\aleph_0})^+\), works at every regular uncountable
cardinal. Taranovsky~\cite{Tar} observed that its outcome yields
a measure in \(\HOD\). It is essential to compute regularity and
the club filter in \(W\) before restricting to \(\HOD^W\).

\begin{corollary}\label{hod}
In \(W\), at every regular uncountable cardinal \(\lambda\), the
restriction to \(\HOD\) of the \(\omega\)-club filter is a normal
\(\lambda\)-complete nonprincipal ultrafilter in \(\HOD\).
\end{corollary}
\begin{proof}
Work in \(W\) and put \(\cofomega=\{\alpha<\lambda:\cf(\alpha)=\omega\}\).
For \(S\subseteq\lambda\) in \(\HOD\), let the players play
ordinals below \(\lambda\), with I winning if the supremum of
the play belongs to \(S\). The payoff is \(\OD\), so \thm{main}
gives an ordinary winning strategy for one side. By regularity the
ordinals below \(\lambda\) closed under the strategy's responses
to finite histories contain a club \(C\). For each
\(\alpha\in C\cap\cofomega\) the opponent can play cofinally in
\(\alpha\), and all the responses stay below \(\alpha\). Thus
\(\alpha\) is the supremum of the play. It follows that \(S\)
or its complement contains \(C\cap\cofomega\).

The family of \(S\in\HOD\cap\pow(\lambda)\) containing such an
intersection is definable from \(\lambda\). Its elements are
hereditarily ordinal definable, so the family itself belongs to
\(\HOD\). The set \(\cofomega\) meets every club, since the supremum of
a strictly increasing sequence of length \(\omega\) in a club
belongs to that club. Hence the filter is proper, and it contains
every strict tail. Given a sequence in
\(\HOD\) of members of the filter, choose witnessing clubs in
\(W\). Intersections of fewer than \(\lambda\) clubs and diagonal
intersections of \(\lambda\) clubs are club
\cite[Chapter~8]{Jech}. The corresponding intersections of the
given sets belong to \(\HOD\), which proves completeness and
normality there. Regularity of \(\lambda\) passes down to \(\HOD\).
\end{proof}

For \(\lambda=\omega_1^W\) the nonzero countable limit ordinals
form a club, and each has cofinality \(\omega\) in \(W\).
Consequently every ordinal-definable subset of \(\omega_1^W\)
contains a club or is disjoint from a club in \(W\).

This case gives a concrete game in which the payoff is ordinal
definable and no winning strategy is. By \cor{hod},
\(\omega_1^W\) is measurable in \(\HOD^W\) and hence inaccessible
there \cite[Lemma~10.4]{Jech}. Thus
\(\alpha=\omega_1^{\HOD^W}<\omega_1^W\). In a binary game let I
win if the even bits code a wellordering of \(\omega\) of order
type \(\alpha\), using a fixed recursive pairing function. Since
\(\alpha\) is countable in \(W\), I can play such a code.
An ordinal-definable winning strategy against constant zero
replies would give a code in \(\HOD^W\). Its order type is
absolute, contradicting the definition of \(\alpha\).

\section{Continuous reducibility on varying alphabets}\label{consequences}

The map in \sect{transfer} changed a game by replacing each letter
independently. A continuous map is more flexible. Each output letter
can depend on a finite initial segment of the input, whose length
may depend on the input itself. Taranovsky~\cite{Tar} proposed
using such maps to compare payoffs even when the alphabets vary.

Two features of the classical Wadge hierarchy survive in this
setting. Any two payoffs are comparable up to complementation, and
there is no infinite strictly descending sequence of degrees.
Nevertheless one elementary binary payoff has a proper class of
degrees below it. In particular no ordinal rank increases under
every strict reduction.

We work with a pair \((V_*,M)\) in any of the following settings.
Under the hypotheses of \thm{external} we may take
\((V,N^V)\). In our construction we may take \((W,D)\) or
\((K,D)\). In each case every \(M\)-game is determined in
\(V_*\), and every countable list in \(V_*\) of elements of
\(M\) belongs to \(M\). For the first setting these assertions
follow from \thm{external} and \cite[Proposition~2.4]{BIMT}.
For the other two use \thm{restore} and \prop{weakdiag}.

Give each alphabet the discrete topology and each space of plays
the product topology. For nonempty \(X,Y\) and payoffs
\(A\subseteq X^\omega,\ B\subseteq Y^\omega\), with all four
sets in \(M\), write
\[
   A\leq_{\rm W}B
   \quad\Longleftrightarrow\quad
   A=F^{-1}(B)\text{ for some continuous }F\colon X^\omega\to Y^\omega
   \text{ in }V_* .
\]
The reduction itself may lie outside \(M\). Mutual reducibility
defines equality of \emph{Wadge degrees}, and \(A<_{\rm W}B\)
means that \(A\leq_{\rm W}B\) but \(B\not\leq_{\rm W}A\).
A degree may have representatives on arbitrarily large alphabets,
as the empty payoff illustrates. A sequence of degrees will
always mean a sequence of representatives \((X_n,A_n)\) in
the indicated universe.

\begin{proposition}\label{wadge}
Either \(A\leq_{\rm W}B\) or \(Y^\omega\setminus B\leq_{\rm W}A\).
In the absence of the first reduction the second can be taken with
output \(n\) depending only on the first \(n\) inputs, starting
at \(n=0\).
\end{proposition}
\begin{proof}
We use Wadge's comparison game
\cite[Exercise~2.3.13]{MartinBook}. Player I produces \(X\)-letters
and II produces \(Y\)-letters, with II allowed to pass. Player II
wins if the sequence of actual \(Y\)-letters is infinite and the
resulting plays \(x,y\) satisfy \(x\in A\) if and only if
\(y\in B\). Tagging the moves and making the first illegal move
lose gives a game in \(M\).

A winning strategy for II defines a continuous reduction because
each output appears after a finite part of the input. Conversely,
given a reduction, II plays the next letter as soon as it is constant
on all completions of the current input, passing otherwise. By
continuity every output letter eventually appears. If no such
reduction exists, determinacy in \(V_*\) gives I a winning strategy.
Play it against an opponent who never passes. Now \(x\in A\)
exactly when \(y\notin B\), and I plays \(x(n)\) before seeing
\(y(n)\). This gives the asserted dependence on the first \(n\)
inputs.
\end{proof}

There is an equivalent version in which II can specify output
coordinates in any order. On each turn II plays an element of
\(\pow(\omega\times Y)\cap M\). The union must be the graph of a
total function \(y\) with \(x\in A\) if and only if \(y\in B\).
Given a continuous map, after \(n\) inputs II can give the finite
set of determined coordinates below \(n\) together with their
values. Conversely a winning strategy gives a continuous map by
reading each coordinate at its first occurrence. In either version
the game belongs to \(M\). Hence in our construction \(K\) and
\(W\) agree on the existence of a continuous reduction by
\prop{weakdiag}, even if they use different graphs.

\begin{proposition}[Local tests]\label{countabletest}
For a game in \(M\), a specified player wins in \(V_*\) if and
only if that player wins in \(M\) on club-many nonempty countable
subalphabets, or equivalently on stationarily many. Likewise
\(A\leq_{\rm W}B\) in \(V_*\) if and only if the corresponding
reduction exists in \(M\) for club-many, or stationarily many,
\(a\in\ct{X\cup Y}\) meeting both alphabets. The restricted
alphabets are \(a\cap X\) and \(a\cap Y\), and the payoffs are
restricted to plays on them. Both club and stationary quantifiers
are taken in \(V_*\).
\end{proposition}
\begin{proof}
An exterior strategy restricts to a strategy on every countable
subalphabet closed under its responses to finite positions. Such
subalphabets contain a club. For the Wadge game we use countably
many finitary operations on \(X\cup Y\), one for each finite
pattern of turns and passes. Restore the tags before applying the
strategy, remove the tag from a response, and impose no requirement
for a pass. This works even if the alphabets overlap. Two constants
ensure that the restriction meets both alphabets.

On a countable subalphabet, the alphabet and the strategy graph
are coded by countable lists of elements of \(M\). They therefore
belong to \(M\), and the two models have the same plays. An
exterior winning strategy thus gives local wins in \(M\) on a
club. If the opponent wins globally, the opponent instead wins
on a club, ruling out even stationarily many local wins for the
specified player. Determinacy in \(V_*\) exhausts the possibilities.

For a continuous reduction the graph on the restricted spaces
may still be uncountable. But the triples \((s,n,y)\) for which
the \(n\)-th output is constantly \(y\) on the cylinder determined
by the finite input \(s\) form a countable table. It belongs to
\(M\) and, by continuity and agreement on plays, recovers the map
there. The same description makes continuity and the reduction
property absolute for a graph in \(M\). Applying the game argument
to the Wadge game proves the second assertion.
\end{proof}

\subsection{Excluding infinite descent by countable restriction}

A proposed descending sequence involves only countably many
comparisons. We can therefore preserve them all on one countable
restriction and carry the resulting data back into \(M\).
This is the step that permits the use of Martin's argument,
based on an idea of Monk
\cite[Exercise~2.3.14 and historical remarks]{MartinBook}.
We use its formulation in terms of a set of binary sequences
whose membership changes under every single bit flip
\cite[pp.~12~ff.]{Lowe}.

\begin{corollary}\label{wf}
There is no infinite strictly descending sequence in \(V_*\) of
these Wadge degrees, even with varying alphabets.
\end{corollary}
\begin{proof}
Suppose \(A_{n+1}<_{\rm W}A_n\) for \(n<\omega\), with \(A_n\)
on \(X_n^\omega\). Take the tagged sum of the \(X_n\). In \(V_*\)
choose a countable subset meeting every summand and closed under
the strategies of II for the forward reductions and of I against
the reverse reductions. Such sets contain a club by the proof of
\prop{countabletest}. On this restriction the payoffs
\(B_n\subseteq Y_n^\omega\) still form a strictly descending
sequence. All the restricted data, including the sequence itself,
belong to \(M\).

Write \(\neg B_n=Y_n^\omega\setminus B_n\). Neither \(B_n\) nor
\(\neg B_n\) reduces to \(B_{n+1}\). In fact, if
\(\neg B_n\leq_{\rm W} B_{n+1}\), composing with the forward
reduction would give \(\neg B_n\leq_{\rm W}B_n\). Complementing
both sides would then give \(B_n\leq_{\rm W}\neg B_n\), and
composition would contradict strictness.

Apply \prop{wadge} to the pairs \((\neg B_n,B_{n+1})\) and
\((B_n,B_{n+1})\), respectively. We obtain maps
\(F_n^0,F_n^1\colon Y_{n+1}^\omega\to Y_n^\omega\) with
\[
 \begin{aligned}
 F_n^0(y)\in B_n&\quad\Longleftrightarrow\quad y\in B_{n+1},\\
 F_n^1(y)\in B_n&\quad\Longleftrightarrow\quad y\notin B_{n+1}.
 \end{aligned}
\]
For both maps the \(k\)-th output uses only the first \(k\) inputs.
Choose the maps in \(V_*\) by their tables of responses to
finite strings. The tables are countable, so their sequence belongs
to \(M\).

The one-turn delay makes an infinite composition possible. For
\(z\in 2^\omega\) solve simultaneously
\[
                     x_n(z)=F_n^{z(n)}(x_{n+1}(z))
                         \qquad(n<\omega).
\]
At coordinate \(k\), for every \(n\) the required entries of
\(x_{n+1}(z)\) have already been defined at coordinates below \(k\).
Thus recursion on \(k\) gives a unique solution in \(M\). Let
\(B=\{z\in 2^\omega:x_0(z)\in B_0\}\in M\). Changing one bit
of \(z\), say at \(n\), leaves \(x_{n+1}(z)\) unchanged and reverses
membership in \(B_n\) at level \(n\). Each preceding equivalence
transmits this reversal, so membership in \(B\) changes.

\Needspace{8\baselineskip}
Finally play nonempty finite binary strings, with I winning if their
concatenation belongs to \(B\). This game belongs to \(M\). Suppose
one player has a winning strategy in \(V_*\). Construct two plays
against it, starting with the same opening if the strategy moves
first. At the opponent's first turn in the first play use the
single bit \(0\), and let \(u\) be the strategy's reply. In the
second play let the opponent start with \(1\cat u\), where \(1\)
denotes the one-bit string. Copy the strategy's reply in the
second play as the opponent's next move in the first, then copy
the reply back, and continue alternately. Both plays follow the
strategy and the concatenations differ in exactly one bit. The
strategy loses one of the two plays. Since the same argument
applies to either player, the game is undetermined, contrary to
determinacy in \(V_*\).
\end{proof}

\subsection{A proper class of degrees below one binary payoff}

For a set with a well-founded ordering one obtains ordinal ranks
by recursion on predecessors. Here the predecessors of a single
degree can already form a proper class. The following example
requires only \(\ZFC\).

\begin{proposition}\label{unranked}
Let \(E\subseteq 2^\omega\) consist of the eventually zero sequences.
For each ordinal \(\alpha\) there is an ordinal-definable payoff
\(A_\alpha\subseteq(\alpha+1)^\omega\), uniformly in \(\alpha\),
such that
\[
             A_\alpha <_{\rm W} A_\beta <_{\rm W} E
                         \qquad(\alpha<\beta).
\]
The strict comparisons persist if either payoff is replaced by
its complement. In each of the settings above, all the displayed
payoffs belong to \(M\).
\end{proposition}
\begin{proof}
Read \(x\in(\alpha+1)^\omega\) from left to right, starting with
the bound \(\alpha\) and lowering it whenever the next letter is
smaller. There are only finitely many drops, since no infinite
sequence of ordinals is strictly decreasing. Put \(x\in A_\alpha\)
if the number of drops is even.

After each letter output the current parity, using \(0\) for even.
This continuously reduces \(A_\alpha\) to \(E\). Reversing the
bits reduces the complement of \(A_\alpha\) to \(E\), or
\(A_\alpha\) to the complement of \(E\). For \(\alpha<\beta\)
replacing every occurrence of \(\alpha\) by \(\beta\) leaves all
drop times unchanged. To reverse the parity instead, output
\(\alpha\) first and then copy the entire input. This adds exactly
one drop. These maps give all required forward reductions.

To prove strictness, measure how long membership can remain
undecided on smaller and smaller closed sets. For a payoff \(A\)
let \(D^0(A)\) be the entire space. In \(D^{\xi+1}(A)\) retain
those points of \(D^\xi(A)\) every neighborhood of which meets
both \(A\) and its complement within \(D^\xi(A)\). Intersect at
limits. These derivatives are unchanged by complementation.
If \(A=F^{-1}(B)\) with \(F\) continuous, induction gives
\[
                  F[D^\xi(A)]\subseteq D^\xi(B)
\]
by taking preimages of neighborhoods at successor stages.

In the present example,
\[
          D^\xi(A_\alpha)=[\xi,\alpha]^\omega\quad(\xi\le\alpha),
                   \qquad D^{\alpha+1}(A_\alpha)=\varnothing .
\]
Indeed, among sequences with all letters at least \(\xi\), a
prefix hitting \(\xi\) settles the parity forever. If \(\xi<\alpha\)
and a prefix avoids \(\xi\), one can either repeat \(\alpha\)
forever or first play \(\xi\) and then repeat \(\alpha\). These
continuations have opposite parities. At \(\xi=\alpha\) only
the constant play remains. This proves the formula. Every derivative
of \(E\) is the whole binary space, since \(E\) and its complement
are both dense. The derivative inclusions now exclude all reverse
reductions, even up to complementation.

Finally the definitions use only ordinals and finite prefixes,
and the models agree on the plays, so the payoffs belong to \(M\).
\end{proof}

No set of payoffs represents all degrees below \(E\). Each
representative can be equivalent to at most one \(A_\alpha\),
so Replacement would bound the ordinals represented. More
directly, any ordinal rank \(r\) increasing under strict reduction
would satisfy \(r(A_\alpha)\ge\alpha\) by induction and
\(r(A_\alpha)<r(E)\) for every \(\alpha\). Taking \(\alpha=r(E)\)
is impossible. The countable restriction in \cor{wf} preserves
all the comparisons in a proposed descending sequence. It need
not preserve a proper class of comparisons.

\section{Homogeneous representations of arbitrary completeness}\label{homog}

We return to \thm{external} in an arbitrary universe of \(\ZFC\)
with a proper class of supercompact cardinals. No restoration of
choice is needed here. The trees of \sect{trees} already give
determinacy. We now extract a representation of each payoff by
measures of arbitrarily high completeness.

The distinction between a tree and its projection matters. We are
free to change the tree as long as it projects to the given payoff.
We follow Woodin's reflection argument
\cite[proof of Theorem~3.1]{Steel} and give the construction for
arbitrary alphabets. This avoids an appeal to
\cite[Remark~3.3]{Steel} for a prescribed tree. In particular,
no step will require a measure concentrating on an empty section.

\subsection{Representing a set of plays by measures}

We use the conventions of \cite[Definitions~1.1--1.4 and
1.8--1.9]{Steel}. A measure of dimension \(n\) on a support \(Z\)
is a countably complete ultrafilter on \(Z^n\), with the dimension
recorded. Its projection to dimension \(m\le n\) is the pushforward
under restriction to the first \(m\) coordinates. A \emph{tower}
\(\seq{\mu_n:n<\omega}\) consists of one measure of each dimension
\(n\), with every later measure projecting to every earlier one.
It is \emph{well-founded} if for every sequence of sets
\(B_n\in\mu_n\) some \(v\in Z^\omega\) satisfies \(v\res n\in B_n\)
for all \(n\). This is countable completeness of the tower.

A \emph{homogeneity system} on \(Y\) assigns to each finite input
\(s\in Y^{<\omega}\) a measure \(\mu_s\) of dimension \(\abs s\)
projecting to the measure at each prefix. An infinite input \(x\)
therefore determines a tower. The system represents the set of
inputs for which this tower is well-founded.

A tree \(T\) on \(Y\times Z\) is \emph{homogeneous} if a
homogeneity system represents \(\pr[T]\) and, for every finite
input \(s\), the section \(T_s=\{t:(s,t)\in T\}\) belongs to
\(\mu_s\) \cite[definition after Proposition~1.5]{Steel}.

A \emph{weak homogeneity system}, in the sense of Kechris and
Martin \cite[Definitions~1.8--1.9]{Steel}, allows a choice of
tower along a given input. The assignment \(s\mapsto\mu_s\) must
be injective, the dimension of \(\mu_s\) is at most \(\abs s\),
and every proper projection of \(\mu_s\) must occur at a prefix of
\(s\). The represented set \(W_{\bar\mu}\) consists of those \(x\)
for which one can select a well-founded tower from the labels
\(\mu_{x\res k}\). Completeness of either kind of system refers
to its individual measures. A set is \(\chi\)-homogeneous if a
homogeneity system of \(\chi\)-complete measures represents it.

\begin{theorem}\label{high}
Assume \(\ZFC\) and a proper class of supercompacts. For any nonempty
set \(Y\), if \(A\subseteq Y^\omega\) has absolute complements at
every set forcing bound, then \(A\) is \(\chi\)-homogeneous for
every infinite cardinal \(\chi\) and has homogeneous tree
representations of arbitrarily high completeness.
\end{theorem}

We will first construct a weak system. A game allows us to list
enough measures along each play to represent membership by the
\emph{existence} of a suitable tower. Applying this construction
to the complement of \(A\) gives a weak system whose
Martin--Solovay tree projects to \(A\)
\cite[Definition~1.18 and Lemma~1.19]{Steel}. The Martin--Steel
theorem \cite[Theorem~2.1]{Steel} will then give homogeneity.

Identify \(Y\) with an ordinal and fix \(\chi\). Choose a Woodin
cardinal \(\nu>\max\{\chi,Y,\omega_1\}\) and a Woodin limit of
Woodin cardinals \(\rho>\nu\). To see that a higher supercompact
suffices for \(\rho\), recall that every supercompact is Woodin
\cite[p.~384]{Jech}. Take a supercompactness embedding at \(\rho\)
whose target is closed sufficiently far to agree about the
Woodinness of \(\rho\). For every \(\beta<\rho\), in the target
\(\rho\) is a Woodin cardinal between the images of \(\beta\)
and \(\rho\). Elementarity therefore gives a Woodin cardinal between
\(\beta\) and \(\rho\) in the ground.

\subsection{A common bound on the measures}

Take absolute complements \(T,U\) for \(A\) at \(\rho\), with
ordinal witness alphabets. We shall use complementarity only for
the trivial forcing and the collapses \(\scol\alpha\) for
\(\alpha<\rho\). For these forcings we can replace \(T\) by a tree
on \(Y\times\rho\).

Indeed for each of the indicated forcings, inaccessibility of
\(\rho\) bounds the number of nice names needed for all inputs in
\(Y^\omega\) strictly below \(\rho\). For each name and each
condition forcing that input into \(\pr[T]\), choose a name for
a witnessing branch below the condition. At each coordinate an
antichain deciding the value gives fewer than \(\rho\) possible
witness entries. Over all coordinates, names, conditions and
forcings these use at most \(\rho\) ordinals. Restrict \(T\) to
these ordinals and rename them inside \(\rho\). By the truth
lemma the projection is unchanged under each of the indicated
forcings. Continue to write \(T\) for the resulting tree.

Now \(T\subseteq V_\rho\). By Woodinness choose \(\kappa>\nu\)
reflecting \(T\) in \(\rho\), as in
\cite[proof of Theorem~3.1]{Steel}. For every
\(\kappa<\lambda<\rho\) we use an embedding \(i\colon V\to M'\)
of critical point \(\kappa\) such that
\[
  i(\kappa)>\lambda+\omega,\qquad
  V_{\lambda+\omega}\subseteq M',\qquad
  i(T)\cap V_{\lambda+\omega}=T\cap V_{\lambda+\omega}.
\]
These embeddings come from the set extenders witnessing reflection
at the indicated ranks, so only choices among sets are needed.
For each node \((s,t)\in T\) of length \(n\) with \(t\in\lambda^n\)
define
\begin{equation}
               \Sigma_\lambda(s,t)
                   =\{B\subseteq\kappa^n:t\in i(B)\}.
                   \label{measures}
\end{equation}
Each entry of this table is a \(\kappa\)-complete measure. It
concentrates on \(T_s\cap\kappa^n\), where \(T_s=\{t:(s,t)\in T\}\),
because \(i(s)=s\), \((s,t)\in i(T)\) and \(t\in i(\kappa)^n\).
Restricting the node projects the measure.

Along any ground branch \((x,v)\in[T]\) with \(v\in\lambda^\omega\)
the table gives a well-founded tower. Indeed, given a sequence
of measure-one sets \(B_n\) along the branch, the image sequence
has a simultaneous realization in \(M'\), namely \(v\) itself,
by \eqref{measures} and the rank agreement. Elementarity gives a
realization in the ground.

The point of reflection is that \emph{all} these measures live
on finite powers of the same \(\kappa\), however large \(\lambda\)
may be below \(\rho\). Let \(\Gamma\) be the disjoint union over \(n<\omega\) of the
sets of all \(\kappa\)-complete measures on \(\kappa^n\), recording
dimension. Choose a Woodin cardinal \(\delta\) with
\(\kappa<\delta<\rho\). Then \(\Gamma\in V_\delta\).

\subsection{Listing the measures along a play}

We must assign measures to finite inputs before a branch witnessing
membership is known. To do this, let I produce \(x\in Y^\omega\)
one letter at a time. After each letter II lists one member of
\(\Gamma\), producing a sequence \(l\). Player II wins if either
of the following holds.
\begin{enumerate}
\item \(x\in\pr[U]\).
\item For some \(\kappa<\lambda<\rho\) and \(v\in\lambda^\omega\),
\((x,v)\in[T]\) and every
\(\Sigma_\lambda(x\res n,v\res n)\) occurs on \(l\).
\end{enumerate}
This payoff for II is the projection of a ground tree \(R\).
A witness first specifies the alternative. In the first case it
gives a branch witness for \(U\). In the second it gives \(\lambda\),
the successive entries of \(v\) and, for each \(n\), an integer
specifying where the required measure occurs. Each requirement can
be tested on finite strings as soon as all the relevant entries
are present. Use a tagged union of the two move alphabets and
require legal moves in both alternatives. Also include the open
case in which I makes the first illegal move, with its stage
specified by the witness. The visible alphabet belongs to
\(V_\delta\). The witness alphabet can be renamed by an ordinal.

After \(\scol\delta\), player II can simply enumerate all ground
members of \(\Gamma\). If \(x\notin\pr[U]\), complementarity gives
a branch witness in the renamed \(T\). The entries of that witness
are bounded below \(\rho\), since the forcing has size less than
the regular cardinal \(\rho\). Hence the second alternative holds.
Even for a new branch the test consults ground tables only at
finite strings. The ground measures need never decide new subsets.

By Neeman's projection theorem \cite[Corollary~6.7]{Neeman}, either
II can force entry into \(\pr[R]\) in the ground or I can avoid
the projection after the collapse. The enumeration strategy excludes
the second possibility. Fix a ground winning strategy for II.
For each nonempty finite input \(s\), following the strategy from
the start determines the measure \(l_s\) it lists after \(s\).

For \(x\in A\), the first alternative of the payoff is impossible
in the ground. The list along \(x\) must therefore contain every
level of a well-founded tower from one table along a ground branch.
Conversely, a well-founded tower concentrating at each level \(n\)
on \(T_{x\res n}\cap\kappa^n\) gives a branch through \(T\) by
simultaneous realization.

\subsection{Encoding the lists by a weak homogeneity system}

The lists may contain repetitions and may present projections in
the wrong order. To obtain a weak system we must assign distinct
labels to distinct inputs and ensure that all proper projections
occur at earlier prefixes. We do this by recording the prefixes
inside the support
\[
                  Z=\{0,1\}\times Y^{<\omega}\times\kappa .
\]
Tag \(0\) marks an ordinary coordinate and tag \(1\) a dummy.
The empty string receives the unique measure of dimension zero.

On the positive integers schedule all finite tasks
\[
                   (n,k,m_1,\ldots,m_{n-1}),\qquad n\ge1,
\]
each unboundedly often. The intended label has dimension \(n\).
It uses the measure listed at input length \(k\), and its proper
positive-dimensional projections should occur at the specified
lengths \(m_i\).

For \(s\) of length \(m>0\) read the task scheduled at \(m\).
Require \(n\le m,\ 1\le k\le m\) and
\(0<m_1<\cdots<m_{n-1}<m\), omitting the last requirement for \(n=1\).
Set \(m_n=m\). Require that \(l_{s\res k}\) have dimension \(n\)
and concentrate on \(T_{s\res n}\cap\kappa^n\). Push it forward
under the map
\[
 (a_1,\ldots,a_n)\longmapsto
      \bigl((0,s\res m_i,a_i):1\le i\le n\bigr).
\]
Check that its projection to each dimension \(1\le i<n\) equals
the label already assigned to \(s\res m_i\). If every test succeeds,
use this pushforward as \(\mu_s\). On any failure use the
dimension-one principal measure on the tuple with entry \((1,s,0)\).

The last coordinate of each positive-dimensional label records the
entire \(s\) almost surely, so the assignment is injective. All
projections occur at prefixes, and the measures retain
\(\kappa\)-completeness. No higher-dimensional label projects to a
dummy, since all its coordinates have tag \(0\).

For \(x\in A\) choose a tower from the list along \(x\) as above.
Suppose we have found its first \(n-1\) positive-dimensional tagged
levels at lengths \(m_i\). Take an occurrence \(k\) of its next
measure, then a sufficiently late occurrence of the task with
these indices. The projection tests succeed by coherence of the
chosen tower. This constructs a tagged tower at all dimensions.
It is well-founded, since we can pull back its large sets, take a
simultaneous realization and attach the prescribed tags.
Conversely, a well-founded tower selected along \(x\) contains
no dummies. At level \(n\) almost every tuple has its ordinal
coordinates in \(T_{x\res n}\). A simultaneous realization gives
a branch through \(T\). Thus \(W_{\bar\mu}=A\).

\subsection{The Martin--Solovay tree and the complement}

We give the ground calculation of
\cite[Definition~1.18 and Lemma~1.19]{Steel} in the completeness
range needed here. It explains how the absence of a well-founded
tower is witnessed by a branch of a tree.

Fix an input \(x\), write \(\mu_k=\mu_{x\res k}\), and let \(d_k\)
be its dimension. When \(\mu_k\) projects to \(\mu_e\), let
\(\pi_{e,k}\) be the map between the well-founded ultrapowers
induced by precomposing functions with restriction to \(d_e\)
coordinates. For \(\theta\ge\abs Z^+\), a branch in the
Martin--Solovay tree above \(x\) is a sequence of ordinals
satisfying
\begin{equation}
 \alpha_0<\theta,\qquad
 \alpha_k<\pi_{e,k}(\alpha_e)\quad
    (e<k,\ \mu_k\text{ projects to }\mu_e).
 \label{msinequality}
\end{equation}
Each test uses only a finite prefix. Projection to dimension zero
bounds every later ordinal by the corresponding ultrapower image
of \(\theta\), so a set of witness ordinals suffices.

Such a branch precludes a well-founded tower along \(x\). The
indices of any tower occur in increasing order by injectivity
and the prefix projection rule. Represent the ordinals at these
indices by ordinal-valued functions modulo the corresponding
measures. For each pair of consecutive tower levels, the inequality
in \eqref{msinequality} holds on a measure-one set of tuples at
the higher level. A simultaneous realization would therefore give
an infinite strictly decreasing sequence of ordinals.

Conversely suppose no well-founded tower occurs. For each possible
tower of indices choose a sequence of measure-one sets with no
simultaneous realization. At each index \(k\) intersect all the
requirements so obtained for that index, starting with the full
\(Z^{d_k}\). There are at most \(2^{\aleph_0}\) towers of indices.
Since \(\nu\) is inaccessible and the measures are
\(\nu^+\)-complete, each intersection is large. Refine each one
by pulling back the intersections for all its earlier projections,
of which there are only finitely many. Denote the resulting large
sets by \(B_k\). Whenever \(\mu_k\) projects to \(\mu_e\), every
\(u\in B_k\) satisfies \(u\res d_e\in B_e\), since every projection
of \(\mu_e\) is also a projection of \(\mu_k\).

On pairs \((k,u)\) with \(u\in B_k\), put \((k,u)\) below \((e,v)\)
when \(e<k\), \(\mu_k\) projects to \(\mu_e\), and \(u\res d_e=v\).
An infinite descent would have strictly increasing dimensions.
Inserting the missing projections would give a full tower, and the
union of the tuples would meet every requirement chosen for that
tower, by the refinement. This is impossible. The relation is
therefore well-founded. Let \(f_k(u)\) be the rank of \((k,u)\)
in this relation, and set \(f_k(u)=0\) off \(B_k\). There are
at most \(\abs Z\) pairs since \(Z\) is infinite. Hence the ranks
are below \(\abs Z^+\), and \(\alpha_k=[f_k]_{\mu_k}\) satisfies
\eqref{msinequality} by the rank inequalities on \(B_k\). This
gives the desired branch.

\begin{proof}[Conclusion of the proof of \thm{high}]
Apply the weak system construction to \(Y^\omega\setminus A\),
interchanging the roles of \(T\) and \(U\) from the outset. It
gives a \(\nu^+\)-complete weak system \(\bar\mu\) representing
the complement of \(A\). We have just proved the ground case of
\cite[Lemma~1.19]{Steel}. Thus for sufficiently large \(\theta\)
the Martin--Solovay tree \(\operatorname{ms}(\bar\mu,\theta)\)
projects to \(A\). Since \(\nu\) is Woodin and
\(\abs Y<\nu\), the Martin--Steel theorem
\cite[Theorem~2.1]{Steel} makes this tree \(\chi\)-homogeneous
for sufficiently large \(\theta\), for every \(\chi<\nu\).
Our original choice of \(\chi\) was arbitrary. This proves
\thm{high} and completes the proof of \thm{external}.
\end{proof}

\parthead{VII}{Normal measures in the restored universe}
\section{Antichains at fixed trace and Mitchell rank}\label{outside}

In \sect{fixed} we identified \(D\) with the canonical model
\(N^W\) of the restoration \(W=\bigcup_{j<\htop}D[G_j]\)
from \eqref{defW}. For a cardinal \(\kappa\) of
\(W\), consider the two algebras
\[
                C_\kappa=\pow(\kappa)^D
                     \ \subseteq\ \pow(\kappa)^W .
\]
The first consists of the canonical subsets of \(\kappa\) in
\(W\) \cite[Theorem~2.7]{BIMT}. A normal measure \(U\) on
\(\kappa\) in \(W\) decides membership for every set in the
larger algebra. How far can we recover \(U\) from its decisions
on the smaller one?

Write \(T_U=U\cap C_\kappa\) for this restriction, called the
\emph{trace} of \(U\). Write \(o_W(U)\) for the rank of \(U\)
in the Mitchell order on normal measures on \(\kappa\) in \(W\),
starting at zero. As in \sect{ordinals}, a normal measure
contains all strict tails. A pair \((T,\alpha)\) is
\emph{realized} if some such \(U\) has trace \(T\) and rank
\(\alpha\).

\begin{mainthm}[Normal measures in \(D\) and \(W\)]\label{many}
In the restoration above, let \(\kappa\) be any measurable
cardinal of \(W\).
\begin{enumerate}
\item For every normal measure \(U\) on \(\kappa\) in \(W\),
\(T_U\) belongs to \(D\) and is a normal, nonprincipal,
\(\kappa\)-complete measure there. In \(D\) the Mitchell order
on normal measures on \(\kappa\) is a wellorder.
\item For every realized pair \((T,\alpha)\) the set
\[
 \mathcal F_{T,\alpha}
   =\{U: U\text{ is normal on }\kappa,\ T_U=T,\ o_W(U)=\alpha\}
\]
is a Mitchell antichain of size at least \(2^\kappa\) in \(W\).
No two distinct members admit an internal comparison in \(W\).
\end{enumerate}
Thus \(\UA\) holds in \(D\) and fails in \(W\).
\end{mainthm}

At each measurable \(\kappa\) of \(W\) there is a normal
measure by the normalization argument in the proof of
\thm{bare}(i) \cite[Theorem~10.20]{Jech}. In particular
\(\kappa\) remains measurable in \(D\). Part (ii) gives the
lower bound even after we fix \emph{both} the trace and the
rank of a given measure. We make no claim that its rank in
\(W\) equals the rank of the trace in \(D\), or that every
normal measure in \(D\) occurs as a trace.

The comparison here concerns normal measures on \(\kappa\) in
this particular restoration. Goldberg's multiplicity theorem
\cite[Theorem~2.1]{HODUA} concerns supercompactness measures on
larger supports. The general question relating Mitchell linearity
to failure of the HOD hypothesis \cite[Question~2.2]{HODUA}
remains outside the scope of the argument.

\subsection{Simultaneous tests for definable families}

The reason for the multiplicity is a symmetry of the forcing at
\(\kappa\). It applies even when \(\kappa\) is merely regular
uncountable in \(W\), and it requires no countable completeness.
In this section a \emph{uniform} ultrafilter on \(\kappa\) is an
ultrafilter all of whose members have size \(\kappa\). Equivalently
it contains every strict tail, since every subset of size less
than \(\kappa\) is bounded by regularity.

Given a sequence \(A=\seq{A_i:i<\kappa}\) of subsets of
\(\kappa\), record the answers of \(U\) to the membership tests
\(A_i\in U\) by the set
\[
                   e_A(U)=\{i<\kappa:A_i\in U\}.
\]
We call this set the \emph{pattern} of \(U\) on \(A\).
For the next theorem fix any regular uncountable \(\kappa\) of
\(W\).

\begin{theorem}[Simultaneous patterns]\label{patterns}
There exists one such \(A\) in \(W\) for which
\begin{equation}\label{patternmap}
                   e_A[\mathcal F]=\pow(\kappa)^W
\end{equation}
for every nonempty family \(\mathcal F\) of uniform ultrafilters
on \(\kappa\) definable over \(W\) from finitely many parameters
in \(D\). Each of these surjections has a section in \(W\).
\end{theorem}

The sequence \(A\) depends only on \(\kappa\) and our
presentation of the restoration. In particular we can fix
\(A\) before specifying either the family or the desired
pattern. We will apply the theorem to each
\(\mathcal F_{T,\alpha}\) once we have shown that the trace
belongs to \(D\) and the rank is definable in \(W\).

The definability condition is on the family. Indeed, if even
one uniform ultrafilter were definable from such parameters,
its singleton would contradict \eqref{patternmap}. This excludes
ordinal-definable uniform ultrafilters, since \(D\) contains
every ordinal of \(W\). The condition on families can itself
be expressed in \(W\). Use a formula code and a rank ordinal
as in \sect{intro}, retaining the finite tuple of parameters
from \(D\), whose membership predicate is definable in \(W\).

Hamkins \cite{HamkinsOD} uses the symmetry of a Cohen subset
to rule out ordinal-definable measures. Other forcing arguments
prescribe the number of normal measures or the number of lifts
of a ground measure, as in Friedman and Magidor
\cite[Theorem~1]{FM} and Kaplan \cite[Theorem~0.2]{Kaplan}.
Here the forcing has already been fixed by the construction of
\(W\). We must account for every definable family simultaneously,
even when the prescribed pattern depends on the very generic
subset used to define the tests.

\subsection{The binary factor at a regular cardinal}

We use the presentation of \(W\) from outside, computing the
forcing at each stage in the corresponding prefix extension.
Recall the increasing sequence of levels \(\gamma_b\) from
\sect{iteration}. First we show that \(\kappa\) occurs as one
of these levels. The collapse at this level has a binary factor.
By the end of that collapse every subset of \(\kappa\) in
\(W\) is already present, including each pattern to be realized.

\begin{lemma}\label{strandstage}
Some \(b\) has \(\gamma_b=\kappa\). Put \(a=b+1\) and
\(B=D[G_b]\). There is a factorization
\[
             B\ \subseteq\ M=B[H]\ \subseteq\
             M[x]=D[G_a],\qquad
             \pow(\kappa)^W=\pow(\kappa)^{M[x]},
\]
where \(x\) is a generic branch over \(M\) for the full tree
\(L={}^{<\kappa}2\) ordered by extension, and \(L^B=L^M\).
\end{lemma}
\begin{proof}
Let \(b\) be least with \(\gamma_b\ge\kappa\). Such a \(b\)
exists by strict increase up to the common height. If \(b=0\),
then \(\gamma_0=\omega_1^D=\omega_1^W\) by agreement on
countable lists, so \(\gamma_0=\kappa\). At a successor
\(b=j+1\), the inequality \(\gamma_j<\kappa<\gamma_{j+1}\)
would put column \(\kappa\) in the collapse \eqref{collapse}.
This column covers every ordinal below \(\kappa\). Taking the
least row for each ordinal would inject \(\kappa\) into
\(\gamma_j\) in \(W\), a contradiction.

At a limit \(b\), put \(\sigma=\sup_{j<b}\gamma_j\le\kappa\).
The ordinal \(\kappa\) is already a regular cardinal in \(D[G_b]\),
since any witness to failure would persist in \(W\). If
\(\sigma=\kappa\), rule \eqref{levels} gives \(\gamma_b=\kappa\).
If \(\sigma<\kappa\), even the successor cardinal of
\(\abs{\sigma}\) in this prefix is at most \(\kappa\), so again
\(\gamma_b=\kappa\).

Set \(\delta=\gamma_a>\kappa\). Every subset of \(\kappa\) in
\(W\) belongs to some set stage of the iteration. If that stage
is later than \(a\), apply \cor{dcquot} at \(a\) to its
characteristic function, of length \(\kappa<\delta\). This
proves \(\pow(\kappa)^W=\pow(\kappa)^{D[G_a]}\).

In \(B\), split column \(1\) of \(Q=Q(\kappa,\delta)\) off
from the remaining matrix \(R\). The entries of this column
are in \(V_2=\{\varnothing,\{\varnothing\}\}\), so the column
is a partial binary function on \(\kappa\) of size less than
\(\kappa\). Its domain is bounded by regularity. Filling gaps
with zeros extends it to an initial segment, so \(R\times L\)
is a dense suborder of \(Q\). By \lem{onecc} the full forcing
adds no sequences of ground elements of length below \(\kappa\).
The same holds for its factor \(R\). In particular \(\kappa\)
remains regular and \(L\) is still the full binary tree in
\(M=B[H]\). Factoring the given generic now yields the
asserted branch \(x\) over \(M\).
\end{proof}

In \(B\) fix a bijection \(d\colon\kappa\times\kappa\to\kappa\),
using the product theorem for infinite wellordered cardinals
in \(\ZF\) \cite[Ch.~3]{Jech}. We now fix the tests for
\thm{patterns}. Regard \(x\) as a binary matrix by means of
\(d\) and use the sets of positions occupied by ones in its rows,
\[
               A_i(x)=\{\xi<\kappa:x(d(i,\xi))=1\}.
\]
For fixed \(i\) and \(h<\kappa\), fewer than \(\kappa\) arguments
\(\xi\) have \(d(i,\xi)<h\), since they inject into \(h\).
Thus in \(W\) a bounded change to the branch affects each
\(A_i(x)\) on a set ignored by every uniform ultrafilter.

\subsection{A tree automorphism determined by two names}

Suppose we could replace \(x\) by a generic branch \(x'\) so
that, up to sets of size less than \(\kappa\), each row is
either unchanged or complemented. A uniform ultrafilter \(U'\)
giving pattern \(y'\) on the new tests would then give a
prescribed pattern \(z\) on the old tests precisely if we
complemented the rows where \(y'\) and \(z\) differ.

The difficulty is that \(y'\) may depend on \(x'\). We know
only a name for it, just as we may know only a name for \(z\)
before seeing \(x\). We solve this problem by building the
automorphism one level at a time, reading the two names on
their respective branches. For each row we can afford to wait
until both names decide the relevant bits.

Work in \(M\). Identify subsets of \(\kappa\) with their
characteristic functions and write \(\oplus\) for addition
modulo two. For a tree name \(\dot z\), let \(\dot z_x(i)\)
be the truth value of \(i\in\dot z_x\) on the generic branch
\(x\). At a node \(t\), membership of \(\check i\) in
\(\dot z\) can be forced true, forced false or undecided.
The forcing relation in \(\ZF\)
\cite[Definition~0.13 and Theorems~0.17--0.18]{JacksonForcing}
gives these three possibilities by a test in \(M\). Decisions
persist under extension.

\begin{lemma}\label{branchswap}
For any two names \(\dot z,\dot y\) and stem \(s\in L\) there
is a length-preserving tree automorphism \(\rho\) in \(M\)
fixing \(s\) with the following property. For any generic \(x\)
through \(s\), set \(x'=\rho x\), the union of the images of
its initial segments. For each \(i<\kappa\) there is \(h_i<\kappa\)
such that whenever \(d(i,\xi)\ge h_i\),
\begin{equation}\label{swapformula}
 x'(d(i,\xi))=x(d(i,\xi))\oplus\dot z_x(i)\oplus\dot y_{x'}(i).
\end{equation}
\end{lemma}
\begin{proof}
Map the root to itself. Suppose \(t\) has length \(\nu\) and
we have already defined \(t'=\rho(t)\). Write
\(d^{-1}(\nu)=(i,\xi)\). Interchange the two successors in
mapping them to the successors of \(t'\) if and only if
\(\nu\ge\dom(s)\), the \(\dot z\)-bit at \(t\) and the
\(\dot y\)-bit at \(t'\) are both decided, and their decisions
differ. At limit lengths take the union of the images of the
predecessors.

This recursion fixes the entire level of \(s\) pointwise. The
test for interchanging successors is symmetric under simultaneously
exchanging the nodes and the names. Consequently the recursion
with the names interchanged gives the inverse, by induction on
length. In particular \(x'\) is generic whenever \(x\) is.

Fix \(i\). Along \(x\) some initial segment decides the
\(\dot z\)-bit at \(i\), and along \(x'\) some initial segment
decides the \(\dot y\)-bit at \(i\). Take \(h_i\) above both
lengths and the length of \(s\). The recursion now gives
\eqref{swapformula} at every position \(d(i,\xi)\ge h_i\).
No bound common to all \(i\) is needed.
\end{proof}

For the actual branches the observation about \(d\) gives
fewer than \(\kappa\) exceptions in \(W\) in each row. The last
bit in \eqref{swapformula} is read on the \emph{image} branch
\(x'\). This is precisely the pattern we will obtain for the
new tests when we transfer the existence of a suitable ultrafilter.

\subsection{Extending the symmetry through the iteration}

A tree automorphism in \(M\) gives \(M[x']=M[x]\), but the
ultrafilters in our family may appear much later. We must
therefore show that the change of branch can be made while
preserving a sufficiently large extension in the iteration.
A single good cut will suffice, since its rank is elementary
in \(W\) by \eqref{elementary}.

\begin{lemma}\label{liftbranch}
For a good cut \(\lambda>a\) and any length-preserving tree
automorphism \(\rho\in M\) there is a \(P_\lambda\)-generic
\(G'_\lambda\) over \(D\) with the original \(b\)-prefix and
\(H\), tree branch \(\rho x\), and
\(D[G'_\lambda]=D[G_\lambda]\).
\end{lemma}
\begin{proof}
We construct an isomorphism between dense suborders of
\(P_\lambda\). The automorphism \(\rho\) belongs to \(B[H]\)
and need not be in \(D\). We first represent its action by a
map in \(B\), then by a map in \(D\) for the prefix through
coordinate \(b\). Only after these steps can we extend the map
to later stages by recursion in \(D\).

\phead{The binary factor}
In \(B\) take an \(R\)-name \(\dot\rho\) for \(\rho\), with
the convention that an evaluation which fails to be a
length-preserving automorphism of \(L\) means the identity.
This convention can be included in the forcing formula itself.
On \(R\times L\) define the partial map
\[
         (r,t)\longmapsto(r,u)
          \quad\text{when}\quad r\forces_R\dot\rho(\check t)=\check u .
\]
Its domain is dense, since the value belongs to the fixed
ground tree and can be decided below any condition. Applying
the same argument to the inverse gives dense range. For two
conditions with comparable first coordinates, the stronger
first coordinate forces both evaluations. The map therefore
preserves and reflects order. It fixes the empty matrix.

This gives in \(B\) an isomorphism \(f\) between dense suborders
of \(Q\). Every member of the given generic has a strengthening
in that generic in the domain of \(f\). Evaluating at \(H\)
shows that the resulting generic has the same \(R\)-projection
\(H\) and tree branch \(\rho x\).

\phead{The prefix through coordinate \(b\)}
In \(D\) take a \(P_b\)-name for \(f\). Use the identity on
the entire evaluated \(Q\) as a default whenever the evaluation
fails to be an isomorphism between dense suborders fixing the
empty matrix. This time the density tests are made in the
evaluated order \(Q\). Restrict \(P_a\) on the source side
to conditions whose normalized \(b\)-coordinate is forced
\emph{by the top of \(P_b\)} to lie in the domain of this
map. Use the corresponding range restriction on the target side.

To see density on the source side, start with any condition and
strengthen its prefix to force a particular name to be an extension
of the given \(b\)-coordinate in the domain. Use this new value
when the strengthened prefix belongs to the generic, and the
empty matrix otherwise. Both values belong to the domain in
their respective cases. The normalization by all triples in
\sect{iteration} therefore gives a coordinate satisfying the
requirement at the top. The same argument applies to the range.
This construction uses a witness below a strengthening, avoiding
the maximum principle over the choiceless ground
\cite[Theorem~2]{Miller}.

Keep the prefix fixed, apply the named map to the graph of the
coordinate, and normalize again. The inverse recovers the
original graph by equality forced at the top, hence recovers
its exact normalized code. The requirement at the top is
what makes this last conclusion possible. Comparisons of
coordinates under a stronger prefix are preserved and reflected
by the named isomorphism. We obtain an isomorphism \(F_a\)
in \(D\) between the specified dense suborders of \(P_a\).
By two-step evaluation its action on the given generic is
exactly the change of branch described above.

\phead{Later coordinates}
For \(a\le k\le\lambda\), let \(S_k,T_k\) be the suborders
of \(P_k\) whose \(a\)-prefixes belong respectively to the
domain and range of \(F_a\). They are dense by concatenation
with stronger prefixes. We recursively extend \(F_a\) to
isomorphisms \(F_k\colon S_k\to T_k\) commuting with all
restrictions at and above \(a\).

Given \(F_k\), transport an ordinary \(P_k\)-name \(\tau\)
by the recursion
\[
          \tau^*=\{(\nu^*,F_k(u)):(\nu,p)\in\tau,\
                                      u\in S_k,\ u\le p\}.
\]
If \(g\) is generic, let \(g'\) be the upward closure of
\(F_k[g\cap S_k]\). Density makes \(g'\) generic and the
inverse recovers \(g\). For each \(p\in g\) some strengthening
lies in \(g\cap S_k\), and every \(F_k(u)\in g'\) with
\(u\in S_k\) comes from \(u\in g\). Induction on name rank
therefore gives \(\tau^*_{g'}=\tau_g\). The two extensions
coincide. The forcing theorem now transfers assertions about
names to assertions about their transports at corresponding
dense conditions, since we can test generics through each
condition over the countable transitive ground. By density
this also transfers assertions forced by the top.

To define \(F_{k+1}\), read the normalized triples at \(k\)
as an ordinary name for the graph, each triple naming the
indicated cell and value under its condition. Transport that
name, then test the entries against \emph{all} representatives
in the target name bound of \sect{iteration}. We need no rank
bound on the transported name itself. The graph remains legal
because the two extensions coincide and the levels are fixed
ordinals. Inverse transport recovers the original graph up to
equality forced by the top, hence recovers its normalized code.
In particular an empty coordinate remains empty in both
directions. The extension test for graphs under corresponding
prefixes proves preservation and reflection of order at \(k+1\).

At limits the maps agree on restrictions. Every support bound
above \(a\) is preserved, since the support of the tail is
unchanged, and the prefix already satisfies the earlier bounds.
This defines the maps and their inverses by set recursion in
\(D\). Apply the map at \(\lambda\) to \(G_\lambda\). Commutation
with restrictions gives the stated prefixes, and inverse
transport gives equality of the extensions.
\end{proof}

\subsection{Realizing a prescribed pattern}

\begin{proof}[Proof of \thm{patterns}]
Fix a nonempty family \(\mathcal F\) as in the theorem. In fact
the proof allows parameters from the intermediate \(M\) of
\lem{strandstage}. Let \(\varphi(U,\vec m)\) define membership
in \(\mathcal F\) over \(W\), with \(\vec m\in M^{<\omega}\).
Fix \(U_0\in\mathcal F\), write \(y=e_{A(x)}(U_0)\), and let
\(z\subseteq\kappa\) in \(W\) be the pattern we wish to realize.
Both \(y\) and \(z\) belong to \(M[x]\) by \lem{strandstage},
even if \(U_0\) does not. Choose tree names \(\dot y,\dot z\)
in \(M\) with these values at \(x\).

Take a good cut \(\lambda>a\) high enough for the parameters,
tests and witness. By \eqref{elementary},
\[
               V_\lambda^{D[G_\lambda]}=V_\lambda^W\prec W .
\]
The assertion we will preserve is that in this rank there exists
a uniform ultrafilter \(U\) on \(\kappa\) satisfying
\(\varphi(U,\vec m)\) and
\[
                    e_{A(x)}(U)=\dot y_x.
\]
The witness \(U_0\) establishes existence. We allow the witness
to change when the branch changes.

\phead{The dependence on the branch}
Express this as a forcing assertion for \(P_\lambda\) using
parameters named at stage \(a\). To keep track of how the
assertion changes, take \(R\)-names in \(B\) for
\(\vec m,d,\dot y\), themselves named over \(D\) by \(P_b\)-names.
Read the branch from the binary factor, construct the tests from
that branch and \(d\), and evaluate the tree name for the pattern
at the same branch. These operations can be performed in the
forcing formula before relativizing the assertion about \(U\)
to the rank. Consequently, if we fix \(G_b,H\) and change
the branch to \(x'\), the parameters \(\vec m\) remain fixed
while the displayed equation becomes
\(e_{A(x')}(U)=\dot y_{x'}\). Knowing only that a \(P_a\)-name
evaluates to \(y\) on the original generic would give no such
control.

By the truth lemma some \(p\in G_\lambda\) forces the assertion.
Already \(p\res a\) forces it in \(P_\lambda\). Otherwise a
condition below this prefix would force the negation. By
\lem{homogeneous} an automorphism fixing the prefix forcing
would send \(p\) to a condition compatible with that one, while
leaving the prefix parameters unchanged.

\phead{The change of branch}
In the actual \(b\)-extension consider the matrix named by
\(p(b)\). Its binary part has bounded domain, so some initial
segment \(s\) of \(x\) extends it. Apply \lem{branchswap} to
\(s,\dot z,\dot y\), then \lem{liftbranch} to the resulting
automorphism \(\rho\). The generic \(G'_\lambda\) contains
\(p\res a\), since it has the same \(G_b,H\) and \(x'=\rho x\)
still extends \(s\). Thus the assertion holds with the changed
branch in \(V_\lambda^{D[G'_\lambda]}\). This is the very rank
\(V_\lambda^{D[G_\lambda]}\) we started with. By its elementarity
in \(W\), some \(U'\in\mathcal F\) satisfies
\(e_{A(x')}(U')=\dot y_{x'}\) in \(W\).

It remains to evaluate \(U'\) on the \emph{original} tests.
For each \(i\), equation~\eqref{swapformula} says that \(A_i(x')\)
agrees with \(A_i(x)\) if \(z(i)=\dot y_{x'}(i)\), and with its
complement otherwise, in each case up to a set of size less
than \(\kappa\) in \(W\). Uniformity of \(U'\) makes these
exceptions immaterial. Hence
\[
 \begin{aligned}
 e_{A(x)}(U')(i)
    &= e_{A(x')}(U')(i)\oplus z(i)\oplus\dot y_{x'}(i)\\
    &= \dot y_{x'}(i)\oplus z(i)\oplus\dot y_{x'}(i)=z(i).
 \end{aligned}
\]
This proves \eqref{patternmap}. Choice in \(W\) gives a section
for each family.
\end{proof}

Even a partial prescription may leave many possibilities.
Partition the indices into two blocks of size \(\kappa\) and
prescribe all the answers on the first block. Varying the
answers on the second block gives at least \(2^\kappa\) members
of \(\mathcal F\) satisfying the prescription. This also explains
the restriction on defining parameters. Allowing \(A\) itself
as a parameter would let us define a nonempty subfamily by
fixing the answer at a single index, contrary to
\eqref{patternmap} for that subfamily.

\subsection{From uniform ultrafilters to normal measures}

We now apply the symmetry argument with both trace and rank
fixed. Two facts about the Mitchell relation are needed. First,
in \(W\) the rank is definable from the measure and its support,
so we can impose the rank constraint without using the measure
as a parameter. Second, a pair of distinct normal measures that
admits an internal comparison must be ordered by the Mitchell
relation. We prove the latter implication in \(\ZF\), since the
determinacy assumption used for the wellorder in \(D\) is
unavailable in \(W\).

\begin{lemma}\label{ranktest}
In \(\ZFC\) the Mitchell rank on normal measures on a fixed
cardinal \(\kappa\) is defined by a first-order set recursion.
\end{lemma}
\begin{proof}
Use Goldberg's characterization by reductions
\cite[Proposition~3.13]{Gold}. For normal measures \(U,V\),
\(U\triangleleft V\) holds if and only if there is a function
\(r\colon\pow(\kappa)\to\pow(\kappa)\) such that
\[
              A\in U\ \Longleftrightarrow\ r(A)\in V,
       \qquad i\in r(A)\text{ depends only on }A\cap i .
\]
Indeed, a function representing the witnessing point gives
such an \(r\) as in the proof of \prop{mitchell}. Conversely put
\(G(i)=\{s\subseteq i:i\in r(s)\}\). The diagonal argument of
\sect{ordinals} shows that every member of \([G]_V\) is a cut
class. The displayed equivalence says that precisely the classes
\(A^\circ\) for \(A\in U\) occur, since \(i\in r(A\cap i)\)
if and only if \(i\in r(A)\). In the transitive collapse,
normality identifies \([\mathrm{id}]_V\) with \(\kappa\) and
\(A^\circ\) with \(A\). This gives the usual Mitchell relation.

This description quantifies only over sets. To see directly
that the relation is well-founded, suppose that
\(U_{n+1}\triangleleft U_n\) for all \(n<\omega\).
Choose witnessing reductions and compose them to obtain
\(r_{nj}\) reducing \(U_j\) to \(U_n\) for each \(j>n\).
The condition on initial segments is preserved by composition.
Define the sets \(A_n\) simultaneously by recursion on
\(i<\kappa\), putting
\[
              i\in A_n\quad\Longleftrightarrow\quad
                          \forall j>n\ (i\notin r_{nj}(A_j)).
\]
The right side depends only on the already constructed
\(A_j\cap i\). Write \(P_n\) for the assertion \(A_n\in U_n\).
Countable completeness and the ultrafilter laws turn the
displayed recursion into
\[
                P_n\quad\Longleftrightarrow\quad
                       \forall j>n\ \neg P_j .
\]
If some \(P_n\) is true, all later assertions are false, so
the equivalence at \(n+1\) makes \(P_{n+1}\) true as well.
If none is true, the equivalence at zero makes \(P_0\) true.
These contradictions prove well-foundedness in \(\ZFC\).
The rank is now given by the set recursion
\(o(V)=\sup\{o(U)+1:U\triangleleft V\}\).
\end{proof}

\begin{lemma}\label{orient}
In \(\ZF\), if two distinct normal measures on \(\kappa\)
admit an internal comparison, one is Mitchell below the other.
\end{lemma}
\begin{proof}
We give the argument for this pair, following
\cite[Lemma~3.5 and Proposition~3.10]{Gold}. By \thm{criterion}
there is a product test with joint law \(H\) and marginals
\(U,V\). The diagonal cannot be large for \(H\), since then
the two marginals would agree. Thus exactly one of the two
strict inequalities between the coordinates holds almost
everywhere. Interchanging the coordinates if necessary,
suppose \(i<j\) almost everywhere. For every \(A\subseteq\kappa\)
the column measures \(P_j\) give
\[
      A\in U
       \ \Longleftrightarrow\
      \{(i,j):i\in A,\ i<j\}\in H
       \ \Longleftrightarrow\
      \{j:A\cap j\in P_j\}\in V .
\]
This is precisely the Ketonen test \eqref{kettest}. We use
only the forward construction of a Mitchell witness from that
test in the proof of \prop{mitchell}. The point represented by
\(j\mapsto P_j\cap\pow(j)\) has precisely the cut classes for
\(A\in U\) as members, by normality of \(V\). Hence
\(U\triangleleft V\).
\end{proof}

\begin{proof}[Proof of \thm{many}]
Fix a measurable \(\kappa\) in \(W\) and a normal measure \(U\)
there. We first show that its trace \(T_U\) belongs to \(D\).
Every countable list in \(W\) of members of \(C_\kappa\) belongs
to \(D\) by \thm{companion}, and its intersection is the same
in both models. Thus \(T_U\) is a countably complete ultrafilter
in \(W\) on the algebra \(C_\kappa\). By the Berkeley group's
theorem on ultrafilters on the canonical algebra
\cite[Proposition~3.1]{BIMT}, \(T_U\in N^W=D\).
The required unbounded supercompacts exist in \(W\) by
\thm{main}, since every extendible cardinal is supercompact
\cite[Lemma~27.1]{Bagaria}.

Cardinality and regularity of \(\kappa\) descend to \(D\).
All strict tails still belong to \(T_U\). For any sequence
in \(D\) of members of \(T_U\) of length less than \(\kappa\),
its intersection belongs to \(C_\kappa\) by Separation in \(D\)
and to \(U\) by completeness in \(W\). The same argument works
for the diagonal intersection of an internal sequence of length
\(\kappa\). Thus the trace is a normal nonprincipal
\(\kappa\)-complete measure in \(D\). The only lists of
uncountable length we have used are those in \(D\).
Proposition~\ref{mitchell} applied in \(D\) gives the wellorder.

Now set \(T=T_U\) and \(\alpha=o_W(U)\). The family
\(\mathcal F_{T,\alpha}\) contains \(U\). Its members are
uniform because they contain all strict tails and \(\kappa\)
is regular. By \lem{ranktest} the family is definable in \(W\)
from \(C_\kappa,T,\kappa,\alpha\), all of which belong to \(D\).
Theorem~\ref{patterns} therefore applies. Its single sequence
of tests works for every realized pair, and a section gives an
injection in \(W\) from \(\pow(\kappa)^W\) into this family.
Mitchell rank strictly increases along the Mitchell relation.
Consequently the family is an antichain, and \lem{orient}
rules out internal comparison between any two distinct members.

Finally, the unbounded extendibles in \(W\) ensure that such
pairs exist. For an extendible \(\kappa\), take an extendibility
embedding \(j\) on a sufficiently high rank and put
\[
                  U=\{A\subseteq\kappa:\kappa\in j(A)\}.
\]
This is the usual derived normal measure
\cite[Chs.~10 and~17]{Jech}. The critical point is \(\kappa\),
so \(j\) fixes the indices of every shorter sequence and
\(\kappa\) belongs to the image of every strict tail. For a
sequence of \(\kappa\) many members of \(U\), the condition that
\(\kappa\) belong to the image of the diagonal intersection
tests exactly the original \(\kappa\) indices and holds at each.
Hence we have a measurable cardinal with a normal witness in
\(W\), and its family supplies a failure of \(\UA\).
In \(D\), \(\UA\) follows from \thm{gameUA}.
\end{proof}

\section{Comparison in the two models}\label{return}

The antichains of \thm{many} might seem to conflict with a
wellordering theorem of the Berkeley Inner Model Theory Group
\cite[Proposition~3.2]{BIMT}. The distinction is in the domain
of the measures. We can see the entire inner wellorder from
\(W\) by restricting attention to the canonical subsets of an
ordinal. On the full power set, many measures have the same
position in that wellorder after restriction.

\begin{theorem}[The canonical wellorder]\label{exteriororder}
Let \(\delta\) be a nonzero ordinal of \(W\) and put
\(C=C_\delta^W=\pow(\delta)^D\). The countably complete
ultrafilters in \(W\) on the algebra \(C\) are precisely the
measures in \(D\) on \(\delta\). For each such pair \(U,V\),
\[
   D\models U\Ket V
     \quad\Longleftrightarrow\quad
   W\models\text{for club-many }s\in\ct C,\ m_U(s)<m_V(s).
\]
In particular, the Berkeley group's wellorder is precisely
the Ketonen order computed in \(D\).
\end{theorem}
\begin{proof}
The Berkeley group's characterization of canonical sets
\cite[Theorem~2.7]{BIMT} gives the equality for \(C\). An internal
measure remains countably complete on \(C\) in \(W\), since
every countable list of its members in \(W\) belongs to \(D\). Conversely any such
exterior ultrafilter on \(C\) belongs to \(D\) by
\cite[Proposition~3.1]{BIMT}, as in \lem{measuregraph}, and its
laws restrict to the internal tests.

For \(X\in D\), both models have the same \(\ct X\) by enumeration.
If \(S\subseteq\ct X\) belongs to \(D\), the union game for \(S\)
belongs to \(D\). Its winning side in \(D\) decides
\(S\in\quasi_X^D\) by \lem{quasi}. This side has an ordinary
winner in \(W\), so by \lem{union} it is exactly the side
containing a club in \(W\). The strict comparison set in the
display is such a test with \(X=C\), since intersections
and minima on the shared countable sets agree. Apply \thm{ket}.
\end{proof}

There is no circularity here. In proving that \(D=N^W\),
\lem{measuregraph} used only that the ultrafilters on the
canonical algebra belong to the smaller model and can be indexed
by ordinals there. Once we know \(D=N^W\), we
can read off the direction of comparison from the union game.

\subsection{Extendible cardinals in the inner model}

The second fact we need concerns the large cardinals themselves.
A bound on how far \(D\) is from \(W\), expressed in terms of
cover and approximation, suffices to transfer extendibility
above that bound.

\begin{corollary}[Transfer of exterior extendibles]\label{innerlarge}
At each extendible \(\nu\) of \(W\) above a smaller extendible
of \(W\), \(D\) has cover and approximation in \(W\) at \(\nu\).
Every \(W\)-extendible strictly above \(\nu\) is extendible
in \(D\). In particular \(D\) has a proper class of extendibles.
\end{corollary}
\begin{proof}
Work in \(W\), which has unbounded extendibles and hence
unbounded supercompacts~\cite[Lemma~27.1]{Bagaria}. Fix an extendible \(\nu\) above a smaller
extendible. In particular \(\nu\) is inaccessible and there is
a smaller supercompact. Theorem~3.7 of \cite{BIMT} gives
\(\nu\)-cover and \(\nu\)-approximation for \(N^W\).
Here smallness in either model means being a surjective image of a
rank below \(\nu\) in that model \cite[Definition~3.4]{BIMT}.
Every small set of members of \(D\) in \(W\) is covered by a
small set in \(D\), and every subset of \(D\) in \(W\) whose
intersections with all such internal small sets belong to \(D\)
itself belongs to \(D\). Apply the Hamkins transfer in
\cite[Theorem~3.9]{BIMT} to this definable inner model.
Every \(W\)-extendible strictly above \(\nu\) is extendible in
\(D\). Given any ordinal of \(D\), choose such a cardinal in
\(W\) above it. The ordinal heights agree.
\end{proof}

\subsection{Proof of the main theorem}

\begin{proof}
Take the restoration \(W\) used in the proof of \thm{companion}.
By \sect{fixed} its ground \(D\) is exactly \(N^W\).
Theorem~\ref{main} and \cor{parameters} give (i) and put all
the indicated payoffs in \(D\). Proposition~\ref{weakdiag} gives the referee winners in
this \(D\), and the agreement on countable lists puts all relevant
plays and transcripts in \(D\). Theorem~\ref{companion} gives
the ordinary winners in \(W\) on the same side.
Corollary~\ref{innerlarge} gives the extendibles in \(D\),
completing (ii).

Apply \thm{gameUA} in \(D\) for (iii) and the uniqueness in
(iv), then \thm{classtower} there for the rest of (iv). All
Hartogs bounds in that recursion are computed in \(D\). The
sequence is unbounded in the common ordinal height. Finally,
\thm{many} applied to the original presentation of \(W\) gives
(v). This last step uses the same forcing presentation throughout.
Theorem~\ref{exteriororder} recognizes the inner order on
\(\pow(\kappa)^D\). Theorem~\ref{many} varies the answers on
\(\pow(\kappa)^W\) while keeping that restriction fixed.
\end{proof}

\Needspace{21\baselineskip}
\subsection{Three comparisons at one measurable cardinal}

We can now answer the questions about a single measure posed
in the introduction. Let \(\kappa\) be measurable in \(W\) and
let \(U\) be a normal measure on \(\kappa\) there. Put
\(T=U\cap\pow(\kappa)^D\) and \(\alpha=o_W(U)\).

\begin{enumerate}
\item In \(D\), \(T\) compares with every measure on
\(\kappa\), by clauses (iii) and (v).
\item In \(D\), let \(\tau\) be \emph{any} cardinal greater than
\(\kappa\), for example \((\kappa^+)^D\). The trace \(T\)
witnesses measurability of \(\kappa\) in \(D\), so
\thm{bare}(i) applies. Intersection with \(\kappa\) projects
\(\quasi_\tau\) to \(\quasi_\kappa\), but the two measures
admit no internal comparison.
\item In \(W\), the measure \(U\) has at least \(2^\kappa\)
distinct companions with trace \(T\) and rank \(\alpha\).
By \thm{many}, no two distinct members of this family,
including \(U\), admit an internal comparison.
\end{enumerate}

Thus one obstruction appears when we pass from ordinals to
their countable subsets. Another appears when we retain the
ordinal and enlarge its algebra of subsets. We used neither an
identification of ranks nor agreement on successor cardinals.

The other comparison theorems also apply in this \(D\).
Since \(D\models\AD\), Martin's measure satisfies the criterion
of \thm{martincrit} and projects to the club measure of \(D\)
by \prop{clubexample}. For the canonical measures,
\thm{twohit} applies to arbitrary sets there, and
\thm{words} places the cutoff for binary words at \(\Theta^D\).

\phead{Extent of the construction}
The extendibles in \(D\) do not supply an application of
\thm{external} with \(D\) as the background, since that theorem
uses choice. The exterior games, complementing trees and high
homogeneity of \thm{external} retain their general background
hypothesis. We have not proved \(\TA\) in \(N^V\) for every
such background.

\parthead{VIII}{Definable games and changes of universe}
\section{What determinacy requires of every ground}\label{vthreeground}

In \(W\) every ordinal-definable payoff on an ordinal belongs to
\(N^W\). Can this persist when the continuum changes? We first
consider forcing that adds a possible play.

Work in an arbitrary universe of \(\ZFC\). Write \(V=U[g]\)
if \(U\) is a transitive inner model of \(\ZFC\) and \(g\) is
generic for a set forcing in \(U\). Such a \(U\) is called a
\emph{ground}. The restriction to set forcing over a model of
choice is important here. Our construction of \(W\) started from
a model without choice and proceeded through the ordinals.

\begin{theorem}[Grounds and countable sequences]\label{vthreeobstruction}
If a ground \(U\) of \(V\) omits even one countable sequence of
ordinals of \(V\), then on every sufficiently large regular cardinal
of \(V\) there is an undetermined game with ordinal-definable
payoff. One formula works at all these cardinals, with one fixed
ordinal parameter besides the alphabet.
\end{theorem}

\begin{proof}
The first difficulty is to describe the game without naming \(U\).
Take a uniform definition \(r\mapsto U_r\) of the grounds of \(V\)
\cite[Theorem~12]{FHR} and choose \(\beta\) large enough that \(U\) occurs for some
\(r\in V_\beta\). Put
\[
             Z_\beta=\bigcap_{r\in V_\beta}U_r .
\]
Usuba's theorem on grounds gives a ground \(B\) contained in every
member of this set-indexed family
\cite[Theorem~1.3 and Fact~2.5]{UsubaGrounds}.
Thus \(B\subseteq Z_\beta\subseteq U\). Only the middle class
will occur in the definition of the payoff.

Fix \(r_*\in(\eta^\omega)^V\setminus U\) and present \(V=B[h]\)
using a poset \(P\in B\). Take any uncountable regular cardinal
\(\kappa\) of \(V\) above \(\eta\) and above the size of \(P\)
in \(B\). It is regular in \(B\) as well. Both players choose
ordinals below \(\kappa\). The first player to violate strict
increase loses. On a legal play, I wins if the entire play has
an infinite subsequence belonging to \(Z_\beta\). This rule uses
only \(\kappa\) and \(\beta\).

For a proposed strategy in \(V\), take a \(B\)-name for it and a
condition in \(h\) forcing that it is a strategy. For each finite
history in \(B\), bound all possible replies below that condition
by taking the supremum of their successors. There are at most
\(\abs P^B\) possibilities, and every finite history of ordinals
is old. In \(B\) take a club \(C\subseteq\kappa\) of limit ordinals
closed under these bounds, including the bound at the empty history.
A reply to a history below \(\gamma\in C\) is below \(\gamma\).

For a strategy of II, let I play an increasing \(\omega\)-sequence
from \(C\) chosen in \(B\). Each reply is below the next prescribed
move. If II plays legally, I's moves witness the payoff.

For a strategy of I, arrange in \(B\) disjoint intervals
\([a_t,b_t)\), one for each \(t\in\eta^{<\omega}\), with both
endpoints in \(C\). Start above the opening bound and place each
level strictly before the next. This uses fewer than \(\kappa\)
club points. At turn \(n\), counting from zero, II plays
\(a_{r_*\res n}\). Every legal answer of I lies in that same
interval. Any infinite subsequence of a legal play therefore visits
intervals whose labels are initial segments of \(r_*\) of unbounded
length. If the subsequence were in \(U\), the table in \(B\) would
recover \(r_*\) in \(U\) by taking their union. Thus there is no
such subsequence in \(U\), hence none in \(Z_\beta\).
\end{proof}

\begin{corollary}\label{vthreeallgrounds}
If ordinal-definable games are determined on an unbounded class
of regular cardinals, every ground contains every countable sequence
of ordinals. So does their intersection, the mantle. In particular
this holds in the \(W\) of \thm{main}.
\end{corollary}
This also explains why starting in \(W\) and adding Cohen reals
cannot produce another example of \thm{main}.

\subsection{Why a fixed set of parameters cannot suffice}

Could one start with a smaller part of the canonical model, allowing
parameters from a fixed set, and restore choice by set forcing?
There is an obstruction even when the smaller model need not have
a definable wellordering.

\begin{theorem}\label{vthreeparameters}
In a transitive universe \(J\) of \(\ZF\), let \(X\) be a nonempty
ordinal-definable set. Let \(I\) consist of the sets hereditarily
definable in \(J\) from ordinals and finite tuples from \(X\), with
different tuples allowed for different constituents. Assume
\(X\in I\) and \(I\) is an inner model of \(\ZF\). Every set-forcing
extension of \(I\) satisfying \(\ZFC\) is a set-forcing extension
of \(\HOD^J\).
\end{theorem}
\begin{proof}
Put \(U=\HOD^J\), \(A=X^{<\omega}\) and let \(V=I[g]\) be such
an extension. We will read all sets of ordinals in \(V\) from a
single generic filter over \(U\).

\phead{Removing a parameter from the forcing}
In \(V\) choose a surjection from an ordinal \(\delta\) onto \(A\).
Take a name and restrict the forcing to a condition in \(g\) forcing
this assertion. The resulting forcing with top and name are in
\(I\), so have a joint definition in \(J\) from ordinals and a tuple
\(a\in A\). Vary this tuple over all \(b\in A\) for which the
definition gives a unique such pair in \(I\), including the
forcing assertion over \(I\) for the same \(\delta\). This test
is definable in \(J\) since \(I\) is definable there.

Take the disjoint sum \(P\) of the resulting forcings, with a new
top. Combine the names into one name \(e\) by tagging conditions
in each component with its index. Both \(P\) and \(e\) are ordinal
definable in \(J\) and belong to \(I\) by hereditary membership.
The original generic on component \(a\) induces a \(P\)-generic
\(k\) over \(I\), since a dense set restricts densely to that
component. Thus \(V=I[k]\) and \(e[k]\) enumerates \(A\).

\phead{A Boolean algebra in \(U\)}
In the regular open algebra of \(P\) computed in \(I\), enumerate
the opens ordinal definable in \(J\) without repetition as
\((D_i:i<\zeta)\) by least definition codes. The enumeration lies
in \(I\). Transfer the Boolean operations to the indices, giving
an algebra \(L\in U\) since the tables are ordinal definable in
\(J\). For any set of indices in \(U\) the join computed in \(I\)
is again ordinal definable in \(J\), hence represented in \(L\).
In particular each maximal antichain in \(U\) has join one in \(I\).
Its opens have dense union, so
\(h=\{i<\zeta:k\cap D_i\ne\varnothing\}\) is generic over \(U\).

\phead{Reading a name}
Let \(S\subseteq\eta\) in \(V\) have a \(P\)-name in \(I\) defined
over \(J\) using ordinals and \(c\in A\). Vary \(c\) as before,
using an empty name when the definition fails to give a unique
name. The resulting family \((\tau_b:b\in A)\) is ordinal
definable in \(J\) and belongs to \(I\). Fix \(i\) with \(e[k](i)=c\).
For \(\xi<\eta\) form in \(I\) the Boolean value
\[
       \bigvee_{b\in A}
         \bigl(\|e(\check i)=\check b\|\wedge
               \|\check\xi\in\tau_b\|\bigr).
\]
It is ordinal definable in \(J\), and its index \(\ell(\xi)\)
defines a function \(\ell\in U\). By the truth lemma,
\(\xi\in S\) exactly when \(\ell(\xi)\in h\).
Thus \(U[h]\subseteq V\) contains every set of ordinals of \(V\).
Both models satisfy choice, so coding transitive closures gives
equality.
\end{proof}

\begin{corollary}\label{vthreebound}
In any model of \(\ZFC+\ODD\), for every ordinal \(\alpha\) some
set is not definable from ordinals and a finite tuple from
\(V_\alpha\).
\end{corollary}
\begin{proof}
Otherwise use \thm{vthreeparameters} with \(J=I\) the entire
universe, \(X=V_{\alpha+1}\) and trivial forcing. Then \(\HOD\)
is a ground and contains all reals by \cor{vthreeallgrounds}.
Its definable wellordering of the reals contradicts \(\ODD\)
by the diagonal argument in \sect{twoworlds}.
\end{proof}

Likewise if \(J\models\AD\) and \(I\) contains every real of \(J\),
no such extension of \(I\) satisfies \(\ODD\). Indeed \(\HOD^J\)
omits a real by determinacy. This applies in particular to the
hereditary model allowing individual sets of reals as parameters,
with \(X=\pow(\mathbb R)^J\), under the hypotheses of
\thm{vthreeparameters}. It leaves open constructions that use the
whole canonical model or proceed through the ordinals.

\subsection{A perfect family below each of many suprema}

The next game tests membership of just the first player's moves.
For a limit ordinal \(\kappa\) of uncountable cofinality, let
\(X\) be a set of strictly increasing \(\omega\)-sequences in
\(\kappa\). Require strict increase throughout the play, with the
first violation losing as before. On a legal play I wins exactly
when the subsequence of I's moves belongs to \(X\). Give
\(\kappa^\omega\) the product of the discrete topologies.

\begin{theorem}\label{vthreeperfect}
Suppose every club in \(\kappa\) contains the range of a member
of \(X\), and this game is determined. On a club of
\(\delta<\kappa\) the following holds whenever \(\cf(\delta)=\omega\).
For each real \(r\in 2^\omega\), the members of \(X\) with supremum
\(\delta\) contain a compact perfect family with pairwise almost
disjoint ranges. Every transitive inner model of \(\ZF\) containing
two distinct members of this family contains \(r\).
\end{theorem}

\begin{proof}
Fix a continuous increasing cofinal \(e:\nu\to\kappa\), where
\(\nu=\cf(\kappa)\). Given a strategy, restrict its opponent's
moves to \(\ran e\). For every finite list of their indices in
\(\nu\), bound the next response by a value of \(e\), generating
the earlier responses by the strategy. Include the opening if
applicable. Take a club of limit indices closed under the resulting
index function. Its image \(C\) is a club in \(\kappa\). For
\(\gamma\in C\), opposing moves in \(\ran e\) below \(\gamma\)
give replies below \(\gamma\). This construction also works when
\(\kappa\) is singular.

For a winning strategy of II, I could play a sequence in \(X\)
whose range lies in \(C\), defeating that strategy. Thus I has
a winning strategy. Form \(C\) for this strategy and take the club
of limit points of \(C\). At any such \(\delta\) of cofinality
\(\omega\), choose \(c_0<c_1<\cdots\) in \(C\) cofinal in
\(\delta\). Assign the intervals \([c_m,c_{m+1})\) consecutively
to the finite binary strings in order of length. Within level \(n\)
use lexicographic order if \(r(n)=1\) and reverse order otherwise.

For \(b\in2^\omega\), on turn \(n\) let II play the left endpoint
assigned to \(b\res n\). The opening is below \(c_0\). The next
move \(s_b(n+1)\) of I lies in the assigned interval, by legality
and closure. Thus I's sequence \(s_b\) is in \(X\) and has supremum
\(\delta\). Distinct branches use disjoint intervals after their
first disagreement. The map \(b\mapsto s_b\) is a continuous
injection from Cantor space, hence its image is compact and perfect.
If \(b\) precedes \(b'\) lexicographically, then eventually
\[
               s_b(n+1)<s_{b'}(n+1) \quad\Longleftrightarrow\quad r(n)=1 .
\]
Both comparison reals and all their finite modifications are in
any inner model containing the two sequences.
\end{proof}

\begin{corollary}\label{vthreeavoid}
Assume \(\ODD\). At every ordinal of uncountable cofinality there
is a club containing no infinite subset belonging to \(\HOD\).
\end{corollary}
\begin{proof}
The diagonal argument of \sect{examples} gives a real outside
\(\HOD\). Apply \thm{vthreeperfect} to the ordinal-definable family
of increasing sequences belonging to \(\HOD\), using this real.
Hence some club contains no such sequence. The first \(\omega\)
points of an infinite subset in \(\HOD\) would give one.
\end{proof}

\subsection{Reflection for integer games}\label{vthreecone}

Every ground of \(W\) contains all its reals, whereas \(\HOD^W\)
omits some. How much determinacy survives in a smaller universe
if we allow a real as a parameter? We first consider integer games
in an arbitrary universe of \(\ZFC\). For a real \(x\), write
\(T_x=\HOD(x)\) for hereditary definability allowing \(x\) as a
fixed parameter, and \(R_x=\mathbb R\cap T_x\). Identify reals with
elements of \(\omega^\omega\). A Turing cone consists of the reals
computing some fixed real. We use an auxiliary game with an extra
coordinate for each player. This method appears in Wilson's
proof of \cite[Lemma~2.10]{Wilson}, which draws on work of Kechris
and Woodin. We return to the comparison with Wilson's result in
\sect{vthreeideals}.

\begin{theorem}\label{vthreereflect}
Assume in \(\ZFC\) that all ordinal-definable integer games are
determined. On one Turing cone of \(x\), every subset of \(R_x\)
definable in the universe from ordinals and the single set \(R_x\)
is a determined integer payoff in \(T_x\). In particular, on that
cone \(T_x\) itself satisfies determinacy for ordinal-definable
integer games.
\end{theorem}
\begin{proof}
If \(R_x=R_y\), then \(x\) and \(y\) are each definable from the
other and ordinals, so \(T_x=T_y\). Thus \(R_x\) determines the
class \(T_x\) by using any generator of \(R_x\).

Consider an ordinal-definable assignment \(x\mapsto A_x\subseteq R_x\)
depending only on \(R_x\). Every \(A_x\) belongs to \(T_x\), since
it is definable from \(x\) and ordinals and its members belong to
\(T_x\). Let each move in an auxiliary game consist of two integers.
The first entries give a play \(z\). The second entries are free.
Code the whole record by a real \(w\) using a fixed recursive coding.
Player I wins if \(z\in A_w\). This is an ordinal-definable integer
game. Let \(p\) code a winning strategy for either side.

For \(x\) computing \(p\), simulate this strategy inside \(T_x\).
Supply the successive digits of \(x\) as the opponent's free entries.
Keep both entries of each reply for the simulation and return the
first entry as the actual move. Every resulting record \(w\) of a
play in \(T_x\) belongs to \(R_x\) and computes \(x\). Consequently
\(R_w=R_x\) and the simulated strategy wins for \(A_x\) in \(T_x\).

Now choose for \(A_x\) the first undetermined payoff in \(T_x\)
among the specified subsets of \(R_x\), using least codes for
definitions over ranks with parameter \(R_x\), and use the empty
set if none exists. This assignment is ordinal-definable and
depends only on \(R_x\). Determinacy on the cone just obtained
rules out every counterexample there. A payoff ordinal-definable in
\(T_x\) is covered by relativizing its rank definition to \(T_x\)
using \(R_x\). The argument depends on coding strategies by reals
and makes no assertion for uncountable sets of moves.
\end{proof}

\subsection{What the games imply about the continuum}\label{vthreelocal}

Here the surrounding universe still satisfies \(\ZFC\).
For a countable sequence \(x\) of ordinals let \(T_x=\HOD(x)\),
using the sequence as one set parameter. Part (ii) below gives a
direct construction on larger alphabets. In \sect{vthreealphabet}
we obtain both equalities and integer determinacy together by
passing to a countable alphabet.

\begin{theorem}[Local cardinal arithmetic]\label{vthreecardinals}
\leavevmode
\begin{enumerate}
\item If all ordinal-definable integer games are determined, then
on a Turing cone of reals \(x\),
\[
                   T_x\models
      2^{\aleph_0}=\aleph_1\quad\text{and}\quad 2^{\aleph_1}=\aleph_2 .
\]
\item Let \(\nu\) be an infinite ordinal. If all ordinal-definable
games on \(\nu\) are determined, then for each \(z\in\nu^\omega\)
there is \(x\in\nu^\omega\) with \(x(2n)=z(n)\) for every \(n\)
such that \(T_x\) satisfies the continuum hypothesis. In particular
at most \(\aleph_1\) reals are definable from \(z\) and ordinals.
\end{enumerate}
\end{theorem}

\begin{proof}
\phead{Counting definitions}
Suppose \(x\in Y\subseteq T_x\) where \(Y\in T_x\) is an infinite
set of sequences closed under interleaving and the two projections.
Write \(\mathcal A_Y\) for the subsets of \(Y\) definable in the
universe from ordinals and \(Y\) as one parameter. This family
belongs to \(T_x\) by the rank definition of ordinal definability
and transitivity. Put \(s=|Y|^{T_x}\). We claim
\[
         T_x\models\quad |\mathcal A_Y|\le s^+
                        \ \Longrightarrow\ 2^s=s^+ .
\]
In \(T_x\) take a bijection \(p\colon Y\to s\).
For any \(b\subseteq s\) in \(T_x\), \(p^{-1}[b]\) has a rank
definition from \(x\) and ordinals in the universe. Replace the
parameter \(x\) in this membership test by a variable \(u\in Y\).
Use the interleaving \(u\oplus v\) to record a positive answer at
\(v\in Y\). The resulting \(A\) belongs to \(\mathcal A_Y\).
Thus in \(T_x\) the map
\[
       A\longmapsto p[\{v\in Y:x\oplus v\in A\}]
\]
maps \(\mathcal A_Y\) onto \(\pow(s)\). Cantor's theorem gives the claim.

To bound \(|\mathcal A_Y|\), put an arrow from \(B\) to \(C\)
if a permitted rule takes each input in \(Y\) to an output in
\(Y\) such that membership of the input in \(B\) agrees with
membership of the output in \(C\), or always has the opposite sign.
When inputs have several presentations require the chosen sign
for every presentation. The rule, sign and \(C\) determine \(B\).
If at most \(s\) rules suffice in \(T_x\) and at least one direction
works for each pair, the bound follows there. Indeed, from
a list of \(s^+\) distinct sets, at most \(s^+\) sets have arrows
to the list. A set outside those and the list would receive \(s^+\)
arrows from distinct sources.

\phead{Two choices of \(Y\) for integer games}
First take \(Y=R_x\) as in \thm{vthreereflect}. Given
\(B,C\in\mathcal A_Y\), let I and II produce respectively
\(u,v\) by alternate moves, with II winning if
\(u\in B\) and \(v\in C\) have the same truth value.
The payoff for I is in \(\mathcal A_Y\). On the cone of
\thm{vthreereflect} the game is determined in \(T_x\).
A strategy for II gives an arrow from \(B\) to \(C\).
A strategy for I gives one from \(C\) to \(B\) with opposite sign.
Strategies are coded by reals, so this gives \(2^s=s^+\)
for \(s\) the continuum of \(T_x\).

Next take \(Y=Y_x\) to be the set of reals Turing reducible to
\(x\), countably infinite in \(T_x\). Permit only strategies coded
by reals in \(Y\), tested against all opponent sequences in \(Y\).
The replies then form a real in \(Y\). If any pair in
\(\mathcal A_Y\) lacks a winning strategy of this kind for either
side, take the pair with least rank definition codes from \(Y\).
Otherwise take two empty sets. Use the comparison game above with
a free integer track for each player, choosing the pair from \(Y_w\)
where \(w\) is the full record. This is an ordinal-definable game.
For \(x\) computing a winning strategy, supply \(x\) on the
opponent's free track as in \thm{vthreereflect}. The simulated
strategy is computable from \(x\). Against any opponent in \(Y_x\)
the record computes \(x\) and is computable from \(x\), so
\(Y_w=Y_x\). Thus the supposedly failing pair has a permitted win.
All pairs compare. This gives \(2^{\aleph_0}=\aleph_1\) in \(T_x\).
Intersect the two cones to obtain (i).

\phead{Strategies on larger alphabets}
A strategy on \(\nu\) need not be coded by a real. We arrange
instead that its replies on a countable alphabet can be computed
from indices for the moves. Put
\[
 e_x(2n)=x(n),\qquad e_x(2n+1)=n,\qquad
 Y_x=\{e_x\circ a:a\colon\omega\to\omega\text{ is total recursive}\}.
\]
Again \(Y_x\) is countably infinite in \(T_x\) and satisfies the
closure conditions. If \(y\in Y_x\), then \(e_y\) has a recursive
translation to indices in \(e_x\), so \(Y_y\subseteq Y_x\).

For \(Y=Y_x\), a rule consists of a \(y\) with \(Y_y=Y\) and
a total recursive program taking finite lists of opponent indices
in \(e_y\) to reply indices in \(e_y\), with the appropriate turn
order. Test it on all recursive opponent index sequences. The
resulting output words belong to \(Y\), and every word in \(Y\)
has such an input presentation. We require the sign test on every
presentation, with no need to identify different indices for the
same letter. These rules form a countable set in \(T_x\), since
each generator \(y\) belongs to \(Y\). The tests use just the
displayed computations and the given sets, hence are absolute
between \(T_x\) and the universe.

Choose the first pair lacking such a win as before, with the same
default. Play the comparison game on \(\nu\) with two free tracks
and use \(Y_w\) for the full record \(w\), obtained by concatenating
the four entries at each round. Pairs of letters can be coded by
letters using a fixed ordinal-definable bijection in \(L\).
Package the components of a winning strategy as one function
\(F\colon\nu^{<\omega}\to\nu\), with a natural number tag for
the requested component and a default on invalid histories.

Given \(z\), we can arrange \(x(2n)=z(n)\) and a recursive
translation of evaluations of \(F\) to indices. Take a recursive
injection \(d\) on finite lists of integers with values larger than
every entry, for example the product of consecutive prime powers
with exponents the entries plus one. Set
\[
 x(2d(i_0,\ldots,i_{k-1})+1)
           =F(e_x(i_0),\ldots,e_x(i_{k-1}))
\]
and fill unused odd places with zeros. This recursion uses only
earlier entries. The output index in \(e_x\) is \(4d+2\).
Now supply \(x\) on the opponent's free track. Simulating all
earlier replies and the next reply on indices gives a permitted
program with generator \(x\). For each recursive opponent input,
\(w\in Y_x\) and \(x\in Y_w\) by projection. Thus \(Y_w=Y_x\).
The chosen pair has a permitted win, so the counting argument
gives the continuum hypothesis in \(T_x\).

Finally \(T_z\subseteq T_x\), and \(\omega_1^{T_x}\le\omega_1\).
The enumeration of the reals of \(T_x\) gives the asserted bound.
\end{proof}

A single \(T_x\) may contain only a small part of the reals.
The theorem leaves open the continuum of the ambient universe.

\subsection{When the set of moves is a parameter}\label{vthreealphabet}

For games on an infinite ordinal \(\nu\) we can recover more than
the cardinal bound in \thm{vthreecardinals}(ii). The idea is to let
the players themselves specify a countable alphabet \(L\). In the
resulting game the payoff may depend on the entire set \(L\).
It matters here that the players need not agree on an enumeration.

Call a property true for \emph{club many} countable \(L\subseteq\nu\)
if it holds for every such \(L\) closed under some fixed countable
list of finitary operations on \(\nu\), including constants.
Write \(\OD(L)\) for definability in the surrounding universe
from ordinals and \(L\) as a single parameter.

\begin{theorem}[Reflection to countable alphabets]\label{vthreeletters}
Let \(\nu\) be an infinite ordinal and suppose all ordinal-definable
games on \(\nu\) are determined. For club many countable
\(L\subseteq\nu\) containing all natural numbers, the following
hold together.
\begin{enumerate}
\item Every \(\OD(L)\) game on \(L\) and every \(\OD(L)\) integer
game is determined in the surrounding universe.
\item On a Turing cone of \(r\), depending on \(L\), the model
\(M_r=\HOD(L,r)\) satisfies
\[
  2^{\aleph_0}=\aleph_1,\qquad 2^{\aleph_1}=\aleph_2,\qquad
  \text{determinacy for ordinal-definable integer games}.
\]
Indeed every subset of \(Z_r=\mathbb R\cap M_r\) definable in the
surrounding universe from \(L,Z_r\) and ordinals is a determined
integer payoff in \(M_r\).
\item For each countable ordinal \(\alpha\in L\),
\(\pow(\alpha)\cap\HOD(L)=\pow(\alpha)\cap\HOD\).
The two models have the same reals.
\end{enumerate}
For every \(z\in\nu^\omega\) there is \(y\in\nu^\omega\) with
\(y(2n)=z(n)\) for every \(n\) such that \(\HOD(y)\) satisfies
all three assertions in the display.
\end{theorem}

\begin{proof}
\phead{Determining the alphabet}
Fix any ordinal-definable assignment \(L\mapsto B_L\subseteq L^\omega\)
on the indicated countable alphabets. On each turn play two letters
below \(\nu\), coded as in \thm{vthreecardinals}. The first letters
give a play \(u\). Take \(L\) to be the union of \(\omega\) with
the set of all letters on \emph{both} coordinates. Player I wins
if \(u\in B_L\). This game is ordinal definable.

Close \(L\) under both outputs of a winning strategy on finite
histories, and include the natural numbers as constants. For any
such \(L\), simulate the strategy in the game on \(L\) by supplying
a fixed enumeration of \(L\) on the opponent's second coordinate.
Use both outputs in continuing the simulation, but play only the
first. Closure keeps the letters in \(L\), and the enumeration
ensures that all of \(L\) appears. Thus one and the same side wins
\(B_L\) throughout a club for this assignment.

Now assign to \(L\) the first undetermined \(\OD(L)\) payoff on
\(L\) in order of least rank definition codes, or the empty set
if there is none. The assignment is ordinal definable, with no
restriction on the ordinal parameters in the codes. Its club
therefore works for \emph{all} the payoffs in (i). For integer games
charge the first noninteger move to its maker. The enumeration used
in the simulation never enters a payoff definition.

\phead{Holding \(L\) fixed}
For (ii), repeat the integer arguments of \thm{vthreereflect}
and \thm{vthreecardinals}(i) with \(L\) as a fixed parameter.
We spell out why the choices in those arguments are still available.
If \(Z_r=Z_s\), each of \(r,s\) is definable from the other,
\(L\) and ordinals. Hence \(L,Z_r\) recover \(M_r\) using any
generator. In the least counterexample argument use definitions
from \(L,Z_r\) and ordinals. The auxiliary game is then \(\OD(L)\).
When \(r\) computes a winning strategy, the record \(w\) of the
simulation in \(M_r\) belongs to \(Z_r\) and computes \(r\).
Thus \(Z_w=Z_r\). This proves the assertion about ambient payoffs,
including those defined by relativizing definitions to \(M_r\).

For the counting argument take first \(Y=Z_r\) and then
\(Y=\{s:s\le_T r\}\). In both cases form \(\mathcal A_Y\) using
definitions from \(L,Y\) and ordinals. This family belongs to
\(M_r\), since \(Y\) is definable from \(L,r\) and every member
of \(Y\) belongs to \(M_r\). In the section map vary only the
real argument of the definition, keeping \(L\) fixed. The first
comparison now uses the reflection just proved. The second uses
the least failing pair defined from \(L,Y\), so its auxiliary game
is again covered by (i). The simulation still gives a strategy
recursive in \(r\), since \(r\) computes the winning strategy
itself. Intersect the finitely many cones by joining their bases.

Given \(z\), choose such an \(L\) containing its range by closing
under the indicated operations. Fix a bijection \(e:\omega\to L\).
Choose \(r\) on the cone also computing the order on \(\omega\)
induced by \(e\) and the sequence of indices \(e^{-1}(z(n))\).
From \(L,r\) one recovers \(e\) by the unique order isomorphism,
then \(z\). Put
\[
       y(2n)=z(n),\qquad y(4n+1)=e(n),\qquad y(4n+3)=r(n).
\]
Conversely \(y\) recovers \(L\) as the range of the middle
sequence and \(r\) by projection. Thus \(\HOD(y)=M_r\).

\phead{Agreement on subsets}
For each ordinal-definable property of \(L\), exactly one of the
property and its negation holds on a club. Apply the first argument
to the assignment of the full or empty payoff according to that
property. Any two such clubs meet, and the existence of a witnessing
list of operations is first order.

Fix a countable ordinal \(\alpha\). At each \(L\) select by least
definition code a subset of \(\alpha\) in \(\HOD(L)\setminus\HOD\),
or the empty set if there is none. For each \(\beta<\alpha\) ask
whether the selected set contains \(\beta\) on a club. The positive
answers form an ordinal-definable subset of \(\alpha\), hence a
member of \(\HOD\). On the intersection of countably many clubs
the selected set is just this subset. Thus there was no counterexample
to select there.

For each countable \(\alpha<\nu\) choose a witnessing list, indexed
separately at each arity. Combine the operations at each index and
arity into one operation by taking \(\alpha\) as an extra input,
with default zero. Closure now gives (iii) for all countable
\(\alpha\in L\) at once. If \(\nu>\omega\) include \(\omega\)
itself as another constant for real agreement. If \(\nu=\omega\)
the only alphabet under consideration is \(\omega\).
\end{proof}

\subsection{A single bound for games on Turing ideals}\label{vthreeideals}

A \emph{Turing ideal} \(I\) is a nonempty set of reals closed downward under
Turing reducibility and under binary join. An integer game is \emph{determined on
\(I\)} if a strategy coded in \(I\) wins against every opponent
sequence in \(I\). Wilson treats countable ideals at an admissible
level of \(L(\mathbb R)\) \cite[Lemma~2.10]{Wilson}. We apply his
argument to all ideals and all ordinal definitions, without using
\(I\) as a payoff parameter.

\begin{theorem}\label{vthreeidealbound}
Assume all ordinal-definable integer games are determined. There is
a real \(t\) such that for every Turing ideal \(I\) containing \(t\),
every ordinal-definable integer game is determined on \(I\), and
\[
       \bigl|\{A\cap I:A\subseteq\mathbb R,\ A\in\OD\}\bigr|
                  \le |I|^+ .
\]
Along every Turing-increasing sequence \(x_0\le_T x_1\le_T\cdots\)
with \(t\le_T x_0\), membership in each ordinal-definable,
Turing-invariant set is eventually constant.
\end{theorem}

\begin{proof}
List the ordinal-definable payoffs \(A_\xi\) by least definition
codes. If no \(t\) works for determinacy, let \(\alpha(t)\) be
the least index of a failure on some ideal containing \(t\).
This is an ordinal-definable function, nondecreasing under Turing
reducibility. Give each player a free integer coordinate as in
\thm{vthreereflect}. Score the ordinary play by \(A_{\alpha(v)}\),
where \(v\) is the join of the two free sequences.

Let \(s\) code a winning strategy and let \(I\) witness failure
at \(\alpha(s)\). Feeding \(s\) on the opponent's free coordinate
gives a strategy recursive in \(s\). Against any opponent in \(I\),
\(s\le_T v\in I\), so \(\alpha(s)\le\alpha(v)\), while \(I\)
witnesses the reverse inequality. This gives the forbidden win.

In any ideal containing the resulting \(t\), compare two
ordinal-definable payoffs by the ordinal-definable game of
\thm{vthreecardinals}. The replies stay in \(I\) by closure.
A winning strategy reduces one trace to the other or its complement.
There are at most \(|I|\) codes, so the same counting argument
gives the bound.

For an invariant set use any \(y\in I\) computing the winning
strategy as the opposing sequence. The play has the same degree as
\(y\), so all such \(y\) have the same verdict. In the union of
the lower cones of the \(x_n\), a winning code is computed by
some \(x_n\) and hence by all later terms. The stage may depend
on the set.
\end{proof}

\subsection{Winning strategies across closed forcing}

We return to changing the continuum in the outer model. With
choice we can fix the referee's answers in \sect{referee} in
advance. This preserves winners. We treat definability in
\sect{vthreecompanion}.

\begin{lemma}\label{vthreeclosed}
Let \(B\) be a transitive model of \(\ZFC\) and let \(C\) be a
set-forcing extension by a countably closed order of \(B\).
For every game of length \(\omega\) in \(B\) on a nonempty set
of \(B\), each player has a winning strategy in \(C\) if and only
if that player has one in \(B\).
\end{lemma}
\begin{proof}
All plays are old, by closure and a wellordering of the set of
moves in \(B\). This preserves any old winning strategy. For the
converse take a name for a winning strategy and a condition forcing
it to win. In \(B\) recursively label the finite histories compatible
with the simulation by conditions. On an opponent's move retain the
condition. At our move choose a strengthening deciding the named
response at that history, play the decided move, and keep the
strengthening. Choice in \(B\) supplies these labels simultaneously.
Along any resulting play in \(B\) a lower bound forces that the
whole play follows the named strategy. Its outcome is already fixed
in \(B\), so the simulated strategy wins.
\end{proof}

\clearpage\section{A companion satisfying the continuum hypothesis}\label{vthreecompanion}

\begin{theorem}[A definable ground and the same games]\label{vthreech}
Let \(B\) be a countable transitive model of \(\ZFC\) with a proper
class of extendible cardinals. There is a set-forcing extension \(C\)
of \(B\) satisfying \(\ZFC\), the continuum hypothesis and the same
large cardinal assertion. The class \(B\) is definable in \(C\) from
ordinals. The two models have the same ordinals, reals and countable
sequences of ordinals, and
\[
                \HOD^B=\HOD^C,\qquad \Nexp^B=\Nexp^C.
\]
For each nonempty \(X\in B\) the two models have the same
ordinal-definable subsets of \(X^\omega\). This also holds on allowing
any one fixed countable sequence of ordinals as an additional parameter
on both sides. Moreover \(\HOD^B(s)=\HOD^C(s)\) for every such
sequence \(s\). For every payoff on \(X\) in \(B\), each player has a
winning strategy in \(B\) if and only if that player has one in \(C\).
\end{theorem}

Countability here ensures the existence of generics. The construction
also gives a forcing prescription over a universe \(B\) with the
indicated large cardinals. It makes no assumption about the size of
the continuum in \(B\).

A homogeneous collapse suffices to make the continuum \(\aleph_1\)
without changing the plays. Homogeneity lets us translate a definition
of a payoff \emph{down} to the ground. To translate definitions up, we
will make the ground itself recognizable in the extension. We do this
by a second homogeneous forcing at an inaccessible cardinal \(\kappa\).
The inclusion relations among the intermediate models generated by
subsets of \(\kappa\) will tell us which subsets of a smaller ordinal
belonged to \(B\).

\subsection{The family to be recovered}

First form \(A=B[h]\) by the forcing of countable partial functions
from \(\omega_1^B\) to \((2^{\aleph_0})^B\), ordered by extension.
Unions give countable closure. Permuting the domain moves the support
of one condition off that of another, so the forcing is weakly
homogeneous. The generic surjection enumerates the old reals in
length \(\omega_1\), and there are no new countable sequences of
ordinals. Thus \(A\) satisfies the continuum hypothesis.

A \emph{ground} of a universe is an inner model of \(\ZFC\) of which
the universe is a set-forcing extension. We include the universe itself.
By Usuba's theorem~\cite{UsubaMantle}, the intersection \(M\) of the
grounds of \(B\), its mantle, is itself a ground. Write \(B=M[k]\)
and \(A=M[l]\), using the two-step iteration for the latter. Choose an
infinite ordinal \(\beta\) large enough that \(k,l\) can each be
coded by a subset of \(\beta\) using enumerations in \(M\). We will
recover the unordered family
\[
                         Z=\pow(\beta)^B .
\]

In \(B\) form a partial order \(I\) with the following three disjoint
sorts of elements. Take a chain of markers \(m_\xi\) in order type
\(\beta+\omega\), and mutually incomparable minimal points \(a_S\),
one for each \(S\in Z\), incomparable with all the markers. For every
\(\xi\in S\) add a maximal point \(e_{S,\xi}\) with strict predecessors
\(a_S\) and \(m_\zeta\) for \(\zeta\leq\xi\). These are all the
comparisons. In any copy the markers are precisely the points admitting
two successive strict upward steps. Their order gives their ordinal
indices. For each minimal nonmarker take the set of largest marker
indices below its various strict successors. This recovers \(S\),
including \(\varnothing\) when there is no successor. Thus a copy
of \(I\) determines \(Z\) without a wellordering of \(Z\).

Choose in \(B\) a strongly inaccessible \(\kappa>\beta+\omega\)
above the sizes of \(I\) and the first forcing. It remains strongly
inaccessible in \(A\) by small forcing. We now work in \(A\) with
the same ordered set \(I\).

\subsection{A forcing whose degrees recover a partial order}

The following construction uses projections as in perfect set forcing
\cite{KanoveiPerfect,DzamonjaPerfect}. We give the argument for the
specific forcing we need. A lower set \(J\) of \(I\) contains
\({\downarrow}i=\{j:j\leq i\}\) whenever it contains \(i\). Write
\(L\) for the lattice of lower sets ordered by inclusion. A filter on
\(L\) contains \(I\), is upward closed and is closed under finite
intersections. We allow the improper filter \(L\).

\Needspace{10\baselineskip}
\begin{lemma}\label{vthreedegrees}
Let \(\kappa\) be strongly inaccessible and \(0<|I|<\kappa\).
There is a forcing \(\tP\) definable from \(\kappa\) and the ordered
set \(I\), closed under descending sequences of length \(<\kappa\),
with each cone isomorphic to \(\tP\). In \(A[G]\), for \(G\) generic
over \(A\), order the subsets of \(\kappa\) by
\[
 x\preceq y \quad\Longleftrightarrow\quad
 x\text{ belongs to every ground of }A[G]\text{ containing }A
 \text{ and }y .
\]
The quotient by mutual comparison is isomorphic to the order of
filters on \(L\) under reverse inclusion. From this quotient one can
define a copy of \(I\).
\end{lemma}

\begin{proof}
\phead{Free levels}
A condition \(p\) describes matrices \(g\colon I\times\kappa\to 2\).
It specifies a club \(D_p\subseteq\kappa\) of free levels. At each such
level all the bits can be chosen independently. At every
\(\alpha\notin D_p\) it specifies for each \(i\in I\) a function
\[
 p_{i,\alpha}\colon 2^{({\downarrow}i)\times(D_p\cap\alpha)}
                  \longrightarrow 2
\]
giving \(g(i,\alpha)\) from the indicated earlier free bits.
Write \([p]\) for the set of ground matrices satisfying the equations,
and \(q\leq p\) for \([q]\subseteq[p]\). This implies
\(D_q\subseteq D_p\), since one can vary a single free bit keeping
its past fixed. The body determines all the equations since every
assignment of free bits extends. Inclusion of bodies can be checked
one level at a time on bounded assignments.

Enumerate \(D_p\) increasingly and continuously in order type
\(\kappa\). Putting a further condition on the free bits in this
enumeration gives the isomorphism onto the cone below \(p\).
Substitute the new equations for any free arguments lost in the
refinement. Substitution only uses earlier arguments, and
\({\downarrow}j\subseteq{\downarrow}i\) for \(j\leq i\).
Conversely, from \(q\leq p\) retain the equations on the levels of
\(D_p\) and reindex. The bits off \(D_p\) were already prescribed by
\(p\), so these operations are inverse. In particular the top decides
every sentence on checked parameters.

A decreasing sequence of length \(<\kappa\) has a lower bound with
free club the intersection of its clubs. At a level lost from the
club take the first equation prescribing that bit and substitute the
previously computed values of any lost arguments. Inductively, the
past so obtained extends to a matrix at every stage. For two stages
prescribing the bit, an extension of this past at the later stage
also satisfies the earlier equation, so the prescriptions agree.
This proof works also at length \(\kappa\) whenever the intersection
contains a club. In particular there are no new bounded assignments.
Fixing the free bits through a given level and keeping the remaining
tail is always possible. Hence the generic gives a matrix \(g\)
satisfying all the conditions in \(G\), with each bounded segment
decided by some member of \(G\).

\phead{Projections}
For a nonempty lower set \(J\) restrict a condition to the coordinates
in \(J\), retaining its club. Its body projects onto the entire
restricted body by free extension of assignments. Use trivial forcing
for \(J=\varnothing\). These are forcing projections with exact
lifting. Given \(r\leq p\res J\) for nonempty \(J\), use \(r\) on
\(J\), fill dropped free bits outside \(J\) with zeros and substitute
into the old equations elsewhere. This gives \(q\leq p\) with
\(q\res J=r\). Also, strengthenings on two lower sets which agree
on their intersection can be realized together below \(p\). With a
common club their equations combine on the union, to which we apply
lifting. A nonempty intersection ensures the clubs agree. For disjoint
sets first shrink both clubs to their intersection, setting discarded
free bits to zero. Denote the projected generic by \(G_J\). Its matrix
is \(g\res(J\times\kappa)\).

\phead{The projections sufficient for a name}
Fix a name \(\dot x\) forced below some condition to be a subset of
\(\kappa\). Strengthen to \(p\) deciding for every \(J\in L\) whether
\(\dot x\) is equal to the evaluation of some ground name in the
\(J\)-forcing, and fixing one such name for each positive answer.
This uses the ground set of nice names for subsets of \(\kappa\),
\(|L|<\kappa\) and closure. Let \(H\) consist of the positive \(J\)'s.

If a condition \(r\leq p\) decides a bit of \(\dot x\) and \(J\in H\),
then \(r\res J\) decides the same bit of the chosen \(J\)-name.
Indeed any contrary decision would lift below \(r\). Conversely, if
below a condition no two opposite decisions on any bit have compatible
\(J\)-projections, a \(J\)-name suffices there. For each bit use the
projections of the positive deciders below that condition as the
conditions putting the bit into the name. Density of decisions and
incompatibility with the opposite sign give the equality.

It follows that \(H\) is a filter. It contains \(I\) and is upward
closed. If \(D,E\in H\), opposite deciders with compatible projections
on \(J=D\cap E\) could first be strengthened to agree on \(J\) by
lifting. The \(D\)-projection of one and the \(E\)-projection of the
other could then be realized together below \(p\), forcing both signs.
Thus \(J\in H\).

We need a stronger separation fact. If \(J\notin H\) and \(r,s\leq p\)
agree on \(J\), some strengthenings of \(r,s\) agree on \(J\) and
decide a bit of \(\dot x\) oppositely. Otherwise no opposite deciders
below \(r\) and \(s\), respectively, could have compatible projections,
by lifting. Then even two deciders \emph{both below \(r\)} with
compatible projections must agree on that bit. Lift a common projected
strengthening below \(s\), decide the bit there and compare separately
with each decider. The name construction above would give a \(J\)-name
below \(r\), contrary to \(p\). For \(J=\varnothing\) we may also
equalize the clubs of the two strengthenings by shrinking.

\phead{Keeping a front}
For \(b\leq p\) and \(c\in D_b\), a front consists of the assignments
\(t\) on the free levels through \(c\), inclusive. Fixing \(t\) gives
a slice \(b_t\). These slices are predense below \(b\). There are
fewer than \(\kappa\) assignments by strong inaccessibility. We will
refine \(b\) while leaving both the club and the equations unchanged
at levels at most \(c\). Such a refinement strengthens each slice.

For two assignments \(t,u\), put
\[
 J(t,u)=\{i\in I:t,u\text{ agree on the free bits through }c
                       \text{ on }{\downarrow}i\}.
\]
This is the largest lower set on which they agree. The two slices
have equal projections there. Suppose \(r\leq b_t\) and \(s\leq b_u\)
have the same club and agree on \(J(t,u)\). We can impose both
strengthenings while keeping the front. Use their common club above
\(c\). At a nonfree level above \(c\), for coordinate \(i\), inspect
the free assignment through \(c\) on \({\downarrow}i\). If it matches
\(t\), use the equation of \(r\), and if it matches \(u\), use that of
\(s\). In the overlap \(i\in J(t,u)\), so the rules agree. Otherwise
use the old equations with earlier values substituted, assigning zero
to dropped free bits. A match at \(i\) is a match at every \(j\leq i\),
so the entire past used by a selected equation is consistent with
the selected slice. This verifies the old equations in all cases.
Omitting one match gives the same construction for a single slice.

First refine successively to decide a prescribed bit on every slice.
Next process each pair \(t,u\) with \(J(t,u)\notin H\). On the current
slices apply the separation fact and impose opposite decisions on
some bit, which may depend on the pair. All earlier decisions persist.
There are fewer than \(\kappa\) operations. The intersection bound at
each limit preserves the front.

\phead{Fusion}
Starting at \(p\), at step \(\alpha<\kappa\) take the free level
\(c_\alpha\) of index \(\alpha\) in the current club, counting from
zero. Apply the front construction there with prescribed bit \(\alpha\).
Take intersection bounds at limits. The levels \(c_\alpha\) increase
continuously. Indeed all free levels through each \(c_\alpha\) are
retained unchanged, and at a limit the supremum of the earlier levels
belongs to every earlier club by closure. Thus the retained levels
form a club, giving a final lower bound \(b^*\). All recorded
decisions still hold on its corresponding slices.

\phead{Reading the degree}
For \(\xi<\kappa\) identify two matrices on \(I\times\xi\) when they
agree on \(J\times\xi\) for some \(J\in H\). This is an equivalence
relation by finite intersection. Form
\[
 z_H(g)=\seq{[g\res(I\times\xi)]_H:\xi<\kappa}.
\]
The use of entire segments matters. For the cofinite filter on an
infinite antichain, agreement off a finite set at each level need not
give agreement off a single finite set through the first \(\omega\)
levels. All possible indexed classes together have size at most
\(\kappa\) in \(A\), so use a ground coding to regard \(z_H(g)\)
as a subset of \(\kappa\).

Below \(b^*\), \(x=\dot x^G\) and \(z_H(g)\) determine each other
from ground tables. At \(\xi=c_\alpha+1\) use the front assignments
consistent with the given class. Any two agree on a member of \(H\)
through \(c_\alpha\), hence their slices have equal projections there.
The corresponding projected name makes their decisions on bit
\(\alpha\) agree. This recovers \(x\). Conversely, given \(x\), retain
at each front all assignments whose recorded decisions, including
the pair decisions, match \(x\). The actual assignment survives,
since the slices below \(b^*\) at this front are predense and
pairwise incompatible. The generic meets exactly the slice given
by the corresponding restriction of \(g\).
Two survivors must agree on a member of \(H\) by pair separation.
Their matrices agree there too by downward dependence. This gives
one class through \(c_\alpha\), and restriction gives all earlier
classes. The conditions \(b^*\) obtainable in this way are dense
below the initial condition. Thus every degree has this form.

\phead{Ordering the degrees}
For every ground filter \(H\) and every \(J\in L\),
\[
                       z_H(g)\in A[G_J]\iff J\in H .
\]
For \(J\in H\) fill the missing coordinates with zeros to read the
classes. Otherwise, at the first free level of any condition take
two assignments agreeing on \(J\) and opposite everywhere else.
The resulting segments are inequivalent, but the slices have equal
\(J\)-projections. No condition can therefore force equality to a
given \(J\)-name.

By the intermediate model theorem and uniform definability of grounds
\cite[Fact~11 and Theorem~12]{FHR}, each \(A[G_J]\) is a ground of
\(A[G]\), and the degree comparison is first order once the class
\(A\) is defined. For two filters \(H,F\), if \(H\supseteq F\), the
\(F\)-classes give the \(H\)-classes by coarsening, so
\(z_H(g)\preceq z_F(g)\). Conversely this inequality gives \(J\in H\)
for every \(J\in F\) by applying the displayed test in \(A[G_J]\).
All filters on \(L\) and even all families of such filters are old by
the size bounds and closure.

Reverse the degree order to get the inclusion lattice of filters.
Its compact elements are exactly the principal filters. A compact
element below the supremum of a nonempty directed family lies below
some member. This holds for principal filters since a directed join
is a union. Conversely every filter is the directed union of the
principal filters generated by its members. Reversing the order on
the compact elements gives \(L\). Its nonzero completely join-irreducible
elements are precisely the principal lower sets, since each lower set
is the union of the principal lower sets of its elements. Their order
recovers \(I\). These are intrinsic operations on the quotient set.
\end{proof}

\subsection{Recovering the ground and comparing definitions}

\begin{proof}[Proof of \thm{vthreech}]
Over \(A\) use \lem{vthreedegrees} with the ordered set \(I\) coding
\(Z\), and put \(C=A[G]\). The second forcing adds no sequences of
ordinals of length \(<\kappa\). In particular \(C\) retains the
continuum hypothesis and \(\pow(\beta)^C=\pow(\beta)^A\).

Both stages preserve all sufficiently high extendibles. Indeed, take
the critical point above the rank of the forcing and lift the ground
rank embeddings with the same generic, since the forcing is fixed
pointwise. To obtain the lift on a prescribed rank, first choose an
inaccessible height above it and take the embedding on a rank high
enough to see the inaccessibility and its image correctly. At those
two inaccessible heights the generic extensions of the ground ranks
are the corresponding ranks of the extensions, by the usual induction
bounding the ranks of names. Restrict the lifted map to the requested
rank. Its graph is in the extension.

Every ground of \(C\) contains \(M\). Indeed, the mantle of \(C\) is
a ground by the same theorem of Usuba. It lies inside \(B\), hence is
a ground of \(B\) by the intermediate model theorem and contains \(M\).
Conversely \(M\) is a ground of \(C\) by composition. It follows that
\[
       A=\bigcap\{T:T\text{ is a ground of } C,\ \pow(\beta)^C\in T\}.
\]
Here and below the intersection denotes a class defined using the
uniform ground parameters. The ground \(A\) occurs on the right.
Every ground there contains the code of \(l\) by transitivity and
can evaluate all the \(M\)-names using \(l\). This defines \(A\)
in \(C\) from \(\beta\). Now \lem{vthreedegrees} recovers a copy of
\(I\) from this class and \(\kappa\). Reading the markers gives the
actual \(Z\). Intersecting all grounds containing \(Z\) as an element
gives \(B\), this time by the code of \(k\). Hence \(B\) is definable
from ordinals in \(C\).

For any nonempty \(X\in B\), a ground wellordering of \(X\) shows
that the plays in \(X^\omega\) are unchanged. Relativizing a definition
to \(B\) transfers it to \(C\). Conversely, fix a formula defining
a payoff in \(C\) from ordinals and, if desired, one countable
ordinal sequence \(s\). Fix an ordinal \(\rho\) above the ranks of all
plays on \(X\). For each \(y\in V_\rho^B\), membership in the uniquely
defined payoff is equivalent to forcing that membership by the top
of the second order on the checked arguments.
This assertion over \(A\) uses the forcing recipe with \(\kappa\)
and the checked ordered set \(I\). Weak homogeneity makes it equivalent
to forcing by the top of the first order over \(B\). There \(I\) is
definable from \(\beta\). Separation over \(V_\rho^B\) recovers the
entire payoff, since all plays are old. This uses only ordinals and
the optional \(s\), even when \(X\) itself is not definable.
The same two decisions apply to membership in a definable
subset of an ordinal. Thus the two universes agree on the
ordinal-definable sets of ordinals, also with \(s\) allowed.
These determine \(\HOD\) and \(\HOD(s)\), respectively. Indeed,
for a hereditarily definable set, order the elements of its
transitive closure with the set adjoined by least definition codes.
The resulting pointed membership relation on an ordinal is definable
with the same parameters, and its collapse is absolute.
Applying \lem{vthreeclosed} twice proves the assertion about
each player's strategies.

Finally both forcings are proper and countably distributive. Apply
\cite[Theorem~2.25]{BIMT} at each step with a supercompact above the
forcing rank and the ordinal bound in question. This gives the same
canonical algebras \(C_\eta\) for every \(\eta\). On old tests the
ambient club predicates also agree. A club witness persists by
agreement on countable lists. A stationary complement stays stationary
by properness, since a countable elementary submodel with trace there
admits a master condition keeping the trace closed under the named
club operations. Induction on the levels of \(L(C_\eta)[F_\eta]\)
now gives equality of the expanded models.
\end{proof}

Consequently, to obtain a pair as in \thm{vthreech} with
\(2^{\aleph_0}=\aleph_2\) on the \(B\) side and determinacy of all
ordinal-definable games on ordinals on both sides, it is necessary
and sufficient to obtain just such a \(B\). The same reduction holds
for the scheme allowing an arbitrary individual countable sequence
of ordinals in each definition, and with any further requirements on
\(B\) alone. The construction preserves indeterminacy as well as
wins on old games.

\subsection{Same reals, different sizes of the continuum}\label{vthreesplit}

It helps to distinguish two applications of the construction.
First, the particular \(W\) built in this paper already satisfies
the continuum hypothesis. Indeed, the first collapse of
\sect{iteration} starts at \(\gamma_0=\omega_1^D\). A column
of \eqref{collapse} whose old rank contains all reals gives an
enumeration covering them in \(\omega_1^D\) rows. Since \(W\)
has the same reals and the same countable ordinal sequences,
this is enough for \(2^{\aleph_0}=\aleph_1\) there.
Applying \thm{vthreech} to \(W\) preserves the games in
\cor{parameters} on ordinal alphabets with a fixed countable
ordinal sequence as parameter. The payoffs still belong to
\(D\), and the ordinary winners are unchanged.

Here is a different application in which the continuum actually
changes. We write \(\Nexp\) for the expanded model, including the
club predicate as in \sect{trees}.

\begin{corollary}\label{vthreepair}
Assume a \VP\ cardinal. There are countable transitive models
\(B\subseteq C\) of \(\ZFC\) with unboundedly many extendibles
in each and with the following properties.
\begin{enumerate}
\item \(B\models 2^{\aleph_0}=\aleph_2\) and
      \(C\models 2^{\aleph_0}=\aleph_1\).
\item They have the same ordinals, reals and countable ordinal
sequences, the same \(\HOD\) and the same expanded canonical model.
\item On each common nonempty set of moves they agree on the
class of ordinal-definable payoffs, also with any one fixed
countable ordinal sequence allowed as a parameter. For each
common payoff they agree on which player wins, if either.
\item On all sufficiently large regular cardinals of \(B\) there
is an ordinal-definable payoff common to both models for which
neither player wins in either model.
\end{enumerate}
\end{corollary}
\begin{proof}
Over the \(W\) just described add \(\aleph_2^W\) Cohen reals by
finite partial functions from \(\omega_2^W\times\omega\) to \(2\),
obtaining \(B\). The countable chain condition preserves cardinals.
In \(W\) we have \((\aleph_2)^{\aleph_0}=\aleph_2\), since each
countable range is bounded and
\((\aleph_1)^{\aleph_0}=\aleph_1\) by the continuum hypothesis.
Counting names made of countably many countable antichains thus
gives the matching upper bound on the continuum. The forcing is
small relative to all sufficiently high extendibles. By
\thm{vthreeobstruction} applied to the ground \(W\) of \(B\),
there are undetermined ordinal-definable games in \(B\) as claimed.
Now apply \thm{vthreech} to \(B\), including its assertion on
indeterminacy.
\end{proof}

The set of reals is unchanged in passing from \(B\) to \(C\).
What changes is the availability of an enumeration of that set by
\(\omega_1\). The first step from \(W\) to \(B\) has a different
effect. It adds plays and destroys \(\ODD\). Returning to the notation
of the opening diagram, put \(J=N^B=N^C\). This model differs from
\(D=N^W\). Every new Cohen real lies in \(J\) by
\cite[Proposition~2.4]{BIMT}, whereas \(D\subseteq W\). The remaining question is whether
a model \(B\) with the larger continuum and \(\ODD\) can be obtained.

\subsection{Keeping every Mitchell order}\label{vthreesmall}

We can also control the effect of the construction on measures.
This matters because the second forcing can be very large relative
to the first measurable cardinal.

\begin{theorem}\label{vthreeorders}
In \thm{vthreech} one can choose \(C\) with exactly the same
measurable cardinals as \(B\). At each such \(\kappa\) the value
of \(2^\kappa\) is unchanged, and extension of normal measures
gives a bijection preserving and reflecting the Mitchell order.
It preserves each rank and each trace on the common canonical
algebra. For each realized trace and rank, the number of normal
measures with those data is unchanged if it is at least \(\kappa\)
in \(B\). In particular, the conclusion of \thm{many} transfers
from \(B\) to \(C\) whenever it holds in \(B\) for \(N^B\).
\end{theorem}

\begin{proof}
\phead{Small forcing}
We give the L\'evy--Solovay argument~\cite{LevySolovay} in the
form needed to compare two measures. Suppose \(M[g]\) is an extension of a \(\ZFC\) universe \(M\)
by a forcing of size \(\theta\) below a strongly inaccessible
\(\kappa\) of \(M\). Use a copy in \(V_\kappa^M\).
Counting names for subsets of smaller ordinals and using the
chain condition shows that \(\kappa\) remains inaccessible.
Names for subsets of \(\kappa\) can be coded by subsets of
\(\theta\times\kappa\), so \(2^\kappa\) is preserved as well.

For a normal measure \(U\) on \(\kappa\) the ultrapower embedding
\(j_U\colon M\to N_U\) lifts by the rule
\(\tau[g]\mapsto j_U(\tau)[g]\) since it fixes the forcing pointwise.
The resulting normal measure \(U^+\) is generated by \(U\).
Indeed for any name for a subset of \(\kappa\), partition
\(\kappa\) by the Boolean values of the membership tests.
There are at most \(2^\theta<\kappa\) cells. One cell belongs
to \(U\) and lies entirely on one side of the interpreted subset.
This also proves uniqueness. The lifted target is exactly the
ultrapower by \(U^+\). Every name in \(N_U\) has the form
\(j_U(f)(\kappa)\) where \(f\) takes name values, after changing
it on a null set. Evaluating these names pointwise in \(M[g]\)
gives a representative for the interpretation of that name.

Conversely, let \(H\) be normal on \(\kappa\) in \(M[g]\).
Using its name in \(M\), group the old subsets of \(\kappa\)
by the Boolean value of membership in \(H\). Choose one old
representative of each value in \(M\). In the extension intersect
the sides of the representatives chosen by \(H\). There are fewer
than \(\kappa\) of them, so the intersection contains a point
\(i<\kappa\). An old set belongs to \(H\) exactly when its
representative contains \(i\). This is a ground test, and the
restriction is normal in \(M\) by testing old sequences.
Thus the indicated correspondence is onto.

For normal \(U,V\) in \(M\), \(N_V\) has all the subsets of
\(\kappa\) in \(M\), by intersecting their images with \(\kappa\).
Likewise \(N_V[g]\) has all such subsets in \(M[g]\).
If \(U\in N_V\), then \(N_V[g]\) forms the same generated
measure \(U^+\). Conversely if \(U^+\in N_V[g]\), apply the
restriction argument inside \(N_V[g]\) over \(N_V\).
It gives \(U\in N_V\). This proves
\[
               U\triangleleft_M V
               \quad\Longleftrightarrow\quad
               U^+\triangleleft_{M[g]} V^+ .
\]

\phead{Locating the coding cardinal}
Inaccessibility descends to a \(\ZFC\) ground. Failure of regularity
or cardinality would persist, as would a ground injection into the
power set of a smaller ordinal. The first forcing of \thm{vthreech}
has size \(2^{\aleph_0}\) in \(B\), below every inaccessible there.
Thus the preceding argument handles every possible measurable at
the first step.

In \(B\) choose an ordinal \(b\) at least \(\beta+\omega\),
the size of \(I\) and the size of the first forcing. Use the
\emph{first} strongly inaccessible \(d>b\) as the coding cardinal
in \lem{vthreedegrees}. It remains the first such cardinal in \(A\).
At each level there are fewer than \(d\) possible rules by
inaccessibility. A club and a list of length \(d\) of such choices
give at most \(d^d=2^d\) conditions in \(A\).
Below \(d\) its closure preserves \(V_d^A\) by induction on ranks.
This preserves all the measures and their order there by the
reduction test of \lem{ranktest}. At \(d\) itself there is no
measurability in either model. A measurable is a limit of
inaccessibles, by reflection in its normal ultrapower, and any
intervening inaccessible would descend to \(B\). Above \(d\)
any possible measurable is inaccessible in \(A\), hence above
\((2^d)^A\). The small forcing argument applies again.

Ranks agree by recursion. Since the common canonical subsets
are old, corresponding measures have identical traces on them.
The bijections therefore match the families for each trace and
rank exactly. At a small step all cardinals at least \(\kappa\)
are preserved. For the second step when \(\kappa<d\), even the
families of measures and their enumerations lie in \(V_d^A\).
This proves the assertion about sizes.
\end{proof}

\subsection{The same measures over two canonical models}\label{vthreeroute}

In the chain \(W\subseteq B\subseteq C\) of \cor{vthreepair}
the first extension adds reals and changes the canonical model
from \(D\) to \(J\). The second changes the size of the continuum
and keeps \(J\) fixed. A normal measure can therefore be tested
on two different canonical algebras. How much do the two answers
together tell us about it?

\begin{corollary}[Simultaneous traces]\label{vthreeincomparable}
Choose \(C\) as in \thm{vthreeorders}. Then \thm{many} holds
also for the pairs \(J\subseteq B\) and \(J\subseteq C\).
In particular, in each outer model every realized trace and
exterior rank at a measurable \(\kappa\) occur for at least
\(2^\kappa\) normal measures, no two of which admit an internal
comparison.

More precisely, through every normal measure \(U\) on \(\kappa\)
in \(W\) there is a family in \(W\) of size at least
\((2^\kappa)^W\) with common trace on \(\pow(\kappa)^D\) and
common Mitchell rank. Its members extend uniquely to \(B\) and
then to \(C\). The extensions have that same exterior rank and
all agree on \(\pow(\kappa)^J\). Every normal measure in \(B\)
or \(C\) arises by extension.
\end{corollary}

\begin{proof}
Write \(B=W[g]\), with \(g\) generic for the Cohen forcing \(P\)
of \cor{vthreepair}. Its size \(\aleph_2^W\) is below every
inaccessible of \(W\). The small forcing argument in
\thm{vthreeorders} gives the required correspondence from \(W\)
to \(B\), including preservation of ranks and \(2^\kappa\).

The trace of each normal measure in \(B\) belongs to \(J\) and
is normal there. Indeed \(B\) has unboundedly many supercompacts,
so \(J\) is closed under countable sequences in \(B\).
As in the proof of \thm{many}(i), the trace is countably complete
on the canonical algebra, hence belongs to \(J\) by
\cite[Propositions~2.4 and~3.1, Theorem~2.7]{BIMT}. Internal
sequences witness completeness and normality by restriction.
The first step of the proof of \thm{vthreeintersection} below
gives \(\ZF+\DC+\TA\) in \(J\), independently of this corollary.
By \prop{mitchell} the normal measures on \(\kappa\) in \(J\)
are Mitchell wellordered there.

Fix \(U\) in \(W\), of rank \(\alpha\), and let \(\xi\) be the
order type in \(J\) of the strict predecessors of the trace of its
extension. The ordinal \(\xi\) identifies this trace in \(J\).
It need not be compared with \(\alpha\). For a ground normal
measure \(V\), use the following assertion in the extension.
\begin{quote}\small
The filter generated by \(V\) is normal of Mitchell rank \(\alpha\),
and its trace on the canonical algebra is the normal measure at
position \(\xi\) in the canonical model's Mitchell wellorder on
\(\kappa\).
\end{quote}
This is a first-order assertion, since the canonical model is
uniformly definable. Some \(p\in g\) forces it for \(\check U\).
In \(W\) take the family of normal \(V\) with the rank and
\(D\)-trace of \(U\) for which this same \(p\) forces the
assertion for \(\check V\).

This family contains \(U\). Its definition over \(W\) uses only
parameters in \(D\). The old algebra and trace belong to \(D\)
by \sect{sources} and \thm{many}. The forcing \(P\) is definable
from \(\omega_2^W\), and the family may depend on the generic
through \(p\), but \(p\) is just finite ordinal data. Thus
\thm{patterns} gives the lower bound in \(W\). Since \(p\in g\),
all these measures extend in \(B\) with the same \(J\)-trace.
Their number still reaches \(2^\kappa\) by small forcing.
The choice of \(C\) preserves that trace, the ranks and the lower
bound by \thm{vthreeorders}.
Equal exterior ranks give an antichain, and \lem{orient} excludes
internal comparisons.
\end{proof}

\Needspace{18\baselineskip}
\phead{The three outer models}
All three satisfy \(\ZFC\) with a proper class of extendibles.
The inner assertions follow from \cor{vthreeescape} and the main
theorem. Each outer model computes the cardinals and Mitchell
ranks in its column, with \(\kappa\) ranging over its measurable cardinals.

\medskip
\begingroup\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.30}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.349\linewidth}@{\hspace{.025\linewidth}}p{.185\linewidth}@{\hspace{.025\linewidth}}p{.216\linewidth}@{\hspace{.025\linewidth}}p{.175\linewidth}@{}}
\toprule
 & \textbf{Restoration \(W\)} & \textbf{Cohen extension \(B\)} & \textbf{Companion \(C\)}\\
\midrule
Continuum & \(\aleph_1\) & \(\aleph_2\) & \(\aleph_1\)\\
Reals & \(\mathbb R^W\) & \(\mathbb R^B\supsetneq\mathbb R^W\) & \(\mathbb R^B\)\\
Canonical inner model & \(D\) & \(J\) & \(J\)\\
\(\TA\) and \(\UA\) in that inner model & Yes & Yes & Yes\\
\(\UA\) in the outer model & No & No & No\\
At least \(2^\kappa\) normal measures per realized trace and rank
& Yes, over \(D\) & Yes, over \(J\) & Yes, over \(J\)\\
Every \(\OD\) payoff on an ordinal belongs to the canonical model & Yes & No & No\\
Determinacy for all \(\OD\) games on ordinals & Yes & No & No\\
\bottomrule
\end{tabular}\par
\endgroup
\medskip

One game accounts for all four negative answers in the last two
rows. Its payoff is ordinal definable in \(B\) and \(C\), yet lies
outside \(J\) (\cor{vthreeescape}). The two models agree on the
outcome of every game in \(B\), including indeterminacy. By contrast
\(W\) and \(C\) both satisfy the continuum hypothesis but differ
on the last two rows. The size of the continuum alone cannot
account for the determinacy in the main theorem.

\phead{The remaining existence question}
Could a different countable transitive \(B'\) with continuum
\(\aleph_2\) satisfy all five clauses of the main theorem with
\(N^{B'}\) in place of \(D\)? If so, its companion \(C'\) could
satisfy them all with the very same inner model. Indeed, the
payoffs and winners transfer by \thm{vthreech}. All countable
lists of elements of the inner model are old by wellordering a
sufficiently large rank in \(B'\). The internal assertions concern
a common model, and \thm{vthreeorders} transfers the last clause.
Thus producing the second model requires no further existence
hypothesis. The example in \cor{vthreepair} shows why the
requirement on definable payoffs in the first model is essential.

\phead{A distinction about the Mitchell order}
In \(W\), the supremum game of \sect{examples} at every regular
uncountable \(\lambda\) prevents even two disjoint stationary
subsets of \(\{\alpha<\lambda:\cf(\alpha)=\omega\}\) from both
belonging to \(\HOD^W\). Indeed the club obtained for either
set would have to favor membership by stationarity, and the two
clubs intersect in a club. Also \(\lambda\) is measurable in
\(\HOD^W\), so \((2^{\aleph_0})^{\HOD^W}<\lambda\).
Thus every such \(\lambda\) is \(\omega\)-strongly measurable
in \(\HOD\), taking the partition length to be \(\omega\)
\cite[Definitions~9 and 11]{WDR}. In particular the HOD hypothesis
fails in \(W\). The linear Mitchell orders in the main theorem
belong to \(D\), while \(W\) has large antichains.
Whether the failure of the HOD hypothesis and linearity for normal
measures can occur together in a single universe of \(\ZFC\) with
an extendible is the separate question of Goldberg
\cite[Question~2.2]{HODUA}.

\clearpage\section{What survives every set forcing}\label{vthreeinvariant}

In the table of \sect{vthreeroute} the canonical model changes
from \(D\) to \(J\), yet the axioms for games and comparison persist.
We first show that the canonical models agree on sentences after
any set forcing over the \(W\) of the \hyperlink{pairmain.2}{main theorem}.
We then ask which individual sets remain hereditarily ordinal
definable inside the canonical models, even when the reals or the
first uncountable ordinal change.

Let \(X\) be \(W\) or any set forcing extension of \(W\).

Write \(J_X=N^X\) and \(\lambda_X=\omega_1^X\). Fix
\(A\in J_X\) with \(A\subseteq\cantor\). In a set forcing extension
\(Y\) of \(X\), let \(A^Y\) be the projection of the positive tree
of a complementing pair from \thm{external}(i) for a bound covering
the forcing. These interpretations agree for different choices and
compose under further forcing. Indeed the product looking for a real
with opposite signs in two pairs is well-founded in the ground and
remains so. For a second forcing named over \(X\), bound the entire iteration
in \(X\) below a condition in the first generic. The original pair
then complements through the second forcing. In the intermediate
extension the same product test compares it with any new pair.
Put \(H_X(A)=\HOD^{J_X}(A)\), allowing \(A\) as a single parameter
in definitions over \(J_X\). The usual proof by least
definition codes gives \(\ZFC\) in \(H_X(A)\), even when \(A\)
itself is not hereditarily definable. Taking \(A=\varnothing\) gives ordinary
\(\HOD\) inside \(J_X\).

\begin{theorem}[An invariant intersection]\label{vthreeintersection}
For every such \(Y\), \(A^Y\in J_Y\). The class
\[
                 I_\infty(X,A)=\bigcap_Y H_Y(A^Y),
\]
where \(Y\) ranges over all set forcing extensions including \(X\),
is an inner model of \(\ZFC\) and equals \(I_\infty(Y,A^Y)\) in
every such extension. Writing \(\lambda=\lambda_X\), \(H=H_X(A)\)
and \(I=I_\infty(X,A)\), we have
\[
             V_\lambda^H=V_\lambda^I\prec I,\qquad
             (\lambda^+)^H=(\lambda^+)^I,\qquad
             H_{\lambda^+}^{H}=H_{\lambda^+}^{I}.
\]
If \(Y\) preserves \(\omega_1^X\), then \(H_X(A)\) and
\(H_Y(A^Y)\) have the same successor of \(\lambda\) and the same
sets of hereditary size at most \(\lambda\).
\end{theorem}

\begin{proof}
\phead{Comparing extensions}
By \sect{sources}, \(X\) has unboundedly many supercompacts.
At any such \(\sigma\) take the tower embedding \(k\colon X\to T\)
and the comparison collapse \(Z=X[G]\), \(G\) generic for
\(\ccol\sigma\), of \eqref{common}. Thus \(N^T=J_Z\),
\(k(\lambda)=\sigma\) by agreement on countable ordinal sequences,
and \(k\) fixes every countable ordinal. In particular \(J_X\) and
\(J_Z\) agree on sentences by elementarity. This works for every
collapse generic by homogeneity, since each given sentence is
relativized to the uniform definition of the canonical model.

Also \(k(A)=A^Z\). Each real in \(Z\) belongs to \(T\) and has a
branch of one sign in \(Z\). Applying \(k\) to the individual
ordinal labels gives a branch through the corresponding moved tree.
A well-foundedness rank in \(T\) for that section would contradict
the branch. The two signs therefore give the assertion. Homogeneity with the
trees fixed now gives \(A^Z\in J_Z\) for every collapse generic.

For a forcing in \(V_\sigma^X\), any condition belongs to
an \(X\)-generic filter \(g\) in \(Z\), since the ground dense sets
are now countable in number. As in \lem{bridge}, absorption
\cite[Fact~5]{ST} makes \(Z\) a collapse at \(\sigma\) over \(X[g]\).
The cardinal \(\sigma\) is still supercompact there. Thus \(J_{X[g]}\)
and \(J_X\) agree on sentences, by comparing both with \(J_Z\).
Any condition forcing a disagreement could have been included in
\(g\). Thus the agreement holds in arbitrary extensions, taking
\(\sigma\) above the forcing. Starting at \(W\), we get
\(\ZF+\DC+\TA\) in every \(J_X\) by \thm{companion}.
Choose the ground trees for \(A\) to cover the iteration. Over
\(X[g]\) they give a complementing pair for \(A^{X[g]}\) through
the collapse. Membership of the positive projection in the canonical model is a
sentence over the collapse with checked tree parameters. The branch
argument applies before we know that
\(A^{X[g]}\) is canonical, so \(A^Z\in J_Z\) reflects by
homogeneity and elementarity to \(A^{X[g]}\in J_{X[g]}\). Since \(g\)
can contain any proposed countercondition, this proves the assertion
for arbitrary \(Y\).

\phead{Computing a rank in the ground}
For \(B\in J_X\), \(S\in J_X\) and \(S\subseteq\ct B\),
membership in \(\quasi_B^{J_X}\) is equivalent to containing a club
in \(X\). Indeed each generator from \lem{quasi} contains such a
club by taking Skolem hulls in \(X\). Their countable substructures
belong to \(J_X\) by countable closure. The converse follows because
the internal filter decides \(S\). As in the proof of \thm{classtower},
push \(\quasi_\lambda^{J_X}\) forward by supremum and restrict to
the subsets of \(\lambda\) in \(H\). The restriction belongs to \(H\)
by definability from \(A\), is nonprincipal and is \(\lambda\)-complete
there since every shorter sequence is countable in \(J_X\).
Thus \(\lambda\) is inaccessible in \(H\).

Code membership on \(P_X(A)=V_\lambda^H\) by a relation
\(R\subseteq\lambda^2\) using a bijection in \(H\). We can compute
\(k(R)\) inside \(J_X\). For \(\xi,\zeta<\sigma\) put
\(b=\max\{\xi,\zeta\}+1\). Then
\[
 (\xi,\zeta)\in k(R)\ \Longleftrightarrow\
 \{a\in\ct b:(\otp(a\cap\xi),\otp(a\cap\zeta))\in R\}
                 \in\quasi_b^{J_X}.
\]
Indeed at the seed \(k[b]\) the two moved order types are precisely
\(\xi,\zeta\). The seed test of \sect{sources} applies since
\(b<\sigma\), and \(k(R)\) is independent of the generic by
\cite[2.3, 2.7, 2.13--2.14]{BIMT}, using ordinal pairing.
Hence \(k(R)\in H\) by the displayed definition from \(R,\sigma\).
Its transitive collapse is
\[
            P_\sigma(X,A)=k(P_X(A))=P_Z(A^Z).
\]
This is a single ground set in \(H\), the same for every collapse
generic by homogeneity with the trees fixed. Moreover
\(P_X(A)\prec P_\sigma(X,A)\), since \(k\) fixes \(P_X(A)\)
pointwise by rank induction using enumerations of length below
\(\lambda\) in \(H\).

\phead{Taking the union}
The ranks \(P_\sigma(X,A)\) form an elementary chain. For
\(\sigma<\tau\) apply the last comparison at \(\tau\) after the
collapse at \(\sigma\). Absorption as above identifies the final
rank with \(P_\tau(X,A)\). More generally
\(P_\tau(Y,A^Y)=P_\tau(X,A)\) at all sufficiently high common
supercompacts, since these are checked sets and the comparison
works below every condition. The union is therefore invariant.
The inclusions are rank-initial. For each ordinal \(\beta\) of
the smaller transitive model the set \(V_\beta\) is uniquely
defined from \(\beta\) in both models, so elementarity identifies
the two sets. By the elementary chain theorem the union is a
transitive model of \(\ZFC\) containing all ordinals. Its definition over \(X\) uses the displayed
calculation from a single code \(R\).

The union lies in each \(H_Y(A^Y)\) element by element, by computing
it in \(Y\). Conversely any member of the intersection appears in
the rank obtained by collapsing below any supercompact above its
rank. This proves the asserted equality and the elementary rank
statement. For \(S\subseteq\lambda^2\) in \(H\), \(k(S)\) belongs
to \(H_Z(A^Z)\) and \(S=k(S)\cap\lambda^2\) lies in its rank below
\(\sigma\). Thus \(H\) and \(I\) agree on binary relations on
\(\lambda\). Wellorders give the same successor cardinal, and pointed
membership relations give the same sets of hereditary size at most
\(\lambda\). When \(\lambda=\omega_1^Y\), applying this calculation
again in \(Y\) compares the two hereditary models with the same
\(I\) at the same \(\lambda\).
\end{proof}

For instance, the Cohen step from \(W\) to \(B\) in \cor{vthreepair}
adds reals and preserves \(\omega_1\). Even then the two hereditary
models in the last assertion agree through this size.

\begin{corollary}\label{vthreeclub}
If \(S\in I_\infty(X,A)\) is a set of ordinals, then in every set
forcing extension of \(X\), at every ordinal \(\nu\) of uncountable
cofinality, either \(S\) or its complement contains a club in \(\nu\).
\end{corollary}
\begin{proof}
Work in that extension. Put \(\chi=\cf(\nu)\) and fix a continuous
increasing cofinal map \(f\colon\chi\to\nu\). Force with \(\ccol\chi\).
The \(\chi\)-chain condition follows by the finite
\(\Delta\)-system argument, so now \(\cf(\nu)=\chi=\omega_1\).
The set \(S\) still belongs to the canonical model. Apply its
quasi-club measure to \(\{a\in\ct\nu:\sup a\in S\}\).
On an exterior club of countable sets the answer is constant.
Build a continuous increasing chain of length \(\chi\) in this club,
including \(f(\alpha)\) at step \(\alpha+1\). Its suprema agree
with \(f\) on a club of indices by continuity and cofinality.
By the chain condition this club contains a ground club. Its image
under \(f\) gives the conclusion before the collapse.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Size and limits of the invariant model}

First consider the parameter-free intersection.
The ordinary generic \(\HOD\) of \(X\) intersects the \emph{exterior}
\(\HOD\)'s of the forcing extensions and is itself invariant
\cite[Theorem~63]{FHR}. Here we intersect the \(\HOD\)'s computed
\emph{inside} their canonical models. Since \(J_Y\) is uniformly
definable in \(Y\), we have
\(I_\infty(X,\varnothing)\subseteq\mathrm{gHOD}^X\).
The positive large cardinal conclusion below allows the full
range of parameters.

\begin{corollary}\label{vthreeramsey}
Let \(I=I_\infty(X,A)\) for any \(A\subseteq 2^\omega\) in
\(J_X\). For every uncountable regular cardinal \(\chi\) of \(X\),
\(V_\chi^I\prec I\) and \(\chi\) is Ramsey in \(I\).
For \(A=\varnothing\), \(I\subsetneq\mathrm{gHOD}^X\).
\end{corollary}
\begin{proof}
Collapse below \(\chi\) to make \(\chi\) the first uncountable
cardinal of an extension \(Y\). By \thm{vthreeintersection},
\(V_\chi^I\prec I\), and \(I\) shares all sets of hereditary
size at most \(\chi\) with \(H=H_Y(A^Y)\). In \(H\), \(\chi\)
is measurable by the quasi-club argument of that theorem. For any coloring of the finite subsets of \(\chi\)
into two colors in \(I\), take in \(H\) a set of size \(\chi\)
homogeneous separately at each finite arity. Indeed, a normal
measure gives a measure-one homogeneous set at each arity by
induction, using diagonal intersection to homogenize the last
coordinate. Intersect these sets over the arities. The coloring,
the homogeneous set and its increasing enumeration all have
hereditary size at most \(\chi\) in \(H\), so this witnesses
Ramseyness in \(I\).

Now take \(A=\varnothing\). The mantle \(M\) of \(X\) is a ground by
\cite[Theorem~1.3]{UsubaMantle}, since unboundedly many
extendibles persist in \(X\). It is also the mantle in any set
forcing extension of \(X\), by the argument of
\sect{vthreecompanion}. In \(M\) take a regular cardinal \(\rho\)
above \(\omega_1^M\) and the size of a forcing from \(M\) to \(X\).
The set
\[
                S=\{\alpha<\rho:\cf^M(\alpha)=\omega\}
\]
belongs to \(\mathrm{gHOD}^X\) by its definition from \(\rho\)
and the mantle. Both \(S\) and its complement are stationary in
\(M\) and remain stationary in \(X\) by the \(\rho\)-chain
condition. Hence \(S\notin I\) by \cor{vthreeclub}.
\end{proof}

\phead{The first two uncountable cardinals}
At \(\lambda=\omega_1^X\), every subset \(S\) of \(\lambda\)
in \(J_X\) belongs to some \(I_\infty(X,A)\). Indeed take \(A\)
to be the set of reals coding wellorders on subsets of \(\omega\)
whose order types are in \(S\). This definition in \(J_X\)
includes finite order types. Since \(\omega_1^{J_X}=\lambda\),
the set of order types coded by \(A\) is exactly \(S\).
Thus \(S\in H_X(A)\), and \thm{vthreeintersection} puts \(S\)
in \(I_\infty(X,A)\). In particular \(S\) itself belongs to every
later \(J_Y\), even if the forcing collapses \(\lambda\).

At \(\rho=\omega_2^X\) a single subset in \(J_X\) is excluded
from all these intersections. The set
\[
                    S_\rho=\{\alpha<\rho:\cf^X(\alpha)=\omega\}
\]
is ordinal definable in \(J_X\), by agreement on countable
sequences of ordinals. Both \(S_\rho\) and its complement are
stationary in \(X\), so \cor{vthreeclub} excludes it from every
\(I_\infty(X,A)\).

\Needspace{21\baselineskip}
\subsection{Which games escape the canonical model?}

The invariance argument also identifies what fails in our example
of two different continuum sizes. The canonical model still has
the game and comparison axioms used in the main theorem.

\begin{corollary}\label{vthreeescape}
In \cor{vthreepair} put \(J=N^B=N^C\). Then \(J\) satisfies
\(\ZF+\DC+\TA\), the Ultrapower Axiom on ordinals and the
existence of unboundedly many extendible cardinals. Every game
in \(J\) on a nonempty set of \(J\) has the same ordinary winner
in \(B\) and \(C\). Nevertheless, for some ordinal \(\lambda\)
the two models share a payoff \(A\subseteq\lambda^\omega\)
which is ordinal definable in both and lies outside \(J\).
\end{corollary}
\begin{proof}
Both universes are set forcing extensions of \(W\).
The first step of the proof of \thm{vthreeintersection} gives
agreement on sentences between \(J\) and \(N^W=D\). Apply
clauses (ii) and (iii) of the \hyperlink{pairmain.2}{main theorem}. The ordinary strategies exist
by \thm{external}(ii) in each universe, and \thm{vthreech}
identifies the winners. Thus any of the undetermined payoffs
in \cor{vthreepair}(iv) must lie outside \(J\).
\end{proof}

In \(W\) every ordinal-definable payoff on an ordinal
belongs to its canonical model. The example separates this assertion
about the surrounding universe from the theory of the canonical
model itself.

\phantomsection\label{vthreeproofs}\phead{Formal status of Part~VIII}
The Lean theorem \lean{V3Main.combined} extends the joint theorem of
\sect{scope} with the applications to the same \(D\) and \(W\).
The theorem \lean{V3Becker.with\_opening} makes explicit the chain
\(W\subseteq B\subseteq C\), the common undetermined payoff
and the conclusions about \(I_\infty(W,\varnothing)\) in the abstract.
The sole large cardinal hypothesis of the joint theorem remains
a \VP\ cardinal.

The general results are proved separately under their stated
hypotheses, in the transitive-set interpretation of \sect{scope}.
These include the reflection and cardinal arithmetic results of
\sect{vthreeground}, the companion construction for countable
transitive models and preservation of Mitchell orders in
\sect{vthreecompanion}, and the invariant intersection of
\sect{vthreeinvariant}. The formal proofs use a direct comparison
of normal measures and recover grounds without the general mantle
theorem. Lean, Doppio and Nanoda checked the exports.

\clearpage
\section{Scope of formal verification}\label{scope}

\subsection{The joint theorem in Lean}

For the extended theorem and the separate results of Part~VIII see
\hyperref[vthreeproofs]{the verification statement on p.~\pageref*{vthreeproofs}}.
The contrast between \(D\) and \(W\) requires a single restoration.
In particular, the traces in clause (v) of the main theorem must
belong to the model in which (iii) wellorders the normal measures.
The Lean theorem \lean{VerificationMaster.result} starts with
a \VP\ cardinal \(\Omega\) in the ambient universe of sets and
produces \(D,K,W\) together. Here \(K\) is the initial exterior
model of the countable presentation. The conclusion identifies
\(D\) with \(N^W\) and supplies the generic filter and the data
of the restoration. All five clauses hold for the same \(D\)
and \(W\), both countable in the ambient universe.

The sole hypothesis, \lean{Standard.StructureVopenka} \(\Omega\),
says that \(\Omega\) is inaccessible and that every family of
\(\Omega\) distinct structures coded in \(V_\Omega\) contains two
distinct members with an elementary embedding from one to the other.
We use the language with equality, one binary and one unary
relation, interpreted arbitrarily on nonempty domains
\cite[Definitions~1--2]{BT}. The equivalence with the predicate
formulation \eqref{bt}, for \emph{all} subsets of \(V_\Omega\),
is proved in Lean~(\lean{Standard.structure\_iff}).
We omit the prefix \lean{UniversalDet} where it occurs.

\medskip
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.23}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}@{\hspace{.035\linewidth}}p{.72\linewidth}@{}}
\toprule
Main theorem & Conclusions for the common pair\\
\midrule
(i) Games in \(W\) &
One transitive model of \(\ZFC\) with unbounded extendibles. For every
indicated payoff the strategy belongs to \(W\) and wins against all
compatible plays in \(W\).\\
(ii) Games in \(D\) &
The canonical model satisfies \(\ZF+\DC+\TA\) and has unbounded extendibles.
It contains the payoffs in (i) and all \(W\)-sequences of length
\(\omega\) of its elements. A referee win in \(D\) gives an ordinary
win for the same player in \(W\).\\
(iii) Ordinal measures &
Internal comparison in \(D\), the least-point description of the
Ketonen order and its agreement with the Mitchell order on normal
measures. Both wellorder assertions are internal to \(D\).\\
(iv) Countable subsets &
Uniqueness for each \(X\) in \(D\), a definable unbounded tower
with every set-length segment in \(D\), coherent projections and
failure of comparison between distinct levels.\\
(v) Exterior measures &
Normal traces in \(D\), simultaneous tests and exterior
antichains at every realized trace and rank. Failure of
\(\UA\) in \(W\).\\
\bottomrule
\end{tabular}\par
\endgroup

\subsection{Parameters and plays}

We interpret the models as transitive sets with actual membership. Separation
and functional Replacement range over finite formulas with parameters.
An assertion of extendibility requires an elementary map on the entire
internal source rank whose graph belongs to the model. The ordinary
\(\OD\) test uses unique definability over \(W\) from a finite tuple
of ordinals. Its agreement with a single first-order test is
\lean{OrdinalDefinition.equivalence}.

Why can an entire sequence serve as a parameter? If \(s\in W\) is an
\(\omega\)-sequence of members of \(D\), the rank of its graph bounds
the ranks of all entries. The corresponding rank of \(D\) is one
alphabet in \(D\), so the shared-play assertion puts \(s\) in \(D\).
The homogeneity argument at a reflecting cut works with any finite tuple
of ground sets. Thus \lean{Unified.parameterGames} proves
\cor{parameters} for every nonempty alphabet in \(D\), and
\lean{Unified.sequenceGames} specializes it to (i). In both cases the
definition of the payoff is evaluated in \(W\).

We also checked the principal conclusions against a separate
specification of the statements. In \lean{VerificationMaster.concordance}
the construction in Theorems~\ref{main}, \ref{companion} and~\ref{many}
is interpreted in the ambient universe. The implications in
Theorems~\ref{external}--\ref{classtower} are checked for every transitive
set model of their respective hypotheses. In particular the comparison
theorems are evaluated in models where choice may fail. Both
specifications use the same metatheory.

\clearpage
\subsection{The stationary tower and the two collapses}\label{absorbed}

We use one collapse to identify the canonical model across
extensions and another to recover a winning strategy.
We suppress the prefix \lean{Foundations}.

\phead{The stationary tower}
Fix a countable transitive \(\ZFC\) model \(M\) with internally
unbounded supercompact cardinals and a supercompact \(\delta\) of \(M\).
We use Magidor's characterization of supercompactness by elementary
embeddings between ranks~\cite[Theorem~12]{WDR}. Inside \(M\), for each
\(\eta>\delta\) and \(a\in V_\eta\) there must be
\(\alpha<\theta<\delta\), \(b\in V_\theta\) and an elementary
\(j:V_{\theta+1}\to V_{\eta+1}\) with \(\crit(j)=\alpha\),
\(j(\alpha)=\delta\) and \(j(b)=a\). The graph of \(j\) belongs
to \(M\). In transitive models of \(\ZFC\), Lean verifies the
equivalence with the normal fine measure formulation of
supercompactness and proves that internal extendibility suffices.

The stationary tower argument in \lean{Concrete.tower\_theorem}
proves well-foundedness of the generic ultrapower, its closure under
countable sequences in the extension and the seed test for clubs. It constructs
hereditary representatives for ordinals and proves properness of the
common extension over both sides. The expanded canonical structures
agree in the tower ultrapower, the tower extension and a suitable
collapse extension of \(M\). The closure and persistence results
of \sect{comparison}, approximation at the required extendibles,
and the detection and measure arguments of \sect{fixed} all concern
the same hierarchy \(N\) of \cite[Definition~2.2]{BIMT}.

\phead{Collapsing below the height}
In \lem{bridge} we must interpret the same parameters after passing
through an intermediate extension. For \(\ccol\delta\) the formal
absorption proof locates a hereditarily small generic filter in
a bounded part of the collapse. It matches refining partitions of
countable atomless orders and recovers the collapse over the
intermediate model. This is the role of \lean{solovay}.

\phead{Collapsing the height itself}
In \lem{neeman} the problem is to recover a strategy. Here the order
is \(\scol\delta\). At a supercompact \(\delta\) in a world with
unbounded supercompacts, \lean{Race.dichotomy} gives the following
alternative for a tree on \(X\times Y\), with nonempty \(X\in V_\delta\)
and arbitrary ground witness set \(Y\). Either II can secure membership
in the projection in the ground, or I can avoid the projection
recomputed in the extension. An ignored first move exchanges the
players. The witness set \(Y\) need not belong to \(V_\delta\).

An auxiliary open game gives either avoidance after collapse or
an ordinal rank for its initial position. In the ranked case the
proof fixes the heights of the elementary maps and the response
tables before the play. A play defeating the resulting ground
strategy would supply a second rank, this time on the well-founded
section of the tree above that play. Alternate elementary maps
decrease the game rank and the section rank relative to their
images. A request can refer back to a parent several rounds earlier.
The construction keeps the map from that parent, and copying the
resulting system to a countable sample gives an impossible descent.

In the joint construction, unbounded extendibles in \(W\)
ensure that this supercompact case suffices. The written proof
in \sect{transfer} invokes Neeman at a Woodin cardinal
\cite[6.7, 6.10]{Neeman}. The formal proof does not establish
that general theorem.

\phead{Arbitrary backgrounds}
The three conclusions of \thm{external} are verified for every
transitive set model \(M\) of \(\ZFC\) with internally unbounded
supercompacts, without a countability hypothesis
(\lean{ExteriorHigh.external}). Given a game from \(N^M\), one pair of trees
in \(M\) at each bound works for all the forcings and generics
at that bound.
The proof verifies the forcing assertion in \(M\) and the partition
in every actual such extension, even for new plays and witnesses.

For \thm{high}, let \(X\in M\) be nonempty. Suppose a payoff in
\(M\) on \(X\) has complementing pairs at every forcing bound.
For every infinite cardinal of \(M\), Lean gives homogeneous trees
at that completeness for the payoff and its complement in \(M\).
For each of the two sets the proof directly constructs an
injective system, with dimension \(n\) at length \(n\) and projections
to every prefix. The same labels satisfy the weak definition with selection in \(M\). This
does not prove a conversion theorem for arbitrary weak systems or
homogeneity of prescribed trees. In the joint construction the
same result applies in \(W\) to every game from \(D\), with complements
taken in \(W\).

\clearpage
\subsection{The comparison and its limits}\label{jointcheck}

\phead{Comparison without choice}
In \(\ZF\), \lean{Boundary.square\_iff} gives \thm{criterion}
on arbitrary supports. The two upper maps preserve and reflect
equality and membership. All representative functions and both
families in the product test belong to the model. The correspondence
on representatives witnessing an isomorphism can be external. As in
\sect{products}, there is no assumption of extensionality of the
uncollapsed ultrapowers or of unrestricted \L o\'s transfer.

The implication \(\ZF+\DC+\TA\Rightarrow\UA\) in \thm{gameUA}
is independent of the construction. In any transitive set model
of the indicated theory, \lean{Integration.core} gives both
formulations of ordinal comparison, the two orders, uniqueness
of the fine measures and \thm{classtower}. The model need not
be countable. Applying this result in the \(D\) constructed by
\lean{Unified.jointWithBasis} proves (iii) and (iv) together.
The exterior calculation in \thm{exteriororder} concerns only the
algebra \(\pow(\delta)^D\). The antichains concern the full
power set in \(W\).

\phead{A common tail of extendibles}
The formal proof of \cor{innerlarge} is specific to the canonical
model. Where the written proof uses the Berkeley group's cover and
approximation theorem and Hamkins's transfer
\cite[3.7, 3.9]{BIMT}, Lean proves the required instance directly.

Fix an extendible \(\nu\) of \(W\) above a smaller one.
For cover, a small set \(A\subseteq D\) is a parameter in the
\emph{exterior} rank cut. One reflects a covering map between the
canonical models of two cuts without assuming \(A\) belongs to
the smaller canonical model. For transfer at \(\eta>\nu\),
the proof restricts an exterior embedding with critical point
\(\eta\). A bounded formulation of approximation moves to the
target cut. Testing against functions with small domains first
identifies the entire required target rank of \(D\). A separate
application of approximation places the restricted graph in
\(D\). The conclusion of \lean{Stronger.transfer\_at} includes
cover and approximation at \emph{each} eligible \(\nu\) and
transfer strictly above it. No general transfer scheme occurs
as an argument.

\phead{Martin's measure}
The implication \lean{Stronger.martin\_part} takes only
\(\ZF+\AD\) in the indicated world. Its proof derives the category
facts in \lem{category} and the cone argument. The proof uses
a game on pairs of finite words to obtain comeager sections,
and induction on the length of a wellordered cover. It avoids
choosing witnesses for meagerness all at once. For the cone
argument both reductions between the coded real and the outcome
are proved. Countable choice for sets of reals is derived from
\(\AD\). The fine variant takes a given fine diagonally normal
measure. Under \(\ZF+\DC+\TA\),
\lean{Stronger.example\_on\_reals} gives the exact supremum
pushforward and the common-support failure of \cor{finefail},
without using the cone argument.

\phead{The club measure}
The written proof of \prop{clubexample} uses the relativized
Sacks theorem~\cite{Sacks,Chan}. In \(\ZF+\AD\), Lean proves
Solovay's theorem~\cite[\S1.1]{Gold} that the club filter on
\(\omega_1\) is a countably complete ultrafilter, normal in the
regressive function sense. It identifies the filter with \(p_*m\)
directly. It also proves the consequence of Sacks's theorem used
here. For each real \(x\) there is a club of \(\alpha<\omega_1\)
such that some \(y\ge_T x\) computes precisely the order types
below \(\alpha\). The ordinary factor map induced by \(p\) exists
and is not internal. The two measures admit no internal comparison,
either on their original supports or after both are pushed forward
by inclusion to \(\omega_1\cup\degrees\).

\phead{The relative assertion in \cor{commonreal}}
Let \(M\) be a transitive set model of \(\ZFC\) and
\(H=L(\mathbb R)^M\) its least transitive inner model of \(\ZF\)
containing all reals and ordinals of \(M\). Assume \(\AD\) in \(H\).
In \lean{VerificationMaster.Goldberg}, \lean{ordinal\_ua} proves
Goldberg's ordinal comparison theorem~\cite[Introduction and
Corollary~4.20]{Gold} from these hypotheses alone.
The theorem \lean{ordinal\_pair} gives the product test, commuting square
and internal comparison in \(H\) for measures on any two ordinals. The theorem
\lean{commonreal} combines this with failure on the real image
\(\omega_1\cup\degrees\) in \(H\). On arbitrary domains comparison
holds if each measure has a set of measure one injecting into
\(\omega_1\) in \(H\).

The proof derives \(\DC\) in \(H\) and reduces \(\UA\) to initial
ordinals strictly between \(\omega_1\) and \(\Theta\), using
sets of full measure that are real images. Comparison at one initial
ordinal below \(\Theta\), bounds on measure orders below it and
approximation for countable families of tests give the full theorem.
The joint proof obtains \(\UA\) in \(D=N^W\) independently from
\(\ZF+\DC+\TA\).

\clearpage
\subsection{Comparison for the canonical measures and their traces}

\phead{The two-sided criterion}
Theorems~\ref{twohit}, \ref{words} and~\ref{bare} are consequences
of \lean{Intrinsic.results} and \lean{Cutoffs.results}. These
require only a transitive model of \(\ZF+\DC+\TA\).
In particular, the argument of \thm{reversecolumns} begins
with an arbitrary joint measure satisfying the specified marginal
and diagonal conditions. Wellorderability is required on the
first support. No choice of conditional measures is assumed.
For \(D\), \lean{Expanded.binary} gives the test at \(\Theta\)
and the exclusions at its finite successors.

\phead{Antichains in the exterior}
The theorem \lean{MitchellChoice.results} gives the
pattern and trace conclusions separately. In
\lean{Expanded.common} a single sequence of tests is fixed at
each regular uncountable cardinal before quantifying over all
the definable families and all realized pairs. The evaluation
maps have sections in \(W\). The rank in these pairs is the full
Mitchell rank in \(W\). The proof changes the generic filter
while retaining the extension. Separate lemmas verify the
automorphism for two names and the lifting in \lem{liftbranch}.
In the application, homogeneity reduces the forcing assertion
to \(p\res a\). The automorphism fixes a stem extending the
binary part of \(p(b)\). Keeping \(G_b,H\) fixed thus retains
\(p\res a\) in the new generic. We need not retain all of \(p\).

The implication from comparison of distinct normal measures
to a strict Mitchell direction, \lean{Expanded.Strict.direction},
uses \(\ZF\) alone. In particular the proof of \(\neg\UA\) in
\(W\) uses no determinacy axiom in \(W\).
The theorem \lean{Expanded.three} gives the three comparisons
of \sect{return}, including the assertion for the successor
computed in \(D\).

\phead{Dependence on the presentation}
The joint theorem uses \lean{Expanded.paper} through the
equivalence of the two \VP\ formulations. A single application of
\lean{Unified.jointWithBasis} supplies the witnesses and the
data describing their construction. The game arguments
and \lean{Stronger.on\_pair} use the resulting pair. The exterior
symmetry argument uses the additional construction data. An existence theorem about the two models
alone would lose this information.

\subsection{Scope and independent checks}

\phead{Proof checking}
We used Lean~4.36.0. The theorem \lean{GoldIntegration.paper}
combines \lean{VerificationMaster.result} with both assertions
of \cor{commonreal}.
All five clauses of the joint theorem use the same witnesses.
The corollary quantifies separately over its models and requires
no \VP\ hypothesis.

Tracing the types and proof terms led to 25,779 declarations for
the joint theorem and 29,655 for the combined theorem.
We inspected the declarations directly because stored summaries can
omit dependencies. The only axioms encountered were \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}. Choice in the
metatheory supplies no choice function inside \(D\).

Lean's native kernel and the independent checkers Doppio and Nanoda
accepted separate exports of the joint theorem, Goldberg's comparison
for all ordinal domains, \cor{commonreal} and the combined theorem.
All three rejected a deliberately corrupted copy of each export.
We also checked that the exported statements and proof bodies matched
the declarations in Lean after normalization. This last test detects
changes that preserve type correctness. For example, adding the unused
hypothesis \lean{True} to the combined theorem gave a proof that Lean accepted
but that failed the statement comparison.

\phead{Limits of the verification}
The formal results concern statements in the interpretations just
described. They neither assert the existence of a \VP\ cardinal
nor formalize the arithmetized consistency inference in
\sect{descent}. In \lem{retract} the formal argument pulls a comparison
back from the larger supports. The converse and the extension of
\cor{crossordinal} to wellorderable supports by relabeling are
written deductions.
The illustrative examples, the general variant with
variable legal moves, \cor{strict}, \cor{wf} and \prop{unranked} are
outside these claims. The proofs in Lean sometimes differ from the written
proofs. Checking them does not certify the prose, every cited
result or the correspondence of the statements to the intended
mathematics. That correspondence requires mathematical review.

\clearpage
\section{Provenance}\label{provenance}

\phead{Authorship and contributions}
Serafim Batzoglou is the author and directed the investigation.
OpenAI Codex, including GPT 6.3 Astra, developed the proofs,
prepared the manuscript and produced the Lean formalization.
This work includes the construction of the two models, the
comparison arguments, the category and cone arguments in Lean,
the direct transfer of extendibility for the canonical pair
and the joint formal theorem. No independent human verification
is claimed.

\phead{Mathematical sources}
The consistency question and the proposal to use homogeneous
forcing to pass from referee strategies to determinacy with
choice come from Taranovsky~\cite{Tar}. The canonical
model and its invariance and approximation theorems are due to
the Berkeley Inner Model Theory Group~\cite{BIMT}. We use the
version of 28 December 2026 throughout. The proof of
\thm{external} adapts the group's proof of
\cite[Theorem~2.10]{BIMT} and Woodin's tree production lemma
as presented by Steel~\cite[Theorem~4.2]{Steel} to moving letters. The restoration
uses Woodin's method as described in
\cite[proof of Theorem~6.6]{ABL}. The comparison of two
restorations, the transfer at the moving index and the
identification after determinacy are developed in
\sect{comparison}, \sect{descent} and \sect{fixed}, respectively.

\phead{The comparison arguments}
The referee games follow Taranovsky~\cite{Tar} and the
Berkeley group~\cite{DetCon}. Goldberg's framework
for choiceless comparison and the games in \cite[\S\S2--4]{Gold}
motivate the ordinal argument. The Berkeley group introduced the least-point order
\cite[Proposition~3.2]{BIMT}. We identify it with the Ketonen
order on the canonical algebra. The projection in \prop{clubexample} is classical
\cite{Blass}. The obstruction concerns the internality of any
comparison. The intrinsic comparison argument builds on the tuple games.
For the exterior symmetry and earlier results on numbers of
measures see \sect{outside}.

\bigskip
\noindent{\large\bfseries\color{ink}Sources for the written proof of the construction}\par
\smallskip
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.68\linewidth}@{}}
\toprule
\textit{Step in the proof} & \textit{Input}\\
\midrule
\lem{neeman} &
The two collapse alternatives in \cite[6.7, 6.10]{Neeman}.\\
\lem{bridge} &
Invariance of the expanded model \cite[2.3]{BIMT} and
absorption \cite[Fact~5]{ST}.\\
\lem{correct} &
The stationary tower seed test \cite{Larson}, \cite[Theorem~34.14]{Jech}, applied to a variant of
the tree argument in \cite[4.2]{Steel}.\\
\lem{graphs} &
Predicate embeddings \cite[Definition~6 and Proposition~7]{BT} and the approximation
property \cite[3.4--3.7]{BIMT} supplied by \thm{restore}.\\
\lem{cap} and \lem{ordcapture} &
Representation and preservation under small proper, countably
distributive forcing \cite[2.13--2.15, 2.25, 2.28]{BIMT}.\\
\lem{ordsets} and \lem{measuregraph} &
Detection by tower images \cite[2.3, 2.7, 2.13]{BIMT}
and the ultrafilter results \cite[3.1--3.2]{BIMT}.\\
\thm{high} &
Reflection and the Martin--Solovay construction
\cite[1.19, 2.1, proof of 3.1]{Steel}, with the second-player
alternative \cite[6.7]{Neeman}.\\
\bottomrule
\end{tabular}\par
\endgroup

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\end{document}